\documentclass[10pt,a4paper,twoside]{article}

\usepackage[textwidth=154mm,textheight=236mm,centering,headheight=16pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[sort,nocompress,noadjust,space]{cite}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathrsfs}

\usepackage{microtype,booktabs,tabularx,array,enumitem,fancyhdr,xcolor,needspace}
\definecolor{ink}{HTML}{162E42}
\definecolor{sea}{HTML}{05665F}
\usepackage[
colorlinks=true,
linkcolor=sea,
urlcolor=sea,
citecolor=sea,
bookmarksopen=true,
bookmarksopenlevel=1,
bookmarksdepth=2,
bookmarksnumbered=true
]{hyperref}
\hypersetup{
	pdftitle={Protected Structures and Protection Systems},
	pdfauthor={Rongchao Ma},
	pdfsubject={Foundations of protection theory},
	pdfkeywords={Protected structures, protection systems, non-collapse, irreducibility, compatibility, closeness under finite tests, completeness, universality}
}

\newtheoremstyle{result}{9pt}{5pt}{\itshape}{}{\normalfont\bfseries\color{ink}}{.}{.45em}{}
\newtheoremstyle{statement}{9pt}{5pt}{\normalfont}{}{\normalfont\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{foundationthm}[theorem]{Theorem}
\newtheorem{intervaltheorem}[theorem]{Theorem}
\newtheorem{actualprop}[theorem]{Proposition}
\newtheorem{actualcor}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{datatest}[theorem]{Consistency criterion}
\newtheorem{permissionthm}[theorem]{Theorem}
\newtheorem{permissionprop}[theorem]{Proposition}

\newtheorem{translationcor}[theorem]{Corollary}

\newtheorem{witnessresult}[theorem]{Theorem}
\newtheorem{rangethm}[theorem]{Theorem}

\newtheorem{marktransport}[theorem]{Proposition}
\newtheorem*{graphcriterion}{\hypertarget{graph-criterion}{Graph representation criterion}}
\newtheorem*{sixminimum}{\hypertarget{six-requests}{Six-request minimum with both antichains fixed}}
\newtheorem*{fccriterion}{\hypertarget{fc-test}{Finite criterion for FC-normal representability}}
\newtheorem{further}{Theorem}

\theoremstyle{statement}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\ISuc}{\mathcal I}
\newcommand{\Philo}{\Phi_{\min}}

\newcommand{\Phihi}{\Phi_{\max}}
\newcommand{\dataheading}[1]{\par\addvspace{8pt}\noindent{\large\sffamily\bfseries\color{ink}#1}\par\nobreak\smallskip}
\newcommand{\lead}[1]{\par\smallskip\noindent{\sffamily\bfseries\color{sea}#1}\enspace}

\newcommand{\Pow}{\mathcal P}
\newcommand{\nil}{\varnothing}
\newcommand{\KK}{\mathcal K}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\BB}{\mathcal B}
\newcommand{\FF}{\mathcal F}
\newcommand{\AAc}{\mathcal A}

\newcommand{\OO}{\mathcal O}
\newcommand{\TT}{\mathcal T}

\newcommand{\EE}{\mathcal E}
\newcommand{\SSy}{\mathsf S}
\newcommand{\PP}{\mathfrak P}
\newcommand{\Id}{\mathrm{id}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\Min}{\operatorname{Min}}

\newcommand{\Int}{\operatorname{Int}}

\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\one}{\mathbf 1}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\pref}[1]{Proposition~\ref{#1}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\cref}[1]{Corollary~\ref{#1}}
\newcommand{\Powfin}{\mathcal P_{\mathrm{fin}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=2pt,parsep=1pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.7em,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newcommand{\parttitle}[1]{%
	\par\Needspace{8\baselineskip}%
	\addvspace{1.6\baselineskip}%
	\refstepcounter{part}%
	\addcontentsline{toc}{part}{Part \thepart.\space #1}%
	\noindent{\sffamily\bfseries\color{sea}PART \thepart\quad / \quad\MakeUppercase{#1}\par}%
	\nobreak}

\newcommand{\Prot}{\operatorname{Prot}}
\title{\vspace{-1.6em}\sffamily\bfseries\color{ink}Protected Structures and Protection Systems}

\author{
	Rongchao Ma \\
	\textit{Department of Physics, University of Alberta} \\
	\textit{Edmonton, Alberta, Canada}
}

\date{\today}

\begin{document}
	\maketitle
	\thispagestyle{empty}
	\vspace{-.8em}

	\begin{abstract}
		We develop an axiomatic theory of protected structures and protection systems.
		A specified mathematical object is protected if it meets a prescribed preservation criterion under every active condition.
		Protection may be relational, as when a given subalgebra must lie in the commutant of an access algebra.
		
		A protected structure singles out a set of requirements that one candidate can meet simultaneously.
		Its underlying protection system specifies the elementary requirements, the permitted exact supports and the law of joint realizability.
		A presentation realizes this law by assigning to each candidate its exact support, the set of all requirements it meets.
		In a direct test, the specified object itself must meet the distinguished requirements.
		When the candidates are responses, these requirements certify protection precisely when every response meeting them preserves the object.
		
		We prove representation theorems for protected structures and protection systems and study non-collapse, irreducibility, compatibility, closeness under finite tests, completeness and universality.
		For fixed permissions, the possible laws form a	lattice isomorphic to the lattice of lower sets of the permission family ordered by inclusion.
		
		The presentations of a protection system collectively determine which jointly realizable sets are permitted as exact supports.
		Permissions outside the law can nevertheless determine whether the system decomposes into independent parts.
		We construct two protected structures on five elementary requirements with the same law, the same distinguished requirements, identical presentations and isomorphic permission families.
		Only one admits a common nontrivial factorization of its law and permissions.
	\end{abstract}

	\par
	
	\noindent{\small\textbf{Keywords}\quad
		\parbox[t]{.82\linewidth}{\raggedright
			Protected structures, protection systems, non-collapse, irreducibility,
			compatibility, closeness under finite tests, completeness, universality.}}\par
	\clearpage
	
	\begingroup
	\color{ink}
	\hypersetup{linkcolor=ink,linktoc=all}
	\small
	\setlength{\parskip}{0pt}
	\makeatletter
	\renewcommand*\l@part[2]{\par\addvspace{.35em}\noindent{\sffamily\bfseries #1}\par\nobreak}
	\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.3em}}
	\renewcommand*\l@subsection{\@dottedtocline{2}{2.3em}{3em}}
	\makeatother
	\fontsize{10}{11.2}\selectfont
	\tableofcontents
	\endgroup
	\clearpage

	\parttitle{Foundations of protection theory}

	\section{Introduction}
	\label{G:1}

	\subsection{Motivation and background}
	\label{sec:motivation}

	We introduce \emph{protected structures} and \emph{protection systems}
	to study which requirements can be met together and when meeting them
	guarantees the preservation of a specified mathematical object.
	Fix a preservation criterion and a set $C$ of active conditions.
	The \emph{protected locus} $\Prot(C)$ consists of the candidates meeting
	the criterion under every condition in $C$.  Protection of a given
	object $S_0$ means $S_0\in\Prot(C)$ (Definition~\ref{target}).
	
	The criterion may be relational.  Let $D$ and $N_0$ be subalgebras of
	an associative algebra.  If independence from access through $D$ means
	elementwise commutation, then $N_0$ is protected precisely when
	$N_0\subseteq D'$, where $D'$ is the commutant of $D$
	\cite{vonNeumann,Palmer}.  In a unital algebra over a field, admitting
	the scalar subalgebra ensures that $\Prot(D)$ is nonempty for every
	$D$.  The inclusion $N_0\subseteq D'$ can still fail.  Similarly, in
	viability theory \cite{Aubin}, a nonempty viability kernel can exclude
	the initial state of interest.
	
	\lead{Protected structures and protection systems.}
	Let $Q$ be a set of elementary requirements.  The \emph{exact support}
	of a candidate is the set of all requirements it meets.  A protected
	structure $\PP=(Q,\BB,\KK\,;\,M)$ specifies a family $\BB$ of permitted
	exact supports, a law $\KK$ of jointly realizable subsets of $Q$ and a
	distinguished set $M\subseteq Q$ to be realized by one candidate.
	For example, take $Q=\{a,b\}$ and permit only $Q$ as an exact support.
	A single candidate meeting both requirements realizes every subset
	of $Q$.  Thus $\{a\}\in\KK$ although $\{a\}\notin\BB$.
	
	The axioms require that $\KK$ be closed under taking subsets
	\eqref{ax:lower}, that every member of $\KK$ be contained in a member
	of $\BB\cap\KK$ \eqref{ax:cofinal}, and that $M\in\KK$ \eqref{markaxiom}.
	The first two axioms define the underlying protection system
	$\SSy=(Q,\BB,\KK)$ (Definitions~\ref{ax:structure}--\ref{generaloutput}).
	Thus the protected structures over $\SSy$ correspond precisely to the
	choices of $M$ in its law.
	
	\lead{Presentations and preservation.}
	A presentation of $\SSy$ consists of a set $W$ of candidates and a
	map $h:W\to\BB$ assigning their exact supports.  It must realize the
	law in the sense that
	\[
	W_h(A)=\{w\in W:A\subseteq h(w)\},\qquad
	\KK=\{A\subseteq Q:W_h(A)\ne\nil\}.
	\]
	A presentation of $\PP$ also retains $M$ (Definition~\ref{presentation}).
	In a direct presentation $W_h(C)=\Prot(C)$ (Definition~\ref{direct}).
	Thus $S_0$ is protected iff $C\subseteq h(S_0)$.  When this holds,
	we may take $M=C$ and record $S_0$ separately.
	In the commutant example, $Q=D$ and
	$h(N)=D\cap N'$ for each candidate subalgebra $N$.  Admitting the
	scalar subalgebra gives the full law $\Pow(D)$.  Protection of $N_0$
	under all of $D$ still requires $h(N_0)=D$.
	
	For responses, let $P_*\subseteq W$ be the independently specified
	class preserving $S_0$ under all active conditions.  The distinguished requirements
	certify preservation precisely when $\nil\ne W_h(M)\subseteq P_*$
	(Definition~\ref{certification}).  The weaker condition
	$W_h(M)\cap P_*\ne\nil$ gives a preserving response meeting $M$,
	but others meeting $M$ may fail to preserve $S_0$.
	
	\subsection{Main results}
	\label{architecture}
	
	\lead{Representation and reconstruction.}
	The first two axioms give $\KK=\bigcup_{B\in\BB\cap\KK}\Pow(B)$.
	Thus the inclusion $\BB\cap\KK\hookrightarrow\BB$ presents the system
	(\pref{basis}) and, with $M$ retained, the protected structure.
	If the tests and responses may vary, both admit realizations by
	outcome tests up to relabeling (\tref{realizationtheorem}).
	
	Write $\operatorname{Down}(\BB)$ for the poset of lower sets of $\BB$
	ordered by inclusion.  A lower set contains every permitted subset
	of each of its members.
	
	A morphism of protection systems is a map $f:Q\to Q'$ preserving
	permissions by inverse image and joint realizability by direct image.
	For protected structures we also require $f[M]=M'$
	(Definition~\ref{fw:arrows}).
	
	\clearpage
	\begin{theorem}[Reconstruction of protected structures and protection systems]\label{intro:reconstruction}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For fixed $Q$ and $\BB$, the assignment
			$\KK\mapsto\BB\cap\KK$ is an order isomorphism from the laws of
			protection systems $(Q,\BB,\KK)$ onto $\operatorname{Down}(\BB)$.
			
			\item On pairs $(Q,\BB)$ with maps that pull permitted supports
			back to permitted supports, $(Q,\BB)\mapsto\operatorname{Down}(\BB)$
			defines a contravariant functor to posets.  A map $f:Q\to Q'$
			sends $I'\in\operatorname{Down}(\BB')$ back to the lower set in
			$\BB$ generated by $\{f^{-1}[B']:B'\in I'\}$.  The Grothendieck
			construction of this functor is isomorphic to the category of
			protection systems.
			
			\item The category of protected structures is isomorphic to the
			category of elements of the functor sending a protection system to
			its law $\KK$ and a morphism $f$ to direct image $A\mapsto f[A]$.
		\end{enumerate}
		The isomorphisms in \textup{(ii)} and \textup{(iii)} preserve the
		sets $Q$ and the maps between them.
	\end{theorem}
	
	See \tref{lowerlaws} and \tref{permissionmaps}\textup{(iii)} for the
	proofs.  The laws for fixed permissions form a complete lattice.  Its
	least element, the empty law, admits no protected structure.
	
	\lead{What the presentations determine.}
	Now fix the law and vary the permissions.  We compare presentations
	as maps $W\to\Pow(Q)$ for each candidate set $W$.  Every support
	occurring in a presentation belongs to $\BB\cap\KK$, and the inclusion
	presentation realizes all of them.  The remaining permissions can
	affect whether the system decomposes into independent parts.
	
	A partition of $Q$ \emph{splits} a family $\mathcal F$ if, for every
	$A\subseteq Q$, one has $A\in\mathcal F$ exactly when each block $L$
	admits a $B\in\mathcal F$ with $A\cap L=B\cap L$.  The choice of $B$
	may depend on $L$.  A system on $Q\ne\nil$ is \emph{jointly irreducible} if no
	partition into at least two nonempty blocks splits both $\BB$ and
	$\KK$ (Definition~\ref{irreducibility}).  A \emph{minimal failure} is
	an inclusion-minimal subset of $Q$ outside $\KK$.
	
	\begin{theorem}[Hidden permissions and joint irreducibility]
		\label{intro:hidden}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For a protection system $(Q,\BB,\KK)$, the permission
			families on $Q$ giving exactly the same presentations of $\KK$
			are $(\BB\cap\KK)\cup F$, where $F\subseteq\Pow(Q)\setminus\KK$.
			
			\item Consider two systems on the same nonempty $Q$ with the same
			law and permission families related by a permutation of $Q$.
			Suppose both families are closed under arbitrary intersections,
			including the empty intersection.  Assume every singleton belongs
			to $\KK$ and each element of $Q$ lies in a minimal failure.
			Then five is the least size of $Q$ at which joint irreducibility
			can differ, even if the systems are required to share all
			presentations and a distinguished set $M$.
		\end{enumerate}
	\end{theorem}
	
	The proof in \tref{th:hidden} uses $Q=\{a,b,c,d,e\}$, $M=\{b\}$ and
	minimal failures $\{a,b\}$, $\{b,d\}$ and $\{c,e\}$.  The only rule
	on permitted supports is $\{a,b\}\to d$ in one system and
	$\{a,b\}\to c$ in the other.  Thus a support containing both $a$ and
	$b$ must contain the indicated third element.  Exchanging $c$ and $d$
	identifies the permission families.  Neither rule affects any member
	of $\KK$, so the two protected structures have identical presentations.
	
	In any split of the law, each minimal failure lies in one block.
	The only nontrivial split is therefore $\{a,b,d\}\mid\{c,e\}$.
	The first rule respects it.  Under the second rule, $\{a,b,c\}$ and
	$\nil$ are permitted, yet combining their traces on the first and
	second blocks, respectively, gives the forbidden support $\{a,b\}$.
	Testing admissible changes to the law recovers the full permission
	family (\tref{pt:recovery}).
	
	\lead{Six basic properties.}
	These are separate from the axioms (Section~\ref{basic-properties}).
	\begin{center}\small
		\renewcommand{\arraystretch}{1.06}
		\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
			\toprule
			Property (definition) & Criterion or test & Related results\\
			\midrule
			Non-collapse (\ref{noncollapse}) & Some candidate in $W_h(M)$ is viable. & \ref{pt:deletion}, \ref{survival}, \ref{orig17.2}\\
			Irreducibility (\ref{irreducibility}) & $W_h(A)\ne W_h(M)$ for all $A\subsetneq M$, or no nontrivial partition splits both $\BB$ and $\KK$. & \ref{essentialtests}, \ref{pt:arbblocks}, \ref{th:patterns}\\
			Compatibility (\ref{compatdef}) & For $\SSy$, $\bigcup_i A_i\in\KK$. For $\PP$, $M\cup\bigcup_i A_i\in\KK$. & \ref{pt:jointlaws}, \ref{pt:jointmark}, \ref{pooling}\\
			Closeness (\ref{closeness}) & Each finite test admits a matching family member. & \ref{finitecharacter}, \ref{th:closedlaw}\\
			Completeness (\ref{completeness}) & Every preserving response meets $M$, or all valid consequences are declared. & \ref{uniformmark}, \ref{fw:admission}, \ref{actualbound}\\
			Universality (\ref{universality}) & The object is initial or terminal for the chosen maps. & \ref{leastlawfamily}, \ref{fw:canonical}, \ref{universalmark}\\
			\bottomrule
		\end{tabularx}
	\end{center}
	
	\clearpage
	\subsection{Relation to existing theory}
	\label{related}
	
	\lead{The law of a protection system.}
	A presentation $h$ gives a relation between elementary requirements and
	candidates by $q\,R\,w$ iff $q\in h(w)$.  For a nonempty finite set of
	requirements, joint realizability is the incidence condition for a face
	of a Dowker complex \cite{Dowker,Robinson}.  Here $\nil\in\KK$ iff
	$W\ne\nil$.  For infinite $Q$, take all finite subsets as
	supports.  Adding $Q$ itself as a support leaves every finite face
	unchanged but makes the entire set of requirements jointly realizable.
	
	Dowker duality compares the complexes on the two sides of $R$.
	Chowdhury and M\'emoli~\cite{ChM} give a functorial formulation.
	Yoon~\cite{Yoon} gives proofs using poset fiber lemmas, and
	de Silva et al.~\cite{DSG} extend the comparison to multiway relations.
	Green et al.~\cite{Green} relate the hypergraph, formal context and
	Dowker cosheaves of a binary relation.  For a protection system, all presenting
	relations together determine $\BB\cap\KK$.  When arbitrary permission
	families are allowed, each set outside $\KK$ can be added to or
	removed from $\BB$ without changing any presentation (\tref{intro:hidden}).
	
	\lead{Implications in a system and in a presentation.}
	The relation $R$ defines a Galois connection \cite{Ore}.  In formal
	concept analysis \cite{Wille,GW}, candidates are objects and requirements
	are attributes.  The attribute closure of $A\subseteq Q$ is the
	intersection of the supports of all candidates meeting $A$.
	Dubois, Medina and Prade~\cite{DMP} compare methods for extracting
	implications from a context.  Antoni et al.~\cite{Antoni} study
	implications in heterogeneous contexts.
	
	A protection system has a second source of implications when $\BB$
	is a Moore family \cite{Moore,Birkhoff48,CM}.  The declared closure
	$\Phi A$ is then the intersection of all permitted supports containing
	$A$.  An implication may hold in every presentation of a system and
	fail on a permission outside the law.  For instance, in the second
	five-element system every realized support satisfies
	$\{a,b\}\to d$, yet the permitted support $\{a,b,c\}$ violates it.
	
	Tarski's axioms for consequence include finitarity
	\cite[Axiom~4, p.~64]{TarskiConsequence}.  We allow $q\in\Phi A$ even if
	$q\notin\Phi F$ for every finite $F\subseteq A$.
	For finite $Q$, the rules $A\to q$ for $q\in\Phi A\setminus A$ are
	definite Horn clauses \cite{Horn}, and their models are precisely
	the permitted supports.  Functional dependencies and implication
	bases give classical formulations of such rules \cite{Armstrong,GD}.
	
	Characteristic models generate the models of a finite Horn theory by
	nonempty intersections \cite[Theorem~2]{KKS}.  Translating between
	models and implications is a classical problem \cite{Khardon}.
	Recent work treats the $D$-base of a finite closure system \cite{ANV}
	and translation for acyclic convex geometries of bounded degree \cite{DOV}.
	To present a protection system, the realized supports must belong to
	$\BB\cap\KK$ and cover every member of $\KK$ by inclusion.  They need
	not generate $\BB$ by intersections (\sref{G:6}).
	
	\lead{Representations and morphisms.}
	For finite $\BB$, \tref{intro:reconstruction}\textup{(i)} yields a
	finite distributive lattice in lower-set form \cite{BirkhoffRings,Birkhoff,DP}.
	Its nonzero join-irreducibles are the laws $\Pow(B)$ for $B\in\BB$.
	On finite nonempty $Q$ one can encode a system by a monotone partial
	Boolean function \cite{Freivald,CHSW} on $\BB$ with zero set
	$\BB\cap\KK$.  Its maximal zeros and minimal ones form
	\hyperlink{dual-antichains}{dual antichains}~\cite{DefrainNourine}.
	
	As the permissions vary, the Grothendieck construction \cite{SGA,JacobsIndexed}
	assembles the orders of laws into the category of protection systems.
	The category of elements \cite{RiehlContext} then pairs a system with
	a member of its law to recover the category of protected structures
	(\tref{permissionmaps}\textup{(iii)}).
	Theorem~\ref{th:distinction} separates both categories from five
	alternatives, including lower families and closure spaces.
	It also proves inequivalence to the corresponding categories of
	binary Chu spaces \cite{PrattJ} and rules out fully faithful functors
	to them taking sets of requirements to row sets and their maps to row maps.
	
	\lead{Consistency and realizability.}
	Scott information systems \cite{Scott,LW} specify entailment on
	consistent finite premises.  In information frames, consistency can
	depend on a token \cite{Spreen}.  When $\BB$ is a Moore family, the
	closure $\Phi$ of a protection system acts on every subset of $Q$,
	including those outside the law.  For the rule systems of Marek,
	Nerode and Remmel~\cite{MarekNerodeRemmel}, we distinguish
	\hyperlink{rule-consistency}{monotonic closure} from
	\hyperlink{full-rules}{deductive closure under all rules}.
	
	Nourine and Vilmin~\cite{NourineVilmin} enumerate maximal closed sets
	avoiding prescribed pairs.  Hirai and Nakashima~\cite{HiraiNakashima}
	allow \hyperlink{implication-models}{forbidden premises}.
	Section~\ref{G:6} characterizes the protection laws induced by graphs
	of incompatible pairs and establishes \hyperlink{common-restrictions}{categorical separation}
	under common restrictions.
	
	\Needspace{12\baselineskip}
	\lead{Combination and factorization.}
	Combining two protection systems requires a choice of joint permissions
	and a joint law.  The classical local-to-global consistency problem asks
	when local relations are projections of a common relation \cite{BFMY}.
	Atserias and Kolaitis treat consistency over positive commutative
	monoids \cite{AK24}, explain why natural join can fail to witness
	consistency for annotated relations \cite{AK25}, and study witness
	functions under gamma acyclicity \cite{AK}.
	
	For finitely many disjoint systems with nonempty laws and product permissions,
	\tref{pt:jointlaws} describes all possible joint laws.  When two
	systems overlap, their permissions must be recovered exactly by
	projection.  To recover the local laws, each locally realizable set
	need only be contained in the projection of a permitted support
	belonging to the joint law.
	For protected structures the distinguished sets must also agree on
	the overlap and their union must be jointly realizable
	(\tref{fw:glue}).  Theorem~\ref{transfer} gives conditions under
	which a map of requirements preserves and reflects compatibility.
	
	Splitting a theory separates groups of variables that
	can vary independently \cite{Parikh,KM}.  L\'opez-Rodr\'iguez et
	al.~\cite{Carve} use a decomposition of a formal context to compute
	implications.  A factorization of a protection system must use one
	partition for both its law and its permissions.  The five-element
	example of \tref{th:hidden} and its \hyperlink{six-requests}{six-element
		refinement} show how permissions outside the law can change joint
	factorizations, symmetries and admissible revisions.
	
	\lead{Protected parts and preservation of the target.}
	Tarski's fixed point theorem \cite{Tarski} concerns monotone self-maps
	of complete lattices.  We start with a family of protected parts in
	a poset and characterize when every host has a greatest protected part
	(\tref{core}).  A host may contain a qualifying protected part even
	when its greatest protected part fails the criterion.  By \tref{markcore},
	testing the greatest part alone suffices for every host exactly when
	the qualifying parts form an upper set within the protected family.  Theorem~\ref{fw:transitioncore} applies
	these ideas to parts preserved under transitions.
	
	When a response acts in stages, Hoare's composition rule \cite{Hoare}
	and Dijkstra's weakest preconditions \cite{Dijkstra} provide two ways
	to reason through an intermediate state.  In Section~\ref{fw:information},
	the first stage must produce an outcome, every possible intermediate
	outcome must admit a continuation and every final outcome must pass
	the test.  Theorem~\ref{bridge} distinguishes soundness on a prescribed
	outcome domain from soundness on the outcomes of the responses that
	meet the requirements.
	
	In abstract interpretation \cite{CC}, completeness can concern the
	loss of precision under abstraction \cite{GRS}.  Ascari, Bruni and
	Gori~\cite{ABG} distinguish the precision of a result from that of
	the intermediate steps.  For a protected structure realized by
	responses, completeness at $M$ means $P_*\subseteq W_h(M)$.
	Soundness means $W_h(M)\subseteq P_*$ (Definition~\ref{completeness}).
	Theorem~\ref{fw:admission} characterizes the selections from a given
	stock that realize a prescribed protected structure.  It gives separate
	criteria for certification and for exact recognition of the preserving
	responses among those selected.  For the law of the full stock,
	\tref{pt:force} determines when every selection realizing that law
	retains a preserving response meeting $M$.
	
	\subsection{Organization and notation}
	
	Part~I (Sections~\ref{G:1}--\ref{sec:CombinationAlgebra}) develops the
	axioms of protected structures and protection systems, their six basic
	properties and their combinations.  Part~II (Sections~\ref{G:5}--\ref{sec:revision})
	studies representation, reconstruction, factorization and transfer.
	Part~III (Sections~\ref{G:7}--\ref{G:8}) treats protected parts, cores
	and limits.  In particular, a law is closed in the product topology
	exactly when every failure contains a finite failure
	(\tref{finitecharacter}).  Part~IV (Sections~\ref{fw:information}--\ref{sec:DiscussionConclusion})
	studies policies, composition and certification.  Appendix~\ref{fw:examples}
	gives examples and a simultaneous realization of laws by invariant parts.
	
	\lead{Notation.}
	Write $\nil$ for the empty set or family, $\mathbb N=\{0,1,\ldots\}$,
	and $\Pow(X)$ and $\Powfin(X)$ for the families of all subsets and
	all finite subsets of $X$, respectively.  Direct and inverse images
	are denoted by $f[A]$ and $f^{-1}[B]$.  In a poset,
	$\dn x=\{y:y\le x\}$ and $\up x=\{y:x\le y\}$.  For a family $I$
	of elements we use $\dn I=\bigcup_{x\in I}\dn x$ and likewise
	for $\up I$.
	
	\clearpage
	\section{Foundations of protected structures and protection systems}
	\label{foundation}
	
	A protected structure singles out requirements that one candidate
	can meet together.  Its underlying protection system records all
	such sets and the permitted exact supports.  The interpretation
	of the requirements determines what they guarantee about a
	specified object.
	
	\subsection{Protection of a specified object and joint realizability}
	
	\begin{definition}[Protection of a specified target]\label{target}
		Let $\mathcal S$ be a set of candidate targets and $\mathfrak A$ a set of
		conditions.  A preservation criterion is expressed by a relation
		$\triangleright\ \subseteq\mathfrak A\times\mathcal S$.  Write
		$a\triangleright S$ when $S$ meets the criterion under $a$.
		The \emph{active conditions} form a specified subset
		$C\subseteq\mathfrak A$.  Define the \emph{protected locus}
		\[
		\Prot(C)=\{S\in\mathcal S:(\forall a\in C)\ a\triangleright S\}.
		\]
		The specified target $S_0\in\mathcal S$ is \emph{protected under $C$}
		when $S_0\in\Prot(C)$.  In particular, $\Prot(\nil)=\mathcal S$.
	\end{definition}
	
	\lead{Elementary requirements and exact supports.}
	Let $Q$ be a set of \emph{elementary requirements} and $W$ a set of
	candidates.  A candidate may be an object tested directly or a
	\emph{response}, a fixed arrangement or a rule for intervening to
	preserve $S_0$.  Write $q\,R\,w$ when $w$ meets $q$, with $R\subseteq Q\times W$.  The \emph{support map} sends $w$ to its \emph{exact
		support} $h(w)=\{q\in Q:q\,R\,w\}$.  A family $\BB\subseteq\Pow(Q)$
	specifies the \emph{permitted exact supports}.  Permissions are
	unrestricted when $\BB=\Pow(Q)$.
	
	\begin{definition}[Support presentation and joint realizability]\label{support-presentation}
		A \emph{support presentation} consists of $W$ and a map $h:W\to\BB$.
		A \emph{witness} of $A\subseteq Q$ is a single $w\in W$ meeting
		every requirement in $A$.  Its support may strictly contain $A$.
		The witness sets and the induced \emph{law of joint realizability} are
		\begin{equation}\label{law}
			W_h(A)=\{w\in W:A\subseteq h(w)\},\qquad
			\KK_h=\{A\subseteq Q:W_h(A)\ne\nil\}.
		\end{equation}
		We call $q\in Q$ a \emph{request} and $A\subseteq Q$ a
		\emph{demand}.  It \emph{succeeds} if $A\in\KK_h$ and
		\emph{fails} otherwise.
	\end{definition}
	
	For direct tests, take $Q=\mathfrak A$, $W=\mathcal S$ and
	$h(S)=\{a:a\triangleright S\}$.  Then $C\in\KK_h$ means
	$\Prot(C)\ne\nil$.  Protection of $S_0$ means $C\subseteq h(S_0)$.
	
	\subsection{The protected-structure axiom system}\label{G:4:3}
	
	We now prescribe a law $\KK$ and distinguish a set $M\subseteq Q$
	to be realized.  The first two axioms express the fact that a witness
	of $A$ in \eqref{law} also witnesses every subset of $A$ and its
	own exact support.
	
	\begin{definition}[Protected-structure axioms]\label{ax:structure}
		Consider the data
		\[
		\PP=(Q,\BB,\KK\,;\,M),\qquad
		\BB,\KK\subseteq\Pow(Q),\qquad M\subseteq Q,
		\]
		where $Q$ is the set of elementary requirements, $\BB$ the family
		of permitted exact supports, $\KK$ the proposed law of joint
		realizability and $M$ the distinguished set of requirements.
		The \textbf{protected-structure axiom system}
		$\mathsf{Ax}_{\mathrm{ProtStr}}$ consists of the following conditions
		for $A,B\subseteq Q$.
		\begin{align}
			\text{Lower closure}\qquad
			& B\in\KK,\ A\subseteq B\ \Longrightarrow\ A\in\KK ,
			\tag{A1}\label{ax:lower}\\
			\text{Cofinality of permitted supports in the law}\qquad
			& A\in\KK\ \Longrightarrow\ (\exists H\in\BB\cap\KK)\ A\subseteq H ,
			\tag{A2}\label{ax:cofinal}\\
			\text{Joint realizability of }M\qquad
			& M\in\KK .\tag{A3}\label{markaxiom}
		\end{align}
	\end{definition}
	
	\begin{definition}[Protected structure]\label{protected}
		A \emph{protected structure} is a quadruple $\PP=(Q,\BB,\KK\,;\,M)$
		satisfying $\mathsf{Ax}_{\mathrm{ProtStr}}$
		(Definition~\ref{ax:structure}).  We call $M$ its \emph{mark}.
		A singleton mark is \emph{elementary}.
	\end{definition}
	
	In $\Pow(Q)$ a family is \emph{lower} if it contains
	every subset of each member.  A subfamily is \emph{cofinal} if
	every member of the family is contained in a member of the
	subfamily.  Thus (A1) makes $\KK$ lower in $\Pow(Q)$ and (A2)
	makes $\BB\cap\KK$ cofinal in $\KK$.
	
	By (A2)--(A3), some $H\in\BB\cap\KK$ contains $M$.  For example,
	let $Q=\{a,b\}$, $\BB=\{Q\}$ and $\KK=\Pow(Q)$.  Then $M=\{a\}$
	defines a protected structure even though $M\notin\BB$.  Every
	permitted support containing $a$ also contains $b$.
	
	\subsection{The protection-system axiom system}\label{G:4:2}
	
	Forgetting $M$ leaves the two axioms governing the permissions and the law.
	
	\begin{definition}[Protection-system axioms]\label{ax:system}
		On a set $Q$ of requirements consider
		\[
		\SSy=(Q,\BB,\KK),\qquad \BB,\KK\subseteq\Pow(Q),
		\]
		where $\BB$ specifies the permitted exact supports and $\KK$ is
		the proposed law of joint realizability.  The
		\textbf{protection-system axiom system} $\mathsf{Ax}_{\mathrm{ProtSys}}$
		consists of the following conditions for $A,B\subseteq Q$.
		\begin{align*}
			\text{Lower closure}\qquad
			& B\in\KK,\ A\subseteq B\ \Longrightarrow\ A\in\KK ,
			\tag*{\eqref{ax:lower}}\\
			\text{Cofinality of permitted supports in the law}\qquad
			& A\in\KK\ \Longrightarrow\ (\exists H\in\BB\cap\KK)\ A\subseteq H .
			\tag*{\eqref{ax:cofinal}}
		\end{align*}
	\end{definition}
	
	\begin{definition}[Protection system]\label{generaloutput}
		A \emph{protection system} is a triple $\SSy=(Q,\BB,\KK)$
		satisfying $\mathsf{Ax}_{\mathrm{ProtSys}}$
		(Definition~\ref{ax:system}).  Its \emph{protection law} is $\KK$.
	\end{definition}
	
	For a protected structure $\PP=(Q,\BB,\KK\,;\,M)$, the triple
	$\SSy=(Q,\BB,\KK)$ is its \emph{underlying protection system}.
	Writing $\PP=(\SSy,M)$ and $\operatorname{Mod}$ for the class of models, we obtain
	\[
	\PP\in\operatorname{Mod}(\mathsf{Ax}_{\mathrm{ProtStr}})
	\quad\Longleftrightarrow\quad
	\SSy\in\operatorname{Mod}(\mathsf{Ax}_{\mathrm{ProtSys}})
	\quad\text{and}\quad M\in\KK .
	\]
	
	Thus the protected structures over a fixed $\SSy$ correspond
	precisely to the members of $\KK$.  The empty law admits none.
	Every nonempty law contains $\nil$ by (A1), and $\{\nil\}$ is
	a law exactly when $\nil\in\BB$.  Neither unions nor intersections
	of permitted supports need be permitted.
	
	We also call $\PP$ a \emph{marked structure} and $(Q,\KK,M)$
	its \emph{marked law}.
	
	\lead{Morphisms.}
	A morphism carries jointly realizable sets forward.
	It must also pull back every permitted support, including those
	outside the law.
	
	\begin{definition}[Morphisms of protected structures and protection systems]\label{fw:arrows}
		A morphism from $\PP=(Q,\BB,\KK\,;\,M)$ to
		$\PP'=(Q',\BB',\KK'\,;\,M')$ is a function $f:Q\to Q'$ satisfying
		\begin{align*}
			H'\in\BB'&\ \Longrightarrow\ f^{-1}[H']\in\BB,\\
			A\in\KK &\ \Longrightarrow\ f[A]\in\KK',\\
			f[M]&=M'.
		\end{align*}
		For protection systems only the first two conditions are imposed.
		In each case an isomorphism is a morphism with an inverse morphism.
		
		The first condition alone says that $f$ \emph{preserves permissions}.
		We call a morphism of protected structures a \emph{marked
			morphism}.  A map is exact on verdicts if
		$A\in\KK\Longleftrightarrow f[A]\in\KK'$ for every $A\subseteq Q$.
		An automorphism is an isomorphism from an object to itself.
		A protected structure is \emph{rigid} if its only automorphism is the identity.
	\end{definition}
	
	\subsection{Presentations of protected structures and protection systems}\label{G:4:1}
	
	The data in Sections~\ref{G:4:3} and~\ref{G:4:2} specify a law.
	A presentation supplies candidates that realize it.
	
	\begin{definition}[Presentations of protected structures and protection systems]\label{presentation}
		A \emph{presentation} of $\PP=(Q,\BB,\KK\,;\,M)$ consists of a
		support presentation $h:W\to\BB$ (Definition~\ref{support-presentation})
		with $\KK_h=\KK$, together with $M$.  A presentation of the
		underlying $\SSy$ consists of $W,h$ with the same equality.
		
		A \emph{witnessed protected structure} additionally specifies
		$w_0\in W_h(M)$ in a presentation of $\PP$.  The candidate $w_0$
		may be an object tested directly or a response for a fixed target.
	\end{definition}
	
	\Needspace{10\baselineskip}
	\begin{proposition}[Presentation by permitted exact supports]\label{basis}
		Fix $Q$ and arbitrary permissions $\BB$.  A family
		$\KK\subseteq\Pow(Q)$ is the law of some $h:W\to\BB$ exactly
		when it is lower and
		\begin{equation}\label{cofinalbasis}
			A\in\KK\ \Longrightarrow\ (\exists B\in\BB\cap\KK)\ A\subseteq B .
		\end{equation}
		In that case the inclusion $\BB\cap\KK\hookrightarrow\BB$
		presents the protection system $(Q,\BB,\KK)$ and, with $M$
		retained, each protected structure over it.
	\end{proposition}
	
	\begin{proof}
		If $w$ witnesses $A$, it witnesses every subset of $A$ and its
		own support $h(w)\in\BB$.  This proves both conditions.
		Conversely, put $W=\BB\cap\KK$ and $h(B)=B$.  Every $A\in\KK$
		has a witness by \eqref{cofinalbasis}.  Lower closure gives
		$A\in\KK$ whenever $A\subseteq h(B)$ for some $B\in W$.
		In particular, each $M\in\KK$ has a witness in this presentation.
	\end{proof}
	
	We call this the \emph{inclusion presentation}.  In comparing
	permissions on a common $Q$ we regard support maps as maps
	into $\Pow(Q)$.
	
	\phantomsection\label{gridpreview}
	\lead{What the presentations determine.}
	In every presentation, each realized support lies in $\BB\cap\KK$.
	The inclusion presentation realizes all of them.  Hence the
	presentations together determine $\BB\cap\KK$.  On $Q=\{a,b\}$,
	for example, the law $\KK=\Pow(\{a\})$ has the same presentations
	under $\BB=\Pow(Q)$ as under $\BB'=\{\nil,\{a\},Q\}$.
	Both systems admit $M=\{a\}$.  Only the first permits $\{b\}$
	as an exact support if the law is enlarged.  The example in
	\tref{intro:hidden} shows how such permissions can affect
	factorization even with the law fixed.
	
	\lead{Individual and joint realizability.}
	For $A\subseteq Q$, compare
	\[
	(\forall q\in A)(\exists w\in W)\ q\in h(w)
	\qquad\text{and}\qquad
	(\exists w\in W)(\forall q\in A)\ q\in h(w).
	\]
	Only the second requires one witness for all of $A$.  In particular,
	$W_h(\nil)=W$, so $\nil\in\KK_h$ exactly when $W\ne\nil$.
	For any family $\KK\subseteq\Pow(Q)$ put
	$U(\KK)=\{q\in Q:\{q\}\in\KK\}$.  In a presentation,
	\[
	\KK_h=\bigcup_{w\in W}\Pow(h(w)),\qquad U(\KK_h)=\bigcup_{w\in W}h(w).
	\]
	The law can lose witness identities, multiplicities and even
	some exact supports.  If $u\ne v$ and $h(u)\subseteq h(v)$, deleting
	$u$ leaves $\KK_h$ unchanged.  In a finite incidence relation
	the total weight of a nonempty face counts its common witnesses
	\cite{Robinson,HS}.  Duplicating a candidate increases this count on every
	nonempty subset of its support and leaves all verdicts unchanged.
	
	\lead{Transport of witnesses.} A morphism $f$ alone does not specify where a witness goes.
	For presentations $h:W\to\BB$ and $h':W'\to\BB'$, a map
	$a:W\to W'$ preserves exact coverage over $f$ when
	$h(w)=f^{-1}[h'(a(w))]$ for all $w\in W$.  To transport a
	designated witness also require $a(w_0)=w'_0$.
	
	\lead{Which witness sets come from a presentation?}
	The sets $V(A)\subseteq W$ must encode conjunction by intersection.
	
	\begin{theorem}[Witness representation, permitted supports and conjunction]
		\label{conj}
		Let $V:\Pow(Q)\to\Pow(W)$ be a map.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Representation.} The map $V$ equals $W_h$ for a unique unrestricted map $h:W\to\Pow(Q)$ iff
			\begin{align}
				V(\nil)&=W,\tag{GP1}\\
				V\left(\bigcup\AAc\right)&=\bigcap_{A\in\AAc}V(A)
				&&(\nil\ne\AAc\subseteq\Pow(Q)).\tag{GP2}
			\end{align}
			
			\item \textup{Permitted supports.} Under \textup{(GP1)--(GP2)}, if a permitted family $\BB$ is prescribed, the additional necessary and sufficient condition is $\{q:w\in V(\{q\})\}\in\BB$ for every $w$.
			
			\item \textup{Conjunction alone.} Condition \textup{(GP2)} alone is equivalent to saying that, for each $w$, the family of $A$ with $w\in V(A)$ is empty or is the power set of one subset of $Q$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Both identities follow from containment in a fixed support. Conversely set $h(w)=\{q:w\in V(\{q\})\}$. Decomposition into singletons proves the equation for nonempty $A$, and (GP1) handles the empty set. The singleton values force uniqueness.
			
			\item Uniqueness makes the stated membership test necessary and sufficient for $h$ to take values in $\BB$. For example, one response with empty support satisfies both identities but is disallowed when $\nil\notin\BB$.
			
			\item For $A\subseteq B$, (GP2) applied to $B=A\cup B$ gives
			$V(B)\subseteq V(A)$.  For each $w$, the family
			$\{A:w\in V(A)\}$ is therefore lower.  If nonempty, it contains
			its union by (GP2), so it is the power set of that union.
			The converse follows by testing membership of each $w$.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	For direct tests, (GP1) reads $\Prot(\nil)=\mathcal S$ and
	(GP2) takes unions of active sets to intersections of protected loci.
	
	For $W\ne\nil$, the map $V(A)=\nil$ satisfies (GP2) alone.
	With one candidate and two requirements, admitting the candidate
	exactly for $|A|\le1$ gives (GP1) alone.  On an infinite $Q$,
	admitting it exactly for finite $A$ gives (GP1) and every finite
	conjunction but violates (GP2).  Two members of $\KK$ can have
	disjoint witness sets.  Their union then lies outside $\KK$.
	
	\lead{Comparing elementary requirements.}
	When a preorder $q\le r$ means that $r$ is at least as demanding as $q$, the implication $r\in h(w)\Rightarrow q\in h(w)$ is a further assumption. It means exactly that each support is lower in that preorder. If no order is supplied, the largest preorder consistent with the supports has
	\[
	q\le_h r \quad\Longleftrightarrow\quad
	W_h(\{r\})\subseteq W_h(\{q\}).
	\]
	Inclusion is reflexive and transitive, and every compatible preorder is contained in $\le_h$. This preorder compares requests. Inclusion compares demands.
	
	\subsection{The axioms on a consequence signature}\label{systemaxioms}
	
	For some protection systems, implications among elementary
	requirements determine the permitted exact supports.  The axioms
	then admit a formulation in terms of closure.  We first identify
	the families $\BB$ for which this formulation applies.
	
	\lead{Permissions given by implications.}
	An implication $A\Rightarrow B$ requires each permitted support
	containing $A$ to contain $B$.  We write $a\Rightarrow b$ for
	the corresponding implication between singletons.
	
	\begin{definition}[Consequence signature and its permitted supports]
		\label{consequence}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Consequence signature.} A consequence signature consists of a set $Q$ of elementary requirements and an operator $\Phi:\Pow({Q})\to\Pow({Q})$ satisfying
			\begin{align}
				A&\subseteq\Phi A,\tag{C1}\\
				A\subseteq B&\ \Longrightarrow\ \Phi A\subseteq\Phi B,\tag{C2}\\
				\Phi\Phi A&=\Phi A.\tag{C3}
			\end{align}
			
			These conditions are extensivity, monotonicity and idempotence,
			respectively.  Such a $\Phi$ is called a \emph{closure operator}.
			The members of $\Phi A=\Phi(A)$ are the declared consequences of $A$.
			
			\item \textbf{Permitted supports.} A set $B$ is \emph{$\Phi$-closed}
			if $\Phi B=B$.  The permitted supports for this signature are
			$\CC_\Phi=\Fix\Phi=\{B\subseteq Q:\Phi B=B\}$.
		\end{enumerate}
	\end{definition}
	
	If $A\subseteq B$ and $B$ is permitted, then $\Phi A\subseteq\Phi B=B$.
	In particular, every permitted support contains $\Phi\nil$.
	A family of implications defining the same closed sets is an
	\emph{implication basis} for $\Phi$.  Different bases can affect
	the cost of computing closures \cite{BN}.
	
	\Needspace{7\baselineskip}
	\begin{proposition}[Permission families defined by closure operators]\label{moore}
		A family $\BB$ has a least member above every $A\subseteq Q$ iff
		it is a \emph{Moore family}, that is, closed under arbitrary
		intersections including the empty intersection $Q$.  The unique
		closure operator with these fixed sets is then
		\[
		\Phi A=\bigcap\{B\in\mathcal B:A\subseteq B\}.
		\]
	\end{proposition}
	
	\begin{proof}
		Use the Moore correspondence \cite{Moore,Birkhoff48,CM}. A least extension of an intersection lies in every factor, hence equals that intersection. Conversely the displayed intersection is the least extension and so defines the unique closure. The empty intersection forces $Q$.
	\end{proof}
	
	\begin{example}[Exclusive alternatives]\label{exclusivesupport}
		On $Q=\{a,b\}$ take $\BB=\{\{a\},\{b\}\}$.  Each candidate must
		meet exactly one requirement.  The empty set has no least permitted
		extension, and $Q$ has no permitted extension.  Closing $\BB$ under
		arbitrary intersections adds both $\nil$ and $Q$.  The enlarged
		family admits the full law $\Pow(Q)$, which was impossible under
		the original permissions.
	\end{example}
	
	For arbitrary $\BB$ use the formula of \pref{moore} with
	$\bigcap\nil=Q$.  Its fixed sets are precisely the intersections
	of subfamilies of $\BB$, including $Q$.  This preserves all
	implications valid on $\BB$ but may admit forbidden supports.
	The criterion in \pref{basis} applies directly to the original $\BB$.
	
	\lead{The axioms in terms of closure.}
	When $\BB=\Fix\Phi$ the permissions and $\Phi$ determine one another
	by \pref{moore}.  In this case we write
	\begin{equation}\label{structure}
		\SSy=(Q,\Phi,\KK),\qquad \PP=(Q,\Phi,\KK\,;\,M).
	\end{equation}
	
	For such a signature, $\mathsf{Ax}_{\mathrm{ProtStr}}$
	(Definition~\ref{ax:structure}) has the following equivalent form.
	\begin{align}
		\text{Lower closure}\qquad & B\in\KK\ \text{and}\ A\subseteq B\ \Longrightarrow\ A\in\KK, \tag{P1}\\
		\text{Closure under consequences}\qquad & A\in\KK\ \Longrightarrow\ \Phi A\in\KK, \tag{P2}\\
		\text{Joint realizability of }M\qquad & M\in\KK .\tag{P3}\label{mark-closed}
	\end{align}
	Conditions (P1)--(P2) define a \emph{joint protection law} on
	$(Q,\Phi)$.  They are equivalent as a pair to (A1)--(A2).
	Indeed, (P1) is (A1).  Given $A\in\KK$, (A2) supplies a successful
	closed $B$ containing $A$.  Since $\Phi A\subseteq B$, lower
	closure gives (P2).  Conversely, under (P2) the set $\Phi A$
	itself supplies the extension in (A2).  Condition (P3)
	is unchanged from (A3).  In particular,
	\begin{equation}\label{consequenceequiv}
		A\in\KK\quad\Longleftrightarrow\quad\Phi A\in\KK .
	\end{equation}
	In every presentation on this signature, $A$ and $\Phi A$ even
	have the same witnesses.  If $A\subseteq h(w)$, then
	$\Phi A\subseteq\Phi h(w)=h(w)$.  Extensivity gives the converse.
	
	\begin{proposition}[Independence of the consequence axioms]\label{cind}
		On finite carriers the following failures are possible.
		\begin{enumerate}[beginpenalty=10000,label=\textup{(C\arabic*)},leftmargin=3.1em]
			\item \textup{Extensivity} can fail under (C2) and (C3).
			\item \textup{Monotonicity} can fail under (C1) and (C3).
			\item \textup{Idempotence} can fail under (C1) and (C2).
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,label=\textup{(C\arabic*)},leftmargin=3.1em]
			\item On a nonempty set the constant empty operator fails only (C1).
			\item On $\{a,b\}$ send $\nil$ to $Q$ and fix every nonempty set.
			This is extensive and idempotent, while $\nil\subseteq\{a\}$ violates (C2).
			\item On $\{a,b,c\}$ adjoin $b$ if $a$ is in the input and $c$ if $b$ is in the input, applying both tests to the original input.
			This is extensive and monotone. Its first and second values on $\{a\}$ differ.\qedhere
		\end{enumerate}
	\end{proof}
	
	The last example applies the two rules just once.  To obtain
	a closure operator, take the intersection of all supersets of the
	input satisfying both implications.  This construction also works
	for infinite sets of implications.
	
	\subsection{Protection in direct and response presentations}\label{relational}
	
	For a protected structure $\PP=(\SSy,M)$, every presentation
	supplies at least one witness of $M$.  The preservation test
	depends on whether the candidates are the objects themselves or
	responses for an object fixed in advance.
	
	\begin{definition}[Direct presentation]\label{direct}
		For the relation of Definition~\ref{target}, take $Q=\mathfrak A$,
		$W=\mathcal S$ and $h(S)=\{a\in Q:a\triangleright S\}$.  With any
		$\BB$ containing $h[\mathcal S]$, this is a \emph{direct presentation}
		of $\SSy=(Q,\BB,\KK_h)$.  For every $A\subseteq Q$,
		$W_h(A)=\Prot(A)$.
	\end{definition}
	
	For active conditions $C$ we therefore have
	\[
	\begin{aligned}
		(\SSy,C)\text{ is a protected structure}
		&\quad\Longleftrightarrow\quad \Prot(C)\ne\nil,\\
		S_0\text{ is protected under }C
		&\quad\Longleftrightarrow\quad S_0\in\Prot(C)
		\quad\Longleftrightarrow\quad C\subseteq h(S_0).
	\end{aligned}
	\]
	In the second case, taking $M=C$ and $w_0=S_0$ gives a witnessed
	protected structure.  Equivalently, one may test $C$ in the law
	induced by restricting $h$ to $\{S_0\}$.  This restriction can
	change the system.
	
	\lead{Relational protection.}
	Independence from access here means elementwise commutation.
	
	\begin{definition}[Access--commutant protection]\label{commutant}
		Let $B$ be an associative algebra, let $D\subseteq B$ be a specified
		access set or access subalgebra, and let $\mathcal N$ be a family of
		candidate subalgebras of $B$.  For $a\in D$ and $N\in\mathcal N$ set
		\[
		a\triangleright_{\rm com}N
		\quad\Longleftrightarrow\quad
		an=na \quad\text{for every } n\in N .
		\]
		For $A\subseteq D$ let $A'=\{b\in B:(\forall a\in A)\ ab=ba\}$
		be the commutant in $B$ \cite[Definition~1.1.4]{Palmer}.  The protection criterion for a specified
		$N_0\in\mathcal N$ under $A$ is $N_0\subseteq A'$.
	\end{definition}
	
	For this direct presentation take $Q=D$ and $W=\mathcal N$.
	Writing $N'$ for the commutant of $N$ in $B$, we obtain
	\[
	h(N)=D\cap N',\qquad
	\Prot(A)=\{N\in\mathcal N:N\subseteq A'\},\qquad
	\KK_h=\bigcup_{N\in\mathcal N}\Pow(D\cap N').
	\]
	Under full access $D$, the commutant $D'$ itself is protected if
	$D'\in\mathcal N$.  Smaller subalgebras can qualify even when
	$D'$ is excluded from $\mathcal N$.
	
	Let $B=M_2(F)$ over a field $F$.  Take $D$ to be the diagonal subalgebra,
	$\mathcal N=\{F1,D,B\}$ and $\BB=\Pow(D)$.  Commuting with the matrix unit $E_{11}$
	forces both off-diagonal entries to vanish, so $D'=D$.
	The scalar subalgebra $F1$ gives $h(F1)=D$ and
	$\KK_h=\Pow(D)$.  Thus $M=D$ defines a protected structure.
	The target $D$ is protected, whereas $B$ fails the test since
	$E_{11}E_{12}=E_{12}$ and $E_{12}E_{11}=0$.
	
	\begin{definition}[Certification of preservation by response tests]\label{certification}
		Let $h:W\to\BB$ present a protection system $\SSy$
		by responses for a specified object $S_0$.  For each active
		condition $a\in C$ let $P_a(S_0)\subseteq W$ consist of the
		responses preserving $S_0$ under $a$, as determined independently
		of the requirements in $Q$.  Put
		\[
		P_*=\bigcap_{a\in C}P_a(S_0),\qquad \bigcap\nil=W .
		\]
		In a protected structure $\PP=(\SSy,M)$, the requirements $M$ \emph{certify preservation}
		of $S_0$ under $C$ in this presentation when
		$\nil\ne W_h(M)\subseteq P_*$.  A specified response $w_0$
		preserves $S_0$ precisely when $w_0\in P_*$.  To infer this
		from the certificate one must verify $w_0\in W_h(M)$.
	\end{definition}
	
	For fixed $w$, writing $a\triangleright_w S_0$ for
	$w\in P_a(S_0)$ recovers Definition~\ref{target} with the same
	response at every condition.  For any proposed $M\subseteq Q$,
	the three tests are
	\[
	\begin{array}{ll}
		\text{attainable preservation} & P_*\ne\nil,\\
		\text{a preserving witness of }M & W_h(M)\cap P_*\ne\nil,\\
		\text{certification by }M & \nil\ne W_h(M)\subseteq P_* .
	\end{array}
	\]
	A preserving response may miss $M$, and some witnesses of $M$
	may fail to preserve $S_0$.  Axiom (A3) ensures existence in the
	last test.  The inclusion depends on the interpretation.
	
	\subsection{Six basic properties of protection}\label{basic-properties}
	
	Fix $\PP=(Q,\BB,\KK\,;\,M)$ with underlying system $\SSy=(Q,\BB,\KK)$.
	The six properties are separate from the axioms.  Compatibility and
	joint irreducibility depend only on these data.  Non-collapse also
	requires a presentation and a choice of viable candidates.
	
	\begin{definition}[Non-collapse]\label{noncollapse}
		Let $h:W\to\BB$ present $\PP$ and let $W_+\subseteq W$ be an
		independently specified class of viable candidates.
		The protected structure satisfies \emph{non-collapse} relative
		to $h,W_+$ when
		\[
		W_h(M)\cap W_+\ne\nil .
		\]
		To require that \emph{every} witness be viable, with existence,
		use $\nil\ne W_h(M)\subseteq W_+$.  For a specified witness
		$w_0$ the test is $w_0\in W_h(M)\cap W_+$.
	\end{definition}
	
	In a direct presentation this asks whether
	$\Prot(M)\cap W_+\ne\nil$.  For a specified target the test is
	$S_0\in\Prot(M)\cap W_+$.  In the matrix example take $W_+$ to
	consist of the nonscalar candidates.  The candidate families
	$\{F1,B\}$ and $\{F1,B,D\}$ give the same protected structure
	with $M=D$, yet only the second has a viable witness of $D$.
	
	For viable preserving responses use
	$W_+\cap P_*$.  For $\SSy$, specify the sets in $\KK$ at which non-collapse is required.
	
	\begin{definition}[Irreducibility]\label{irreducibility}
		In a presentation $h$ of $\PP$, the distinguished set $M$ is
		\emph{irreducible for its witnesses} if $W_h(A)\ne W_h(M)$
		for each $A\subsetneq M$.
		
		For a family $\mathcal F\subseteq\Pow(Q)$ write
		$\mathcal F|_C=\{H\cap C:H\in\mathcal F\}$.  A partition $\pi$ of
		$Q$ into nonempty blocks \emph{splits} $\mathcal F$ if for every
		$A\subseteq Q$,
		\[
		A\in\mathcal F\quad\Longleftrightarrow\quad
		(\forall C\in\pi)\ A\cap C\in\mathcal F|_C .
		\]
		For $Q\ne\nil$ call a protected structure \emph{jointly irreducible}
		if no partition with at least two blocks splits both $\BB$ and $\KK$.
		This also defines joint irreducibility of $\SSy$.
		In a splitting of $\PP$, the distinguished set on a block $C$
		is $M\cap C$.
	\end{definition}
	
	The first test asks whether removing any requirement enlarges
	the witness set, which in a direct presentation is the protected
	locus.  Applied to a set $A$ outside the law, the same test says
	that every proper subset succeeds, since $W_h(A)=\nil$.
	Such an $A$ is a \emph{minimal failure}.  The second test concerns
	independent choices on disjoint blocks of requirements.
	
	\begin{definition}[Compatibility]\label{compatdef}
		A family $(A_i)_{i\in I}$ of subsets of $Q$ is
		\emph{compatible with the mark} in $\PP$ when
		$M\cup\bigcup_{i\in I}A_i\in\KK$.  In $\SSy$ it is
		\emph{compatible} when $\bigcup_{i\in I}A_i\in\KK$.
		To retain a designated witness $w_0$ of $M$, require
		$\bigcup_{i\in I}A_i\subseteq h(w_0)$.
	\end{definition}
	
	In a direct presentation put $L=\bigcap_i\Prot(A_i)$, with empty
	intersection $\mathcal S$.  Compatibility requires $L\ne\nil$,
	and compatibility with $M$ requires $L\cap\Prot(M)\ne\nil$.
	To retain a specified $S_0\in\Prot(M)$ require $S_0\in L$.
	
	\lead{Global compatibility.}
	The individually realizable requirements are \emph{globally compatible} when $U(\KK)\in\KK$.
	
	\Needspace{7\baselineskip}
	\begin{definition}[Closeness under finite tests]\label{closeness}
		For $H,H'\subseteq Q$ and a finite $F\subseteq Q$, write
		$H\equiv_F H'$ when $H\cap F=H'\cap F$.  A set $H$ lies in the
		closure of $\mathcal F\subseteq\Pow(Q)$ for this comparison when
		\[
		(\forall F\subseteq Q\text{ finite})(\exists H'\in\mathcal F)
		\quad H'\equiv_F H .
		\]
		The family is \emph{closed} if every such $H$ belongs to it.
	\end{definition}
	
	Identifying each subset of $Q$ with its indicator function gives
	the product topology on $\{0,1\}^{Q}$ with discrete factors.
	Agreement on $F$ includes both positive and negative answers.
	Here closedness is a property of a family such as $\BB$, $h[W]$
	or $\KK$.  For $\KK$, this test reduces to finite detection
	of failures (\tref{finitecharacter}).  In Definition~\ref{consequence}, $\Phi$-closedness
	is a property of an individual subset of $Q$.
	
	\lead{Comparing whole structures.}
	To compare $\PP$ with $\PP'=(Q,\BB',\KK'\,;\,M')$ choose finite
	sets $F\subseteq Q$ and $E_{\BB},E_{\KK}\subseteq\Pow(Q)$.
	The structures agree on these tests when
	\[
	M\cap F=M'\cap F,\qquad
	\BB\cap E_{\BB}=\BB'\cap E_{\BB},\qquad
	\KK\cap E_{\KK}=\KK'\cap E_{\KK}.
	\]
	For protection systems omit the first equality.  Each set of
	tests is finite, even when a demand tested for membership is infinite.
	
	\begin{definition}[Completeness]\label{completeness}
		Fix a presentation by responses and $P_*$ as in
		Definition~\ref{certification}.  For $\PP=(\SSy,M)$, the test at $M$ is \emph{sound} when $W_h(M)\subseteq P_*$,
		\emph{complete} when $P_*\subseteq W_h(M)$ and \emph{exact}
		when $W_h(M)=P_*$.  For any $A\subseteq Q$ use the same
		conditions with $A$ in place of $M$.
	\end{definition}
	
	Certification requires soundness and the existence of a witness.
	Completeness requires that every preserving response meet the
	requirements.  If $W_h(A)=P_*=\nil$, the test at $A$ is exact
	but $A$ cannot define a protected structure over $\SSy$.
	
	\lead{Completeness of consequences.}
	The \emph{actual reply} at a demand $A$ is the set of requests met by every
	witness of $A$.  Write $\Psi_h$ for the \emph{actual consequence operator} given by
	\[
	\Psi_h(A)=\bigcap_{w\in W_h(A)}h(w),\qquad \bigcap\nil=Q .
	\]
	A declared consequence operator $\Phi$ as in
	Definition~\ref{consequence} is \emph{sound for $h$} if
	$\Phi A\subseteq\Psi_h(A)$ for every $A$ and \emph{complete for $h$}
	if $\Psi_h(A)\subseteq\Phi A$ for every $A$.  This comparison
	makes sense for arbitrary permissions.  Taking $\BB=\Fix\Phi$
	ensures soundness by closedness of each $h(w)$.
	
	In a direct presentation, completeness of $\Phi$ means that for every
	$A\subseteq Q$ and $q\notin\Phi A$ some target in $\Prot(A)$
	fails $q$.  Together, soundness and completeness give $\Phi=\Psi_h$.
	
	\begin{definition}[Universality]\label{universality}
		Fix a category of objects and admissible maps.  An object is \emph{initial} if it has
		exactly one map to each object in the category and \emph{terminal}
		if it receives exactly one map from each object.  In an inclusion
		order these questions concern the least and greatest objects,
		respectively.
	\end{definition}
	
	Order the laws admitting $M$ on fixed $Q,\BB$ by inclusion.
	An initial object is a least such law.
	For presentations of a fixed system with maps $a:W\to W'$ satisfying
	$h'\circ a=h$, the inclusion presentation of \pref{basis} is
	terminal.  Indeed the unique map into it sends $w$ to $h(w)$.
	
	\subsection{The order of protection laws}\label{order-laws}
	
	Fix $Q,\BB$ and order systems by inclusion of their laws.  By
	\pref{basis}, a family $\KK$ is a protection law exactly when
	\[
	\KK=\bigcup_{B\in\BB\cap\KK}\Pow(B).
	\]
	Axiom (A1) gives inclusion from right to left and (A2) the reverse.
	
	\begin{permissionthm}[Lower-set representation and lattice operations on laws]\label{lowerlaws}
		Let $\LL(\BB)$ denote the laws satisfying \textup{(A1)--(A2)} on $(Q,\BB)$, and let $\operatorname{Down}(\BB)$ be the family of lower sets of the poset $(\BB,\subseteq)$. For $I\subseteq\BB$ put $\dn I=\bigcup_{B\in I}\Pow(B)$,
		the downward closure in $\Pow(Q)$.  For $B\in\BB$ the law
		$\Pow(B)$ is the \emph{principal law} generated by $B$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Lower-set representation.} The maps
			\[
			\LL(\BB)\ \longrightarrow\ \operatorname{Down}(\BB),\quad
			\KK\longmapsto\BB\cap\KK,\qquad
			I\longmapsto\dn I
			\]
			are inverse order isomorphisms for inclusion.
			\item \textup{Lattice operations.} In particular, $\LL(\BB)$ is a complete lattice. For any family of its members,
			\[
			\bigvee_{i\in D}\KK_i=\bigcup_{i\in D}\KK_i,\qquad
			\bigwedge_{i\in D}\KK_i
			=\dn\Bigl(\BB\cap\bigcap_{i\in D}\KK_i\Bigr).
			\]
			For $D=\nil$ the ambient intersection is $\Pow(Q)$, so the greatest law is $\dn\BB$ and the least is $\nil$.
		\end{enumerate}
	\end{permissionthm}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By (A1)--(A2), $\KK=\dn(\BB\cap\KK)$. For $I$ lower in $\BB$, its downward closure is presented by $I$ and $\BB\cap\dn I=I$. Both maps are monotone.
			\item Transport union and intersection of lower sets through this isomorphism, using that downward closure commutes with unions.\qedhere
		\end{enumerate}
		
	\end{proof}
	
	The meet is the largest law in $R=\bigcap_i\KK_i$.  It equals
	$R$ precisely when $R$ satisfies (A2).  In particular, $\BB=\nil$
	allows only the empty law, whereas $\BB=\{\nil\}$ also allows
	$\{\nil\}$.
	
	\lead{A meet can lose the distinguished requirements.}
	On $Q=\{a,b,c\}$ permit only $\{a,b\}$ and $\{a,c\}$.  The two
	principal laws intersect in $\Pow(\{a\})$.  This intersection
	contains no permitted support, so their meet is empty.  Both
	systems admit $M=\{a\}$, yet the system given by their meet
	admits no protected structure.
	
	\lead{Adding a candidate.}
	The supports that can be added to a presentation without changing
	the law are precisely $\BB\cap\KK$.  An added candidate witnesses
	its whole support, and (A1) accounts for every subset.  This
	criterion leaves open which supports already occur.
	
	\lead{A partial Boolean function.}
	Put $D=\BB$.  On $D$ set $p(B)=0$ for success and $p(B)=1$
	for failure.  Under $0<1$, (A1) makes $p$ monotone on its domain.
	Conversely, a monotone partial map $p:\Pow(Q)\rightharpoonup\{0,1\}$
	with domain $D$ determines a system and a total extension by
	\[
	\BB=D,\qquad \KK=\dn p^{-1}[\{0\}],\qquad
	\widehat p(A)=\min\{p(B):B\in D,\ A\subseteq B\},\quad \min\nil=1 .
	\]
	The zeros are lower in $D$, so \tref{lowerlaws} shows that the two constructions are inverse. Enlarging $A$ removes upper bounds from the minimum, making $\widehat p$ monotone. It agrees with $p$ on $D$, and every monotone extension is bounded above by each term in the minimum. Thus $\widehat p$ is the greatest monotone total extension, with zero set $\KK$. An undefined input is forbidden as an exact support but may succeed through a larger one. In particular, a mark may lie outside $D$.
	
	On a finite nonempty carrier, preservation of the two-element order in the sense of \cite[Definition~1.2]{CHSW} is monotonicity on comparable inputs in $D$.  Equivalently, no input assigned $1$ lies below an input assigned $0$.  This is the positive extension criterion of Zuev \cite{Zuev}, as stated in \cite[p.~313]{CHI}.
	
	\subsection{Protected structures over a fixed system}\label{marks-and-witnesses}
	
	The law of $\SSy$ determines which sets $M$ define protected
	structures over it.  The permissions constrain what else a
	witness of $M$ must meet in every presentation.
	
	\lead{Extremal laws.}
	Call the empty law \emph{negative}, the law $\Pow(Q)$ \emph{full}
	and any law containing $\nil$ \emph{normalized}.  A law is
	\emph{proper} if it differs from $\Pow(Q)$.  By (A1), normalization
	means $\KK\ne\nil$ and hence $W\ne\nil$ in any presentation.
	By (A2), the full law is possible exactly when $Q\in\BB$.
	
	\begin{proposition}[Independence of the law axioms and existence of extremal laws]\label{lawindependence}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Independence.} Axioms \textup{(P1)} and \textup{(P2)} are independent even on a fixed two-point signature among candidate families containing $\nil$.
			\item \textup{Extremal laws.} Every consequence signature admits the negative law, the full law and the least normalized law $\Pow(\Phi\nil)$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item On ${Q}=\{a,b\}$ use $\Phi\nil=\nil$, $\Phi\{a\}={Q}$, $\Phi\{b\}=\{b\}$ and $\Phi{Q}={Q}$. These values satisfy (C1)--(C3). The family $\{\nil,{Q}\}$ satisfies (P2) and fails (P1). The family $\{\nil,\{a\}\}$ satisfies (P1) and fails (P2).
			\item The two extreme laws are immediate. Every normalized law contains $\Phi\nil$ by (P2) and all its subsets by (P1). Monotonicity and idempotence show that those subsets form a law.\qedhere
		\end{enumerate}
	\end{proof}
	
	When $\Phi\nil=\nil$, the law $\{\nil\}$ is normalized but
	has no nonempty mark.  Even a nonempty $M$ may consist entirely of requirements in $\Phi\nil$.  Viability therefore still requires the
	independent choice in Definition~\ref{noncollapse}.
	
	\begin{theorem}[Protected structures over a system and implications in every presentation]\label{markedfoundation}
		Let $\SSy=(Q,\BB,\KK)$ be a protection system and let $M\subseteq Q$.
		Allow $h:W\to\BB$ to range over its presentations, with $W$ variable.
		\begin{enumerate}[beginpenalty=10000,label=\textup{(\alph*)}]
			\item \textup{Choice of distinguished requirements.} The following are equivalent.
			\begin{enumerate}[beginpenalty=10000]
				\item $(\SSy,M)$ is a protected structure.
				\item Some $B\in\BB\cap\KK$ contains $M$.
				\item Some presentation of $\SSy$ has a witness of $M$.
				\item Every presentation of $\SSy$ has a witness of $M$.
			\end{enumerate}
			\item \textup{Universal witness implications.} Assume $\BB=\Fix\Phi$ for a closure $\Phi$ and $M\in\KK$. Then $\Phi M$ is the least member of $\BB\cap\KK$ containing $M$. For any $N\subseteq Q$,
			\[
			\bigl(\text{for every such presentation }h,\ W_h(M)\subseteq W_h(N)\bigr)
			\quad\Longleftrightarrow\quad N\subseteq\Phi M .
			\]
			Consequently, on this signature two protected structures over this system have the same witnesses for their distinguished requirements in every presentation exactly when the closures of those requirements coincide.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,label=\textup{(\alph*)}]
			\item We prove the equivalence in four steps.
			\begin{enumerate}[beginpenalty=10000,leftmargin=4.5em]
				\item[\textup{(i)$\Rightarrow$(ii)}] Apply (A2) to the successful mark $M$.
				\item[\textup{(ii)$\Rightarrow$(iii)}] The support $B$ witnesses $M$ in the inclusion presentation of \pref{basis}.
				\item[\textup{(iii)$\Rightarrow$(iv)}] All presentations have the same successful demands.
				\item[\textup{(iv)$\Rightarrow$(i)}] The inclusion presentation exists, so (iv) gives $M\in\KK$ and hence (A3).
			\end{enumerate}
			\item In fact for arbitrary permissions,
			\[
			\bigl(\forall h,\ W_h(M)\subseteq W_h(N)\bigr)
			\quad\Longleftrightarrow\quad
			N\subseteq\bigcap\{B\in\BB\cap\KK:M\subseteq B\}.
			\]
			The inclusion presentation tests each term, and the support of every witness in every presentation is one of those terms. A failed input gives the empty intersection $Q$. For successful $M$ on a consequence signature, $\Phi M$ is the least term by (P2) and monotonicity. Apply the formula in both directions for the last assertion.\qedhere
		\end{enumerate}
	\end{proof}
	\lead{Implications in one presentation and in all presentations.}
	Take $\Phi$ to be the identity on $\Pow(\{a,b\})$ and let
	$\KK=\Pow(\{b\})$.  For the failed proposal $M=\{a\}$, every
	presentation satisfies $W_h(M)\subseteq W_h(\{b\})$ vacuously,
	although $b\notin\Phi M$.  With the same permissions and the full
	law, a presentation consisting solely of a candidate with support
	$Q=\{a,b\}$ gives the two singletons identical witness sets.  The inclusion presentation distinguishes them.
	
	\lead{Symmetry of a protected structure.}
	Replacing a mark by its closure preserves its witnesses but can
	change its symmetries.  On $Q=\{a,b\}$ let $\Phi$ fix $\nil$ and
	send each nonempty set to $Q$.  With the full law, $\{a\}$ and
	$Q$ have identical witnesses in every presentation.  The permutation
	exchanging $a$ and $b$ fixes the second mark and moves the first.
	
	\Needspace{17\baselineskip}
	\subsection{Least laws and consequences in presentations}\label{replies}
	
	The law of a system specifies which sets of requirements one
	candidate can meet.  The actual reply $\Psi_h(A)$ of
	Section~\ref{basic-properties} records what every such candidate
	must meet in a given presentation.  For a proper law, $A\in\KK$
	exactly when $\Psi_h(A)\ne Q$.  Indeed, a witness with support
	$Q$ would give the full law, and a failure gives the empty
	intersection $Q$.
	
	\lead{Two presentations of one protected structure.}
	Take $Q=\{a,b,c\}$, $\BB=\Pow(Q)$, $\KK=\Pow(\{a,b\})$ and
	$M=\{a\}$.  Let $h(u)=\{a,b\}$ and $h(v)=\{a\}$.  Present
	$\PP$ first by $u$ alone and then by both responses.
	\begin{center}\small
		\begin{tabular}{@{}llll@{}}
			\toprule
			Responses & Witnesses of $M$ & Actual reply at $M$ & Actual reply at $\{c\}$\\
			\midrule
			$u$ & $\{u\}$ & $\{a,b\}$ & $Q$\\
			$u,v$ & $\{u,v\}$ & $\{a\}$ & $Q$\\
			\bottomrule
		\end{tabular}
	\end{center}
	Adding $v$ removes $b$ from the requests common to all witnesses of $M$. At $\{c\}$ both replies equal $Q$ by the empty-intersection convention. Neither response covers $c$.
	
	Now require every support containing $a$ to contain $b$. The first row remains possible, while the second violates the new rule. The first presentation alone cannot distinguish the declarations. Asking whether we may add $v$ distinguishes them.
	
	\lead{Varying the law at fixed permissions.}
	Call $M\subseteq Q$ \emph{feasible} under $\BB$ if some law in
	$\LL(\BB)$ contains it.  Equivalently, some protected structure
	has the prescribed $Q,\BB,M$.  In the example the least law
	admitting $\{a\}$ is $\Pow(\{a\})$ with unrestricted permissions
	and $\Pow(\{a,b\})$ under $a\Rightarrow b$.
	
	\begin{foundationthm}[Intersection closure of permissions, least laws and intersection closure of laws]\label{leastlawfamily}
		For fixed $Q$ and $\BB\subseteq\Pow(Q)$ the following conditions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Permissions.} $\BB$ is closed under intersections of nonempty subfamilies.
			\item \textup{Least laws.} For every feasible $M$ there is a least law in $\LL(\BB)$ containing $M$.
			\item \textup{Laws.} $\LL(\BB)$ is closed under intersections of nonempty subfamilies.
		\end{enumerate}
		When they hold, the least law admitting a feasible $M$ is $\Pow(C_{\BB}(M))$, where
		\[
		C_{\BB}(M)=\bigcap\{B\in\BB:M\subseteq B\}.
		\]
		If \textup{(i)} and \textup{(iii)} include the empty intersection and \textup{(ii)} requires existence for every $M\subseteq Q$, the three strengthened conditions are again equivalent. They hold exactly when $\BB=\Fix\Phi$ for a closure operator $\Phi$, in which case $C_{\BB}(M)=\Phi M$.
	\end{foundationthm}
	\begin{proof}
		For $B\in\BB$ the single support $B$ presents $\Pow(B)$. Conversely, if $M$ belongs to a law, (A2) gives a permitted extension in that law. Thus $M$ is feasible exactly when the family defining $C_{\BB}(M)$ is nonempty. For any feasible $M$, even before assuming (i),
		\[
		\bigcap_{\substack{\KK\in\LL(\BB)\\ M\in\KK}}\KK
		=\bigcap_{\substack{B\in\BB\\ M\subseteq B}}\Pow(B)
		=\Pow(C_{\BB}(M)).
		\]
		Each law on the left contains a principal family in the middle by (A2) and (A1), and every such family occurs on the left. A least law, if it exists, must equal this intersection. Then (A2) at its largest demand $C_{\BB}(M)$ forces $C_{\BB}(M)\in\BB$, since no larger extension lies in the intersection.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] By (i), $C_{\BB}(M)\in\BB$. Hence the displayed intersection itself is a law containing $M$, which proves leastness.
			\item[\textup{(ii)$\Rightarrow$(iii)}] Let $\KK$ be the intersection of a nonempty family of laws. It satisfies (A1). Each $A\in\KK$ is feasible. Its least law lies inside every constituent law, hence inside $\KK$. Applying (A2) in the least law supplies one permitted extension of $A$ in $\KK$. This proves (A2) without choosing extensions separately in the constituent laws.
			\item[\textup{(iii)$\Rightarrow$(i)}] For $\nil\ne\mathcal D\subseteq\BB$ put $C=\bigcap\mathcal D$. By (iii) the family $\bigcap_{B\in\mathcal D}\Pow(B)=\Pow(C)$ is a law. Applying (A2) at $C$ gives a permitted extension inside $\Pow(C)$, necessarily $C$.
		\end{enumerate}
		For the empty intersections the extra requirements are $Q\in\BB$ and $\Pow(Q)\in\LL(\BB)$, respectively. Each is equivalent to feasibility of $Q$, and thus to feasibility of every demand. The last assertion follows from \pref{moore}. In particular, for $\BB=\nil$ the sole law is $\nil$. Even the empty demand is infeasible. The original conditions hold and the strengthened ones fail, also when $Q=\nil$.
	\end{proof}
	
	\lead{Generation of laws and retention of distinguished requirements.}
	Define $j:\BB\to\LL(\BB)$ by $j(B)=\Pow(B)$.  A nonempty family
	of laws is \emph{directed} if any two have an upper bound in the
	family.  A law is \emph{compact} in the lattice if containment
	in a directed union implies containment in one member.
	A \emph{finite presentation} here means one with finite $W$.
	
	\begin{further}[Generation of laws and compatibility of distinguished requirements]\label{th:basic}
		For arbitrary permissions the following statements hold.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Generation.} Every monotone $u:\BB\to L$ into a complete lattice extends uniquely along $j$ to a map preserving all joins. It is given by
			\[
			\bar u(\KK)=\bigvee_{B\in\BB\cap\KK}u(B).
			\]
			The compact laws are exactly those admitting a finite presentation.
			\item \textup{Lattice operations at a fixed mark.} For a feasible $M$ put $\BB_M=\{B\in\BB:M\subseteq B\}$. The laws admitting $M$ are closed under nonempty joins. They are closed under binary meets in $\LL(\BB)$ iff any two members of $\BB_M$ have a common lower bound in $\BB_M$. They are closed under arbitrary meets iff $\BB_M$ has a least member.
			\item \textup{Compatibility of marks.} A family of possible marks of one system is compatible
			in that system (Definition~\ref{compatdef}) exactly when it has
			a common upper bound in $\KK$ under inclusion.  Its union is
			then the least such bound.  For compatibility with a designated
			mark, include that mark in the family.
		\end{enumerate}
	\end{further}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Theorem~\ref{lowerlaws} identifies $j$ with the principal lower-set embedding. The extension formula is the lower-set case of the join-completion theorem \cite[Theorem~2]{Schmidt}. Indeed each law is the union of its $j(B)$, and the displayed formula respects unions. Each $j(B)$ below a union lies below one summand, by testing $B$. Finite joins are therefore compact, including the empty join. The finite subjoins form a directed family with union $\KK$, so compactness gives a finite presentation.
			\item Use the meet formula of \tref{lowerlaws}. If $M$ succeeds in two laws, choose a successful permission over $M$ in each. A common lower bound over $M$ witnesses the meet. Necessity follows by applying the meet test to $j(B)$ and $j(C)$ for $B,C\in\BB_M$. For arbitrary meets apply the same test to all $j(B)$ with $B\in\BB_M$. A least permission over $M$ succeeds in every law admitting $M$ by (A1)--(A2). The join assertion follows from union.
			\item The union lies below every common upper bound.  Apply (A1)
			to a successful bound.  Conversely, a successful union is
			itself a common upper bound.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Limits on feasibility and leastness.}
	On $Q=\{a,b\}$ permit only $\nil,\{a\},\{b\}$.  Each feasible demand has
	a least law, although the pair is infeasible.  In the example of
	Section~\ref{order-laws} with permissions $\{a,b\}$ and $\{a,c\}$,
	the demand $\{a\}$ has two incomparable minimal laws and no least
	law.
	
	Finite intersections alone do not suffice.  Permit the cofinite
	subsets of $\mathbb N$ and take $M=\{0\}$.  Every nonempty finite
	intersection of permissions containing $M$ is again permitted.
	Their total intersection is $M$, which is forbidden as an exact
	support.  Thus finite meets of the corresponding principal laws
	retain $M$, while their full meet loses it.
	
	\lead{Varying the presentation at a fixed law.}
	Theorem~\ref{markedfoundation} concerns implications valid in every
	presentation of $\SSy$.  We now ask which implications and which
	actual replies can occur in at least one presentation.
	
	\begin{foundationthm}[Witness inclusion, least reply and exact attainability]\label{replyatdemand}
		Fix a protection system $\SSy=(Q,\BB,\KK)$.  Put $\ISuc=\BB\cap\KK$ and
		\[
		\Omega(Y)=\bigcap\{B\in\ISuc:Y\subseteq B\},\qquad \bigcap\nil=Q.
		\]
		Let $A,X\subseteq Q$. Vary $h:W\to\BB$ over all presentations of $\KK$, allowing $W$ to vary. Use the actual reply $\Psi_h(A)$ for these arbitrary permissions.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Witness inclusion.} There exists such an $h$ with $W_h(A)\subseteq W_h(X)$ if and only if
			\[
			\text{for every }C\in\KK,\qquad A\subseteq C\ \Longrightarrow\ C\cup X\in\KK.
			\tag{W}\label{replyextension}
			\]
			\item \textup{Least reply.} Under \eqref{replyextension} the least value of $\Psi_h(A)$ among presentations satisfying this witness inclusion is $\Omega(A\cup X)$.
			\item \textup{Exact attainability.} The criterion for an exact reply is
			\[
			(\exists h)\ \Psi_h(A)=X
			\quad\Longleftrightarrow\quad
			\text{\eqref{replyextension} holds and }\Omega(A\cup X)=X .
			\]
		\end{enumerate}
	\end{foundationthm}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Suppose $W_h(A)\subseteq W_h(X)$. Every witness of a successful $C\supseteq A$ witnesses $A$ and hence $X$. The same response witnesses $C\cup X$, proving \eqref{replyextension}.
			
			Conversely, assume \eqref{replyextension}. Offer the inclusion presentation on
			\[
			\mathcal J=\{B\in\ISuc:A\nsubseteq B\text{ or }X\subseteq B\}.
			\]
			For every $Y\in\KK$, (A2) gives $B\in\ISuc$ containing $Y$. If $B\in\mathcal J$, it covers $Y$. Otherwise $A\subseteq B$, so $B\cup X$ succeeds by \eqref{replyextension}. Another application of (A2) gives a support in $\ISuc$ containing $B\cup X$. It belongs to $\mathcal J$ and covers $Y$. By (A1) no failure is covered. This is a presentation of $\KK$ satisfying the witness inclusion.
			\item Write $j$ for this inclusion. For any presentation $h$, the witness inclusion holds exactly when $h[W]\subseteq\mathcal J$. Indeed every offered support is successful, and the inclusion excludes precisely those containing $A$ but missing some member of $X$. Thus $\mathcal J$ is the largest possible family of distinct supports under the constraint. Its members covering $A$ are exactly those in $\ISuc$ containing $A\cup X$. Intersecting reverses inclusion, giving
			\[
			X\subseteq\Omega(A\cup X)=\Psi_j(A)\subseteq\Psi_h(A).
			\]
			\item If $\Psi_h(A)=X$, every witness of $A$ covers $X$, so $h$ qualifies and both bounds are equalities. Conversely, if \eqref{replyextension} holds and $\Omega(A\cup X)=X$, the presentation $j$ attains $X$. When $A$ fails, (A1) excludes every successful extension. Then \eqref{replyextension} is vacuous and both intersections equal $Q$, even for an empty repertoire.\qedhere
		\end{enumerate}
	\end{proof}
	
	A least reply can be forbidden as an exact support.  With only
	$\{a,b\}$ and $\{a,c\}$ permitted and both offered, take
	$A=X=\{a\}$.  The least reply is their intersection $\{a\}$.
	
	\lead{Changing the permissions.}
	Take $Q=\{a,b\}$, $\KK=\Pow(Q)$ and $A=X=\{a\}$. Condition \eqref{replyextension} holds. If only $Q$ is permitted, every presentation returns $Q$ at $A$. If $\{a\}$ is permitted too, offering both supports returns exactly $X$. Both permission families are closed under arbitrary intersections.
	
	\lead{Closed permissions.}
	For $A\in\KK$ and $\BB=\Fix\Phi$, condition \eqref{replyextension} gives $A\cup X\in\KK$. Thus $\Omega(A\cup X)=\Phi(A\cup X)$ by \tref{markedfoundation}. Therefore $\Psi_h(A)=X$ is attainable exactly when \eqref{replyextension} holds, $A\subseteq X$ and $\Phi X=X$. For $A=\nil$ and a nonempty law, the possible replies are precisely the $\Phi$-closed sets $X$ with $C\cup X\in\KK$ for every $C\in\KK$.
	
	\lead{Joint conclusions.}
	With unrestricted permissions and law $\Powfin(\mathbb N)$,
	condition \eqref{replyextension} at $A=\nil$ holds for each singleton
	$X$ separately and fails for $X=\mathbb N$.  The theorem prescribes
	one reply at a time.
	
	Even at two different inputs, separate attainability need not give a common presentation. Take $Q=\{a,b,c\}$ and $\BB=\KK=\Pow(Q)$. Offering $Q$ and $\{a,b\}$ gives reply $\{a,b\}$ at $\{a\}$. Offering $Q$ and $\{b,c\}$ gives reply $\{b,c\}$ at $\{b\}$. If both replies held together, every witness of $\{a\}$ would meet $b$ and hence $c$, contradicting the first reply.
	
	\subsection{Preservation tests relative to a reference}\label{G:2:1}
	
	We now construct presentations in which the candidates are responses.
	To evaluate a response, choose a reference $s$ representing the
	target $S_0$ and specify how its outcomes will be compared with $s$.
	The required comparisons give the elementary tests.
	
	\begin{definition}[Reference and comparison data]
		\label{reference}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Reference.}
			Let $X$ be a set of possible references and let $s\in X$ be the reference under study.
			
			\item \textbf{Comparison data.}
			A family of comparison data consists of a set $I$ of tests and, for each $i\in I$, a set $Z_i$ of possible outcomes and a relation
			\[
			R_i\subseteq X\times Z_i .
			\]
			Write $P_i(x)=\{z\in Z_i:xR_i z\}$.
			A successful comparison at $i$ means $z\in P_i(s)$.
			
			\item \textbf{Reference mark.}
			A designated family $J\subseteq I$ selects the comparisons to be made at $s$.
			We call $J$ the \textbf{reference mark}.
		\end{enumerate}
	\end{definition}
	
	For a fixed $s$, the sets $P_i(s)$ suffice.  The relations $R_i$
	allow the reference to vary.  If each test measures a common
	outcome $z\in Z$ by a map $p_i:Z\to Z_i$, the outcomes passing
	all selected tests form the set
	\begin{equation}\label{pullmark}
		P_J(s)=\bigcap_{i\in J}p_i^{-1}[P_i(s)]\subseteq Z ,
		\qquad P_{\nil}(s)=Z .
	\end{equation}
	An outcome may be a state, a copy with its origin recorded or a
	history.  An undefined measurement can be represented by a failure
	value.  The same outcome must pass every selected test.
	
	\begin{definition}[Baseline, calibration and passing the comparisons]
		\label{calibration}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Baseline.}
			A baseline at $i$ is a designated outcome $b_i(x)\in Z_i$ representing the unchanged reference under the test.
			With a common baseline $b:X\to Z$ use $b_i=p_i b$.
			
			\item \textbf{Calibration.}
			The comparison is \textbf{calibrated} at $x$ if
			\begin{equation}\label{cal}
				b_i(x)\in P_i(x).
			\end{equation}
			
			\item \textbf{Passing the comparisons.}
			An outcome $z$ passes the reference mark $J$ at $s$ when
			$z\in P_J(s)$ in \eqref{pullmark}.
		\end{enumerate}
	\end{definition}
	
	A common baseline $b(s)$ passes precisely when every selected test
	is calibrated at $s$.  A test of improvement may deliberately
	reject the baseline.  Calibration alone says nothing about which
	outcomes a response can produce.
	
	Passing the tests establishes preservation of a designated feature
	only if every passing outcome under consideration retains it.
	
	\begin{example}[An individual and a replacement]
		\label{token}
		Let a record be $(a,u)$ with identifier $a$ and operating data $u$.
		Equality of operating data permits $(a,u)$ to be replaced by $(b,u)$ for $b\ne a$.
		Equality of identifiers permits $(a,u)$ to become $(a,v)$ for $v\ne u$.
		Their conjunction is equality of records.
		To infer retention of an individual from agreement of identifiers requires a model in which the identifier cannot be reassigned.
		If a copy can inherit it, include the relation of origin in the outcome and test that relation, or weaken the identity claim.
	\end{example}
	
	\lead{Strength of the criterion.}
	For a reference $H$, a fixed nonempty $D\subseteq H$ and an outcome
	$H'$, the conditions $H'=H$, $D\subseteq H'$ and $H'\ne\nil$ are
	successively weaker in the sense of implication.  A part selected after the outcome is known need
	not be the part designated in advance.
	
	\subsection{Presentations by passive and active responses}
	\label{G:3:1}
	
	A \emph{challenge} is a condition of use, an input or a disturbance
	history under which we assess an outcome.  A \emph{passive} response
	leaves an arrangement in place.  An \emph{active} response prescribes
	an intervention.  It can be a \emph{policy}, a rule that selects the
	intervention from the information available.  One policy counts as
	one response even when it prescribes different interventions.
	
	In this outcome model we denote the set of all challenges by $C$
	and the required challenges by $C_*\subseteq C$.  Thus $C_*$ here
	plays the role of the active set $C$ in Definition~\ref{target}.
	
	\begin{definition}[Outcome presentation]
		\label{mechanism}
		For each challenge $c\in C$ fix an outcome set $Z_c$ and an
		index set $I_c$ of comparisons.  At a reference $s\in X$, comparison $i\in I_c$
		accepts the set $P_{ci}(s)$, where $P_{ci}:X\to\Pow(Z_c)$ is
		obtained as in Definition~\ref{reference}, using inverse images
		as in \eqref{pullmark} if needed.
		Each pair $(c,i)$ is an \emph{elementary requirement} to pass comparison
		$i$ at challenge $c$.  The set of requests is
		\begin{equation}\label{requests}
			Q=\{(c,i):c\in C,\ i\in I_c\}.
		\end{equation}
		Let $W$ be the set of available responses, called the
		\emph{repertoire}.  A relation $D\subseteq C\times W$ specifies
		where each response is admissible.  For $(c,w)\in D$ let
		$O_c(w)\subseteq Z_c$ be the set of possible outcomes, which
		may be empty.  These data, with the coverage rule below, form
		an \emph{outcome presentation}.
	\end{definition}
	
	For a chosen set $J_c\subseteq I_c$ of comparisons at each
	required challenge, the proposed set of requirements is
	\[
	M=\{(c,i):c\in C_*,\ i\in J_c\}.
	\]
	For a common reference mark $J_c=J$ this is $C_*\times J$.
	The reference mark selects comparisons in advance.  Whether $M$
	defines a protected structure depends on the responses.  A test
	of correlation across challenges can use one joint outcome.
	
	\begin{definition}[Robust coverage and the induced support map]\label{robust}
		A response $w$ \emph{covers} $q=(c,i)$ at $s$ exactly when
		\begin{equation}\label{covereq}
			(c,w)\in D,\qquad \nil\ne O_c(w)\subseteq P_{ci}(s).
		\end{equation}
		Its exact support $h_s(w)$ consists of all requirements covered
		by $w$.  We write $W_s(A)=W_{h_s}(A)$ for the witnesses of
		$A\subseteq Q$.  The set $A$ is \emph{available} when
		$W_s(A)\ne\nil$.  A specified response $w_0$ secures $A$ when
		$w_0\in W_s(A)$.
	\end{definition}
	
	If $h_s[W]\subseteq\BB$, Definition~\ref{robust} gives a presentation of the protection
	system $(Q,\BB,\KK_{h_s})$.  This system admits the distinguished
	requirements $M$ exactly when one response covers them all.
	Inadmissibility or an empty outcome set precludes coverage at that challenge.
	
	\begin{proposition}[Robust coverage of a family of requests]
		\label{jointout}
		Put $C_A=\{c:(\exists i)\ (c,i)\in A\}$ and $A_c=\{i:(c,i)\in A\}$.
		A given response belongs to $W_s(A)$ iff for each $c\in C_A$ it is admissible there and
		\begin{equation}\label{jointoutcome}
			\nil\ne O_c(w)\subseteq
			\bigcap_{i\in A_c}P_{ci}(s).
		\end{equation}
		If the response is admissible and its outcome set is nonempty at each challenge in $C_A$, violation is equivalent to existence of one such challenge and one possible outcome failing at least one of its requested tests.
	\end{proposition}
	
	\begin{proof}
		Group the quantifiers of \eqref{covereq} by the challenge.
		Containment in each member of a nonempty family is equivalent to containment in its intersection.
		Negating the inclusions yields exactly the asserted failure.
		The empty family imposes no condition on a specified $w$.
	\end{proof}
	
	\begin{example}[Uniform choice of a standard]
		\label{uniformstandard}
		Suppose a lower performance bound can be set at intervention.
		A response includes both the control and the positive bound it commits to meet.
		After that commitment the comparison is fixed.
		Formally a response-dependent parameter can be copied into the outcome, and the comparison can test that parameter against an independently specified range as well as the performance.
		If the response could choose the comparison without any restriction, choosing a test accepting every outcome would defeat the intended specification.
	\end{example}
	
	\lead{Binary outcomes.}
	When the tests and outcomes are free to vary, give each request
	$q$ its own challenge with outcome set $\{0,1\}$ and a single
	test accepting only $1$.  Let the sole outcome of $w$ be $1$ if
	$q\in h(w)$ and $0$ otherwise.  With all responses admissible this
	recovers $h$ by \eqref{covereq}.  It need not reproduce prescribed
	tests or outcomes.
	
	\lead{Changing the responses.}
	The next example varies the repertoire with $Q$ and $\BB$ fixed.
	We compare the resulting protection systems and then two protected
	structures over the same system.
	
	\begin{example}[Three protection systems with the same permissions]\label{threemodes}
		The reference is the word $s=111$ in $\{0,1\}^3$. At challenge $0$ nothing changes, and at challenge $c\in\{1,2,3\}$ the $c$th digit is reversed. At each of the four challenges there are two tests of the final word. Request $e_c$ asks that it be $111$, and request $m_c$ asks that at least two digits be $1$. Permit exactly the supports that contain $m_c$ whenever they contain $e_c$.
		
		Every response below is admissible at all challenges and has one outcome at each. Let $u$ do nothing. For $j=1,2,3$ let $v_j$ reverse the $j$th digit at every challenge. Let $p$ be the policy that does nothing at $0$ and reverses the $c$th digit at $c\in\{1,2,3\}$. It can identify the challenge from the changed word, since $s$ is known. The supports are
		\[
		h(u)=\{e_0,m_0,m_1,m_2,m_3\},\qquad
		h(v_j)=\{e_j,m_j,m_0\},\qquad h(p)=Q,
		\]
		and all are permitted. Put $E=\{e_0,e_1,e_2,e_3\}$ and $N=\{m_0,m_1,m_2,m_3\}$.
		\begin{center}\small
			\begin{tabular}{@{}llll@{}}
				\toprule
				Mode of response & Responses & $E\in\KK$ & $N\in\KK$\\
				\midrule
				Fixed arrangement & $u$ & no & yes\\
				Interventions chosen in advance & $u,v_1,v_2,v_3$ & no & yes\\
				Policy & $u,p$ & yes & yes\\
				\bottomrule
			\end{tabular}
		\end{center}
		In the second row every requirement in $E$ can be met separately,
		but no response meets them together.  The three rows give three
		different laws on the same $Q,\BB$.
		
		In the third row $\KK=\Pow(Q)$.  Write $\SSy=(Q,\BB,\KK)$ and
		consider the protected structures $(\SSy,E)$ and $(\SSy,N)$.
		Suppose preservation means recovery of $s$ at every challenge.
		Then $W_h(E)=P_*=\{p\}$, whereas $W_h(N)=\{u,p\}$.  Thus $E$
		certifies preservation and $N$ does not.  Offering $p$ alone
		leaves both protected structures unchanged and makes both tests
		exact in the new presentation.
		
		The challenges here are separate tests starting from $111$.
		If we instead allow successive flips without resetting the word,
		the passive response retains the majority after one flip but loses
		it along $111\to011\to001$.  The set $N$ refers to the original
		four challenges.  Persistence under repeated flips
		requires tests on the corresponding histories.
	\end{example}
	
	\subsection{Realizing protection systems and protected structures}\label{specifications}
	
	A protection system specifies $Q,\BB,\KK$.  To realize it by
	outcomes, one must implement the elementary requirements by tests
	and supply responses whose permitted supports induce precisely
	$\KK$.  To realize $(\SSy,M)$, the same data must also identify
	$M$ as the distinguished requirements.
	
	Fix the outcome model of Section~\ref{G:3:1}, with reference
	$s\in X$, challenges $C$, outcome sets $Z_c$ and comparisons
	$P_{ci}:X\to\Pow(Z_c)$ indexed by $i\in I_c$.  These data
	determine $Q$ in \eqref{requests}.
	
	\begin{definition}[Protection in a context with possible outcomes]
		\label{pt:context}
		Choose the required challenges $C_*\subseteq C$.  For each $c\in C_*$
		specify a comparison domain $D_c^*\subseteq Z_c$ and a set
		$H_c(s)\subseteq Z_c$ of outcomes preserving the designated feature
		of $s$.  The sets $H_c(s)$ are specified independently of the tests.
		The resulting \emph{protection context} is
		\[
		\mathfrak C=\bigl(X,s,C,(Z_c,I_c,(P_{ci})_{i\in I_c})_{c\in C},
		C_*,(D_c^*,H_c(s))_{c\in C_*}\bigr).
		\]
		For response data $W,D,O$ as in Definition~\ref{mechanism},
		require $O_c(w)\subseteq D_c^*$ whenever $c\in C_*$ and $(c,w)\in D$.
		Under robust coverage the preserving responses form the set
		\[
		P_*=\{w\in W:(\forall c\in C_*)\
		[(c,w)\in D\ \text{and}\ \nil\ne O_c(w)\subseteq H_c(s)]\}.
		\]
		Thus one response must be admissible at each required challenge,
		produce an outcome there and preserve the designated feature for
		every possible outcome.  For $C_*=\nil$ we have $P_*=W$.
	\end{definition}
	
	This is Definition~\ref{certification} with the reference and its
	designated feature as target, active set $C_*$, and preservation
	at $c$ given by the condition in brackets.  If a copy or encoding
	is acceptable, $H_c(s)$ must specify how it represents the original.
	
	\begin{definition}[Protection specification]\label{specification}
		Choose a family of permitted exact supports $\BB\subseteq\Pow(Q)$
		and a proposed set of requirements $M\subseteq Q$.  The \emph{protection
			specification} is
		\[
		\Sigma=\bigl(X,s,C,(Z_c,I_c,(P_{ci})_{i\in I_c})_{c\in C},\BB,M\bigr).
		\]
		A specification \emph{matches} a context when the reference,
		challenges, outcome sets and comparison data agree.
	\end{definition}
	
	For example, let $J$ be a reference mark and $C_0\subseteq C$ the
	challenges at which its comparisons are to be tested.  If comparison
	$j\in J$ at $c\in C_0$ requires the tests indexed by
	$L_{cj}\subseteq I_c$, then
	\[
	M=\bigcup_{c\in C_0}\left(\{c\}\times\bigcup_{j\in J}L_{cj}\right).
	\]
	A request accepting all of $Z_c$ tests admissibility and production
	of an outcome by \eqref{covereq}.  If adding such a request enlarges
	$Q$, specify permissions on the enlarged set.
	
	\begin{definition}[Protection mechanism and its support map]
		\label{protectionmechanism}
		A \emph{protection mechanism} $\EE=(W,D,O)$ supplies the repertoire,
		admissibility relation and family of possible outcome sets of
		Definition~\ref{mechanism} on the specified challenges and outcome
		sets.  These data may encode restrictions on resources, information
		and the use of a common rule.  At the reference $s$, the tests of
		$\Sigma$ give the support map $h_s:W\to\Pow(Q)$ defined by
		\begin{equation}\label{realizedsupport}
			h_s(w)=\{(c,i)\in Q:(c,w)\in D,\ \nil\ne O_c(w)\subseteq P_{ci}(s)\}.
		\end{equation}
	\end{definition}
	
	A mechanism may present the required system even when no response
	meets $M$.  The following definition separates realization of the
	system from realization of a protected structure over it.
	
	\begin{definition}[Realized protection system]
		\label{realizedsystem}
		For $\SSy=(Q,\BB,\KK)$ we write $\operatorname{Real}(\Sigma,\EE,\SSy)$ and call
		$(\Sigma,\EE,\SSy)$ a \textbf{realized protection system}
		when the following four requirements hold.
		\begin{enumerate}[beginpenalty=10000,label=\textup{(R\arabic*)},leftmargin=3.15em]
			\item \textbf{Specification.}
			$\Sigma$ is a protection specification.
			
			\item \textbf{Mechanism.}
			$\EE$ is a protection mechanism with the challenges and outcome spaces of $\Sigma$.
			
			\item \textbf{Permitted supports.}
			$\SSy$ is a protection system with precisely the request set and permitted family of $\Sigma$.
			Every $h_s(w)$ belongs to $\BB$.
			
			\item \textbf{Realized law.}
			The law of $\SSy$ satisfies, for every $A\subseteq Q$,
			\begin{equation}\label{realizationlaw}
				A\in\KK\quad\Longleftrightarrow\quad
				(\exists w\in W)\ A\subseteq h_s(w).
			\end{equation}
		\end{enumerate}
		If $M\in\KK$, designating $M$ realizes the protected structure
		$(\SSy,M)$.  A \emph{witnessed realization} also designates
		$w_0\in W_s(M)$.
	\end{definition}
	
	\begin{center}\small
		\renewcommand{\arraystretch}{1.15}
		\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
			\toprule
			Object & Data retained & Definition\\
			\midrule
			Protected structure $\PP$ & Elementary requirements, permitted exact supports, law and distinguished requirements $M\in\KK$ & \ref{protected}\\
			Protection system $\SSy$ & Elementary requirements, permitted exact supports and law of joint realizability & \ref{generaloutput}\\
			Protection context & Reference, challenges, outcome domains, tests and a criterion of preservation & \ref{pt:context}\\
			Specification $\Sigma$ & Reference, challenges, tests, permissions and proposed requirements $M$ & \ref{specification}\\
			Mechanism $\EE$ & Responses, admissibility and possible outcomes & \ref{protectionmechanism}\\
			Realized system & A specification, a mechanism and a system satisfying (R1)--(R4) & \ref{realizedsystem}\\
			\bottomrule
		\end{tabularx}
	\end{center}
	
	\subsection{Certification in a realization of a protected structure}
	\label{meaning}
	
	Consider a presentation of $\PP=(\SSy,M)$ by responses.
	Certification depends on which outcomes preserve the specified
	object.  Soundness on a prescribed outcome domain can be stronger
	than soundness on the outcomes of the available witnesses.
	
	\begin{definition}[Interpreted realization of a protected structure]
		\label{interpreted}
		Fix a context, a matching specification and a mechanism
		satisfying the domain restriction in Definition~\ref{pt:context}.
		They realize
		$\PP=(Q,\BB,\KK\,;\,M)$ with the specified requests, permissions
		and distinguished requirements under the following conditions.
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Support constraint.}
			Every support in \eqref{realizedsupport} belongs to $\BB$.
			On a consequence signature \eqref{structure} this requires
			every support to be $\Phi$-closed.
			\item \textbf{Joint realizability.}
			The induced law $\KK_{h_s}$ equals $\KK$ and contains $M$.
		\end{enumerate}
		To certify preservation of the designated feature of $s$,
		additionally require $W_s(M)\subseteq P_*$.  Realization already
		supplies a witness of $M$.  If the feature is identity, the
		context must specify which outcomes count as the same individual.
	\end{definition}
	
	For $M\subseteq Q$, recall from \pref{jointout} that
	$M_c=\{i:(c,i)\in M\}$ and $C_M=\{c:M_c\ne\nil\}$.  The outcomes
	passing all tests of $M$ at $c\in C_M$ form
	$T_c=\bigcap_{i\in M_c}P_{ci}(s)$.  For each required challenge
	that is tested, \emph{soundness on the outcome domain} means
	$D_c^*\cap T_c\subseteq D_c^*\cap H_c(s)$.  Completeness on that
	domain means the reverse inclusion, and exactness means equality.
	Definition~\ref{completeness} compares sets of responses instead.
	
	\begin{theorem}[Soundness on outcomes, soundness for witnesses and exact replacement]\label{bridge}
		In the preceding context take $M\subseteq Q$ with $C_*=C_M$.
		Assume that $D_c^*$ contains all possible outcomes at each
		required challenge.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Soundness on outcomes.}
			Every witness of $M$ guarantees $H_c(s)$ at every required challenge if
			\begin{equation}\label{soundidentity}
				D_c^*\cap T_c\subseteq H_c(s)\quad(c\in C_M).
			\end{equation}
			Condition \eqref{soundidentity} is necessary and sufficient for outcome-by-outcome soundness on the stated domains.
			
			\item \textup{Soundness for witnesses.}
			For the given presentation, every witness guarantees the intended criterion if and only if
			\begin{equation}\label{witsound}
				\bigcup_{w\in W_s(M)} O_c(w)\subseteq H_c(s)
				\quad(c\in C_M).
			\end{equation}
			To certify preservation by $M$, also require $W_s(M)\ne\nil$.
			
			\item \textup{Exact replacement.}
			If $D_c^*\cap T_c=D_c^*\cap H_c(s)$ at every required challenge, replacing the tests of $M$ by the intended criteria changes no witnessing response, with admissibility and nonempty outcomes retained.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By \pref{jointout}, a witness has a nonempty set of outcomes inside $D_c^*\cap T_c$ at each required challenge. This proves sufficiency. A point in the left side of \eqref{soundidentity} but outside $H_c(s)$ is exactly a false positive on that domain.
			\item Distribute the universal quantifier over witnesses to obtain containment of their union.
			\item The two containment tests agree on every subset of $D_c^*$.\qedhere
		\end{enumerate}
	\end{proof}
	
	When $C_*$ differs from $C_M$, apply the domain test on their
	intersection.  At each untested $c\in C_*\setminus C_M$ check
	admissibility, existence of an outcome and preservation separately
	for every witness.  For example, if $M=\nil$ and the sole response
	is inadmissible at a required challenge, $M$ succeeds but $P_*=\nil$.
	For exactness every preserving response must also pass all tests,
	including any on $C_M\setminus C_*$.
	
	\lead{Realization with fixed or variable tests.}
	The criterion in Section~\ref{G:4:1} applies to the support map
	of a mechanism with prescribed tests.
	With free tests and responses, every system and every protected
	structure admits an outcome realization.
	
	\begin{theorem}[Realization of protection systems and protected structures]\label{realizationtheorem}
		In \textup{(i)} let $\Sigma$ be a specification and $\EE$ a
		mechanism on its challenges and outcome sets.  In \textup{(iii)}
		only the protection system is prescribed.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Induced system.} A system $\SSy$ with $\operatorname{Real}(\Sigma,\EE,\SSy)$ exists iff $h_s[W]\subseteq\BB$. In that case it is unique, even if $M$ fails. For fixed $Q,\BB$, two such triples have the same protection system iff every support in either is contained in some support in the other.
			\item \textup{Equivalence of axioms.} For $\BB=\CC_\Phi$, axioms \textup{(A1)--(A2)} are jointly equivalent to \textup{(P1)--(P2)}. For a matching context and a mechanism satisfying its domain restriction, realization with $M\in\KK$ then agrees with Definition~\ref{interpreted}.
			\item \textup{Realization.} If the tests and mechanism may vary,
			every protection system admits an outcome realization up to
			relabeling of requirements.  For each protected structure over that
			system, one can realize it with a designated witness.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Axiom (R3) requires $h_s[W]\subseteq\BB$. Conversely, under this restriction \pref{basis} gives the protection law $\KK=\dn h_s[W]$, uniquely determined by (R4). For fixed $Q,\BB$, equality of the laws gives the stated containments by testing each entire support as a demand. Conversely, these containments transfer every success in both directions.
			\item The equivalence of the two pairs of axioms was proved in Section~\ref{systemaxioms}. For $M\in\KK$, (R3)--(R4) give precisely the two conditions of Definition~\ref{interpreted}. Certification additionally requires soundness for the witnesses, as in \tref{bridge}\textup{(ii)} when $C_*=C_M$.
			\item Apply the binary outcome construction of Section~\ref{G:3:1}
			to the inclusion presentation $W=\BB\cap\KK$ of \pref{basis}.
			Use a singleton reference space and admit every response.  Identify
			$q$ with the sole test at challenge $q$.  Each $B\in W$ has
			support $B$.  For $(\SSy,M)$, use $M$ in the specification.
			Axiom (A2) supplies a $B$ containing $M$, which we may designate
			as the witness.  This also covers $M=\nil$.\qedhere
		\end{enumerate}
	\end{proof}
	
	Part \textup{(iii)} allows new tests and responses.  For prescribed
	data, part \textup{(i)} applies even to an empty repertoire, which
	induces $\nil$.  A single candidate with empty support induces
	$\{\nil\}$, provided $\nil\in\BB$.
	
	\lead{Role of lower closure.}
	In part \textup{(ii)}, (A2) alone need not imply (P2).  On
	$Q=\{a,b,c\}$ take the closure generated by $a\Rightarrow b$
	and the candidate $\KK=\{\nil,\{a\},Q\}$.  Since $Q\in\BB\cap\KK$,
	(A2) holds.  Both (A1) and (P2) fail, since
	$\Phi\{a\}=\{a,b\}\notin\KK$.
	
	\Needspace{10\baselineskip}
	
	\begin{definition}[Specialization, exactness and witness translation]
		\label{specialization}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Specialization.}
			A specialization gives a class of concrete data, hypotheses on those data and a translation into a protection system, together with an interpretation of the responses. Distinguished requirements $M$ give a protected structure when $M\in\KK$.
			
			\item \textbf{Exactness.}
			A specialization is exact for joint success if it preserves and reflects success of every indicated demand. Exactness for a comparison requires agreement on the declared outcome domain.
			
			\item \textbf{Witness translation.}
			A claim about a particular witness also requires a translation of that witness.
		\end{enumerate}
	\end{definition}
	For instance, let $f:Q\to Q'$ and $a:W\to W'$ relate two
	presentations.  The condition
	$q\in h(w)\Longleftrightarrow f(q)\in h'(a(w))$ for all $q,w$
	preserves each named witness.  To reflect success, every nonempty
	$W_{h'}(f[A])$ must also meet $a[W]$.
	
	\Needspace{15\baselineskip}
	\begin{example}[A route, a service and a deployed response]
		\label{routeexample}
		A reference route $r$ connects two terminals at time $0$. There is one challenge. Let $b$ be a backup route and let $-$ denote an interruption. The outcome domain consists of three records of service at times $0,1,2$. The requests are retention of $r$ throughout ($q_r$), uninterrupted connection ($q_u$) and connection at the end ($q_e$). Interpret each record as the complete history on these three times.
		\begin{center}
			\begin{tabular}{@{}lccc@{}}
				\toprule
				History & $q_r$ & $q_u$ & $q_e$\\
				\midrule
				$(r,r,r)$ & yes & yes & yes\\
				$(r,b,b)$ & no  & yes & yes\\
				$(r,-,b)$ & no  & no  & yes\\
				\bottomrule
			\end{tabular}
		\end{center}
		Permit supports closed under the implications $q_r\Rightarrow q_u$ and $q_u\Rightarrow q_e$. A repair response $w_0$ has the last two records as its possible outcomes. A standby response $w_1$ has only the middle record. Both are admissible. Thus
		\[
		h_s(w_0)=\{q_e\},\qquad h_s(w_1)=\{q_u,q_e\},\qquad
		\KK=\Pow(\{q_u,q_e\}).
		\]
		The system admits a protected structure with $M=\{q_u,q_e\}$. The deployed repair $w_0$ does not witness it, and no response retains the reference route. If we delete $w_0$ the protection law is unchanged. If we instead delete $w_1$ the law shrinks to $\Pow(\{q_e\})$. The reference, tests and permitted supports remain fixed throughout.
	\end{example}
	
	\lead{One law and different replies.}
	In Example~\ref{routeexample} keep standby alone.  The actual reply
	at $\nil$ is then $\{q_u,q_e\}$.  Restoring repair leaves the law
	fixed and reduces this reply to $\{q_e\}$, the intersection of the
	two supports.
	
	\lead{Identical supports and different preservation verdicts.}
	Restrict Example~\ref{routeexample} to $Q=\{q_e\}$ with permissions $\Pow(Q)$ and distinguished set $Q$. In two mechanisms the sole response $w$ is admissible. Its unique outcome is $(r,b,b)$ in the first and $(r,-,b)$ in the second. Both have $h_s(w)=Q$, law $\Pow(Q)$ and actual reply $Q$ at every demand. Only the first guarantees uninterrupted service and passes the witness test in \tref{bridge}(ii). On the original domain of three histories, $q_e$ alone cannot certify continuity. Recording $q_u$ distinguishes the mechanisms.
	
	\lead{Common requirements across presentations.}
	We seek one set of requirements recognizing exactly the
	preserving responses in every mechanism.  Call a response \emph{excluded}
	if it lies outside the preserving class in its own mechanism.
	
	\Needspace{16\baselineskip}
	
	\begin{permissionprop}[Exact recognition of preservation across presentations]
		\label{uniformmark}
		Let $i$ range over a set $I$. On a common request set $Q$ let $h_i:W_i\to\Pow(Q)$ be support maps,
		and let $P_i\subseteq W_i$ be the prescribed classes of preserving
		responses.  Put
		\[
		L_*=\bigcap_{i\in I}\ \bigcap_{w\in P_i}h_i(w),
		\qquad\bigcap\nil=Q.
		\]
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Exactness.}
			For $M\subseteq Q$, the equalities $W_{h_i}(M)=P_i$ hold for all $i$ if and only if
			\[
			M\subseteq L_*\quad\text{and}\quad
			M\cap(L_*\setminus h_i(w))\ne\nil
			\quad\text{for every }i\in I,\ w\in W_i\setminus P_i .
			\]
			
			\item \textup{Greatest exact demand.}
			Consequently such a demand exists if and only if no excluded response covers $L_*$.
			When it exists, $L_*$ is the greatest such demand.
			
			\item \textup{Uniform success.}
			There exists a common exact demand successful in every given mechanism if and only if no excluded response covers $L_*$ and $P_i\ne\nil$ for every $i$.
		\end{enumerate}
	\end{permissionprop}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The inclusions $P_i\subseteq W_{h_i}(M)$ for all $i$ say precisely that $M$ is contained in every support in the intersection, equivalently $M\subseteq L_*$. Subject to this inclusion, an excluded $w\in W_i\setminus P_i$ fails $M$ precisely when $M$ meets $L_*\setminus h_i(w)$. Excluding them all gives the reverse inclusions.
			
			\item If some excluded response covers $L_*$, it witnesses every candidate $M\subseteq L_*$. Otherwise $L_*$ itself meets every required difference and is greatest.
			
			\item For an exact demand, success in mechanism $i$ means $W_{h_i}(M)=P_i\ne\nil$. Thus the two conditions together make $L_*$ an exact and successful mark throughout, and any such mark forces both conditions.
			\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Boundary cases.}
	With $I=\nil$ every demand is exact and $L_*=Q$. With $P_i=\nil$ for some $i$, exactness requires failure there. Even a nonempty $P_i$ cannot be identified if a preserving and an excluded response have identical supports. Any demand accepts both or neither.
	
	\lead{Two presentations of the same system.}
	Take $Q=\{a,b\}$, permit every support and use one admissible challenge with deterministic outcome $Y\subseteq Q$, the facilities still operating. The two tests are membership of $a$ and of $b$. Preservation means $Y\ne\nil$. Offer one response for each listed outcome.
	\begin{center}\small
		\begin{tabular}{@{}llll@{}}
			\toprule
			Mechanism & Outcomes and supports & Law & Exact mark\\
			\midrule
			First & $\nil,\{a\},Q$ & $\Pow(Q)$ & $\{a\}$\\
			Second & $\nil,\{b\},Q$ & $\Pow(Q)$ & $\{b\}$\\
			\bottomrule
		\end{tabular}
	\end{center}
	
	Both presentations give the same system.  Each has distinguished
	requirements recognizing preservation exactly, yet none work in
	both presentations.  Indeed $L_*=\nil$, which even the excluded
	responses cover.  Adding a test of $Y\ne\nil$ with unrestricted
	permissions gives one requirement that works for both.
	
	\lead{Scope.}
	On the disjoint union of the response sets, the passage from the
	preserving responses to their common requests is the incidence
	derivation of formal concept analysis \cite{GW}.  It tests the
	given responses.  For a guarantee over a whole domain of outcomes,
	use \tref{bridge}\textup{(i)}.
	
	\lead{A restricted test language.}
	If requests are restricted to $L\subseteq Q$, every allowed exact
	demand lies in $L_*\cap L$.  All preserving responses cover this
	intersection.  If an excluded response also covers it, no allowed
	exact demand exists.  Otherwise $L_*\cap L$ is exact.  In
	Example~\ref{routeexample} only standby preserves uninterrupted
	service, yet repair and standby agree on the sole test $q_e$.
	
	\Needspace{19\baselineskip}
	\subsection{Realizing a protected structure from a prescribed stock}
	\label{framework}
	
	We ask which selections of responses present a prescribed protected
	structure, which certify preservation and which recognize it exactly.
	
	A \emph{stock} $U$ is a set of responses from which we may choose
	a repertoire $R\subseteq U$.  Fix $h:U\to\Pow(Q)$ and a class
	$P\subseteq U$ of preserving responses, specified independently
	of the tests.  For the robust criterion use $P_*$ from
	Definition~\ref{pt:context} with $W=U$.  Selection leaves each
	support and preservation verdict unchanged.
	
	For $R\subseteq U$ put
	\[
	W_R(A)=\{w\in R:A\subseteq h(w)\},\qquad
	\KK_R=\bigcup_{w\in R}\Pow(h(w)).
	\]
	Allow every subfamily containing a prescribed, possibly empty set
	$R_0\subseteq U$ of compulsory responses.  Fix permissions $\BB$,
	a proposed set $M\subseteq Q$ and a family $\KK\subseteq\Pow(Q)$.
	We impose no axioms on $\KK$ in advance.
	Define
	\[
	\begin{aligned}
		E_0&=\{w\in U:h(w)\in\BB,\ \Pow(h(w))\subseteq\KK\},\\
		E_s&=\{w\in E_0:M\subseteq h(w)\ \Longrightarrow\ w\in P\},\\
		E_e&=\{w\in E_0:M\subseteq h(w)\ \Longleftrightarrow\ w\in P\}.
	\end{aligned}
	\]
	The set $E_0$ excludes forbidden supports and all responses
	witnessing a proposed failure.  The sets $E_s$ and $E_e$ further
	impose soundness and exactness, respectively.
	
	\Needspace{16\baselineskip}
	\begin{theorem}[Selection of responses for a prescribed protected structure]\label{fw:admission}
		Choose one of the three requirements below.
		\begin{center}\normalfont\small
			\begin{tabularx}{.97\linewidth}{@{}lXl@{}}
				\toprule
				Requirement & Condition on the selected responses & Stock $E$\\
				\midrule
				Realization & One response meets all of $M$. & $E_0$\\
				Sound certification & Every witness preserves. & $E_s$\\
				Exact recognition & The witnesses are precisely the preserving responses in $R$. & $E_e$\\
				\bottomrule
			\end{tabularx}
		\end{center}
		
		In each case require $R_0\subseteq R\subseteq U$,
		$h[R]\subseteq\BB$ and $M\in\KK_R=\KK$. Such a repertoire exists if and only if
		\begin{equation}\label{fw:test}
			M\in\KK,\qquad R_0\subseteq E,\qquad
			(\forall A\in\KK)(\exists w\in E)\ A\subseteq h(w).
		\end{equation}
		Whenever \eqref{fw:test} holds, $E$ is the greatest solution under inclusion. In that case the solutions are precisely the repertoires $R_0\subseteq R\subseteq E$ that meet $W_E(A)$ for every $A\in\KK$. To require that a designated $w_0$ both witness $M$ and preserve the reference, include $w_0$ in $R_0$ and check $w_0\in P$ and $M\subseteq h(w_0)$.
	\end{theorem}
	
	\begin{proof}
		An offered response witnesses every subset of its support. Thus any solution is contained in $E_0$. Soundness and exactness impose, respectively, the one-way and two-way tests in the definitions of $E_s$ and $E_e$. This proves $R\subseteq E$ in each case. Every success must have a witness in $R$, so \eqref{fw:test} follows.
		
		Conversely, $\KK_E\subseteq\KK$ by the definition of $E_0$, and the covering condition gives the reverse inclusion. All supports are permitted. Thus $E$ itself works. A subfamily containing $R_0$ retains precisely the same law if and only if it meets each indicated witness set. The pointwise tests remain valid on every subfamily. The last assertion follows by testing the specified response itself.
	\end{proof}
	
	For a lower family $\KK$, the test $\Pow(h(w))\subseteq\KK$ reduces to $h(w)\in\KK$. For an arbitrary candidate this simplification can fail. If $Q=\{a\}$ and $\KK=\{\{a\}\}$, the support $\{a\}$ passes the membership test, yet its witness also secures $\nil\notin\KK$.
	
	\begin{example}[Realization, certification and exact recognition]\label{fw:three}
		Take $Q=\{a,b\}$, $\BB=\Pow(Q)$, $\KK=\{\nil,\{a\},\{b\}\}$ and $M=\{a\}$. There are three alternatives $u,v,z$ with supports $\{a\},\{a\},\{b\}$, respectively. Suppose $P=\{u,z\}$ and $R_0=\nil$. All three together present $\PP=(Q,\BB,\KK\,;\,M)$. Soundness removes $v$, leaving $\{u,z\}$, which still generates the law. Exactness removes $z$ as well. Now $\{b\}$ loses its sole witness. No presentation of $\PP$ from this stock recognizes preservation exactly. If $v$ is compulsory, even sound certification fails.
	\end{example}
	
	If a joint budget or another constraint restricts the repertoires,
	intersect the solution family of \tref{fw:admission} with the
	allowed family.  A greatest solution may then cease to exist.
	
	\subsection{Preserving witnesses across presentations from a fixed stock}
	
	Use the notation of Section~\ref{framework} with $R_0=\nil$,
	$h:U\to\BB$, $\KK=\KK_U$ and $M\in\KK$.  Fix
	$\PP=(Q,\BB,\KK\,;\,M)$ and the preserving class $P\subseteq U$.
	A \emph{strengthening} of $M$ is any $N$ with $M\subseteq N\subseteq Q$.
	
	A preserving witness of $M$ may exist in every repertoire
	presenting $\PP$ even when some witnesses fail to preserve the
	target.  To decide this, remove all preserving witnesses of $M$
	from $U$ and test whether the remaining repertoire still presents
	the system.
	
	\begin{theorem}[Equivalent criteria for a preserving witness in every repertoire presenting the structure]\label{pt:force}
		The following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Uniform existence.} Every $R\subseteq U$ with $\KK_R=\KK$ has
			$W_R(M)\cap P\ne\nil$.
			\item \textup{Deletion test.} Removing all preserving witnesses of $M$ strictly reduces the law,
			that is, $\KK_{U\setminus(P\cap W_U(M))}\subsetneq\KK$.
			\item \textup{Sufficient strengthening.} Some $N\in\KK$ contains $M$ and satisfies $W_U(N)\subseteq P$.
		\end{enumerate}
		Thus one successful strengthening suffices uniformly over the repertoires
		in the first condition. Its witnessing response may depend on the repertoire.
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Leftrightarrow$(ii)}] Put $R_-=U\setminus(P\cap W_U(M))$. This is the largest subset
			without a preserving witness of $M$. Monotonicity of the law in
			the repertoire gives the equivalence of the first two conditions.
			\item[\textup{(ii)$\Rightarrow$(iii)}] If deletion reduces the law, take $A\in\KK\setminus\KK_{R_-}$. Every witness of $A$
			in $U$ preserves and covers $M$. At least one such witness exists.
			Consequently $N=A\cup M$ succeeds and $W_U(N)=W_U(A)\subseteq P$.
			\item[\textup{(iii)$\Rightarrow$(i)}] Every repertoire inducing $\KK$ has a witness of such an $N$, which
			is a preserving witness of $M$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Soundness and exactness.}
	Take three responses with supports $\{m,x\},\{m,y\},\{m\}$, in that
	order. Only the first two preserve. For $M=\{m\}$ the demand
	$N=\{m,x\}$ satisfies the third condition. No demand selects precisely the preserving
	responses, since their common support is contained in the third support.
	
	\lead{Restrictions on the repertoire.}
	Let $M=\{m\}$ and let $g_x,b_x$ have support $\{m,x\}$ and $g_y,b_y$ have support
	$\{m,y\}$. Only the $g$ responses preserve. Allow only
	$\{g_x,b_y\}$ and $\{b_x,g_y\}$. Both give the same law and each
	has a preserving witness of $\{m\}$. Every successful strengthening
	also has a nonpreserving witness in their union. The joint restriction
	excludes the repertoire $\{b_x,b_y\}$ consisting entirely of nonpreserving responses.
	
	\subsection{Logical dependence of the two axiom systems}
	\label{logicsection}
	
	We compare (A1)--(A3) with the conditions on witnesses and on
	realizations.  Since (R3) already requires a protection system,
	the derivation uses only its support restriction.
	
	\begin{proposition}[Derivation, independence and witness representation of the system axioms]\label{minimalaxioms}
		Fix (R1)--(R2) and take a candidate triple $(Q,\BB,\KK)$ with the prescribed $Q,\BB$ and arbitrary $\KK\subseteq\Pow(Q)$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Derivation.} Requiring only $h_s[W]\subseteq\BB$ and (R4) implies both system axioms.
			\item \textup{Independence.} There exist fixed $Q,\BB$ for which (A1) and (A2)
			are independent even among families containing $\nil$.
			\item \textup{Witness representation.} For $V:\Pow(Q)\to\Pow(W)$ satisfying (GP1)--(GP2) with
			permitted supports, $\{A:V(A)\ne\nil\}$ satisfies (A1)--(A2).
			Conversely, every protection system admits such a description.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The first assertion follows from (R4) and \pref{basis}.
			\item Take $Q=\{a,b\}$ and $\BB=\{\nil,Q\}$. The family $\{\nil,Q\}$ satisfies only (A2), whereas $\{\nil,\{a\}\}$ satisfies only (A1).
			\item Apply \tref{conj}. Conversely use $W=\BB\cap\KK$ and $V(A)=\{B\in W:A\subseteq B\}$. The identities follow by containment and (A1)--(A2) recover exactly $\KK$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{proposition}[Independence of the protected-structure axioms]\label{markindependence}
		For one fixed permission family and one nonempty set $M$,
		each of (A1)--(A3) can fail while the other two hold, even among
		candidate families $\KK$ containing $\nil$.  The same examples
		give independence on a consequence signature as follows.
		\begin{enumerate}[beginpenalty=10000,label=\textup{(P\arabic*)},leftmargin=3.1em]
			\item \textup{Lower closure} can fail under (P2) and (P3).
			\item \textup{Closure under consequences} can fail under (P1) and (P3).
			\item \textup{Joint realizability of $M$} can fail under (P1) and (P2).
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		Let $Q=\{a,b\}$ and $M=\{a\}$. The closure generated by $a\Rightarrow b$ fixes $\nil,\{b\},Q$ and sends $M$ to $Q$. Put $\BB=\Fix\Phi=\{\nil,\{b\},Q\}$.
		\begin{center}\small
			\begin{tabular}{@{}lccc@{}}
				\toprule
				Candidate $\KK$ & (A1), (P1) & (A2), (P2) & (A3), (P3)\\
				\midrule
				$\{\nil,\{a\},Q\}$ & no & yes & yes\\
				$\{\nil,\{a\}\}$ & yes & no & yes\\
				$\{\nil,\{b\}\}$ & yes & yes & no\\
				$\Pow(Q)$ & yes & yes & yes\\
				\bottomrule
		\end{tabular}\end{center}
		\begin{enumerate}[beginpenalty=10000,label=\textup{(P\arabic*)},leftmargin=3.1em]
			\item The first family contains $Q$ but omits $\{b\}$, while every image stays in the family.
			\item The second is lower and contains $M$ but omits $\Phi M$.
			\item The third is lower and pointwise fixed but omits $M$.
		\end{enumerate}
		Here (A1) and (A3) are identical to (P1) and (P3), respectively.
		To check (A2) directly, only one set is forbidden as an exact support, namely $\{a\}$.
		It has a successful permitted extension exactly when $Q$ succeeds.
		Thus only the second row violates (A2).  The last row satisfies
		all the axioms.
	\end{proof}
	
	Proposition~\ref{markindependence} varies $\KK$.  Once a system is
	fixed, only (A3) remains to be checked.  Protection of a specified
	object still depends on the interpretation
	(Definitions~\ref{direct} and~\ref{certification}).
	
	\begin{center}\small
		\renewcommand{\arraystretch}{1.18}
		\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{34mm}>{\raggedright\arraybackslash}p{31mm}X@{}}
			\toprule
			Data & Conditions & Logical role\\
			\midrule
			Protected structure & (A1)--(A3) & Distinguish $M\in\KK$ in $(Q,\BB,\KK)$ (Definitions~\mbox{\ref{ax:structure}--\ref{protected}}).\\
			Protection system & (A1)--(A2) & Specify $Q$, the permissions and the law (Definitions~\mbox{\ref{ax:system}--\ref{generaloutput}}).\\
			Declaration & (C1)--(C3) & Describe permissions by a closure operator (\pref{moore}).\\
			Witnesses on $W$ & (GP1)--(GP2) & Recover the support map from the witness sets (\tref{conj}).\\
			Realization & (R1)--(R4) & Relate the specification, the mechanism and the induced system (\tref{realizationtheorem}).\\
			\bottomrule
		\end{tabularx}
	\end{center}
	
	\section{When a protection mechanism is unavoidable}
	\label{pt:necessity}
	
	Two responses with the same exact support may differ in whether
	they preserve the specified target.  Removing the only preserving
	response can then leave the protection system and all its protected
	structures unchanged.  We ask when intervention is necessary,
	which deletions a protected structure can tolerate and how much
	information a preserving policy needs.
	
	\subsection{Necessity relative to a reference and a class of interventions}
	
	Fix a context as in Definition~\ref{pt:context}, with reference $s$
	and $C_*\ne\nil$.  A resource is \emph{necessary} if preservation
	is attainable with it and unattainable without it.  If all responses
	fail, no resource qualifies as necessary.
	
	\begin{definition}[Admissible designs and capability requirements]
		\label{pt:essential}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Designs.}
			Take a mechanism $(U,D,O)$ as in Definition~\ref{protectionmechanism}
			satisfying the domain restriction of the context.  Each response
			is one design.  Fix the passive alternatives $U_0\subseteq U$
			in advance.  The other designs are active.  Restriction to a
			repertoire leaves admissibility and outcomes unchanged for
			each retained design.
			
			\item \textbf{Capabilities.}
			Let $L$ be the set of capabilities.  Each design $w\in U$
			requires $\Lambda(w)\subseteq L$.  Given $B\subseteq L$,
			precisely the designs with $\Lambda(w)\subseteq B$ are
			available.  Call $B$ \emph{sufficient} if one of them preserves
			the reference.  Deleting $J\subseteq L$ leaves $B=L\setminus J$.
		\end{enumerate}
	\end{definition}
	
	For each required challenge $c$ put
	$P_c=\{w\in U:(c,w)\in D,\ \nil\ne O_c(w)\subseteq H_c(s)\}$.
	The preserving designs form $P_*=\bigcap_{c\in C_*}P_c$.
	Preservation is attainable iff $P_*\ne\nil$.  For a presentation
	$h:U\to\BB$ of a protected structure $\PP=(Q,\BB,\KK\,;\,M)$,
	non-collapse relative to $P_*$ asks for a preserving design that
	also meets $M$, that is, $W_h(M)\cap P_*\ne\nil$.
	
	\begin{theorem}[Active intervention, capability deletion and non-collapse]
		\label{pt:deletion}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Active intervention.}
			Intervention is necessary iff $P_*\ne\nil$ and for
			each $w\in U_0$ some $c\in C_*$ satisfies $w\notin P_c$.
			The challenge may depend on $w$.
			
			\item \textup{Capability deletion.}
			Suppose $P_*\ne\nil$.  Deleting $J$ makes preservation unattainable
			exactly when $J\cap\Lambda(w)\ne\nil$ for every $w\in P_*$.
			The individually necessary capabilities form
			$I=\bigcap_{w\in P_*}\Lambda(w)$.  A least sufficient set
			under inclusion exists iff $I$ is sufficient, and then equals $I$.
			
			\item \textup{Non-collapse and a common survivor.}
			Let $V$ be a set of realizations of the reference and
			$V_c(z)\subseteq V$ the survivors at outcome $z\in Z_c$.
			Take $H_c(s)=\{z\in Z_c:V_c(z)\ne\nil\}$ independently of
			the mark.  In a presentation $h:U\to\BB$ a mark $M$ satisfies
			non-collapse relative to
			$W_+=P_*$ iff some witness $w$ of $M$ is admissible at each
			$c\in C_*$, has $O_c(w)\ne\nil$ there and admits a survivor
			at every possible outcome.  For such a $w$, one realization
			survives throughout iff
			\[
			\bigcap_{c\in C_*}\ \bigcap_{z\in O_c(w)} V_c(z)\ne\nil .
			\]
			This condition can be strictly stronger.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item With intervention excluded, the preserving class is
			$U_0\cap P_*$.  This set is empty iff each passive
			design fails at some required challenge.  For two challenges
			take the outcome pairs $(1,0)$ and $(0,1)$ for passive designs
			and $(1,1)$ for an active design, accepting only $1$ at each
			challenge.
			
			\item A preserving $w$ remains available iff $\Lambda(w)$ avoids
			$J$.  Taking $J$ to be a singleton gives $I$.  Every sufficient
			set contains some $\Lambda(w)$ with $w\in P_*$ and hence contains
			$I$.  Conversely, each such $\Lambda(w)$ is sufficient, so a
			least sufficient set must be contained in $I$ and thus equal it.
			
			\item By Definition~\ref{noncollapse} we need $w\in W_h(M)\cap P_*$.
			Substitution gives the first test.  A common survivor belongs
			to every indicated set and conversely.  For strictness take
			one challenge and a sole witness with two possible outcomes
			whose survivor sets are $\{v_1\}$ and $\{v_2\}$, $v_1\ne v_2$.\qedhere
		\end{enumerate}
	\end{proof}
	
	If the only two preserving designs require $\{a\}$ and $\{b\}$,
	respectively, at least one capability is needed.  Neither is
	individually necessary, and there is no least sufficient set.
	
	\lead{Preserving witnesses under deletion.}
	A single capability may support several responses.  We now
	delete responses individually, counting distinct responses even
	when their supports agree.  As in \tref{pt:force}, fix
	$h:U\to\BB$, $\KK=\KK_U$ and $M\in\KK$.  A repertoire
	$R\subseteq U$ presents $\PP$ by restriction precisely when
	$\KK_R=\KK$.  Put
	\[
	G=P_*\cap W_U(M),\qquad
	\mathcal D=\KK\setminus\KK_{U\setminus G}
	=\{A\in\KK:W_U(A)\subseteq G\}.
	\]
	The successes lost on deleting $G$ form an upper set $\mathcal D$
	in $\KK$.  Indeed, if $A\in\mathcal D$ and $A\subseteq B\in\KK$,
	then $W_U(B)\subseteq W_U(A)\subseteq G$.
	
	Write $\Max(\mathcal F)$ for the inclusion-maximal members of
	a family $\mathcal F$.  Two successes are \emph{incompatible}
	when their union fails (Definition~\ref{compatdef}).  For
	$k\in\mathbb N$, we say that $M$ \emph{tolerates $k$ deletions}
	in this stock if
	\[
	W_{R\setminus T}(M)\cap P_*\ne\nil
	\quad\text{whenever}\quad
	R\subseteq U,\quad \KK_R=\KK,\quad T\subseteq R,\quad |T|\le k .
	\]
	Before deletion every repertoire under consideration presents the
	same protected structure.  After deletion we require only a
	preserving witness of $M$.  The law may shrink, and other witnesses
	may fail to preserve the target (Definition~\ref{certification}).
	
	\begin{further}[Deletion tolerance and the minimum number of preserving witnesses]
		\label{th:robuststock}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Deletion tolerance.}
			The mark tolerates $k$ deletions iff no cofinal
			$\mathcal F\subseteq\mathcal D$ has $|\mathcal F|\le k$.
			\item \textup{Minimum witness count.}
			If $\mathcal D$ has a finite cofinal subfamily, the minimum
			of $|R\cap G|$ over all $R\subseteq U$ presenting $\KK$ is
			\[
			|\Max(\mathcal D)|
			=|\{B\in\Max(\KK): W_U(B)\subseteq G\}|.
			\]
			\item \textup{Incompatible demands.}
			For finite $Q$ the formula always applies.  In this case $M$
			tolerates $k$ deletions iff there are $k+1$ pairwise incompatible
			successful demands containing $M$, each of whose witnesses
			in $U$ preserves the reference.
		\end{enumerate}
	\end{further}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Fix $R\subseteq U$ presenting $\KK$.  We can delete
			all preserving witnesses of $M$ in $R$ within the bound $k$
			iff $|R\cap G|\le k$.  Each $A\in\mathcal D$
			has a witness $w\in R\cap G$.  Its support $h(w)$ lies in
			$\mathcal D$ by upward closure in $\KK$.  Thus
			$h[R\cap G]\cap\mathcal D$ is cofinal in $\mathcal D$.
			
			Conversely, given a finite cofinal $\mathcal F\subseteq\mathcal D$,
			add to $U\setminus G$ one witness from $U$ for each
			$B\in\mathcal F$.  This restores every lost success, so the
			resulting $R$ presents $\KK$ with $|R\cap G|\le|\mathcal F|$.
			
			\item In a finite cofinal subfamily every member lies below a
			maximal member.  Cofinality makes these maximal members precisely
			$\Max(\mathcal D)$, and every cofinal subfamily contains them.
			The two constructions in \textup{(i)} give the minimum,
			including zero for $\mathcal D=\nil$.  Upward closure gives
			$\Max(\mathcal D)=\mathcal D\cap\Max(\KK)$.
			
			\item For finite $Q$, the family $\mathcal D$ is finite.
			If $M$ tolerates $k$ deletions, parts \textup{(i)--(ii)}
			give at least $k+1$ maximal members of $\mathcal D$.
			Each is maximal in $\KK$, hence equals the support of each of
			its witnesses.  These witnesses lie in $G$, so each such demand
			contains $M$.  Distinct maximal successes are incompatible.
			Conversely, the $k+1$ demands in \textup{(iii)} require distinct
			witnesses in $R\cap G$, since a shared witness covers the union.\qedhere
		\end{enumerate}
	\end{proof}
	
	For $k=0$ the criterion is $\mathcal D\ne\nil$, the deletion
	test of \tref{pt:force}.  To see the role of finiteness in
	part \textup{(iii)}, let $Q=\mathbb N$, $U=\Powfin(Q)$ and
	$h(w)=w$ with unrestricted permissions.  Take $M=\{0\}$ and let
	preservation mean $0\in w$.  Then $\KK=\Powfin(Q)$ and
	$\mathcal D$ consists of its members containing $0$.  No finite
	subfamily is cofinal, since its union omits some integer.
	Thus $M$ tolerates every finite number of deletions, although
	any two successes have a successful union.
	
	\subsection{Information required for uniform protection}
	
	A policy must choose a common action for challenges it cannot distinguish.
	
	Let $\mathcal A$ be the set of actions.  Admissibility and outcomes
	depend only on the challenge and the action.  For $c\in C_*$ let
	$F_c$ consist of the actions admissible at $c$ with a nonempty
	outcome set contained in $H_c(s)$.  A \emph{signal} is a map
	$\sigma:C_*\to Y$.  Write $Y_\sigma=\sigma[C_*]$
	and call $C_y=\{c\in C_*:\sigma(c)=y\}$ the \emph{fiber} of
	$y\in Y_\sigma$.  We allow every policy
	$\delta:Y_\sigma\to\mathcal A$.  It takes action $\delta(\sigma(c))$
	at $c$.
	
	Take one test at each $c\in C_*$ accepting exactly $H_c(s)$.
	Identify $Q$ with $C_*$ and permit every support.  The supports of a policy
	$\delta$ and a constant action $a$ are respectively
	\[
	h_\sigma(\delta)=\{c\in C_*:\delta(\sigma(c))\in F_c\},
	\qquad B_a=\{c\in C_*:a\in F_c\}.
	\]
	Here $W_{h_\sigma}(Q)=P_*$ by \eqref{covereq}.  The signal thus
	gives a protection system $\SSy_\sigma=(Q,\Pow(Q),\KK_{h_\sigma})$.
	It admits the protected structure $(\SSy_\sigma,Q)$ exactly when
	a preserving policy exists.  In that case the distinguished
	requirements recognize preservation exactly.
	
	\begin{theorem}[Prescribed signals and the minimum number of signal values]
		\label{pt:signals}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Prescribed signal.}
			The preserving policies form the product
			$\prod_{y\in Y_\sigma}\bigl(\bigcap_{c\in C_y}F_c\bigr)$.
			For finite $Y_\sigma$ this product is nonempty iff each factor
			is nonempty.
			
			\item \textup{Signal design.}
			Allow both $\sigma$ and $Y$ to vary.  For an integer $k\ge1$,
			a preserving policy with at most $k$ signal values exists iff
			$C_*$ has a cover by at most $k$ sets $B_a$.  The minimum finite
			cover size, when it exists, equals both the least number of
			signal values and the least number of distinct actions required.
			
			\item \textup{Lower bounds.}
			Pairwise disjoint sets $F_c$ for $m$ challenges force at least
			$m$ signal values for preservation.  For each integer $m\ge3$
			there are $m$ challenges requiring exactly two values although
			every proper subfamily admits a common action.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item On each fiber $C_y$, the action $\delta(y)$ must lie in
			every $F_c$ for $c\in C_y$.  This also suffices.  We can select
			one action from each of finitely many nonempty factors.
			
			\item A preserving policy covers $C_*$ with one action per
			signal value.  Conversely, given a cover
			$B_{a_1},\ldots,B_{a_r}$, report the first index
			$j$ with $c\in B_{a_j}$ and prescribe $a_j$ at $j$.  This attains
			both minima for a smallest cover.
			
			\item Challenges with disjoint action sets cannot share a signal
			value.  For the second assertion take
			$\mathcal A=C_*=\{1,\ldots,m\}$ and $F_c=\mathcal A\setminus\{c\}$.
			An omitted index serves every challenge in a proper subfamily.
			No index serves all challenges, but any two distinct indices
			give a cover.\qedhere
		\end{enumerate}
	\end{proof}
	
	For restricted signals apply \textup{(i)} to each allowed signal.
	For prescribed permissions, \textup{(R3)} of Definition~\ref{realizedsystem}
	also requires $h_\sigma(\delta)\in\BB$ for every offered policy.
	
	\subsection{Four models of protection against specified loss}
	
	In each model, one response must meet the preservation criterion
	at every challenge.  Varying the available actions or the signal
	changes the supports of the policies.  The question is when the
	resulting law contains the full set of requirements.
	
	\begin{example}[Recovery of an input under a map]\label{pt:retrieval}
		Let $p:X\to Y$ with $X$ finite and nonempty.  At input $x\in X$
		a decoder observes $p(x)$ and a tag $t(x)\in\{1,\ldots,k\}$.
		The target is the identity map on $X$.  The least number of tag
		values allowing a single decoder $\delta$ to satisfy
		$\delta(p(x),t(x))=x$ for every $x$ is
		\[
		k_{\min}=\max_{y\in p[X]}|p^{-1}[\{y\}]|.
		\]
	\end{example}
	
	\begin{proof}
		The signal $(p(x),t(x))$ identifies $x$ iff $t$ is injective on
		each fiber of $p$.  Numbering each fiber separately uses exactly
		as many tags as the largest fiber requires.
	\end{proof}
	
	A constant tag suffices exactly when $p$ is injective.  If only
	$p(x)$ must be recovered, it always suffices.
	
	\begin{example}[Static compensation of an additive disturbance]
		\label{pt:physical}
		For disturbances $d\in[-D,D]$, require $|d-u|\le L$ with
		$0<L<D$ and action bound $|u|\le r$.  A finite signal of $d$
		can be designed to attain both the least capacity and the least
		number of signal values,
		\[
		r_{\min}=D-L,\qquad k_{\min}=\lceil D/L\rceil .
		\]
	\end{example}
	
	\begin{proof}
		At $d=D$ we need $u\ge D-L$.  Each action covers an interval
		of length at most $2L$, so a cover by $k$ actions requires
		$2kL\ge2D$.  For $k=k_{\min}\ge2$ take $k$ equally
		spaced actions from $-(D-L)$ to $D-L$, including both endpoints.
		Consecutive actions differ by $2(D-L)/(k-1)\le2L$.  Their closed
		intervals of radius $L$ therefore cover $[-D,D]$.  Apply
		\tref{pt:signals}\textup{(ii)}.
	\end{proof}
	
	For $0\le D\le L$ the passive response $u=0$ suffices.
	
	\begin{example}[Continuity of a service]\label{pt:service}
		A service must operate at one accessible site.  Among three sites,
		only site $c$ is inaccessible in scenario $c\in\{1,2,3\}$.
		Thus $F_c=\{1,2,3\}\setminus\{c\}$, as in
		\tref{pt:signals}\textup{(iii)}.  Any two scenarios share an
		accessible site, yet no fixed site works in all three.  A binary
		signal reporting whether site~$1$ is accessible suffices.  Use
		site~$1$ when accessible and site~$2$ otherwise.  In particular,
		the policy can leave scenarios $2$ and $3$ indistinguishable.
	\end{example}
	
	\begin{example}[Reserves and information]\label{pt:economic}
		Let $C_*$ be a finite nonempty set of scenarios.  In scenario $c$
		the obligations of $n\ge1$ accounts are $d_{c1},\ldots,d_{cn}\ge0$.
		An action allocates a budget $b\ge0$ among the accounts.  No
		subsequent transfers are allowed.  To meet every obligation the
		allocation must belong to
		\[
		F_c=\Bigl\{u\in[0,\infty)^n:\ \sum_{i=1}^n u_i\le b,\quad
		u_i\ge d_{ci}\ \text{for every }i\Bigr\}.
		\]
		For the partition $\pi$ of $C_*$ into signal fibers, the least
		budget is
		\[
		b(\pi)=\max_{B\in\pi}\sum_{i=1}^n\max_{c\in B}d_{ci}.
		\]
		For any integer $k\ge1$, the least budget with at most $k$
		signal values is $\min_{|\pi|\le k}b(\pi)$.
	\end{example}
	
	\begin{proof}
		By \tref{pt:signals}\textup{(i)}, one allocation must lie in
		$\bigcap_{c\in B}F_c$ on each block $B$.  Its $i$th component must
		be at least $\max_{c\in B}d_{ci}$.  Taking these maxima on each
		block attains $b(\pi)$.  Reporting the block containing $c$ realizes
		any partition, and there are only finitely many partitions.
	\end{proof}
	
	Consider two scenarios with obligations $(1,0)$ and $(0,1)$.
	A constant signal requires one allocation dominating $(1,1)$,
	whereas a signal distinguishing the scenarios allows the policy
	to allocate the single unit to the account that needs it.
	For $b<1$ preservation is unattainable even with full information.
	For $b\ge2$ the fixed allocation $(1,1)$ suffices.  Hence the
	ability to distinguish the scenarios is necessary exactly for
	$1\le b<2$.
	
	\section{Combination and the algebra of protection systems}
	\label{sec:CombinationAlgebra}
	
	When protection systems are combined, the local laws need not
	determine a unique joint law.  For protected structures the choice
	of joint law can decide whether a single response meets all the
	distinguished requirements together.
	
	\subsection{Couplings of protection systems}
	
	Consider finitely many systems $\SSy_i=(Q_i,\BB_i,\KK_i)$,
	$1\le i\le n$, with $n\ge2$ and $\KK_i\ne\nil$.  Use disjoint
	tagged copies of the $Q_i$.  Identify a demand on their union
	with its tuple $(A_i)_i$ of local demands, ordered by coordinatewise
	inclusion.  Permit a tuple of exact supports when each component
	is permitted, so $\BB^\times=\prod_i\BB_i$.
	
	A \emph{coupling} consists of a common response set $W$ and
	presentations $h_i:W\to\BB_i$ of the respective systems.
	The joint support of $w$ is $h(w)=(h_i(w))_i$.  By \eqref{law}
	the \emph{joint law} is
	\[
	\KK_h=\bigl\{(A_i)_i:(\exists w\in W)(\forall i)\
	A_i\subseteq h_i(w)\bigr\}=\dn h[W].
	\]
	Write $\mathcal J$ for the family of these laws as $W$ and
	the presentations vary.  The local laws and permissions stay fixed.
	Given local protected structures $(\SSy_i,M_i)$, a coupling admits
	their combined requirements precisely when $(M_i)_i\in\KK_h$.
	
	Put $I_i=\BB_i\cap\KK_i$ and $T_i=\bigcap I_i$.
	By (A2), $I_i\ne\nil$.  Thus $T_i$ succeeds by (A1), even if
	it is forbidden as an exact support.  Every response covers
	$T_i$ in component $i$.  Call $i$ \emph{variable} if some
	success in $\KK_i$ is not contained in $T_i$, equivalently if
	$\KK_i\ne\Pow(T_i)$.
	
	\begin{theorem}[Forced joint verdicts, uniqueness and least joint laws]\label{pt:jointlaws}
		The members of $\mathcal J$ are exactly the families
		$\dn\mathcal S$ where $\mathcal S\subseteq\prod_i I_i$ and
		the projection of $\mathcal S$ onto each $i$ is cofinal in $I_i$.
		The greatest joint law is $\prod_i\KK_i$.  The demands
		succeeding in every coupling form the family
		\begin{equation}\label{pt:forcedformula}
			\bigcap_{J\in\mathcal J}J
			=
			\left\{(A_i)_i\in\prod_i\KK_i:
			\bigl|\{i:A_i\nsubseteq T_i\}\bigr|\le1\right\}.
		\end{equation}
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Uniqueness.}
			The joint law is unique iff at most one index is variable.
			\item \textup{Least joint law.}
			If at least two indices are variable, a least joint law exists
			iff $T_i\in I_i$ for every $i$.  In particular, a least joint
			law always exists on consequence signatures.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		Each $h_i(w)$ belongs to $I_i$ and each $B\in I_i$ has a witness,
		so the projections of $h[W]$ are cofinal.  Conversely, take
		$W=\mathcal S$ and use the coordinate projections as support maps.
		By (A2) and cofinality they cover every local success, and (A1)
		excludes any further successes.  Taking $\mathcal S=\prod_i I_i$
		gives the greatest law, since only finitely many coordinates
		need witnesses.
		
		Every joint success succeeds locally.  For a tuple of local
		successes, suppose $A_i\subseteq T_i$ except possibly at $j$.
		Any witness for $A_j$ then covers the whole tuple, including
		the case in which every $A_i\subseteq T_i$.
		
		Conversely, suppose $A_i\nsubseteq T_i$ and $A_j\nsubseteq T_j$
		for $i\ne j$.  Choose $B_i\in I_i$ and $B_j\in I_j$ with
		$A_i\nsubseteq B_i$ and $A_j\nsubseteq B_j$.  Take all tuples in
		$\prod_\ell I_\ell$ whose $i$th entry is $B_i$ or whose $j$th
		entry is $B_j$.  Each projection is onto, but no tuple covers
		$(A_\ell)_\ell$.  This proves \eqref{pt:forcedformula}.
		
		\begin{enumerate}[beginpenalty=10000]
			\item The intersection equals the greatest law iff no two
			indices are variable.
			\item A least joint law must equal the intersection.
			If every $T_i\in I_i$, offer the tuples in $\prod_i I_i$ that
			equal $(T_i)_i$ except in at most one coordinate.  Their projections
			are onto and their lower closure is \eqref{pt:forcedformula}.
			
			Conversely, suppose a coupling realizes the intersection.
			For each $i$ choose a variable $j\ne i$.  Replace $T_j$ in
			$(T_\ell)_\ell$ by $A_j\in\KK_j$ with $A_j\nsubseteq T_j$.
			The resulting demand is forced by \eqref{pt:forcedformula}.
			The exact support of its witness also satisfies that formula.
			Since its $j$th entry is not contained in $T_j$, its $i$th
			entry must equal $T_i$.
			Hence $T_i\in I_i$.  For $\BB_i=\Fix\Phi_i$, the empty demand
			succeeds and (P2) gives $\Phi_i\nil\in I_i$.  Every permitted
			support contains $\Phi_i\nil$, so $T_i=\Phi_i\nil$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{corollary}[When a coordination guarantee is necessary]\label{pt:jointmark}
		For local marks $M_i\in\KK_i$, the proposed joint demand
		$(M_i)_i$ can serve as a mark in every coupling iff at most one
		$M_i$ is not contained in $T_i$.  Otherwise the same local
		protected structures admit couplings with opposite joint verdicts.
	\end{corollary}
	\begin{proof}
		Apply \eqref{pt:forcedformula}.  The greatest joint law always
		contains the tuple of local marks.  A verdict based solely on the
		local data would be the same in both couplings.
	\end{proof}
	
	\begin{example}[A forced family without a realizing coupling]\label{pt:noleast}
		In each of two copies of $\{a,b\}$ permit only the singletons
		and take $\KK_i=\{\nil,\{a\},\{b\}\}$.  Match equal letters in one coupling and opposite
		letters in another.  Their common successes have at most one
		nonempty coordinate.  No permitted joint support has this form,
		so the intersection violates (A2).  Permitting $\nil$
		on both sides leaves the local laws unchanged and makes the
		intersection attainable.
	\end{example}
	
	\subsection{Substitution under shared responses}
	
	Now fix the response labels $W$.  Let $h,g:W\to\Pow(Q)$ be two
	support assignments.  A \emph{probe} adds one request $e\notin Q$
	covered precisely by the responses in a chosen $D\subseteq W$.
	It leaves coverage on $Q$ unchanged.  We permit all augmented
	supports and test $A\cup\{e\}$ using one response for both parts.
	For a family $\mathcal D\subseteq\Pow(W)$ of allowed choices put
	\[
	\mathcal O_h(A)=\{D\in\mathcal D:D\cap W_h(A)\ne\nil\}
	\qquad(A\subseteq Q),
	\]
	and define $\mathcal O_g$ in the same way.
	
	\Needspace{10\baselineskip}
	\begin{theorem}[Substitution and identification of supports]\label{pt:substitute}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Agreement.} The verdicts on $A\cup\{e\}$ agree
			for all $A\subseteq Q$ and all $D\in\mathcal D$ iff
			$\mathcal O_h(A)=\mathcal O_g(A)$ for every $A\subseteq Q$.
			\item \textup{Identification.} If $\mathcal D$ contains all
			singletons, agreement on $\{q,e\}$ for all $q\in Q$ and all
			singleton probes $D=\{w\}$ is equivalent to $h=g$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The augmented witness set is $D\cap W_h(A)$ for $h$,
			and $D\cap W_g(A)$ for $g$.
			\item For $D=\{w\}$ the verdict on $\{q,e\}$ tests $q\in h(w)$.
			These memberships determine $h$.  Conversely equal maps give
			equal witness sets, also when $W$ or $Q$ is empty.\qedhere
		\end{enumerate}
	\end{proof}
	
	For instance, exchange the supports $\nil$ and $\{q\}$ of two
	responses.  The law, the actual consequences and the number of
	occurrences of each support remain unchanged.  A probe selecting
	the first response detects the exchange.
	
	\subsection{Morphisms, witness transport and restriction}\label{fw:maps}
	
	A system morphism preserves success.  To follow a particular
	witness we also need a map between the presentations.  Throughout
	this subsection and the following ones, laws may be empty unless
	a mark or another hypothesis rules this out.
	
	For $\SSy_i=(Q_i,\BB_i,\KK_i)$ put $I_i=\BB_i\cap\KK_i$.
	By \tref{lowerlaws}, a family $J\subseteq I_i$ presents $\KK_i$
	by inclusion iff it is cofinal in $I_i$, since $\KK_i=\dn I_i$.
	
	\begin{definition}[Exact coverage maps]\label{exact-coverage}
		Let $h_i:W_i\to\BB_i$ present $\SSy_i$ for $i=1,2$.  Suppose
		$f:Q_1\to Q_2$ preserves permissions in the sense of
		Definition~\ref{fw:arrows}.  An \emph{exact coverage map} over $f$
		is a function $a:W_1\to W_2$ satisfying
		\[
		h_1(w)=f^{-1}[h_2(a(w))]\qquad(w\in W_1).
		\]
		To transport the marks require $f[M_1]=M_2$ as well, and to
		transport designated witnesses $w_1,w_2$ require $a(w_1)=w_2$.
	\end{definition}
	
	\begin{theorem}[Composition, witness transport and the terminal presentation]
		\label{fw:canonical}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Composition.} System morphisms, marked morphisms
			and pairs $(f,a)$ preserving exact coverage admit identities
			and compose.  A permutation of $Q$ is an automorphism of
			$(Q,\BB,\KK\,;\,M)$ iff it preserves $\BB$, $\KK$ and $M$
			setwise.
			\item \textup{Witness transport.} For an exact coverage map
			$a$ over $f$ and every $A\subseteq Q_1$,
			\[
			W_{h_1}(A)=a^{-1}[W_{h_2}(f[A])].
			\]
			Thus $f$ preserves success.  It also reflects success, meaning
			$f[A]\in\KK_2$ implies $A\in\KK_1$, iff $a[W_1]$ meets
			every nonempty $W_{h_2}(f[A])$.
			\item \textup{Terminal presentation.} Fix one system
			$(Q,\BB,\KK)$ and use exact coverage maps over $\Id_Q$.
			The inclusion $i:I=\BB\cap\KK\hookrightarrow\BB$ is terminal
			in the sense of Definition~\ref{universality}.  For a fixed mark
			$M$ and a designated witness of prescribed support $B_0\in I$
			containing $M$, the same conclusion holds with $B_0$ designated
			in the inclusion presentation.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Direct images compose in forward order and inverse images
			in reverse order.  Substitution in Definition~\ref{exact-coverage}
			gives exact coverage over the composite.  Identities satisfy
			each condition.  Apply Definition~\ref{fw:arrows} to a
			permutation and its inverse for the automorphism criterion.
			\item The inclusion $A\subseteq h_1(w)$ is equivalent to
			$f[A]\subseteq h_2(a(w))$.  The inverse image in the formula
			is nonempty exactly when the target witness set meets $a[W_1]$.
			\item By (A1)--(A2) the inclusion presents $\KK$.
			Every presentation $h:W\to\BB$ takes values in $I$.
			Exact coverage over $\Id_Q$ requires $i\circ a=h$, so
			$a(w)=h(w)$ is the unique possible map and it works.
			It sends the designated witness to $B_0$.\qedhere
		\end{enumerate}
	\end{proof}
	
	Even a map exact on verdicts may admit no exact coverage map
	over it.  On $Q=\{a\}$ take unrestricted permissions and the full
	law.  Offer $\nil$ and $Q$ in the first presentation and only $Q$
	in the second.  The response with empty support has no image preserving exact
	coverage over $\Id_Q$.
	
	\lead{Changing the request set.}
	Given $\SSy=(Q,\BB,\KK)$, a presentation $h:W\to\BB$ and
	any map $f:T\to Q$, define the \emph{pullback} along $f$ by
	\[
	\BB_f=\{f^{-1}[B]:B\in\BB\},\qquad
	\KK_f=\{A\subseteq T:f[A]\in\KK\},\qquad
	h_f(w)=f^{-1}[h(w)].
	\]
	For a mark $M$ put $M_f=f^{-1}[M]$.
	
	\begin{proposition}[Pullback of systems and marks, composition and induced closure]\label{fw:restriction}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{System.} The triple $(T,\BB_f,\KK_f)$ is a
			protection system presented by $h_f$, and $f$ is exact on verdicts.
			\item \textup{Mark.} If $M\in\KK$, then $M_f\in\KK_f$.
			The map $f$ is a marked morphism to $(\SSy,M)$ iff $M\subseteq f[T]$.
			\item \textup{Composition.} Pullback first along $f$ and then
			along $g:S\to T$ equals pullback along $f\circ g$.
			\item \textup{Closure.} If $\BB=\Fix\Phi$, then $\BB_f$ is
			the fixed family of the closure $A\mapsto f^{-1}[\Phi(f[A])]$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Each $h_f(w)$ is permitted and $W_{h_f}(A)=W_h(f[A])$.
			This gives the stated law and both axioms by \pref{basis}.
			\item We have $f[M_f]=M\cap f[T]$.  Apply (A1) for success
			and Definition~\ref{fw:arrows} for equality of marks.
			\item Use $f[g[A]]=(f\circ g)[A]$ and
			$g^{-1}[f^{-1}[B]]=(f\circ g)^{-1}[B]$.
			\item We have $A\subseteq f^{-1}[B]$ iff $f[A]\subseteq B$.
			The least permitted extension of $f[A]$ is $\Phi(f[A])$, so
			its inverse image is the least member of $\BB_f$ containing
			$A$.  Apply \pref{moore}.\qedhere
		\end{enumerate}
	\end{proof}
	
	For the inclusion of $T\subseteq Q$ write $\SSy|_T$ for the
	resulting \emph{restriction}.  Its two families are the traces
	$\BB|_T$ and $\KK|_T$, where
	$\mathcal H|_T=\{H\cap T:H\in\mathcal H\}$ as in
	Definition~\ref{irreducibility}.  By (A1),
	$\KK|_T=\KK\cap\Pow(T)$.  The restricted mark $M\cap T$
	may omit requirements of the original mark.
	
	\subsection{Identifying indistinguishable requests}\label{fw:reduce}
	
	Merging requests with identical singleton verdicts can lose both
	the mark and permissions that fail as demands.  Recovery by pullback
	requires stronger conditions.
	
	Fix $\PP=(Q,\BB,\KK\,;\,M)$.  Call $q,r\in Q$
	\emph{indistinguishable} and write $q\sim r$ if
	\[
	(\forall B\in\BB\cup\{M\})\quad
	\bigl(q\in B\ \Longleftrightarrow\ r\in B\bigr).
	\]
	Equality of membership patterns makes $\sim$ an equivalence
	relation.  For a surjection $u:Q\to T$, the \emph{saturation}
	of $A\subseteq Q$ is $u^{-1}[u[A]]$, the union of the fibers
	meeting $A$.
	
	\begin{theorem}[Coarsest quotient of a protected structure with exact pullback]\label{fw:quotient}
		Let $p:Q\to\bar Q=Q/{\sim}$ be the quotient map.  Then
		\[
		\bigl(\bar Q,\ \{p[B]:B\in\BB\},\
		\{p[A]:A\in\KK\}\,;\,p[M]\bigr)
		\]
		is a protected structure whose pullback along $p$ equals $\PP$.
		Every presentation descends with the same response labels and
		the same witnesses for each translated demand.  A permission or
		the mark separates any two distinct quotient requests.
		
		More generally, taking direct images under a surjection $u:Q\to T$
		and pulling back recovers $\PP$ iff each fiber of $u$ lies in one
		$\sim$-class.  In that case there is a unique map $v:T\to\bar Q$
		with $p=v\circ u$.
	\end{theorem}
	\begin{proof}
		Under the fiber condition, every $B\in\BB$ and the mark are
		unions of fibers, so taking their images and inverse images
		recovers them.  For each $A\subseteq Q$ and $B\in\BB$,
		\[
		A\subseteq B\quad\Longleftrightarrow\quad u[A]\subseteq u[B].
		\]
		Thus any presentation $h$ induces $h'(w)=u[h(w)]$ with
		$W_{h'}(u[A])=W_h(A)$.  Surjectivity writes every $D\subseteq T$
		as $u[u^{-1}[D]]$.  Hence the induced law is exactly
		$\{u[A]:A\in\KK\}$ and $u[M]$ succeeds.  The witness identity
		also recovers the original law by pullback.  For $u=p$ the
		separation assertion follows from the definition of $\sim$.
		
		Conversely, every inverse image under $u$ is a union of fibers.
		Recovery of the permissions and mark therefore forces the fiber
		condition.  It makes $v(u(q))=p(q)$ well defined, and surjectivity
		of $u$ gives uniqueness.
	\end{proof}
	
	For these quotients, a demand and its saturation can differ
	even though they have the same witnesses.  Indistinguishability here concerns the permitted
	supports and the mark.  Equality of outcome predicates on a larger
	domain would require a separate test.
	
	\subsection{Combining systems on overlapping request sets}\label{fw:overlap}
	
	Given $\SSy_i=(Q_i,\BB_i,\KK_i)$ for $i=1,2$, set
	$Q=Q_1\cup Q_2$ and $D=Q_1\cap Q_2$.  An \emph{exact common
		extension} is a system $\SSy$ on $Q$ with $\SSy|_{Q_i}=\SSy_i$
	for both $i$.  For protected structures the restrictions must
	also recover the two marks.
	
	For $\mathcal H_i\subseteq\Pow(Q_i)$ define
	\[
	\mathcal H_1\bowtie\mathcal H_2
	=\{B\subseteq Q:B\cap Q_i\in\mathcal H_i\text{ for }i=1,2\}.
	\]
	This is the family of unions of pairs agreeing on $D$.  In
	indicator coordinates it is the natural join of two relations
	\cite{BFMY,Fagin}.  For annotated relations the corresponding
	consistency question also involves the annotations carried by
	the tuples \cite{AK24,AK25,AK}.
	
	Here we must recover each permission exactly.  To recover a
	success it suffices to cover it by the trace of a successful
	support.  With $I_i=\BB_i\cap\KK_i$, define the \emph{assembly}
	$\SSy^\star=(Q,\BB^\star,\KK^\star)$ by
	\begin{equation}\label{fw:assembly}
		\BB^\star=\BB_1\bowtie\BB_2,\qquad
		J=I_1\bowtie I_2,\qquad \KK^\star=\dn J.
	\end{equation}
	For systems on the same carrier, compare both families by inclusion.
	
	\begin{theorem}[Exact assembly of two restrictions]\label{fw:glue}
		The assembly is a protection system with $\BB^\star\cap\KK^\star=J$.
		It is the greatest system on $Q$ whose restrictions are contained
		in the given systems.  It is an exact common extension iff
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Matching permissions.} $\BB_1|_D=\BB_2|_D$.
			\item \textup{Cofinal successful traces.} For each $i$,
			$J|_{Q_i}$ is cofinal in $I_i$.
		\end{enumerate}
		If either condition fails, no exact common extension exists.
		For local marks $M_i\in\KK_i$, an exact common extension of
		the protected structures exists iff \textup{(i)--(ii)} hold and
		\[
		M_1\cap D=M_2\cap D,\qquad M_1\cup M_2\in\KK^\star .
		\]
		The global mark is then necessarily $M_1\cup M_2$.
	\end{theorem}
	\begin{proof}
		Since $J\subseteq\BB^\star$, its inclusion presents $\KK^\star$.
		A permitted $B$ contained in a member of $J$ has successful
		traces by (A1), so $B\in J$.  This gives the claimed intersection.
		Both restrictions are contained in the given systems.
		Conversely, in any system with this property all permissions
		belong to $\BB^\star$.  By (A2) each success extends to a
		successful permission.  Its traces lie in the $I_i$, so the
		extension belongs to $J$ and the success belongs to $\KK^\star$.
		
		A local permission occurs as a trace of $\BB^\star$ iff its
		trace on $D$ occurs on the other side.  Thus \textup{(i)}
		recovers both permission families.  For the laws,
		\[
		\KK^\star|_{Q_i}=\dn(J|_{Q_i})\subseteq\dn I_i=\KK_i,
		\]
		with equality exactly under the cofinality condition for $i$.
		Since every competing extension is contained in the assembly,
		no smaller system can restore a missing trace or verdict.
		
		Sets $M_1,M_2$ are traces of one subset of $Q$ iff they agree
		on $D$.  Under \textup{(i)--(ii)} their union can succeed in an exact
		extension iff it succeeds in the assembly, since the assembly
		is itself the greatest such extension.
	\end{proof}
	
	\begin{corollary}[Assembly for closed permissions and repeated assembly]\label{fw:agreement}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Consequence signatures.} If $\BB_i=\Fix\Phi_i$,
			the systems have an exact common extension iff
			$\SSy_1|_D=\SSy_2|_D$.  The assembled permissions are again
			the fixed sets of a closure operator.
			\item \textup{Repeated assembly.} For arbitrary permissions,
			assembly of systems is commutative, associative and idempotent,
			even when some local verdicts are lost.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Necessity follows by restricting twice.  For sufficiency
			take $B_1\in I_1$ and put $T=B_1\cap D$.  Equality on $D$
			gives $T\in\KK_2$ by lower closure and a $C_2\in\BB_2$ with
			$C_2\cap D=T$.  By (P2), $\Phi_2 T\in I_2$.  From
			$T\subseteq\Phi_2 T\subseteq C_2$ we obtain
			$(\Phi_2 T)\cap D=T$.  Thus $B_1$ has a match in $I_2$.
			Interchanging the indices gives the other projection, so
			\tref{fw:glue} applies.  The family $\BB^\star$ contains $Q$
			and is closed under nonempty intersections by taking traces.
			Now apply \pref{moore}.
			
			\item A system is determined by $(\BB,I)$ with
			$I=\BB\cap\KK$, since $\KK=\dn I$.  By \tref{fw:glue},
			assembly applies $\bowtie$ separately to both entries.
			In each entry, membership after iteration requires that every
			original trace condition hold.  Order, grouping and repetition
			of the same condition leave this test unchanged.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{example}[Two obstructions on the same overlap]\label{fw:obstruction}
		Let $Q_1=\{a,x\}$ and $Q_2=\{b,x\}$.  First take
		\[
		\BB_1=\{\{a\},\{x\}\},\quad \KK_1=\dn\BB_1,\qquad
		\BB_2=\{\{b\},\{x\}\},\quad \KK_2=\Pow(\{x\}).
		\]
		On $\{x\}$ both systems permit every support and every demand
		succeeds.  Yet $I_2=\{\{x\}\}$, so $\{a\}\in I_1$ has no
		match and no larger successful permission on its side.
		The assembly loses $\{a\}$ and no exact extension exists.
		
		Next impose $a\Rightarrow x$ as the only constraint on the
		first side and take the full law there.  On the second side allow
		all supports and take $\KK_2=\{\nil,\{b\},\{x\}\}$.  The restricted
		systems agree and both have consequence signatures, so the systems
		extend exactly.  The marks $\{a\}$ and $\{b\}$ agree on the
		overlap.  Every permitted support containing their union must
		also contain $x$, so its second trace contains the failure
		$\{b,x\}$.  The protected structures have no exact extension.
	\end{example}
	
	\lead{Admissible pairs of responses.}
	For fixed presentations $h_i:W_i\to\BB_i$ choose a set
	$E\subseteq W_1\times W_2$ of admissible pairs.  Require
	$h_1(w_1)\cap D=h_2(w_2)\cap D$ for each pair in $E$.
	Their support unions form a family $\mathcal S_E\subseteq J$.
	The realized law $\dn\mathcal S_E$ equals $\KK^\star$ iff
	$\mathcal S_E$ is cofinal in $J$.  The inclusion presentations
	of the $I_i$ attain equality when all matching pairs are allowed.
	
	For instance, keep the same $Q_i$ and permit all supports.
	On the first side offer only $\{a,x\}$, and on the second only
	$\{b\}$.  No pair agrees on $x$.  Adding $\{a\}$ on the first
	side leaves its full law unchanged, yet the new pair has support
	$\{a,b\}$.  Thus changing a presentation can change the joint
	verdict even with the same local laws and the same pairing rule.
	
	For disjoint $Q_i$ and nonempty laws, \eqref{fw:assembly} gives
	the greatest joint law of \tref{pt:jointlaws}.  Formula
	\eqref{pt:forcedformula} gives the guarantees common to all
	couplings.  If either law is empty, $J=\nil$, so the assembly
	cannot recover a nonempty law on the other side.
	
	\Needspace{16\baselineskip}
	\subsection{Certification of protection in a fixed context}\label{fw:use}
	
	Once a mechanism realizes a protection system, we ask whether the
	distinguished requirements define a protected structure, certify
	preservation and apply to the response actually used.
	
	\begin{corollary}[Realization, certification, deployment and active intervention]\label{fw:certificate}
		Fix a context as in Definition~\ref{pt:context}, a matching
		specification with permissions $\BB$ and proposed demand $M$,
		and a mechanism $(W,D,O)$ satisfying the domain restriction of
		the context.  Let $h_s$ be its support map and $P_*$ its preserving
		class.  Fix a candidate law $\KK$, a deployed response $w_0\in W$
		and independently designated passive alternatives $W_0\subseteq W$.
		
		Apply the tests in order, assuming the preceding ones at each step.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Realization.} The mechanism realizes $(Q,\BB,\KK)$ iff
			\[
			h_s[W]\subseteq\BB,\qquad \KK=\bigcup_{w\in W}\Pow(h_s(w)).
			\]
			\item \textup{Certification.} The proposed demand is a mark
			certifying preservation iff $\nil\ne W_s(M)\subseteq P_*$.
			\item \textup{Deployment.} The certificate applies to the
			deployed response iff $w_0\in W_s(M)$.
			\item \textup{Active intervention.} Intervention is necessary
			iff $W_0\cap P_*=\nil$.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		The support condition and the displayed law give (A1)--(A2)
		by \pref{minimalaxioms} and are precisely the remaining requirements
		of Definition~\ref{realizedsystem}.  Definition~\ref{certification}
		gives \textup{(ii)--(iii)}, hence $w_0\in P_*$.  In particular,
		preservation is attainable.  Removing all active alternatives
		leaves the preserving class $W_0\cap P_*$, which proves
		\textup{(iv)}.  For $C_*\ne\nil$ this is precisely
		\tref{pt:deletion}\textup{(i)} with $U=W$ and $U_0=W_0$.
	\end{proof}
	
	In Example~\ref{routeexample} take uninterrupted service as the
	criterion and $M=\{q_u,q_e\}$.  Then $W_s(M)=P_*=\{w_1\}$.
	The mark certifies preservation, but the deployed repair $w_0$
	fails test \textup{(iii)}.  Exact recognition at deployment
	requires $w_0\in W_s(M)=P_*$.
	
	To test necessity independently of a certificate, require both
	$P_*\ne\nil$ and $W_0\cap P_*=\nil$.  The second condition alone
	would hold even if every response failed.  For $C_*=\nil$ we have
	$P_*=W$, so only the absence of passive alternatives could force
	intervention.  If the mechanism changes, check the outcome domains
	in \tref{bridge} or the family of mechanisms in \pref{uniformmark}.
	
	\subsection{Consequences of a record of successes and failures}\label{fw:logic}
	
	Fix $Q$ and $\BB$.  A \emph{verdict record} is a pair
	$(\mathcal A,\mathcal N)$ of families of demands.  Its
	\emph{models} are the laws $\KK\in\LL(\BB)$ with
	$\mathcal A\subseteq\KK$ and $\mathcal N\cap\KK=\nil$.
	Call the record \emph{consistent} if it has a model.
	To require a proposed mark to succeed, include it in $\mathcal A$.
	There is no restriction on the number of responses.
	
	A support must avoid covering any recorded failure.  Write
	\[
	I^-=\{B\in\BB:(\forall N\in\mathcal N)\ N\nsubseteq B\},
	\qquad I^-(A)=\{B\in I^-:A\subseteq B\}.
	\]
	
	\begin{theorem}[Consistency of verdict records and forced verdicts]\label{fw:inference}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Consistency.} A model exists iff $I^-(A)\ne\nil$
			for all $A\in\mathcal A$.  The greatest model is then $\dn I^-$.
			\item \textup{Forced verdicts.} For a consistent record and
			any demand $X$,
			\begin{align*}
				X\text{ fails in every model}
				&\quad\Longleftrightarrow\quad I^-(X)=\nil,\\
				X\text{ succeeds in every model}
				&\quad\Longleftrightarrow\quad
				(\exists A\in\mathcal A)\ I^-(A)\subseteq I^-(X).
			\end{align*}
			If neither test holds, both verdicts are possible.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By (A1) every successful permission of a model belongs
			to $I^-$.  By (A2) each recorded success must therefore have
			an extension in $I^-$.  Conversely, under this condition the
			inclusion of $I^-$ presents a model.  It is greatest by (A2).
			\item The greatest model decides whether $X$ can succeed.
			If $I^-(A)\subseteq I^-(X)$ for a recorded success $A$, every
			support witnessing $A$ in a model also covers $X$.  Otherwise
			offer all supports in $I^-\setminus I^-(X)$.  They still cover
			each recorded success, avoid all recorded failures and fail
			to cover $X$.\qedhere
		\end{enumerate}
	\end{proof}
	
	With no recorded success the empty repertoire gives a model, so
	no success is forced.  Recording even $\nil$ as a success requires
	at least one response.
	
	\lead{Boolean consequences.}
	Let $s_A$ stand for the assertion $A\in\KK$.  A record
	\emph{entails} a formula if it holds in every model of the record.
	For example, $s_A\land s_B\land\neg s_{A\cup B}$ asserts separate
	success and incompatibility.  A finite formula may involve infinite
	demands.  An assignment to its atoms \emph{augments} the record
	by adding the demands assigned true to $\mathcal A$ and the
	others to $\mathcal N$.
	
	\lead{Compactness of records.}
	A \emph{finite subrecord} retains only finitely many entries from
	each family.  We say that \emph{compactness of records} holds
	for $\BB$ if every record whose finite subrecords are consistent
	is itself consistent.  For $A\subseteq Q$ write
	$\BB_A=\{B\in\BB:A\subseteq B\}$.  The \emph{finite extension
		condition} requires, for each $A$, a finite $F_A\subseteq\BB_A$
	such that
	\[
	(\forall B\in\BB_A)(\exists C\in F_A)\quad C\subseteq B .
	\]
	If $A$ is infeasible, $F_A=\nil$ suffices.
	
	\begin{further}[Boolean inference and compactness of verdict records]\label{th:records}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Boolean inference.} A record entails a finite
			Boolean formula iff every falsifying assignment to its atoms
			makes the augmented record inconsistent.  If a falsifying
			assignment gives a consistent augmentation, its greatest model
			is a counterexample to the proposed entailment.
			\item \textup{Compactness.} Compactness of records is equivalent
			to the finite extension condition.  In that case every entailed finite
			Boolean formula follows from a finite subrecord.
		\end{enumerate}
	\end{further}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A counterexample gives a falsifying assignment and a model
			of the corresponding augmentation.  Conversely every model of
			such an augmentation realizes that assignment.  Apply
			\tref{fw:inference} to obtain the greatest one.
			\item Assume the finite extension condition.  By
			\tref{fw:inference} an inconsistent record has an
			$A\in\mathcal A$ such that each $B\in\BB_A$ covers some
			recorded failure.  Choose one such failure for each $C\in F_A$.
			Every $B\in\BB_A$ contains one of these $C$, so the chosen
			failures together with $A$ already give a finite contradiction.
			
			Conversely, if no such finite family exists for $A$, require
			$A$ to succeed and every member of $\BB_A$ to fail.  For any
			finite list of these failures some $B\in\BB_A$ contains none
			of them.  That single support realizes the finite subrecord,
			whereas the full record contradicts (A2).
			
			Finally, under compactness, take a finite contradiction for
			each falsifying assignment in \textup{(i)}.  Retain the premises
			from the original record in each contradiction.  Their union
			is finite and still excludes every falsifying assignment.\qedhere
		\end{enumerate}
	\end{proof}
	
	On a consequence signature $F_A=\{\Phi A\}$ suffices.  For
	$\BB=\{\{a,b\},\{a,c\}\}$ the finite extension condition holds
	although $\{a\}$ has no least permitted extension.  For singleton
	permissions on $\mathbb N$ the condition fails at $\nil$.
	Requiring $\nil$ to succeed and every singleton to fail gives
	an inconsistent record with every finite subrecord consistent.
	For finite $Q$ and an explicit permission table,
	\tref{th:records}\textup{(i)} gives a finite decision procedure.
	
	\Needspace{13\baselineskip}
	\subsection{Protection by a common algebraic recovery operation}
	\label{fw:algebra}
	
	In Example~\ref{pt:retrieval} the decoder could be any function
	of the signal.  We now require a single homomorphism to recover
	the input without knowing which map produced the observed value.
	
	Let $A,B$ be nonempty algebras of the same finitary signature.
	Thus each basic operation has a prescribed finite arity, the
	same in both algebras.  A \emph{homomorphism} preserves these
	operations, including constants.  A \emph{subalgebra} is a
	nonempty subset closed under all the operations.  A family of
	subsets \emph{generates} an algebra if no proper subalgebra
	contains their union.
	
	Let $f_i:A\to B$ be homomorphisms indexed by a nonempty set $I$.
	At challenge $(i,x)\in I\times A$ the signal is
	$\sigma(i,x)=f_i(x)$, with no index attached.  The repertoire $W=\operatorname{Hom}(B,A)$ consists
	of all homomorphisms $r:B\to A$.  Every such response is
	admissible, with sole outcome $r(f_i(x))$.  A reference
	$s:A\to A$ prescribes $s(x)$ as the only accepted outcome.
	Fix $s_0=\Id_A$ and require recovery of $x$ at every challenge.
	
	With one request per challenge and unrestricted permissions, put
	\[
	Q=I\times A,\qquad h(r)=\{(i,x):r(f_i(x))=x\},\qquad M=Q .
	\]
	The witnesses of the full demand $M$ are exactly the preserving
	responses, even when both sets are empty.  Thus $M$ can serve as a
	mark iff some $r$ satisfies $r\circ f_i=\Id_A$ for every $i$.
	
	If we allow arbitrary decoders, the action set is $A$ and the
	only acceptable action at $(i,x)$ is $x$.  The fiber test of
	\tref{pt:signals}\textup{(i)} then reads
	\[
	f_i(x)=f_j(y)\quad\Longrightarrow\quad x=y .
	\]
	This condition defines a unique decoder on the observed values.
	For our repertoire it must also extend to a homomorphism on
	all of $B$.
	
	A \emph{congruence} on $B$ is an equivalence relation respected
	by every basic operation.  Let $\theta$ be the least congruence
	identifying $f_i(x)$ with $f_j(x)$ for all $i,j\in I$ and $x\in A$.
	It is the intersection of all such congruences, a family containing
	the total relation.  Applying each operation to representatives
	defines the operations on the quotient $B/\theta$, independently
	of the representatives.  Write $p:B\to B/\theta$ for the quotient
	homomorphism $b\mapsto[b]$.
	
	\begin{theorem}[Common recovery through a quotient algebra]\label{fw:retract}
		The composites $p\circ f_i$ coincide in a homomorphism
		$j:A\to B/\theta$.  The map $t\mapsto t\circ p$ is a bijection
		from homomorphisms $t:B/\theta\to A$ with $t\circ j=\Id_A$
		to witnesses of $M$.  If the images $f_i[A]$ together generate
		$B$, then $M$ succeeds iff $j$ is injective, and the witness
		is unique whenever it exists.
	\end{theorem}
	\begin{proof}
		The defining identifications give the common map $j$.
		For a witness $r$, the relation $r(b)=r(b')$ is a congruence
		containing all the generating pairs, hence contains $\theta$.
		Thus $t([b])=r(b)$ is well defined.  It preserves the quotient
		operations and satisfies $t\circ j=\Id_A$.  Surjectivity of $p$
		makes the factorization unique.  Conversely any such $t$ gives
		$(t\circ p)\circ f_i=\Id_A$ for every $i$.
		
		Under the generation hypothesis $j[A]$ generates $B/\theta$
		and is already a subalgebra.  Hence $j$ is onto.  A left inverse
		forces injectivity, and the inverse of a bijective homomorphism
		respects every basic operation.  This proves existence and
		uniqueness in the stated case.
	\end{proof}
	
	\lead{Three tests of the criterion.}
	Take $B=A$ with $\Id_A$ as the sole passive response.
	For a single nonidentity automorphism $\alpha$ of $A$,
	the unique recovery is $\alpha^{-1}$.  Hence intervention
	is necessary by \tref{pt:deletion}\textup{(i)}.  If the possible
	maps are $\Id_A$ and $\alpha$, each has an inverse but no single
	response inverts both.  Finally take $f(x)=2x$ on the additive
	group of integers.  Here $\theta$ is equality and $j$ is injective.
	The image consists of the even integers, which do not generate
	the whole group.  Extending the inverse on that image to a
	homomorphism on $\mathbb Z$ would require $2r(1)=1$.
	
	\clearpage
	\parttitle{Representation and structure of protection systems}
	
	\section{Representation and universal properties of protection laws}
	\label{G:5}
	
	For a protection system on a consequence signature, the permitted
	supports in its law give a canonical presentation.  We ask when
	prescribed outcome tests can realize the system and which protected
	structures over it recognize preservation exactly across a given
	family of presentations.
	
	\subsection{Soundness and completeness of protection-law representations}
	\label{G:5:1}
	
	Fix a consequence signature $(Q,\Phi)$ with permitted supports
	$\CC_\Phi=\Fix\Phi$.  A law on this signature satisfies
	\textup{(P1)--(P2)} of Section~\ref{systemaxioms}.
	For a law $\KK$ write $I=\KK\cap\CC_\Phi$.  In the inclusion
	order on $\CC_\Phi$, a lower set contains every $\Phi$-closed
	subset of each of its members.  The law itself contains every
	subset of each success.
	
	Soundness here asks whether each permitted support map induces a
	protection system on the signature.  Completeness asks whether every
	such system has a presentation.  In Definition~\ref{completeness}
	the corresponding tests compare the witnesses of specified
	requirements with the responses preserving a target.
	
	\begin{theorem}[Soundness and completeness of the closed-support representation]
		\label{repr}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Soundness.} Every $h:W\to\CC_\Phi$ induces a
			law $\KK_h$ whose successful closed supports form a lower set
			in $\CC_\Phi$.
			\item \textup{Completeness.} The assignment $\KK\mapsto I$
			is a bijection from laws to lower sets in $\CC_\Phi$, with
			inverse
			\[
			I\longmapsto \{A\subseteq Q:\Phi A\in I\}.
			\]
			The inclusion $i:I\hookrightarrow\CC_\Phi$ presents this law.
			For each successful $M$, its least witness under inclusion in
			this presentation is $\Phi M$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Apply \pref{basis} with $\BB=\CC_\Phi$ and the equivalence
			of \textup{(A1)--(A2)} and \textup{(P1)--(P2)}.  Lower closure
			restricts to $\CC_\Phi$.
			\item By \tref{lowerlaws} the inverse is $I\mapsto\dn I$.
			A closed $B$ contains $A$ iff it contains $\Phi A$, so
			$A\in\dn I$ iff $\Phi A\in I$.  This gives the inclusion
			presentation and the least witness.\qedhere
		\end{enumerate}
	\end{proof}
	
	We call $i$ the \emph{canonical presentation}.  It offers
	every successful closed support.  Other presentations can
	omit some of them.
	
	\begin{corollary}[Equality of laws by mutual containment of supports]\label{down}
		Two presentations on the same signature induce the same law iff
		each support of either is contained in a support of the other.
		In particular, $h:W\to\CC_\Phi$ presents $\KK$ iff $h[W]$ is
		cofinal in $I$.  The closed supports that can be added without
		changing the law are precisely the members of $I$.
	\end{corollary}
	\begin{proof}
		Test each entire support as a demand in the other presentation.
		Conversely, containment transfers every success in both directions.
		Comparing with $i$ gives the cofinality criterion.  Adjoining
		$B\in\CC_\Phi$ replaces $\KK$ by $\KK\cup\Pow(B)$, which
		equals $\KK$ iff $B\in\KK$.
	\end{proof}
	
	With identity closure on $Q=\{a,b\}$, offering only $Q$ gives
	the full law.  Its witness for $\{a\}$ has support $Q$, although
	the least canonical witness is $\{a\}$.
	
	\lead{A fixed language of outcomes.}
	Fix a reference and a common outcome space $Z$.  Let $P_q\subseteq Z$
	be the acceptance set of request $q\in Q$.  Each response is
	admissible and supplies a nonempty set
	$O\subseteq Z$ of possible outcomes.  It covers $q$ iff
	$O\subseteq P_q$, as in \eqref{covereq}.  For $A\subseteq Q$
	and $B\subseteq Z$ put
	\begin{equation}\label{models}
		m(A)=\bigcap_{q\in A}P_q,\qquad
		t(B)=\{q\in Q:B\subseteq P_q\},\qquad
		\Psi A=t(m(A)).
	\end{equation}
	Thus $m(\nil)=Z$, $t(\nil)=Q$ and $t(O)$ is the exact support
	of the response.  The maps $m,t$ reverse inclusion and satisfy
	\[
	A\subseteq t(B)\quad\Longleftrightarrow\quad B\subseteq m(A).
	\]
	These are the defining relations of an order-reversing Galois
	connection.  They give $mtm=m$ and $tmt=t$
	\cite{Ore,GW,Birkhoff48}.  Thus $\Psi$ is a closure operator.
	It depends only on the tests.  For the support map $h$ of any
	repertoire, $tmt=t$ makes every $h(w)$ $\Psi$-closed, so
	$\Psi A\subseteq\Psi_h(A)$ by Section~\ref{basic-properties}.
	The actual reply $\Psi_h(A)$ can depend on the repertoire.
	
	For these tests alone we use the induced signature $(Q,\Psi)$.
	A \emph{$\Psi$-law} satisfies \textup{(P1)--(P2)} with $\Psi$
	in place of $\Phi$.  A realization may use any repertoire of
	nonempty outcome sets, including the empty repertoire.  It is
	\emph{deterministic} if every offered set is a singleton.
	
	\begin{theorem}[Realization by outcome sets and by single outcomes]\label{semantic}
		Let $\KK\subseteq\Pow(Q)$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Outcome sets.} A repertoire realizing $\KK$ exists
			iff $\KK$ is a $\Psi$-law satisfying
			\begin{equation}\label{consistency}
				A\in\KK\quad\Longrightarrow\quad m(A)\ne\nil .
			\end{equation}
			For a $\Psi$-law it suffices to exclude $Q$ as a success when
			$m(Q)=\nil$.  When realizable, $\KK$ is presented by the
			outcome sets $m(A)$ for $A\in\KK$.
			\item \textup{Single outcomes.} A deterministic realization
			exists iff $\KK$ is lower and for each $A\in\KK$ some
			$z\in m(A)$ satisfies $t(\{z\})\in\KK$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By \tref{repr} the closed supports induce a $\Psi$-law.
			If $O$ witnesses $A$, then
			$\nil\ne O\subseteq m(A)$.  Conversely, under
			\eqref{consistency} the response $m(A)$ has support $\Psi A$,
			which contains $A$ and succeeds by (P2).  By (P1) the indicated
			repertoire gives exactly $\KK$.  If $m(A)=\nil$, then
			$\Psi A=Q$ and $m(Q)=\nil$.  Thus (P2) reduces the consistency
			check to $Q$.  If $Z=\nil$, only the empty repertoire is
			possible and its law is $\nil$.
			
			\item Every induced law is lower.  A singleton witness $\{z\}$
			of $A$ has $z\in m(A)$ and witnesses its own support.  Conversely, offer all $\{z\}$
			with $t(\{z\})\in\KK$.  The condition covers every success and
			lower closure excludes every failure.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{example}[Two obstructions to realization]\label{twofails}
		Let $Q=\{a,b\}$, $Z=\{0,1\}$, $P_a=\{0\}$ and $P_b=\{1\}$.
		Here $\Psi=\Id$.  The full law satisfies both law axioms, yet
		$m(Q)=\nil$.  The law $\{\nil\}$ is realized by the single
		response $O=Z$, which covers neither request.  Each singleton
		outcome covers one request, while the empty repertoire induces
		$\nil$.  Thus $\{\nil\}$ has no deterministic realization.
	\end{example}
	
	\lead{Separate outcome spaces.}
	Return to $Q=\{(c,i):c\in C,\ i\in I_c\}$ in \eqref{requests}.
	Write $A_c=\{i:(c,i)\in A\}$.  At each $c$ use \eqref{models}
	with $Z_c$ and $P_{ci}(s)$ to obtain $m_c,t_c,\Psi_c$.
	Define the closure $\Psi$ on $Q$ by $(\Psi A)_c=\Psi_c(A_c)$.
	The closure axioms hold in each coordinate.
	
	\begin{corollary}[Realization with one outcome space per challenge]\label{blocksem}
		A response is an assignment of a nonempty set $O_c\subseteq Z_c$
		at every challenge $c$, admissible everywhere.  Allow any repertoire
		of these assignments, including the empty repertoire.
		A $\Psi$-law $\KK$ is realizable iff $m_c(A_c)\ne\nil$ for
		every $A\in\KK$ and $c\in C$, including $A_c=\nil$.
	\end{corollary}
	\begin{proof}
		For a witness of $A$ we have $\nil\ne O_c\subseteq m_c(A_c)$
		at every $c$.  When $A_c=\nil$, this follows from the definition
		of a response and $m_c(\nil)=Z_c$.  Conversely, assign
		$O_c=m_c(A_c)$ for every $c$.
		The resulting response has support $\Psi A$.  Offering these
		responses for all successes gives $\KK$ by (P1)--(P2), without
		choosing a point in each $Z_c$.
	\end{proof}
	
	A fixed mechanism can restrict the assignments.  For instance,
	a policy must use the same action throughout a signal fiber
	(\tref{pt:signals}).  For the given repertoire, check that the
	actual supports are permitted and their lower closure equals
	$\KK$, as in \cref{fw:certificate}\textup{(i)}.
	
	Admissibility is essential.  If the sole test $q$ accepts every
	outcome, then $\Psi\nil=\{q\}$.  A repertoire consisting of one
	response inadmissible at that challenge induces $\{\nil\}$, which
	violates (P2) for $\Psi$.
	
	\subsection{Canonical presentation and exact coverage}\label{G:5:2}
	
	Fix the protection system $\SSy=(Q,\Phi,\KK)$ and put
	$I=\KK\cap\CC_\Phi$.  For presentations $h:W\to\CC_\Phi$ and
	$h':W'\to\CC_\Phi$ of $\SSy$, the maps of
	Definition~\ref{exact-coverage} over $\Id_Q$ are the functions
	$a:W\to W'$ satisfying $h'\circ a=h$.  For a witnessed protected
	structure over $\SSy$, we also require $a$ to send the designated
	witness to its counterpart.
	
	\begin{theorem}[Terminality of the canonical presentation]\label{terminal}
		The canonical presentation $i:I\hookrightarrow\CC_\Phi$ is
		terminal for these maps.  Each $h$ admits a unique map
		$a_h:W\to I$ with $i\circ a_h=h$, given by $a_h(w)=h(w)$.
		For a mark $M$ and a prescribed $B_0\in I$ containing $M$,
		designating $B_0$ in $i$ gives a terminal object among presentations
		whose designated witness has exact support $B_0$.
	\end{theorem}
	\begin{proof}
		Apply \tref{fw:canonical}\textup{(iii)} with $\BB=\CC_\Phi$.
		In particular a designated witness maps to $\Phi M$ precisely
		when its support is $\Phi M$.
	\end{proof}
	
	Uniqueness depends on exact coverage.  With identity closure on
	$Q=\{a,b\}$, offer $\{a\}$ and $Q$.  If maps may enlarge supports,
	the first response can map to either $\{a\}$ or $Q$ in the
	canonical presentation of the full law.
	
	\dataheading{Exact recognition of preservation across presentations}
	
	Consider a family of presentations $h:W^h\to\CC_\Phi$ of $\SSy$
	including $i$.  For each $h$ specify the preserving responses
	$P_h\subseteq W^h$ independently of the requirements.  Write $P=P_i$.
	We seek a protected structure $(\SSy,M)$ for which
	$W_h(M)=P_h$ for every $h$ in the family.  Such an $M$
	\emph{represents} the classes.  At the canonical presentation alone,
	$P$ is \emph{representable at $i$} if $P=W_i(M)$ for some $M\in\KK$.
	Representation requires exact recognition
	(Definition~\ref{completeness}).  Certification requires only that
	every witness of $M$ preserve the target.
	
	\begin{permissionprop}[Canonical characterization of preservation by a mark]\label{canonicalmark}
		A representing mark exists iff both conditions hold.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Preservation under the canonical map.}
			$P_h=a_h^{-1}[P]$ for every $h$.
			\item \textup{Least preserving support.}
			The class $P$ is a nonempty upper set in $I$ with a least
			member $C$, equivalently $P=\{B\in I:C\subseteq B\}$ for
			some $C\in I$.
		\end{enumerate}
		The representing marks are then exactly the $M\subseteq Q$
		with $\Phi M=C$.  Their greatest member is $C$.
	\end{permissionprop}
	\begin{proof}
		By \tref{fw:canonical}\textup{(ii)}, for every $A\subseteq Q$,
		\[
		W_h(A)=a_h^{-1}[W_i(A)],\qquad
		W_i(A)=\{B\in I:\Phi A\subseteq B\}.
		\]
		If $M$ represents the classes, the first equality gives
		\textup{(i)}.  Since $M$ succeeds, $\Phi M\in I$ by \tref{repr}.
		The second equality gives \textup{(ii)} with $C=\Phi M$.
		
		Conversely, if \textup{(i)--(ii)} hold and $\Phi M=C$, then
		$M\subseteq C\in\KK$, and the two equalities give $W_h(M)=P_h$
		for all $h$.  In particular $C$ itself works since $\Phi C=C$.
	\end{proof}
	
	\lead{Necessity of both conditions.}
	Use identity closure and the full law on $Q=\{a\}$.
	Let $P=\{Q\}$, and in a second presentation with two copies
	of $Q$ declare only one copy preserving.  Condition \textup{(ii)}
	holds, yet no demand separates the copies.  Conversely, taking
	$P=\{\nil\}$ and its inverse images satisfies \textup{(i)}.
	Condition \textup{(ii)} fails since $\nil\in P$ and
	$\nil\subseteq Q$ but $Q\notin P$.
	
	On $\mathbb N$ take identity closure and the full law.  Let
	preservation mean having cofinite support.  The preserving class
	in $i$ is upper and closed under finite intersections.  It has
	no least member, since removing a point leaves a cofinite set.
	If the only presentation under consideration offers just
	$\mathbb N$, the empty mark recognizes preservation exactly.
	The requirement that the family include $i$ is therefore
	essential to the criterion.  For arbitrary families see
	\pref{uniformmark}.
	
	\lead{Counting the classes.}
	At $i$ there are exactly $|I|$ representable classes.  Each
	$C\in I$ determines one by \textup{(ii)} and is recovered as
	its least member.  Condition \textup{(i)} determines the class
	in each additional presentation.
	
	\dataheading{Least supports selected by a mark}
	
	Now allow arbitrary permissions $\BB$.  Fix a system
	$(Q,\BB,\KK)$ and write $I=\BB\cap\KK$.  Use its inclusion
	presentation $i:I\hookrightarrow\BB$.  For $A\subseteq Q$ put
	\[
	\mathcal U(A)=W_i(A)=\{B\in I:A\subseteq B\},\qquad
	\Omega(A)=\bigcap\mathcal U(A),\qquad \bigcap\nil=Q .
	\]
	This is the operator $\Omega$ of \tref{replyatdemand}, namely
	the actual consequence operator $\Psi_i$.  In \eqref{models}
	take $Z=I$ and $P_q=\{B\in I:q\in B\}$.  Then $m(A)=\mathcal U(A)$
	and $t(P)=\bigcap P$ for $P\subseteq I$.  Thus $\Omega$ is a
	closure and $\mathcal U(\Omega(A))=\mathcal U(A)$.
	As before, representability at $i$ means $P=\mathcal U(M)$ for
	some $M\in\KK$.
	
	\begin{permissionprop}[Representable classes, simultaneous representation and least members]\label{markbasis}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Representable classes.}
			A class $P\subseteq I$ is representable at $i$ iff
			\[
			P\ne\nil,\qquad P=\mathcal U\bigl(\bigcap P\bigr).
			\]
			Its greatest representing mark is then $C=\bigcap P$.
			All representing marks are the $M\in\KK$ with $\Omega(M)=C$.
			Intersection gives a bijection from the representable classes
			onto $\KK\cap\Fix\Omega$.
			
			\item \textup{Simultaneous representation.}
			In a family of presentations $h:W^h\to\BB$ including $i$,
			prescribe preserving classes $P_h$ as above, with $P_i=P$.
			A single mark represents them all iff $P$ is representable at
			$i$ and $P_h=h^{-1}[P]$ for every $h$.  Every mark representing
			$P$ then works.
			
			\item \textup{Least members.}
			Every representable class at $i$ has a least member iff $I$
			is closed under intersections of nonempty subfamilies.
			Requiring this for every law on $(Q,\BB)$ is equivalent to
			existence of a least law admitting each feasible mark.
		\end{enumerate}
	\end{permissionprop}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item If $P=\mathcal U(M)$ for a mark $M$, then $P\ne\nil$
			by (A2) and $P=\mathcal U(\Omega(M))$.  Conversely, under the
			two displayed conditions $C=\bigcap P$ succeeds by (A1) and
			represents $P$.  Hence $\mathcal U(M)=P$ iff $\Omega(M)=C$.
			Extensivity gives $M\subseteq C$, and $\Omega(C)=C$.
			Conversely each $C\in\KK\cap\Fix\Omega$ gives the nonempty
			class $\mathcal U(C)$ with intersection $C$.  This proves
			the bijection.
			
			\item Every offered support belongs to $I$ and
			$W_h(M)=h^{-1}[\mathcal U(M)]$.  Taking $h=i$ fixes the class
			that all other presentations must pull back.
			
			\item Under the intersection condition, $\bigcap P$ belongs
			to $I$ and is least in $P$ by \textup{(i)}.  Conversely, let
			$\nil\ne\mathcal D\subseteq I$.  The demand
			$M=\bigcap\mathcal D$ succeeds by (A1).  A least member of
			$\mathcal U(M)$ contains $M$ and is contained in each member
			of $\mathcal D$, so it equals $M$.  Thus $M\in I$.
			
			For the greatest law $\dn\BB$ we have $I=\BB$.  Conversely,
			closure of $\BB$ under nonempty intersections passes to each
			$I$ by (A1).  Apply \tref{leastlawfamily}.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{A greatest mark without a least support.}
	Permit only $\{a,b\}$ and $\{a,c\}$ and offer both.
	The greatest mark selecting both is $\{a\}$, their intersection.
	It is forbidden as an exact support, so the selected class has
	no least member.  For the empty law there are no representable
	classes and the intersection condition holds vacuously.
	
	Finite intersections alone do not suffice.  In the cofinite
	example above, now permit only cofinite supports.  The full law
	is still possible.  The empty mark selects every permitted support,
	so its class is representable and has no least member.
	
	\lead{Return to consequence signatures.}
	For $\BB=\CC_\Phi$ and $A\in\KK$ the least member of
	$\mathcal U(A)$ is $\Phi A$.  Thus $\Omega(A)=\Phi A$ on
	successes and $\KK\cap\Fix\Omega=I$, recovering
	\pref{canonicalmark}.  On a failure $\Omega(A)=Q$ even if
	$\Phi A\ne Q$.  The nonempty intersections in
	\pref{markbasis}\textup{(iii)} do not require $Q\in\BB$.
	For example, if $\BB=\Pow(S)$ with $S\subsetneq Q$, each
	feasible $M$ has least law $\Pow(M)$ although $Q$ is infeasible.
	
	\lead{Two universal constructions.}
	For a fixed protection system on $(Q,\Phi)$ the canonical
	presentation is terminal for exact coverage maps.  For protected
	structures with fixed $Q,\Phi,M$ ordered by inclusion of their
	laws, the initial object has law $\Pow(\Phi M)$ by
	\tref{leastlawfamily}.
	
	To see what this initial law says about maps, let
	$f:Q\to Q'$ preserve permissions and take $M$ onto the mark
	$M'$ of $(Q',\Phi',\KK'\,;\,M')$.  The permitted set
	$f^{-1}[\Phi'M']$ contains $M$, so it contains $\Phi M$.
	Thus $f[\Phi M]\subseteq\Phi'M'$.  Since $\Phi'M'\in\KK'$ by
	(P2), (P1) gives $f[A]\in\KK'$ for every $A\subseteq\Phi M$.
	This verifies the remaining condition for a marked morphism in
	Definition~\ref{fw:arrows}.  The request map determines this
	morphism uniquely.  Transporting a designated witness also
	requires a response map.
	
	\lead{One witness for all individually successful requests.}
	Recall $U(\KK)=\{q:\{q\}\in\KK\}$.  Every success lies inside
	$U(\KK)$ by (P1), so global compatibility $U(\KK)\in\KK$
	is equivalent to $\KK=\Pow(U(\KK))$.  For a law admitting
	$M$ we therefore have
	\[
	\KK=\Pow(\Phi M)\quad\Longleftrightarrow\quad
	U(\KK)\in\KK\ \text{ and }\ U(\KK)=\Phi M .
	\]
	Global compatibility alone does not imply leastness.  With
	identity closure on $\{a,b,c\}$, the law $\Pow(\{a,b\})$ is
	globally compatible and strictly contains the least law
	admitting $\{a\}$.
	
	\lead{Minimum size of a presentation.}
	Fix a law $\KK$ on $(Q,\Phi)$ and write $I=\KK\cap\CC_\Phi$.
	A presentation is finite if its response set is finite.
	Two presentations agree up to renaming if a bijection of their
	response sets preserves each exact support.
	
	\begin{theorem}[Finite presentability, minimum size and uniqueness]\label{finitepres}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A finite presentation exists iff $I$ has a finite
			cofinal subfamily.
			\item In that case $\Max(I)$ is the least cofinal subfamily
			under inclusion, and $|\Max(I)|$ is the minimum number of responses.
			\item A presentation of minimum size is then unique up to renaming.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By \cref{down}, a finite presentation supplies a finite
			cofinal family of supports.  Conversely, inclusion of any such
			family gives a finite presentation.
			\item In a finite cofinal family each member lies below a
			maximal one.  These maximal members are precisely $\Max(I)$,
			and every cofinal family contains them.  Offering one response
			for each attains the bound.
			\item At that size each maximal support occurs exactly once
			and there are no other responses.\qedhere
		\end{enumerate}
	\end{proof}
	
	For $\KK=\nil$ the minimum is zero.  If $\KK=\{\nil\}$ the
	minimum is one, with the empty support.  These minima count
	all responses.  In \tref{th:robuststock} the stock is fixed
	and only preserving witnesses of a given mark are counted.
	
	At an infinite minimum, cardinality alone need not determine
	the presentation.  Take identity closure on $\mathbb N$ and
	$\KK=\Powfin(\mathbb N)$.
	No finite family is cofinal, since its union is finite.  The
	finite initial intervals form a countable cofinal family.
	Removing any one interval leaves another countable presentation
	of the same law, with a different set of exact supports.
	
	\section{Morphisms of protection systems and exact transport}
	\label{sec:morphisms}
	
	A request map $f:Q\to Q'$ acts in two directions.  It sends a
	demand $A$ to $f[A]$ and pulls a target support $B'$ back to
	$f^{-1}[B']$.  By Definition~\ref{fw:arrows}, a system morphism
	preserves success in the first direction and permissions in the
	second.  For protected structures it must also send the chosen
	mark onto the target mark.
	
	A morphism can turn a failure into a success.  We ask which target
	laws preserve \emph{and} reflect success, and when there is a least
	or a greatest such law.  We first examine how the two directions
	of transport determine the categories of systems and protected
	structures.
	
	\dataheading{Translating declared consequences}
	
	Let $(Q,\Phi)$ and $(Q',\Phi')$ be consequence signatures.
	When laws and marks are specified, write them as $\KK,\KK'$
	and $M,M'$, respectively.
	
	\begin{definition}[Morphisms on consequence signatures]\label{signaturemap}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Signature maps.} A function $f:Q\to Q'$ is a
			\emph{signature map} if it respects consequences, meaning
			\begin{equation}\label{continuity}
				f[\Phi A]\subseteq\Phi' f[A]\qquad(A\subseteq Q).
			\end{equation}
			\item \textbf{System morphisms.} A signature map is a system
			morphism if $A\in\KK$ implies $f[A]\in\KK'$.
			\item \textbf{Marked morphisms.} A system morphism is a
			morphism of protected structures if $f[M]=M'$.
		\end{enumerate}
	\end{definition}
	
	\begin{lemma}[Inverse images of closed supports]\label{inverse}
		A function $f:Q\to Q'$ respects consequences iff
		$f^{-1}[B']\in\CC_\Phi$ for every $B'\in\CC_{\Phi'}$.
	\end{lemma}
	\begin{proof}
		This is the continuity criterion for closure spaces \cite[p.~60]{Erne}.
		For $B'$ closed, put $A=f^{-1}[B']$.  By \eqref{continuity},
		$f[\Phi A]\subseteq\Phi'f[A]\subseteq B'$, so $\Phi A\subseteq A$.
		Conversely, if inverse images of closed sets are closed, then
		$f^{-1}[\Phi'f[A]]$ is a closed set containing $A$.  It contains
		$\Phi A$, which gives \eqref{continuity}.
	\end{proof}
	
	Thus Definition~\ref{signaturemap} specializes
	Definition~\ref{fw:arrows}.  Identities and composition follow
	from \tref{fw:canonical}\textup{(i)}.  Applying \eqref{continuity}
	to an isomorphism and its inverse gives $f[\Phi A]=\Phi'f[A]$.
	If requests have specified coordinates, preserving those
	coordinates is an additional requirement on the translation.
	
	\lead{Recording failures in a closure.}
	A single closure on an enlarged request set can record both the
	declared consequences and the law.  Its action on maps requires
	a separate check.
	
	\begin{proposition}[Encoding a system by a failure symbol]\label{pt:flag}
		Fix $e\notin Q$.  Systems $(Q,\Phi,\KK)$ on consequence signatures
		correspond bijectively to closure operators $D$ on
		$\Pow(Q\cup\{e\})$ satisfying
		\[
		D(A\cup\{e\})=D(A)\cup\{e\}\qquad(A\subseteq Q).
		\]
		For $A\subseteq Q$ the correspondence and its inverse are
		\[
		D(A)=
		\begin{cases}
			\Phi A,& A\in\KK,\\
			\Phi A\cup\{e\},& A\notin\KK,
		\end{cases}
		\qquad
		\Phi A=D(A)\cap Q,\qquad
		A\in\KK\ \Longleftrightarrow\ e\notin D(A).
		\]
		A protected structure also specifies $M\subseteq Q$ with
		$e\notin D(M)$.
	\end{proposition}
	\begin{proof}
		Starting with a system, the formulas give an extensive operator.
		It is monotone since $\Phi$ is monotone and failures are upward
		closed by (P1).  Idempotence follows from $\Phi\Phi A=\Phi A$
		and $A\in\KK\iff\Phi A\in\KK$ by \eqref{consequenceequiv}.
		
		Conversely, $\Phi$ inherits extensivity and monotonicity from $D$.
		Adjoining $e$ leaves the ordinary requests in the closure unchanged,
		so
		\[
		\Phi\Phi A=D(D(A)\cap Q)\cap Q=D(D(A))\cap Q=\Phi A.
		\]
		Monotonicity of $D$ gives (P1).  At a success, $D(A)=\Phi A$,
		so $D(\Phi A)=D(A)$ gives (P2).  The formulas recover $D$ on
		subsets of $Q$, and the rule for adjoining $e$ determines the rest.
	\end{proof}
	
	\lead{Preserving success and reflecting success.}
	Extend $f$ to $\widehat f$ by $\widehat f(e)=e'$, where $e'$
	is the target failure symbol.  With $D,D'$ as in \pref{pt:flag},
	\[
	\widehat f[D(X)]\subseteq D'(\widehat f[X])
	\qquad(X\subseteq Q\cup\{e\})
	\]
	holds iff $f$ satisfies \eqref{continuity} and \emph{reflects}
	success, that is, $f[A]\in\KK'$ implies $A\in\KK$.
	Indeed, the ordinary requests give \eqref{continuity}.  On
	$X=A\subseteq Q$ the symbol requires every failure to map to a
	failure.  On inputs containing $e$ this requirement is automatic.
	Thus the encoding recovers isomorphisms respecting the distinguished
	data, but the direction of the success implication changes for
	general maps.
	
	For example, take identity consequences on $Q=\{a\}$.
	The identity from the law $\{\nil\}$ to the full law preserves
	success.  At $\{a\}$ only the source closure adds the failure
	symbol.  Reversing the two laws gives reflection without preservation.
	Both systems admit the empty mark.
	
	\dataheading{Objects and morphisms in the comparison categories}
	
	Return to arbitrary permissions.  In the partial Boolean description
	of Section~\ref{order-laws}, $p$ has domain $D=\BB$ and labels a
	permitted support by $0$ for success and $1$ for failure.  Its
	greatest monotone extension $\widehat p$ has zero set $\KK$.
	The conditions on a system morphism $f:Q_1\to Q_2$ become
	\[
	f^{-1}[B]\in D_1\quad(B\in D_2),\qquad
	\widehat p_2(f[A])\le\widehat p_1(A)\quad(A\subseteq Q_1).
	\]
	With these maps the partial tables and systems form isomorphic
	categories by \tref{lowerlaws}.  We compare five alternatives.
	Throughout, \emph{closed permissions} means closure under arbitrary
	intersections, including the empty intersection $Q$ (\pref{moore}).
	
	\begin{enumerate}[label=\arabic*.,leftmargin=1.75em,beginpenalty=10000]
		\item For a lower family alone, preserve success by direct image.
		\item For a closure space alone, pull closed sets back to closed
		sets \cite[p.~60]{Erne}.
		\item For systems with closed permissions, use both conditions
		of Definition~\ref{fw:arrows}.
		\item For an independent pair of permissions and a lower family,
		use the same conditions but omit (A2) on objects.
		\item For partial tables, require $f^{-1}[B]\in D_1$ and
		$p_1(f^{-1}[B])=p_2(B)$ for every $B\in D_2$.
		We call these maps \emph{exact on the tables}.
	\end{enumerate}
	In the marked versions require $f[M]=M'$ and take a successful
	mark, or any subset for a closure space alone.  Without marks
	the law may be empty.
	
	A binary \emph{Chu space} is a matrix $r:Q\times X\to\{0,1\}$
	\cite[\S~1.4]{Pratt}.  A map to $s:Q'\times X'\to\{0,1\}$
	consists of a row map
	$f:Q\to Q'$ and a column map $g:X'\to X$ satisfying
	\[
	s(f(q),x')=r(q,g(x'))\qquad(q\in Q,\ x'\in X').
	\]
	A space is \emph{extensional} if its
	columns are distinct.  A mark is any subset of the rows and must
	map onto the target mark.
	
	A functor $F$ sends objects and arrows to objects and arrows,
	preserving sources, targets, identities and composition.  It is
	\emph{fully faithful} if for every $X,Y$ the induced map from
	arrows $X\to Y$ to arrows $F(X)\to F(Y)$ is bijective.  If $F$
	is an equivalence, it is fully faithful and every object in the
	target category is isomorphic to an image object \cite[Lemma~4.2.19]{Stacks}.
	A \emph{subterminal} object receives at most one arrow from each
	object.  Full faithfulness identifies the arrows $Y\to X$ with
	those $F(Y)\to F(X)$.  For an equivalence, every source in the
	target category is isomorphic to some $F(Y)$, so $X$ is
	subterminal iff $F(X)$ is.
	Thus one can compare subterminal classes and arrow counts
	independently of the underlying sets.
	
	\begin{further}[Separation of categories and embeddings over request sets]\label{th:distinction}
		Compare protection systems with the unmarked categories above and
		protected structures with the marked ones.  All conclusions hold
		also on restricting to finite sets.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{General case.} Neither category is equivalent
			to any of its five counterparts above.
			\item \textup{Successful singletons.} All five distinctions
			persist if carriers are nonempty, every singleton succeeds
			wherever a law is present, and marks are nonempty when present.
			\item \textup{Chu spaces.} Under the hypotheses of \textup{(i)},
			neither category is equivalent to its counterpart for binary
			Chu spaces or for extensional binary Chu spaces.
			\item \textup{Embeddings over request sets.} No fully faithful
			functor into either corresponding Chu category can take every
			request set to the row set and every request function to the
			row map.  Three requests suffice for the obstruction, with
			all supports permitted and all singletons successful.  In the
			marked case one can fix a singleton mark in the source category
			and allow arbitrary image marks.
		\end{enumerate}
	\end{further}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \emph{General case.} For the first four comparisons we
			count subterminal classes by carrier size.
			\begin{center}\normalfont\small
				\begin{tabular}{@{}lrrr@{\qquad}rrr@{}}
					\toprule
					&\multicolumn{3}{c}{Unmarked}&\multicolumn{3}{c}{Marked}\\
					\cmidrule(lr){2-4}\cmidrule(l){5-7}
					Subterminal classes & $|Q|=0$ & $1$ & Total & $|Q|=0$ & $1$ & Total\\\midrule
					Lower families &2&3&5&1&3&4\\
					Closure spaces &1&2&3&1&4&5\\
					Closed permissions &2&5&7&1&5&6\\
					Systems and protected structures &3&8&11&1&6&7\\
					Independent pairs &4&12&16&2&12&14\\
					\bottomrule
				\end{tabular}
			\end{center}
			Every object on at most one point is subterminal since an
			arrow is determined by its underlying function.  For a larger
			unmarked target, each point gives an arrow from a singleton
			with all permissions and empty law, omitting absent fields.
			For a marked target on $Q$ use a source on $Q$ with the same
			mark $M$, all permissions and law $\Pow(M)$ when applicable.
			Besides the identity use a transposition within $M$ if
			$|M|\ge2$, the constant map to its point if $|M|=1$, or any
			nonidentity function if $M=\nil$.
			
			On either small carrier only the identity is a permutation.
			On the empty carrier the domains $\nil,\{\nil\}$ allow one
			and two laws, respectively.  On a singleton the domains
			$\nil,\{\nil\},\{Q\},\Pow(Q)$ allow $1,2,2,3$ laws by
			\tref{lowerlaws}, contributing $0,1,2,3$ marked objects.
			The last two domains give the closed permissions.  Counting
			the fields separately or independently gives the other rows.
			
			\emph{Exact tables.} A singleton with empty domain is terminal
			for unmarked exact tables.  A terminal system would have one
			point by the point test.  An arrow from a singleton with all
			permissions and full law forces the target carrier to succeed.
			By (A2) it must be permitted.  A two-point source permitting
			only the singletons, with the law they generate, cannot map to it.
			
			For a table $p$ on $Q$ with $|Q|\ge2$, let $\pi_1,\pi_2$ be
			the projections of $Q^2$.  Give each cylinder $\pi_i^{-1}[B]$
			the label $p(B)$ for $B\in D$, leaving all other inputs undefined.
			Inclusion between cylinders from different projections forces
			the smaller base to be empty or the larger base to be $Q$.
			In either case the bases are ordered by inclusion.  Thus labels
			are well defined and monotone, and both projections are exact.
			For a successful mark $M$, the set $M\times M$ lies in a
			cylinder labeled zero and projects onto $M$ in both coordinates.
			This excludes larger subterminal tables also in the marked case.
			
			Protected structures and marked exact tables each have seven
			subterminal classes.  For each representative we count arrows
			to all seven, including the identity.
			\begin{center}\normalfont\small
				\begin{tabular}{@{}llllrr@{}}
					\toprule
					$|Q|$ & $M$ & $D$ & $\KK$ & Marked morphisms & Exact tables\\
					\midrule
					$0$ & $\nil$ & $\{\nil\}$ & $\{\nil\}$ & 5 & 4\\
					$1$ & $\nil$ & $\{\nil\}$ & $\{\nil\}$ & 1 & 1\\
					$1$ & $\nil$ & $\{Q\}$ & $\Pow(Q)$ & 1 & 1\\
					$1$ & $\nil$ & $\Pow(Q)$ & $\Pow(Q)$ & 2 & 3\\
					$1$ & $\nil$ & $\Pow(Q)$ & $\{\nil\}$ & 4 & 2\\
					$1$ & $Q$ & $\{Q\}$ & $\Pow(Q)$ & 1 & 1\\
					$1$ & $Q$ & $\Pow(Q)$ & $\Pow(Q)$ & 2 & 2\\
					\midrule
					\multicolumn{4}{@{}l}{Total}&16&14\\
					\bottomrule
				\end{tabular}
			\end{center}
			Between singletons the marks must agree and the target domain
			must lie in the source domain.  Then test inclusion of laws or
			equality of labels on the target domain.  From the empty carrier
			every target input pulls back to $\nil$, labeled zero.  The
			extra marked morphism goes to the fifth row.
			
			\item \emph{Successful singletons.} The first four comparison
			categories have a terminal singleton. Give it the full law and the
			full mark when applicable. Use just the full set as permission for
			closure spaces and systems with closed permissions, and the empty
			permission family for independent pairs.
			
			A terminal system would have one point since a singleton with
			full permissions and full law maps to any point.  With its point
			marked, this source forces a terminal protected structure to
			have a singleton mark.
			
			To test the rest of the marked carrier take two points, permit
			all supports, declare only the empty set and the singletons
			successful and mark the first point.  The second can map anywhere,
			forcing a singleton carrier by uniqueness.  In both cases the
			two-point source permitting only the singletons now gives the
			contradiction in \textup{(i)}.
			
			To distinguish exact tables, ask whether there is a subterminal
			$S$ such that for every $Y$ some $X$ has arrows to both $S$
			and $Y$.  Equivalence preserves this property.
			For systems take the singleton $S$ with full permissions, full law
			and full mark when needed. For $X$ enlarge the permissions of $Y$ to
			all subsets, keeping its law and any mark. The constant map to $S$
			and the identity to $Y$ work.
			
			For exact tables the two projections above remain available. Each
			point of $Q^2$ lies in a zero-labeled cylinder since its first
			coordinate succeeds, and a nonempty mark stays nonempty. Hence any
			subterminal $S$ has one point. Its full input must be defined and
			labeled zero by singleton success. An arrow $X\to S$ forces
			$p_X(Q_X)=0$, so monotonicity makes every defined entry of $X$ zero.
			No such $X$ maps exactly to a table $Y$ with an entry labeled one.
			Take two points with full domain, all proper subsets successful, the
			pair failed, and one point marked when needed.
			\item \emph{Chu inequivalence.} Distinct columns identify $X$, up to
			relabeling, with a family of subsets of $Q$. The map $g$ is then
			forced by inverse image. The point tests in \textup{(i)} apply to
			this family with or without a mark. There are $2+4=6$ unmarked and
			$2+8=10$ marked subterminal classes. When repeated columns are
			allowed, any target with a column receives two distinct arrows from
			the matrix with each column doubled, keeping the rows and any mark
			fixed. Use the identity on rows and choose the first or the second
			copy of every column. With no columns only the row function remains,
			so precisely the column-free objects on at most one row are
			subterminal. This gives $2$ unmarked and $3$ marked classes. Both
			pairs of counts differ from $11$ and $7$. Every test used here stays
			finite for finite objects.
			\item \emph{Embeddings over request sets.} Take $Q=\{a,b,c\}$ and
			permit every subset. Let $X$ have law $\Pow(Q)$ and $Y$ have law
			$\Pow(Q)\setminus\{Q\}$. When marked, give both the mark $\{a\}$.
			Every nonsurjective $f:Q\to Q$ fixing $a$ gives an arrow $X\to Y$,
			whereas $\Id_Q$ fails at the demand $Q$.
			
			Suppose such a functor exists.  Each image has distinct columns.
			Otherwise swapping two equal columns gives a nonidentity arrow
			from the image to itself over $\Id_Q$.  Its preimage would have
			request function $\Id_Q$ and hence would be the identity.
			
			Each column of the image of $Y$ takes the same value on two of the
			three rows. Send one of these rows to the other and fix the rest,
			keeping $a$ fixed. This nonsurjection preserves the column. By the
			Chu equation the same column occurs in the image of $X$. Matching
			each target column to its unique source copy therefore satisfies the
			Chu equation over $\Id_Q$.
			
			In the marked case write $N_X,N_Y$ for the image marks. The constant
			map to $a$ forces both empty or $N_X\ne\nil$ and $N_Y=\{a\}$. In the
			latter case, for each $q\ne a$ a nonsurjection fixing $a,q$ excludes
			$q$ from $N_X$. Hence $N_X=N_Y$. In either case fullness now lifts
			the Chu arrow over $\Id_Q$ to an arrow $X\to Y$ over $\Id_Q$, a
			contradiction.\qedhere
		\end{enumerate}
	\end{proof}
	
	For a finite alphabet the argument in \textup{(iv)} works whenever
	there are at least three rows and more rows than symbols.  The
	restriction on the row maps matters here.  Parts \textup{(i)--(iii)}
	impose no such restriction on equivalences.
	
	\lead{Two map conditions on the same tables.}
	Both conventions give the same isomorphisms.  In either case a
	bijection with a valid inverse transports the domain and every
	label.  For general arrows neither condition implies the other.
	On $Q=\{a,b\}$ put $D=\Pow(Q)$ and $L=D\setminus\{Q\}$.
	Writing pairs as (permissions, law), the identity
	$(D,L)\to(D,D)$ preserves success but changes the label of $Q$.
	The identity $(D,D)\to(L,L)$ agrees on every target entry but
	loses success of $Q$.  Both examples allow the mark $\{a\}$.
	
	\dataheading{Pullback and reconstruction from permitted supports}
	
	Let $f:Q\to Q'$ preserve permissions.  Write
	$\tau_f:\BB'\to\BB$ for $T\mapsto f^{-1}[T]$.  For any
	$J\subseteq\Pow(Q')$ set
	\[
	f^*J=\{A\subseteq Q:f[A]\in J\}.
	\]
	Section~\ref{fw:maps} used the permissions $\tau_f[\BB']$
	induced by $f$.  Here the source permissions $\BB$ are fixed
	and may include other supports.  We ask which laws on these
	permissions make $f$ a morphism.
	
	In a poset $E$, write $\dn_E$ and $\up_E$ for downward and
	upward closure within $E$.  Without a subscript we take the
	ambient power set, as in \tref{lowerlaws}.  For a lower set
	$I'\subseteq\BB'$ put
	\[
	\mathcal D(Q,\BB)=\operatorname{Down}(\BB),\qquad
	\mathcal D(f)(I')=\dn_{\BB}\tau_f[I'].
	\]
	Here $\mathcal D$ reverses the direction of maps.  In the
	forward direction, $\mathrm{Succ}$ sends each system to $\KK$
	and each system morphism $f$ to $A\mapsto f[A]$ on successes.
	
	\begin{permissionthm}[Pullback of laws, least laws at a mark and categorical reconstruction]\label{permissionmaps}
		Let $(Q',\BB',\KK')$ be a protection system.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Pullback.} The family $f^*\KK'$ is the greatest
			law on $(Q,\BB)$ making $f$ a system morphism to this target.
			\item \textup{Least law at a mark.} Suppose $M\subseteq Q$
			has a least permitted extension $C$ and $f[M]=M'\in\KK'$.
			Then $\Pow(C)$ is the least source law admitting $M$, and
			there is a unique marked morphism over $f$
			\[
			(Q,\BB,\Pow(C)\,;\,M)\longrightarrow(Q',\BB',\KK'\,;\,M').
			\]
			\item \textup{Reconstruction.} On pairs $(Q,\BB)$ with
			permission-preserving maps, $\mathcal D$ is a contravariant
			functor to posets.  Its Grothendieck construction, with objects
			$((Q,\BB),I)$ for $I\in\mathcal D(Q,\BB)$ and a unique arrow
			to $((Q',\BB'),I')$ over $f$ iff $I\subseteq\mathcal D(f)(I')$,
			is isomorphic to the category of protection systems.
			
			The category of elements of $\mathrm{Succ}$ has objects
			$(\SSy,M)$ with $M\in\mathrm{Succ}(\SSy)$ and arrows $f$
			satisfying $\mathrm{Succ}(f)(M)=M'$.  It is isomorphic to
			the category of protected structures.  Both isomorphisms
			retain the request sets and functions.
		\end{enumerate}
	\end{permissionthm}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By \pref{fw:restriction}\textup{(i)}, the inverse images
			of the offered target supports present $f^*\KK'$.  These
			supports belong to $\BB$.  The success condition for $f$ is
			precisely $\KK\subseteq f^*\KK'$.
			\item Offering $C$ alone presents $\Pow(C)$.  Any law admitting
			$M$ contains a permitted success above $M$ by (A2), hence
			contains $\Pow(C)$ by leastness and (A1).  In particular
			$f^*\KK'$ contains $\Pow(C)$ since $M'\in\KK'$.  Part
			\textup{(i)} and the mark equation give the morphism, which is
			determined by its request function.
			\item Regard $\BB$ as the distinct columns of the binary Chu
			space with entry $1$ at $(q,B)$ iff $q\in B$ \cite{Pratt}.
			Its column map over $f$ must be $\tau_f$ and exists exactly
			when $f$ preserves permissions.  Applying downward closure to
			images under this monotone map gives $\mathcal D(f)$
			\cite[p.~10]{JacobsDown}.
			
			Identities act identically on lower sets.  For a further
			permission-preserving map $g:Q'\to Q''$ and $I''$ lower in
			$\BB''$, monotonicity of $\tau_f$ gives
			\[
			\mathcal D(f)\bigl(\mathcal D(g)(I'')\bigr)
			=\dn_{\BB}\tau_f\bigl[\dn_{\BB'}\tau_g[I'']\bigr]
			=\dn_{\BB}\tau_f\bigl[\tau_g[I'']\bigr]
			=\mathcal D(g\circ f)(I'').
			\]
			Indeed, $T\subseteq\tau_g(U)$ implies
			$\tau_f(T)\subseteq\tau_f(\tau_g(U))$.  Thus the inner
			downward closure adds nothing after the outer one.
			
			To identify the arrows of the Grothendieck construction
			\cite[p.~3]{JacobsIndexed}, write $\KK'=\dn I'$.  A member
			$B\in\BB$ lies in $\mathcal D(f)(I')$ iff $B\subseteq f^{-1}[T]$
			for some $T\in I'$, equivalently $f[B]\in\KK'$.  Hence
			\[
			\mathcal D(f)(I')=\BB\cap f^*\KK',\qquad
			I\subseteq\mathcal D(f)(I')\ \Longleftrightarrow\
			\dn I\subseteq f^*\KK'.
			\]
			By \tref{lowerlaws} the object assignment $I\mapsto\dn I$
			has inverse $\KK\mapsto\BB\cap\KK$.  By \textup{(i)} the
			same request functions are arrows on both sides.  Identities
			and composition agree, proving the first isomorphism.
			
			Direct image respects identities and composition, so
			$\mathrm{Succ}$ is a covariant set-valued functor.  In its
			category of elements \cite[Definition~2.4.1]{RiehlContext},
			the object condition is exactly (A3) and the arrow condition
			is $f[M]=M'$ as in Definition~\ref{fw:arrows}.  A system with
			empty law contributes no marked object.\qedhere
		\end{enumerate}
	\end{proof}
	
	The Chu columns record permissions.  The lower set $I$ specifies
	which permitted supports succeed, and the inequality in
	\tref{permissionmaps}\textup{(iii)} selects the maps that preserve
	success.  For independent pairs it is (A2) that singles out the
	full subcategory of systems.  A realized system also specifies
	a mechanism (Definition~\ref{realizedsystem}).
	
	\lead{Surjectivity of pullback.}
	All source laws occur iff $\tau_f$ is onto.  Indeed, if
	$f^*J=\Pow(B)$ for $B\in\BB$, then the formula for
	$\mathcal D(f)$ gives $T\in\BB'\cap J$ with
	$B\subseteq\tau_f(T)$.  Since $\tau_f(T)\in\Pow(B)$, equality
	holds.  Conversely, for a source law $\KK$ put
	$I'=\{T\in\BB':\tau_f(T)\in\KK\}$.  This is lower in $\BB'$.
	Surjectivity gives $\tau_f[I']=\BB\cap\KK$, so $\dn I'$ pulls
	back to $\KK$.
	
	\lead{Necessity of permission preservation.}
	For an arbitrary function $f$, preservation of permissions is
	equivalent to $f^*$ taking every target law to a source law.
	Sufficiency is \tref{permissionmaps}\textup{(i)}.  For necessity,
	each $B'\in\BB'$ gives a principal law with
	\[
	f^*\Pow(B')=\Pow(f^{-1}[B']).
	\]
	If the right side is a source law, (A2) at its greatest member
	forces $f^{-1}[B']\in\BB$, even for an empty inverse image.
	A single law need not test this condition.  For instance, the
	empty law pulls back to the empty law under every function.
	
	\lead{Identification of requests.}
	On $Q=\{a,b,c\}$ permit all supports of size at most two.
	On $Q'=\{u,v\}$ permit just the singletons.  Send $a,b$ to $u$
	and $c$ to $v$.  Both inverse images are permitted.  Offering
	only $\{u\}$ gives pullback $\Pow(\{a,b\})$, strictly larger than
	the least law $\Pow(\{a\})$ admitting $M=\{a\}$.  The translation
	identifies $a$ and $b$, whereas the least law distinguishes them.
	
	\lead{\hypertarget{dual-antichains}{Dual antichains on a finite permission poset.}}
	An antichain consists of pairwise incomparable elements.  Two
	antichains are dual if the downward closure of the first and
	the upward closure of the second partition the poset
	\cite[preprint, Definition~2.1]{DefrainNourine}.
	For finite $Q$ take $I=\BB\cap\KK$ and write $\AAc=\Max I$,
	$\mathcal J=\Min(\BB\setminus I)$ for the maximal successful
	and minimal failed permissions, respectively.  Then
	\[
	\BB=\dn_{\BB}\AAc\ \mathbin{\dot\cup}\ \up_{\BB}\mathcal J,
	\qquad \KK=\dn_{\Pow(Q)}\AAc .
	\]
	Each member of $I$ lies below a maximal one, and each member of
	its complement lies above a minimal one.  The second equality
	follows from \tref{lowerlaws}, so $\AAc=\Max\KK$.  Conversely,
	given a dual pair, put $I=\dn_{\BB}\AAc$.  Its law $\dn I$
	recovers both antichains, including the empty cases.  A mark is
	any subset of some member of $\AAc$.
	
	Between two such descriptions a function $f:Q\to Q'$ is a system
	morphism precisely when
	\[
	(\forall T\in\BB')\ f^{-1}[T]\in\BB,\qquad
	(\forall U\in\AAc)(\exists V\in\AAc')\ f[U]\subseteq V .
	\]
	The first condition includes failed permissions.  The second
	tests success on the maximal successes, which suffice by (A1).
	For marks add $f[M]=M'$.  Since the translations retain the same
	functions, they give category isomorphisms in both finite cases.
	In the partial table $\AAc$ and $\mathcal J$ are the maximal
	inputs labeled $0$ and the minimal inputs labeled $1$.
	
	\dataheading{Several translations with a common source}
	
	Given functions $f_i:T\to Q_i$ into systems
	$\SSy_i=(Q_i,\BB_i,\KK_i)$ indexed by a set, put
	\[
	\mathcal U=\bigcup_i\{f_i^{-1}[B]:B\in\BB_i\},\qquad
	R=\{A\subseteq T:(\forall i)\ f_i[A]\in\KK_i\}.
	\]
	The maps require every permission in $\mathcal U$ and allow
	success only in $R$.  Write $\mathcal U^\wedge$ for all
	intersections of subfamilies of $\mathcal U$, including $T$.
	
	Call a system on $T$ \emph{initial for the family} if for every
	test system $X=(Q_X,\BB_X,\KK_X)$ and function $g:Q_X\to T$,
	\[
	g\text{ is a morphism to this system}
	\quad\Longleftrightarrow\quad
	(\forall i)\ f_i\circ g\text{ is a morphism to }\SSy_i .
	\]
	
	\Needspace{13\baselineskip}
	\begin{further}[Initial systems and closing the permissions under intersections]\label{th:initial}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Arbitrary permissions.} An initial system exists
			iff $R=\dn(\mathcal U\cap R)$.  It is then uniquely
			$(T,\mathcal U,R)$.
			\item \textup{Closed permissions.} If the system on $T$ and the
			test systems must have closed permissions, the unique solution
			is always $(T,\mathcal U^\wedge,R)$.  The targets may still
			have arbitrary permissions.
			\item \textup{Universal map.} For any system $(Q,\BB,\KK)$,
			closing $\BB$ under arbitrary intersections gives a morphism
			\[
			(Q,\BB^\wedge,\KK)\xrightarrow{\ \Id_Q\ }(Q,\BB,\KK).
			\]
			Every morphism to the right side from a system with closed
			permissions factors uniquely through this map.  The same holds
			for marked morphisms with the same mark on both sides.
		\end{enumerate}
	\end{further}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Test the identity on a solution.  Each $f_i$ must be
			a morphism, so the permissions contain $\mathcal U$ and the
			law lies in $R$.  Testing the identity from $(T,\mathcal U,\nil)$
			forces the reverse inclusion on permissions.  For each $A\in R$
			the identity from $(T,\Pow(T),\Pow(A))$ forces $A$ to succeed.
			As $R$ is lower, the remaining axiom (A2) is precisely the
			equality in \textup{(i)}.  Conversely, pullback of
			$\mathcal U$ along $g$ tests all the permission conditions on
			the composites, and membership in $R$ tests all their success
			conditions.
			\item Use $\mathcal U^\wedge$ in the empty-law test.  Inverse
			images commute with arbitrary intersections, so the same
			argument applies once we verify (A2).  For $A\in R$ intersect
			all $f_i^{-1}[B]$ with $f_i[A]\subseteq B\in\BB_i\cap\KK_i$.
			The intersection contains $A$.  At each $i$ at least one such
			$B$ exists by (A2) in $\SSy_i$, so the image of the intersection
			succeeds by (A1).  Thus the intersection belongs to $R$.  For
			an empty index set it is $T$ and $R=\Pow(T)$.
			\item Apply \textup{(ii)} to a single identity map.  The
			factorization retains the underlying function and hence the
			mark equation.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{A pair with no product.}
	Take two copies of $Q=\{a,b\}$ with all permissions and just the
	proper subsets successful.  For the projections from $T=Q\times Q$,
	every singleton of $T$ belongs to $R$.  Each nonempty permitted
	cylinder projects onto all of $Q$ in the other coordinate, so
	$\mathcal U\cap R=\{\nil\}$.  Intersections supply the missing
	singleton witnesses.
	
	A product would give a unique morphism into it for each pair of
	morphisms from a common source.  Maps from a singleton with all
	permissions and empty law select arbitrary points.  Thus the
	product projections would identify its carrier bijectively with
	$T$.  The product property would then make it initial for these
	projections, contrary to \tref{th:initial}\textup{(i)}.  This
	question differs from coupling responses on disjoint request
	sets in \tref{pt:jointlaws}.
	
	\dataheading{Forward transport and exact verdicts}
	
	Fix a permission-preserving $f:Q\to Q'$.  Order the laws in
	$\LL(\BB)$ and $\LL(\BB')$ by inclusion.  For a source law $\KK$
	a \emph{forward law} is a target law $J$ with $\KK\subseteq f^*J$.
	The map $f$ then preserves success.  The law $J$ is \emph{exact
		for $\KK$} if $f^*J=\KK$, so $f$ also preserves failures.
	
	\lead{Two obstructions to a least forward law.}
	An image with no permitted extension cannot succeed by (A2).
	Even when extensions exist, none may be least.  Let $Q=\{a\}$,
	$\BB=\{Q\}$ and $f(a)=u$.  On $Q'=\{u,v,w\}$ permit just
	$\{u,v\}$ and $\{u,w\}$.  Both pull back to $Q$.  Either alone
	presents a forward law for the full source law.  A least one
	would contain $\{u\}$ and lie in the intersection $\Pow(\{u\})$,
	contradicting (A2).
	
	\lead{One law or all laws.}
	For one $\KK$ write $\mathcal T_{\KK}$ for all its forward laws.
	A least one exists iff $\mathcal T_{\KK}$ is nonempty and its
	intersection is a law.  Indeed, the intersection contains every
	required image and must equal the least member if one exists.
	Only (A2) can fail in a nonempty intersection.
	
	When every $\KK$ has a least forward law, denote it by $f_!\KK$.
	This defines a \emph{left adjoint} to $f^*$, meaning
	\[
	f_!\KK\subseteq J\quad\Longleftrightarrow\quad
	\KK\subseteq f^*J .
	\]
	Conversely, this equivalence characterizes the least forward
	law at each $\KK$.
	
	\begin{permissionprop}[Criterion for forward transport]\label{forwardlaw}
		The pullback $f^*:\LL(\BB')\to\LL(\BB)$ has a left adjoint iff
		for each $B\in\BB$ the family
		\[
		\mathcal E_B=\{T\in\BB':f[B]\subseteq T\}
		\]
		has a least member $c_f(B)$.  In that case
		\[
		f_!\KK=\bigcup_{B\in\BB\cap\KK}\Pow(c_f(B)).
		\]
	\end{permissionprop}
	\begin{proof}
		For the principal law $\Pow(B)$ a forward law is exactly one
		in which $f[B]$ succeeds.  If $\mathcal E_B=\nil$ there is
		none by (A2).  Otherwise let $U=\bigcap\mathcal E_B$.  Then
		\[
		\bigcap\mathcal T_{\Pow(B)}=\Pow(U).
		\]
		Indeed each $T\in\mathcal E_B$ gives a forward law $\Pow(T)$,
		and each forward law contains such a $T$ by (A2), hence all
		subsets of $U$ by (A1).  This intersection is a law iff $U$
		is permitted, by (A2) at $U$ and the single-support presentation.
		This proves necessity.
		
		Conversely the displayed union is a law, presented by the
		$c_f(B)$ for $B\in\BB\cap\KK$.  It contains the image of each
		success since every success lies in such a $B$ by (A2).
		In any forward law $f[B]$ succeeds and has a successful permitted
		extension.  That extension contains $c_f(B)$, so (A1) puts the
		whole union in the forward law.  This proves leastness, also for
		the empty union.
	\end{proof}
	
	The target need only have least extensions for the indicated
	images.  For example, take $Q=\{a\}$, $\BB=\Pow(Q)$, $f(a)=u$
	and $\BB'=\{\nil,\{u\},\{v\}\}$ on $Q'=\{u,v\}$.  The required
	least extensions are $\nil$ and $\{u\}$.  Every source law has a
	least forward law although $\{u,v\}$ is infeasible.
	
	\lead{Target supports preserving failures.}
	Fix $\KK\in\LL(\BB)$.  A permitted $B'$ can be offered without
	turning a source failure into a success iff $f^{-1}[B']\in\KK$.
	Indeed, the demands translated into subsets of $B'$ are precisely
	the subsets of $f^{-1}[B']$.  Put
	\[
	G=\{B'\in\BB': f^{-1}[B']\in\KK\},\qquad f_*\KK=\dn G .
	\]
	A \emph{right adjoint} $f_*$ to $f^*$ assigns to each $\KK$ the
	greatest target law $J$ with $f^*J\subseteq\KK$.
	
	\begin{permissionthm}[Greatest and least exact laws]\label{exactlaws}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Greatest exact law.} The assignment above is a
			right adjoint, so for each target law $J$,
			\[
			f^*J\subseteq\KK\quad\Longleftrightarrow\quad J\subseteq f_*\KK.
			\]
			An exact law exists iff $f^*f_*\KK=\KK$, in which case
			$f_*\KK$ is the greatest one.  If $\KK$ has a least forward
			law $L$, the exact laws are precisely the $J$ satisfying
			$L\subseteq J\subseteq f_*\KK$.
			\item \textup{Least exact law.} Suppose an exact law exists.
			For each $A\in\KK$ the family $G_A=\{B'\in G:f[A]\subseteq B'\}$
			is nonempty.  Put
			\[
			P=\{T\in G:(\exists A\in\KK)\ T\subseteq\bigcap G_A\}.
			\]
			Then $\dn P$ is the greatest lower bound of the exact laws
			in $\LL(\BB')$.  A least exact law exists iff
			$f^*(\dn P)=\KK$.  The exact laws then form the interval
			$[\dn P,f_*\KK]$.
		\end{enumerate}
	\end{permissionthm}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item If $f^*J\subseteq\KK$ and $B'\in\BB'\cap J$, then
			$f[f^{-1}[B']]\subseteq B'$ gives $f^{-1}[B']\in\KK$ by
			(A1).  Thus $\BB'\cap J\subseteq G$ and $J\subseteq\dn G$
			by (A2).  Conversely, if $f[A]\in J\subseteq\dn G$, some
			$B'\in G$ contains $f[A]$.  Hence $A\subseteq f^{-1}[B']\in\KK$.
			This proves the adjunction since $G$ presents $\dn G$.
			
			In particular $f^*f_*\KK\subseteq\KK$.  Any exact $J$ lies
			below $f_*\KK$, giving the opposite inclusion after pullback.
			Equality makes $f_*\KK$ itself exact.  If $L$ exists, the
			other inclusion $\KK\subseteq f^*J$ is equivalent to
			$L\subseteq J$ by leastness and monotonicity.
			
			\item For each $A\in\KK$, any exact law contains a permitted
			extension of $f[A]$ by (A2).  By \textup{(i)} this extension
			belongs to $G_A$.  Thus $G_A$ is nonempty and (A1) puts all
			of $P$ in every exact law.
			
			For $T\in G\setminus P$, offer all $B'\in G$ with
			$T\nsubseteq B'$.  For each $A\in\KK$ at least one member
			of $G_A$ remains, by the definition of $P$.  The resulting
			law omits $T$, preserves success and reflects it by
			\textup{(i)}.  This construction needs no choice of a support
			for each $A$.
			
			Let $R$ be the intersection of all exact laws.  The preceding
			argument gives $\BB'\cap R=P$.  By \tref{lowerlaws} their meet
			is $\dn P$.  This meet is the least exact law iff it is exact,
			and monotonicity of $f^*$ gives the interval assertion.\qedhere
		\end{enumerate}
	\end{proof}
	
	The intersection $R$ always satisfies $f^*R=\KK$ when exact laws
	exist.  It may fail (A2), in which case it differs from the meet
	and there is no least exact law.  For $\KK=\nil$ we have
	$G=P=\nil$ and the only exact target law is $\nil$.
	
	\lead{A least exact law without a least forward law.}
	Include $Q=\{a,b\}$ in $Q'=\{a,b,c\}$.  Permit every source
	support and take $\KK=\Pow(\{a\})$.  Permit just $\{a,b\}$ and
	$\{a,c\}$ in the target.  Both extend $\{a\}$ but neither is
	least, so the principal-law test in the proof of \pref{forwardlaw}
	excludes a least forward law.  Exactness rules out $\{a,b\}$
	since $\{b\}$ fails.  Thus $\Pow(\{a,c\})$ is the unique exact law.
	
	Add a fourth point $d$ and also permit $\{a,d\}$.  Now the exact
	laws are the two principal laws on $\{a,c\}$ and $\{a,d\}$ and
	their union.  The two principal laws are incomparable and minimal.
	Their intersection $\Pow(\{a\})$ contains no permitted support,
	so their meet is $\nil$.  Here $P=\nil$ and no least exact law
	exists.
	
	\lead{No exact law.}
	Keep the same source but send both $a$ and $b$ to $u$ in
	$Q'=\{u\}$ with all target supports permitted.  A forward law
	exists, yet the images of $\{a\}$ and $\{b\}$ coincide and
	cannot receive different verdicts.  Indeed $G=\{\nil\}$ and
	$f^*f_*\KK=\{\nil\}\subsetneq\KK$.
	
	\lead{Transport on consequence signatures.}
	Return to $(Q,\Phi)$ and $(Q',\Phi')$.  Here every image has a
	least permitted extension in the target.
	
	\begin{proposition}[Transport adjunction]\label{transport}
		For a signature map $f$ and laws $\KK,\KK'$ on the respective
		signatures, the families
		\[
		f^*\KK'=\{A\subseteq Q:f[A]\in\KK'\},\qquad
		f_!\KK=\bigcup_{A\in\KK}\Pow(\Phi'f[A])
		\]
		are laws on the source and target, respectively, and
		\begin{equation}\label{transportadj}
			f_!\KK\subseteq\KK'\quad\Longleftrightarrow\quad
			\KK\subseteq f^*\KK'.
		\end{equation}
	\end{proposition}
	\begin{proof}
		By Lemma~\ref{inverse} and \tref{permissionmaps}\textup{(i)}
		the pullback is a law.  In \pref{forwardlaw} take $c_f(B)=\Phi'f[B]$.
		The union is unchanged if we include every $A\in\KK$, since
		$A\subseteq\Phi A\in\CC_\Phi\cap\KK$ and
		$\Phi'f[A]\subseteq\Phi'f[\Phi A]$.  This gives \eqref{transportadj}.
	\end{proof}
	
	\lead{Transport of presentations and witnesses.}
	For a signature map $f$, let $h:W\to\CC_\Phi$ and
	$h':W'\to\CC_{\Phi'}$ present $\KK$ and $\KK'$.
	Define $\widehat h(w')=f^{-1}[h'(w')]$.
	By \pref{fw:restriction}, $\widehat h$ presents $f^*\KK'$.
	The following tests distinguish the data carried by the maps.
	
	\begin{center}
		\begingroup\small
		\renewcommand{\arraystretch}{1.18}
		\begin{tabularx}{\linewidth}{@{}>{\bfseries\raggedright\arraybackslash}p{32mm}>{\raggedright\arraybackslash}X@{}}
			\toprule
			Data & Test and consequence\\
			\midrule
			Declared consequences &
			A signature map preserves implications by \eqref{continuity}.
			Agreement on every source implication means
			$q\in\Phi A$ iff $f(q)\in\Phi'f[A]$, equivalently
			$\Phi A=f^{-1}[\Phi'f[A]]$ for all $A$.\\[4pt]
			Verdicts &
			A system morphism preserves success.  By \cref{down},
			$\KK=f^*\KK'$ iff each support of either presentation $h$ or
			$\widehat h$ is contained in a support of the other.\\[4pt]
			Marks &
			A marked morphism also satisfies $f[M]=M'$.  It may still
			turn a failure into a success.\\[4pt]
			Witnesses &
			An exact coverage map $a:W\to W'$ over $f$ satisfies
			$h=\widehat h\circ a$.  Surjectivity suffices for reflection
			by \tref{fw:canonical}\textup{(ii)}.  To transport designated
			witnesses require $a(w_0)=w'_0$.\\
			\bottomrule
		\end{tabularx}
		\endgroup
	\end{center}
	
	\subsection{Factorization through protection laws}\label{G:5:3}
	
	Verdicts determine some features of presentations only relative to
	a specified class of realizations.
	Fix a consequence signature $(Q,\Phi)$ and let $\mathscr H$ be a
	set of presentations on it.  We may restrict $\mathscr H$, for
	example by imposing a bound on the number of responses.
	Write $\pi(h)=\KK_h$.  If only demands in
	$\mathcal E\subseteq\Pow(Q)$ are tested, the recorded successes
	are $\pi_{\mathcal E}(h)=\KK_h\cap\mathcal E$.
	
	\begin{theorem}[Factorization through recorded verdicts]\label{quotient}
		For $b:\mathscr H\to Z$ there is a unique function
		$\bar b:\pi[\mathscr H]\to Z$ with $b=\bar b\circ\pi$ iff
		$b(h)=b(k)$ whenever $\KK_h=\KK_k$.  The same statement holds
		for $\pi_{\mathcal E}$ with equality of the restricted records.
	\end{theorem}
	\begin{proof}
		For every record in the image, the presentations giving it form a
		nonempty fiber.  A factor forces $b$ to be constant on that fiber.
		Conversely the common value defines $\bar b$ uniquely, without a
		choice of representatives.  This applies to either record.
	\end{proof}
	
	By \tref{finitepres} the law determines the minimum size of a
	finite presentation on the signature, with value infinity if
	none exists.  The size
	of the given presentation need not factor through $\pi$.  For
	example, one response and two copies of it give the same law.
	
	\lead{The least law forced by prescribed successes.}
	Write $\LL_\Phi=\LL(\CC_\Phi)$.  For demands
	$\AAc\subseteq\Pow(Q)$ put
	\[
	G_\Phi(\AAc)=\bigcup_{A\in\AAc}\Pow(\Phi A).
	\]
	\begin{proposition}[Lattice of laws and free generation]\label{free}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Lattice of laws.} Ordered by inclusion,
			$\LL_\Phi$ is a complete lattice satisfying the finite
			distributive laws.  Joins are unions and meets are intersections.
			\item \textup{Free generation.} The least law containing
			$\AAc$ is $G_\Phi(\AAc)$.  For every $\KK\in\LL_\Phi$,
			\[
			G_\Phi(\AAc)\subseteq\KK\quad\Longleftrightarrow\quad
			\AAc\subseteq\KK .
			\]
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		Unions and intersections preserve (P1)--(P2), including the
		empty union $\nil$ and empty intersection $\Pow(Q)$.
		Distributivity follows from the set operations.
		Each $\Pow(\Phi A)$ is the least law admitting $A$ by
		\tref{leastlawfamily}.  Their join gives \textup{(ii)}.
	\end{proof}
	
	The three constructions have different inputs.  Prescribed
	successes generate a least law.  A fixed law gives the terminal
	presentation of \tref{terminal}.  A function of presentations
	descends to the law precisely under the condition of \tref{quotient}.
	
	\begin{example}[Why the closure belongs to the signature]\label{signatureexample}
		On $Q=\{a,b\}$ the single support $Q$ gives the full law both
		for identity closure and for the closure fixing $\nil$ and
		sending every nonempty set to $Q$.  These operators disagree on
		singletons.  Thus all verdicts of one presentation need not
		determine the declaration.  If each permitted support can instead
		be offered alone, each resulting law has that support as its
		greatest member.  All such laws together recover $\CC_\Phi$,
		hence $\Phi$ by \pref{moore}.
	\end{example}
	
	\lead{Implications compatible with a law.}
	Now fix only $Q$ and a lower family $\KK$.  A consequence
	operator $\Phi$ is \emph{compatible with $\KK$} if
	$A\in\KK$ implies $\Phi A\in\KK$.  This is (P2) for the
	proposed declaration.  It concerns the law, whereas compatibility
	of demands in Section~\ref{basic-properties} concerns a common
	witness.  Order operators by pointwise inclusion.  For $A\subseteq Q$
	put
	\begin{equation}\label{safe}
		D_{\KK}(A)=\{q\in Q:(\forall B\in\KK)\
		(A\subseteq B\ \Rightarrow\ B\cup\{q\}\in\KK)\}.
	\end{equation}
	Thus $q\in D_{\KK}(A)$ means that adjoining $q$ to any successful
	extension of $A$ preserves success.  The original witness need
	not cover $q$.  With all supports permitted, $\KK$ is a law
	by (A1)--(A2), and this is the test in \eqref{replyextension}
	for $X=\{q\}$.  Here we vary the declaration and ask when all
	the individually compatible implications can hold together.
	
	\begin{theorem}[Compatible implications and the greatest compatible operator]\label{strongest}
		Let $\KK$ be a lower family on $Q$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Individual implications.} There exists a
			compatible $\Phi$ with $q\in\Phi A$ iff $q\in D_{\KK}(A)$.
			\item \textup{Greatest operator.} A greatest compatible
			consequence operator exists iff
			\begin{equation}\label{safecriterion}
				A\in\KK\quad\Longrightarrow\quad D_{\KK}(A)\in\KK .
			\end{equation}
			It is then $D_{\KK}$, and the compatible operators are exactly
			the consequence operators below it.
			\item \textup{Sufficient conditions.} Condition
			\eqref{safecriterion} holds if every failure contains a finite
			failure.  It also holds if every success lies in a maximal
			success.  Under the latter hypothesis $D_{\KK}(A)$ is the
			intersection of all maximal successes containing $A$, with
			empty intersection $Q$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		Write $D=D_{\KK}$.
		\begin{enumerate}[beginpenalty=10000]
			\item If $q\in\Phi A$ and $A\subseteq B\in\KK$, then
			$B\cup\{q\}\subseteq\Phi B\in\KK$ by monotonicity and
			compatibility.  Conversely, given $q\in D(A)$, send $B$ to
			$B\cup\{q\}$ when $A\subseteq B$ and to $B$ otherwise.
			This operator is extensive, monotone and idempotent, and
			\eqref{safe} makes it compatible.
			\item By \textup{(i)}, $D(A)$ is the union of $\Phi A$ over
			all compatible operators.  A greatest one would therefore
			equal $D$ and satisfy \eqref{safecriterion}.
			
			Conversely assume \eqref{safecriterion}.  Formula \eqref{safe}
			makes $D$ extensive and monotone.  If $q\in D(D(A))$ and
			$A\subseteq B\in\KK$, then $D(A)\subseteq D(B)\in\KK$.
			Thus $D(B)\cup\{q\}\in\KK$, whence $B\cup\{q\}\in\KK$.
			This gives $D(D(A))\subseteq D(A)$, and extensivity gives
			equality.  Every consequence operator below $D$ is compatible
			by lower closure.
			\item For $A\in\KK$ adjoin any finite subset of $D(A)$ to
			$A$ one element at a time.  At each step \eqref{safe} preserves
			success.  Hence every finite subset of $D(A)$ succeeds by
			lower closure.  If every failure contains a finite failure,
			$D(A)$ must succeed.
			
			Under the maximal extension hypothesis, every maximal success
			containing $A$ contains all of $D(A)$ by maximality.  Conversely,
			if all such maximal successes contain $q$, every successful
			extension $B$ of $A$ lies in one of them, so $B\cup\{q\}$
			succeeds.  This proves the intersection formula.  For successful
			$A$ the intersection lies in a success, giving
			\eqref{safecriterion}.  For failed $A$ the test in \eqref{safe}
			is vacuous and $D(A)=Q$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\section{Identification and extension of protection rules}
	\label{identification}
	
	In a protected structure $(Q,\Phi,\KK\,;\,M)$ every witness of
	the mark covers $\Phi M$.  In a given presentation the witnesses
	may all cover more.  These additional consequences can depend on
	the available responses.
	
	We first vary the declaration while keeping the successful closed
	supports fixed.  We then fix the declaration and the law and vary
	the presentation.  In the canonical presentation, declared and
	actual consequences agree on every successful demand.
	
	\phantomsection\label{informationguide}
	\dataheading{Information determined by each record}
	
	Fix a request set $Q$.  For a system $(Q,\Phi,\KK)$ write
	$\ISuc=\KK\cap\Fix\Phi$ for its successful closed supports.
	For a support map $h:W\to\Pow(Q)$, recall from
	Section~\ref{basic-properties} that the \emph{actual reply} is
	\[
	\Psi_h(A)=\bigcap_{w\in W_h(A)}h(w),\qquad \bigcap\nil=Q .
	\]
	We distinguish the following data, always with $Q$ known.
	
	\begin{center}
		\begingroup\small\renewcommand{\arraystretch}{1.16}
		\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{40mm}>{\raggedright\arraybackslash}X@{}}
			\toprule
			\textbf{Given data} & \textbf{What they determine}\\
			\midrule
			Permissions $\BB$ and a proposed law $\KK$ &
			A presentation exists iff $\KK=\dn(\BB\cap\KK)$ by
			\textup{(A1)--(A2)} and \tref{lowerlaws}.\\[3pt]
			Law $\KK$ alone &
			The compatible implications are given by $D_{\KK}$ in \eqref{safe}.
			They hold together in one compatible declaration exactly under
			\eqref{safecriterion}.\\[3pt]
			Successful closed supports $\ISuc$ &
			Their downward closure gives $\KK$.  The least member containing
			each successful $A$ gives $\Phi A$ (\tref{repr}).\\[3pt]
			All permissions $\Fix\Phi$ &
			Intersecting the permitted extensions gives $\Phi A$ even for
			a failed $A$ (\pref{moore}).\\[3pt]
			Support map $h$ &
			The map gives the witnesses of each demand.  Its image $h[W]$
			suffices to recover $\KK_h$ and all replies $\Psi_h(A)$.\\[3pt]
			Actual operator $\Psi_h$ &
			Every input with $\Psi_h(A)\ne Q$ succeeds.  For the remaining
			inputs the verdict on $Q$ decides success.\\
			\bottomrule
		\end{tabularx}
		\endgroup
	\end{center}
	
	Even the entire map $h$ can leave $\ISuc$ undetermined.  In
	Example~\ref{signatureexample} the sole response has support $Q$.
	The two declarations give the same full law but different families
	of successful closed supports.
	
	\dataheading{Extending the declared rule from successful demands}
	
	Let $\KK$ be a law on $(Q,\Phi)$.  We keep $\ISuc$ fixed.
	By \tref{repr}, $\KK=\dn\ISuc$ and, for each $A\in\KK$,
	\[
	c(A)=\bigcap\{B\in\ISuc:A\subseteq B\}=\Phi A .
	\]
	Thus the data specify the rule on every success.  To impose
	the implications with successful premises, put
	\[
	\FF=\{B\subseteq Q:(\forall A\in\KK)\
	(A\subseteq B\ \Longrightarrow\ c(A)\subseteq B)\}.
	\]
	Define two maps on $\Pow(Q)$ by
	\[
	\Philo X=\bigcap\{B\in\FF:X\subseteq B\},\qquad
	\Phihi X=
	\begin{cases}
		c(X),&X\in\KK,\\
		Q,&X\notin\KK .
	\end{cases}
	\]
	We take the interval below in the pointwise order on closure
	operators.  The bounds alone do not guarantee monotonicity (C2)
	or idempotence (C3).
	
	\begin{intervaltheorem}[Interval of declarations with given successful closed supports]
		\label{operatorinterval}
		The maps $\Philo$ and $\Phihi$ are closure operators.  For any
		closure operator $\Psi$ on $\Pow(Q)$ the following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Successful fixed sets.} $\KK$ is a $\Psi$-law
			and $\KK\cap\Fix\Psi=\ISuc$.
			\item \textup{Agreement on successes.} $\Psi A=c(A)$ for all
			$A\in\KK$.
			\item \textup{Operator bounds.} $\Philo\le\Psi\le\Phihi$.
			\item \textup{Fixed-set bounds.}
			$\ISuc\cup\{Q\}\subseteq\Fix\Psi\subseteq\FF$.
		\end{enumerate}
		The data determine the declaration uniquely iff $\Philo X=Q$
		for every failure $X$.
	\end{intervaltheorem}
	\begin{proof}
		Both $\FF$ and $\ISuc\cup\{Q\}$ are closed under arbitrary
		intersections.  For $\FF$ the defining implications pass to
		intersections.  For $\ISuc$, an intersection of a nonempty
		subfamily is $\Phi$-closed and succeeds by (P1).  Adjoining $Q$
		accounts for the empty intersection.
		
		By \pref{moore} the first family defines $\Philo$.  Every
		$\Phi$-closed set respects the defining implications, so
		$c(A)\in\FF$ for $A\in\KK$.  Each member of $\FF$ containing
		$A$ contains $c(A)$, whence $\Philo A=c(A)$.  The second
		family defines $\Phihi$.  Its least extension of a success $A$
		is $c(A)$, and its only member that can contain a failure is $Q$.
		Thus
		\[
		\Fix\Philo=\FF,\qquad \Fix\Phihi=\ISuc\cup\{Q\}.
		\]
		
		By \tref{repr}, \textup{(i)} implies \textup{(ii)}.
		Conversely \textup{(ii)} gives (P2) since $c(A)\in\KK$ on
		successes, and the successes with $c(A)=A$ are exactly $\ISuc$.
		This gives the first inclusion in \textup{(iv)} since $Q$ is
		always fixed.  For the second, take $B=\Psi B$ and $A\in\KK$
		with $A\subseteq B$.  Then $c(A)=\Psi A\subseteq\Psi B=B$.
		
		For closures $L,H$ we have $L\le H$ iff $\Fix H\subseteq\Fix L$.
		Indeed, $B\subseteq LB\subseteq HB=B$ proves one direction.
		For the other, $HX$ is then $L$-fixed and contains $X$.
		Hence \textup{(iv)} is equivalent to \textup{(iii)}, which gives
		\textup{(ii)} since both bounds agree on successes.
		Both endpoints qualify and coincide exactly under the stated
		condition on failures.
	\end{proof}
	
	\lead{Testing uniqueness on failures.}
	Nonuniqueness is equivalent to the existence of a proper failed
	set $B\in\FF$.  Such a $B$ is fixed by $\Philo$ and sent to $Q$
	by $\Phihi$.  Conversely, if the endpoints disagree at $X$,
	then $X$ fails and $B=\Philo X$ is proper.  It fails by (P1)
	since it contains $X$.  Testing $B\in\FF$ uses only the known
	values of $c$ on successful subsets of $B$.
	
	\begin{datatest}[Realizability of a law with prescribed successful fixed sets]\label{lawdata}
		Given $\KK,\ISuc\subseteq\Pow(Q)$, there exists a closure $\Phi$
		for which $\KK$ is a law and $\KK\cap\Fix\Phi=\ISuc$ iff
		\[
		\KK=\dn\ISuc,\qquad
		\bigcap\mathcal J\in\ISuc
		\quad(\nil\ne\mathcal J\subseteq\ISuc).
		\]
	\end{datatest}
	\begin{proof}
		Necessity follows from \tref{repr} and the intersection argument
		above.  Conversely, $\ISuc\cup\{Q\}$ is closed under arbitrary
		intersections.  Its closure sends each $A\in\KK$ to the
		intersection of the nonempty family of members of $\ISuc$
		covering $A$, hence to a success.  This gives (P2), while (P1)
		follows from $\KK=\dn\ISuc$.  The only possible extra fixed set
		is $Q$, which succeeds only if $Q\in\ISuc$.
	\end{proof}
	
	If $\ISuc=\nil$, the law is empty and the endpoints are the
	identity and the constant operator with value $Q$.  In this case
	they coincide iff $Q=\nil$.
	
	\lead{Presentations admitted by a declaration.}
	To compare different declarations, regard all support maps as
	maps $h:W\to\Pow(Q)$.  For any declaration in the interval,
	$h$ presents the given system iff $h[W]\subseteq\ISuc$ and every
	success is covered (\cref{down}).  We allow all response sets
	$W$, including $\nil$.  Prescribed outcome tests may further
	restrict the available supports (\tref{semantic}).
	
	\begin{corollary}[Comparison of presentations at a fixed law]\label{presentcompare}
		Let $\Phi$ and $\Psi$ be closure operators compatible with the
		same law $\KK$.
		Put $\ISuc_\Phi=\KK\cap\Fix\Phi$ and
		$\ISuc_\Psi=\KK\cap\Fix\Psi$.  The following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item Every map presenting $\KK$ with $\Phi$-closed supports
			also presents it with $\Psi$-closed supports.
			\item $\ISuc_\Phi\subseteq\ISuc_\Psi$.
			\item $\Psi A\subseteq\Phi A$ for every $A\in\KK$.
		\end{enumerate}
		Thus two compatible declarations admit exactly the same
		presentations iff they agree on successes.  For fixed $\Phi$
		the declarations admitting the same presentations form the
		interval of \tref{operatorinterval} for $\ISuc_\Phi$.
	\end{corollary}
	\begin{proof}
		Apply \textup{(i)} to the inclusion of $\ISuc_\Phi$ to get
		\textup{(ii)}.  For $A\in\KK$, \textup{(ii)} makes $\Phi A$
		a $\Psi$-fixed extension of $A$, giving \textup{(iii)}.
		Conversely \textup{(iii)} yields $B\subseteq\Psi B\subseteq\Phi B=B$
		for each $B\in\ISuc_\Phi$.  Every offered support belongs to
		this family in a presentation under $\Phi$, so the same map
		works under $\Psi$.  Apply the equivalence in both directions.
	\end{proof}
	
	\lead{Necessity of compatibility.}
	On $Q=\{a,b\}$ take $\KK=\Pow(\{a\})$.  The rules generated
	separately by $\{a\}\Rightarrow b$ and $\nil\Rightarrow b$
	disagree at the success $\nil$.  Yet neither admits any
	presentation of $\KK$, since a closed support covering $a$
	must contain $b$.  Compatibility excludes
	this vacuous agreement by ensuring a canonical presentation.
	
	\lead{Changing the law to test a permission.}
	Fix a system $(Q,\BB,\KK)$ and a proposed support $X\subseteq Q$.
	If $X$ succeeds, ask whether $\KK\cap\Pow(X)$ is a law on
	$(Q,\BB)$.  If $X$ fails, ask the same of $\KK\cup\Pow(X)$.
	In either case $X$ is maximal in the proposed family, so (A2)
	requires $X\in\BB$.  Conversely, a permitted $X$ can be offered
	alone in the first case or added to an existing presentation
	in the second.  Restriction may discard a specified mark.
	
	\phantomsection\label{intervalgroups}\lead{Symmetries of the data.}
	If a permutation $g$ of $Q$ preserves $\KK$ and $\ISuc$ setwise,
	then $c(g[A])=g[c(A)]$ for successes $A$ since direct image
	under a bijection commutes with intersections.  Thus $g$ preserves
	$\FF$ and commutes with both endpoints.  Conversely, preserving
	$\KK$ and commuting with any declaration in the interval
	preserves $\ISuc$.  For a specified mark require also $g[M]=M$.
	
	A symmetry of the endpoints can fail to preserve an intermediate
	declaration.  On $Q=\{a,b,c\}$ take $\KK=\{\nil\}$ and
	$\Phi=\Id$.  Both endpoints commute with every permutation.
	The intermediate rule generated by $\{a\}\Rightarrow b$ fails
	to commute with the exchange of $a$ and $c$.
	
	\lead{The law alone.}
	Fixing $\ISuc$ always gives a greatest declaration $\Phihi$.
	If only $\KK$ is fixed, the greatest compatible operator of
	\tref{strongest} may be larger or may fail to exist.  For
	$Q\ne\nil$, $\KK=\Pow(Q)$ and $\Phi=\Id$, every set belongs
	to $\ISuc$.  Both endpoints are the identity, while the
	greatest operator compatible with the full law is constant
	with value $Q$.
	
	\dataheading{Consequences of the available witnesses}
	
	Fix a support map $h:W\to\Pow(Q)$ and consider a proposed
	declaration $\Phi$.  Compatibility with $\KK_h$ requires
	$\Phi A$ to succeed whenever $A$ succeeds.  Soundness for $h$
	requires every witness of $A$ to cover $\Phi A$, or
	$\Phi\le\Psi_h$.  Completeness for $h$ requires the reverse
	inclusion (Section~\ref{basic-properties}).
	
	For example, offer $\{a\}$ and $Q=\{a,b\}$.  The full law is
	compatible with the declaration generated by $\{a\}\Rightarrow b$.
	Yet this declaration is unsound for the given map.  The first
	response witnesses $\{a\}$ without covering $b$.
	
	\begin{actualprop}[Bounds on declared and actual consequences]\label{actualbound}
		Let $h:W\to\Pow(Q)$ have law $\KK_h$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Actual consequences.} $\Psi_h$ is the greatest
			closure operator fixing each offered support.  Its fixed sets
			are the intersections of subfamilies of $h[W]$, including $Q$.
			It is compatible with $\KK_h$.
			\item \textup{Signature bounds.} If $h[W]\subseteq\Fix\Phi$,
			put $\ISuc=\KK_h\cap\Fix\Phi$ and use the endpoints of
			\tref{operatorinterval}.  Then
			\[
			\Philo\le\Phi\le\Phihi\le\Psi_h\le D_{\KK_h}.
			\]
			Equality $\Psi_h=\Phihi$ holds iff every member of $\ISuc$
			is an intersection of offered supports.  The final bound is
			pointwise.  $D_{\KK_h}$ is a greatest compatible closure
			exactly under \eqref{safecriterion}.
		\end{enumerate}
	\end{actualprop}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Let $\HH$ be the family of all intersections of
			subfamilies of $h[W]$.  Intersecting the offered supports
			containing $A$ gives the least member of $\HH$ containing $A$.
			By \pref{moore} this defines a closure with fixed family $\HH$
			\cite{Ore,GW,Moore}.  Every closure fixing the offered supports
			fixes $\HH$ pointwise, so it lies below $\Psi_h$.  Every witness
			of $A$ covers $\Psi_h(A)$, proving compatibility.
			\item Since the offered supports are $\Phi$-closed, $h$
			presents a law on $(Q,\Phi)$ by \tref{repr}.  The first two
			bounds follow from \tref{operatorinterval}.  Every offered
			support succeeds, so
			\[
			h[W]\subseteq\ISuc,\qquad
			\Fix\Psi_h\subseteq\ISuc\cup\{Q\}=\Fix\Phihi .
			\]
			Reversing the order of fixed families gives $\Phihi\le\Psi_h$
			and the equality criterion.  Apply \tref{strongest}\textup{(i)--(ii)}
			to $\Psi_h$ for the last bound and the condition on $D_{\KK_h}$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{A fixed map and the canonical presentation.}
	A closure $L$ permits all supports of this particular $h$ iff
	$L\le\Psi_h$.  Indeed, the bound forces $L(h(w))=h(w)$ for every
	$w$, and the converse is \pref{actualbound}\textup{(i)}.
	
	For the canonical presentation $i$ all of $\ISuc$ is offered.
	In the notation of \tref{replyatdemand} and
	Section~\ref{G:5:2},
	\[
	\Psi_i(A)=\Omega(A)=\bigcap\{B\in\ISuc:A\subseteq B\}
	=\Phihi A .
	\]
	A presentation of the same system gives this operator iff for each
	$B\in\ISuc$ and $q\notin B$ some offered support contains $B$
	and omits $q$.  This tests the intersection condition one
	request at a time.  Adding responses can only enlarge the law
	and decrease the actual operator.  At a failure every presentation
	of the law returns $Q$.  Thus $\Phi$ is sound and
	complete for some presentation of this system iff $\Phi=\Phihi$.
	When equality holds the canonical presentation suffices.
	
	\lead{Recovering the law from an actual operator.}
	A reply of $Q$ can mean that no witness exists or that every
	witness covers $Q$.  One verdict resolves the ambiguity.
	
	\begin{actualcor}[Laws with a prescribed actual consequence operator]\label{actuallaws}
		Let $D$ be a closure operator on $\Pow(Q)$ and allow arbitrary
		support maps, including the empty map.  The possible laws of
		maps with $\Psi_h=D$ are exactly
		\[
		\KK^-_D=\{A\subseteq Q:D(A)\ne Q\}
		\qquad\text{and}\qquad \Pow(Q).
		\]
		More precisely,
		\[
		A\in\KK_h\quad\Longleftrightarrow\quad
		D(A)\ne Q\ \text{ or }\ Q\in\KK_h .
		\]
		If a specified $M$ must be a mark, the first law is available
		iff $D(M)\ne Q$.
	\end{actualcor}
	\begin{proof}
		If $Q$ succeeds, some support is $Q$ and every demand succeeds.
		Otherwise all supports are proper.  At a success $A$, $D(A)$
		is contained in any one of its covering supports and is therefore
		proper.  A failure gives the empty intersection $Q$.
		
		Conversely, offer all proper members of $\Fix D$.  Their
		intersection closure is $\Fix D$, since the empty intersection
		supplies $Q$.  Thus the actual operator is $D$ by
		\pref{actualbound}.  This realizes $\KK^-_D$.  Adjoining $Q$
		leaves the operator unchanged and gives the full law.  The
		condition on $M$ follows from (A3).
	\end{proof}
	
	If $D(\nil)=Q$, monotonicity makes $D$ constant and $\KK^-_D$
	is empty.  It requires $W=\nil$ since every response covers
	$\nil$.  This includes $Q=\nil$.  Otherwise $D(\nil)$ is itself
	a proper fixed set.
	
	Knowing a sound declaration and the verdict on $Q$ need not
	suffice.  On $Q=\{a,b\}$ offer $\{a\}$ alone in one presentation
	and $\{b\}$ alone in another.  Both respect $\Phi=\Id$ and fail
	at $Q$, yet their laws differ.  A prescribed stock of responses
	may also restrict which laws can be realized (\tref{fw:admission}).
	
	\dataheading{Consequences common to all presentations}
	
	For systems $(Q,\Phi_i,\KK_i)$, $i=1,2$, on the same request set
	put $\ISuc_i=\KK_i\cap\Fix\Phi_i$.  For $A,N\subseteq Q$ define
	the universal witness implications by
	\[
	A\preccurlyeq_i N
	\quad\Longleftrightarrow\quad
	W_h(A)\subseteq W_h(N)\ \text{for every presentation of system }i .
	\]
	Here $h:W\to\Pow(Q)$ ranges over all maps with
	$h[W]\subseteq\Fix\Phi_i$ and $\KK_h=\KK_i$, allowing $W$ to vary.
	
	\begin{witnessresult}[Universal witness implications and the verdict on the full demand]\label{universalwitness}
		The following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item $\preccurlyeq_1$ and $\preccurlyeq_2$ coincide, and
			$Q\in\KK_1$ iff $Q\in\KK_2$.
			\item $\KK_1=\KK_2$ and $\ISuc_1=\ISuc_2$.
			\item For every $W$, a map $h:W\to\Pow(Q)$ presents the first
			system iff it presents the second.
		\end{enumerate}
		For each system the relation alone determines $\Phihi$.
	\end{witnessresult}
	\begin{proof}
		Suppress the index.  The canonical presentation tests every
		member of $\ISuc$, and every offered support in any presentation
		belongs to $\ISuc$.  Thus, as in \tref{markedfoundation},
		\[
		A\preccurlyeq N\ \Longleftrightarrow\ N\subseteq\Omega(A),
		\qquad
		\Phihi A=\Omega(A)=\{q\in Q:A\preccurlyeq\{q\}\}.
		\]
		This includes failures, for which the implication is vacuous.
		
		Under \textup{(i)}, \cref{actuallaws} applied to the canonical
		presentation recovers $\KK$ from $\Omega$ and the verdict on $Q$.
		Then $\ISuc=\KK\cap\Fix\Omega$, giving \textup{(ii)}.
		By \cref{presentcompare} this gives \textup{(iii)}.  Conversely,
		\textup{(iii)} gives the same witness implications and a common
		presentation, whose law decides $Q$.
	\end{proof}
	
	\lead{The verdict on the full demand.}
	On $Q=\{a,b\}$ take identity consequences.  Compare the law
	of all proper subsets with the full law.  Every proper input
	is its own least canonical witness in both systems.  At $Q$
	the first intersection has no terms and the second has the
	single term $Q$.  Thus both relations are reverse inclusion,
	although only the second law admits $Q$ as a mark.
	
	\lead{Arbitrary permissions.}
	For a general system $(Q,\BB,\KK)$ let $\ISuc=\BB\cap\KK$.
	The same formula for $\Omega$ and the verdict on $Q$ still
	recover $\KK$ by \cref{actuallaws}.  For the successful permitted
	supports, \pref{markbasis}\textup{(iii)} gives the criterion
	\[
	\ISuc=\KK\cap\Fix\Omega
	\quad\Longleftrightarrow\quad
	\ISuc\text{ is closed under intersections of nonempty subfamilies}.
	\]
	Indeed, the inclusion presentation gives $\Omega$ as its
	actual operator.  By \pref{actualbound}\textup{(i)} its fixed
	sets are all intersections of members of $\ISuc$.  Each nonempty
	intersection succeeds by (A1), and the empty intersection $Q$
	succeeds only if $Q\in\ISuc$ by (A2).
	
	\lead{A missing successful support.}
	On $Q=\{a,b,c\}$ take the full law.  Compare $\BB_1=\Pow(Q)$
	and $\BB_2=\Pow(Q)\setminus\{\{a\}\}$.  Both permit $Q$.  In
	the second family $\{a\}=\{a,b\}\cap\{a,c\}$, so both canonical
	operators are the identity.  Their universal implications and
	verdicts agree, yet a map offering $Q$ and $\{a\}$ presents only
	the first system.  Being fixed by $\Omega$ does not by itself
	make a successful demand a permitted exact support.
	
	\dataheading{Actual operators realizable by a fixed system}
	
	Fix $(Q,\Phi,\KK)$ again, with $\ISuc=\KK\cap\Fix\Phi$.
	Theorem~\ref{replyatdemand} tests one proposed reply at a time.
	We now require a single presentation to realize all the replies
	of an operator.  Allow $W$ to vary, including $W=\nil$.
	For any permission family $\BB$ put
	\[
	\mathfrak A(\BB,\KK)
	=\{\Psi_h:h:W\to\BB,\ \KK_h=\KK\},\qquad
	\mathfrak A_{\Phi,\KK}=\mathfrak A(\Fix\Phi,\KK).
	\]
	We call the members of each range \emph{attainable} for the
	specified permissions and law.
	Each range is a set since replacing $h$ by the inclusion of $h[W]$
	leaves its law and actual operator unchanged.
	
	\begin{rangethm}[Attainable operators, their pointwise union and their greatest member]\label{actualrange}
		Let $\Phihi$ be the upper endpoint in \tref{operatorinterval}
		and let $D_{\KK}$ be as in \eqref{safe}.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Attainable operators.}
			\[
			\mathfrak A_{\Phi,\KK}
			=\{D:D\text{ is a closure on }\Pow(Q),\
			\Phihi\le D,\ D[\KK]\subseteq\KK\}.
			\]
			\item \textup{Pointwise union.} For every $A\subseteq Q$,
			\[
			\bigcup_{D\in\mathfrak A_{\Phi,\KK}} D(A)=D_{\KK}(A).
			\]
			\item \textup{Greatest member.} A greatest member exists iff
			$D_{\KK}[\KK]\subseteq\KK$.  In that case
			$\mathfrak A_{\Phi,\KK}=[\Phihi,D_{\KK}]$ in the order on
			closure operators.  This holds in particular for finite $Q$.
		\end{enumerate}
	\end{rangethm}
	\begin{proof}
		Write $U=\Phihi$.
		\begin{enumerate}[beginpenalty=10000]
			\item Necessity is \pref{actualbound}.  Conversely let $D$
			satisfy the three conditions.  Offer the family $\KK\cap\Fix D$.
			Each member is $\Phi$-closed since $\Phi\le U\le D$.
			At every success $A$, the set $D(A)$ is the least offered
			support containing $A$.  By (P1) no failure is covered.
			At a failure $A$ the actual reply is $Q=U(A)=D(A)$.
			Thus the law is $\KK$ and the actual operator is $D$.
			
			\item For $q\in Q$, membership in the union means that
			$W_h(A)\subseteq W_h(\{q\})$ in some presentation.
			By \tref{replyatdemand}\textup{(i)} this is equivalent to
			\eqref{replyextension} with $X=\{q\}$, precisely
			$q\in D_{\KK}(A)$.
			
			In fact, for such $q$ the presentation in that proof offers
			all $B\in\ISuc$ with $A\nsubseteq B$ or $q\in B$.  Its actual
			operator is
			\[
			V(X)=
			\begin{cases}
				U(X\cup\{q\}),& A\subseteq U(X),\\
				U(X),& A\nsubseteq U(X).
			\end{cases}
			\]
			In the first case every canonical witness of $X$ contains
			$A$, so exactly those also covering $q$ remain.  In the
			second case $U(X)\ne Q$, hence $X$ succeeds and its least
			canonical witness $U(X)$ remains.
			
			\item A greatest member must equal the pointwise union.
			Conversely, if $D_{\KK}$ preserves success,
			\tref{strongest}\textup{(ii)} makes it a closure.
			Since $U$ is attained, \textup{(ii)} gives $U\le D_{\KK}$.
			Every closure between them preserves success by (P1), so
			\textup{(i)} gives the entire interval.  For finite $Q$
			apply \tref{strongest}\textup{(iii)}.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{The common endpoint.}
	The greatest declaration compatible with the prescribed successful
	closed supports is the least actual operator attainable in this
	system.  Thus
	\[
	[\Philo,\Phihi]\cap\mathfrak A_{\Phi,\KK}=\{\Phihi\}.
	\]
	Every larger actual operator differs on a success, since all
	of them return $Q$ on failures.  The union in
	\tref{actualrange}\textup{(ii)} concerns individual conclusions.
	A single presentation need not realize the union.
	
	\dataheading{Effect of a new permission on attainable operators}
	
	Allow arbitrary permissions $\BB$ and keep the law $\KK$ fixed.
	If $C$ succeeds but is forbidden as an exact support, each
	witness of $C$ covers a strict superset of $C$.  Permitting $C$
	allows new presentations.  We ask whether their actual operators
	could already be realized.
	
	\begin{permissionthm}[Detectability of one additional permission]\label{detectpermission}
		Let $(Q,\BB,\KK)$ satisfy \textup{(A1)--(A2)} and let
		$C\in\KK\setminus\BB$.  Then
		\[
		\mathfrak A(\BB\cup\{C\},\KK)=\mathfrak A(\BB,\KK)
		\quad\Longleftrightarrow\quad D_{\KK}(C)=C .
		\]
		In either case some presentation of $\KK$ uses the new permission.
	\end{permissionthm}
	\begin{proof}
		Adjoining a response of support $C$ to any original presentation
		preserves the law by (A1).  Conversely, in any enlarged presentation
		of $\KK$ we can delete all responses of exact support $C$ without
		losing a success.  Indeed, (A2) in the original system supplies
		$B\in\BB\cap\KK$ strictly containing $C$.  Every witness of $B$
		survives deletion and covers all subsets of $C$.
		
		Restoring one or more copies of $C$ changes the remaining
		operator $D$ to
		\[
		E(A)=
		\begin{cases}
			D(A)\cap C,& A\subseteq C,\\
			D(A),& A\nsubseteq C .
		\end{cases}
		\]
		Thus the enlarged range consists of the old operators and their
		images under this operation.
		
		Suppose $D_{\KK}(C)=C$.  By \pref{actualbound}\textup{(i)} and
		\tref{strongest}\textup{(i)}, every old operator satisfies
		$C\subseteq D(C)\subseteq D_{\KK}(C)=C$.  Monotonicity gives
		$D(A)\subseteq C$ for $A\subseteq C$, so $E=D$.
		
		Conversely, if $D_{\KK}(C)\ne C$, then $C\subseteq D_{\KK}(C)$
		allows us to take $q\in D_{\KK}(C)\setminus C$.  By \eqref{safe} and
		\tref{replyatdemand}\textup{(i)} some original presentation has
		$q\in D(C)$.  After adjoining $C$ we have
		\[
		E(C)=C,\qquad q\in D(Y)=E(Y)\quad(C\subsetneq Y\subseteq Q).
		\]
		If an original presentation realized $E$, each of its supports
		$Y$ covering $C$ would strictly contain $C$ and be fixed by $E$.
		Thus $q\in E(Y)=Y$ for every such support.  This would give
		$q\in E(C)=C$, a contradiction.
	\end{proof}
	
	\lead{Two laws on three requests.}
	On $Q=\{a,b,c\}$ permit and offer only $\{a,b\}$ and $\{a,c\}$.
	Both are maximal successes and must occur in every presentation.
	For $C=\{a\}$ neither $b$ nor $c$ can be adjoined to every
	successful extension of $C$.  Thus $D_{\KK}(C)=C$, and permitting
	the intersection $C$ leaves the operator range unchanged.
	
	For the full law, first permit only $Q$.  Now $D_{\KK}(C)=Q$.
	Offering $C$ as well changes the reply at $C$ from $Q$ to $C$.
	
	\phantomsection\label{missingreply}\lead{Individual replies can miss the change.}
	Return to the full law with every support except $C=\{a\}$
	permitted.  For any one input $A$, all replies $X$ with
	$A\subseteq X\subseteq Q$ are attainable.  For $X\ne C$ offer
	$Q$ and $X$.  For $X=C$ offer $Q,\{a,b\},\{a,c\}$.  Thus
	permitting $C$ changes neither the possible replies at any
	single input nor the universal witness implications.
	
	Once $C$ is permitted, offering $Q$ and $C$ gives an operator
	with exactly these two fixed sets.  Every offered support must
	be fixed by the actual operator.  An old presentation realizing
	this operator could therefore offer only $Q$, which gives the
	wrong reply at $C$.  The difference lies in which replies can
	occur together.
	
	\lead{Counting the attainable operators.}
	With all supports permitted, the fixed families are exactly
	the families containing $Q$ and closed under intersections.
	Each such family can be offered in full and determines its
	operator by \pref{moore}.  If $C$ is forbidden, a fixed family
	containing $C$ is still attainable iff it contains both
	$\{a,b\}$ and $\{a,c\}$.  These are the only strict supersets
	other than $Q$ that can supply $C$ by intersection.  When both
	are present, offering all fixed sets except $C$ suffices.
	
	Group the families by the number $r$ of fixed two-element sets.
	The last two rows count the families in the first two rows
	that are lost when $C$ is forbidden.
	\begin{center}\small
		\begin{tabular}{@{}lrrrrr@{}}
			\toprule
			Fixed families & $r=0$ & $r=1$ & $r=2$ & $r=3$ & Total\\
			\midrule
			With $\nil$ fixed & 8 & 24 & 12 & 1 & 45\\
			Without $\nil$ fixed & 4 & 9 & 3 & 0 & 16\\
			\midrule
			Lost, with $\nil$ fixed & 4 & 12 & 4 & 0 & 20\\
			Lost, without $\nil$ fixed & 1 & 2 & 0 & 0 & 3\\
			\bottomrule
		\end{tabular}
	\end{center}
	
	For each of the $\binom 3r$ choices of pairs, their intersections
	force $\binom r2$ singletons.  With $\nil$ fixed, the other
	singletons are optional.  Without $\nil$, at most one singleton
	is allowed and it must lie in every chosen pair.  This gives
	$4,3,1,0$ choices per selection for $r=0,1,2,3$, respectively.
	
	For a lost family require $C$ and exclude selections containing
	both pairs through $a$.  With $\nil$ fixed there are four choices
	for $r=0$, four for each pair for $r=1$, and two for each of the
	two eligible selections for $r=2$.  Without $\nil$ the only
	possibilities are no pair or one pair through $a$.  Thus there
	are $45+16=61$ operators with all permissions and
	$61-(20+3)=38$ without $C$.
	
	\lead{Sufficiency of individual replies.}
	For two consequence signatures on the same $Q$ with the same
	law, equality of the sets of attainable replies at each input
	does imply equality of the operator ranges.  Indeed, intersecting
	the replies at $A$ gives the least reply in each system, namely
	its value of $\Phihi A$, attained by the canonical presentation.
	Equal least replies give equal universal witness implications, so \tref{universalwitness}
	gives the same presentations and hence the same operators.
	The three-request example escapes this conclusion because
	omitting $\{a,b\}\cap\{a,c\}$ violates intersection closure.
	
	\begin{example}[Individually possible implications and a greatest rule]\label{safeexample}
		Let $Q$ be infinite, $\KK=\Powfin(Q)$ and $\Phi=\Id$.
		Adjoining any one request preserves finiteness, so
		$D_{\KK}(\nil)=Q\notin\KK$ although $\nil\in\KK$.
		By \tref{strongest} there is no greatest declaration compatible
		with $\KK$ alone.  By \tref{actualrange} the system has no
		greatest attainable operator either.  Yet fixing
		$\ISuc=\Powfin(Q)$ gives both endpoints of
		\tref{operatorinterval}.  The lower endpoint is the identity.
		The upper one fixes finite sets and sends every infinite set to $Q$.
		
		On $Q=\mathbb N$ instead take $\KK=\Pow(Q)\setminus\{Q\}$.
		Every success is contained in a maximal one,
		and the maximal successes are the complements of singletons.
		Their intersections give the identity operator by
		\tref{strongest}\textup{(iii)}.  A greatest compatible operator
		therefore exists even though the failure $\mathbb N$ contains
		no finite failure.
	\end{example}
	
	The pointwise union in \tref{actualrange} can even fail
	idempotence.  On $Q=\mathbb N\sqcup\{r\}$ take $\Phi=\Id$
	and $\KK=\Powfin(\mathbb N)$.  Adjoining a natural number
	preserves success, whereas adjoining $r$ never does.  Hence
	$D_{\KK}(\nil)=\mathbb N$.  No success contains $\mathbb N$,
	so $D_{\KK}(\mathbb N)=Q$.
	
	The ranges above allow every presentation of a fixed system.
	Prescribed outcome tests may impose further implications on
	each response.
	
	\section{Joint realization and universal bounds for protection laws}
	\label{sec:joint-realization}
	
	Section~\ref{identification} allowed every presentation of a fixed
	protection system.  We now ask which systems can be realized when
	both outcome tests and declared consequences are prescribed.  For
	protected structures with fixed requirements we study the least
	and greatest possible laws.  We also ask how far finite consistency
	data determine the declaration.
	
	\subsection{Realization under prescribed tests and protection rules}
	\label{jointsection}
	
	Fix a set $Z$ of outcomes and tests $P_q\subseteq Z$ for $q\in Q$.
	In the notation of \eqref{models}, $m(A)$ consists of the outcomes
	passing every test in $A$, and $t(O)$ is the set of tests passed
	by every outcome in $O$.  The tests induce the closure $\Psi=t\,m$.
	Independently fix a closure operator $\Phi$ on $\Pow(Q)$ and
	require each response support to be $\Phi$-closed.  A consequence of either rule may trigger the other.
	To include all such consequences, put
	\begin{equation}\label{jointoperator}
		\Gamma A=\bigcap\{B\subseteq Q:A\subseteq B,\ \Phi B=B=\Psi B\}.
	\end{equation}
	The common fixed sets contain $Q$ and are closed under arbitrary intersections. By \pref{moore}, they are exactly the fixed sets of the closure $\Gamma$. Thus $\Gamma A$ exists even if no outcome meets all its requests.
	
	\begin{theorem}[Simultaneous realization and greatest admissible outcome sets]\label{jointrealization}
		Allow an arbitrary repertoire of nonempty sets of outcomes on $Z$, including the empty repertoire. Require the exact support $t(O)$ of every response $O$ to be $\Phi$-closed.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Simultaneous realization.} A family $\KK$ is the resulting law of some such repertoire iff it is lower and
			\begin{equation}\label{jointcriterion}
				A\in\KK\quad\Longrightarrow\quad
				\Gamma A\in\KK\quad\text{and}\quad m(\Gamma A)\ne\nil .
			\end{equation}
			\item \textup{Greatest outcome sets.} If this holds, $m(\Gamma A)$ is the greatest possible outcome set of a permitted response covering $A\in\KK$. All these sets may be used together without changing the law.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A witness of $A$ covers every subset of $A$, so the law is lower. Suppose $O$ covers $A$. Its support $B=t(O)$ is fixed by $\Psi$ by the derivation identities following \eqref{models}, and is fixed by $\Phi$ by hypothesis. Hence $A\subseteq\Gamma A\subseteq B$. The response witnesses $\Gamma A$ and $\nil\ne O\subseteq m(\Gamma A)$.
			
			Conversely use $O_A=m(\Gamma A)$ for each $A\in\KK$. This set is nonempty and $t(O_A)=\Psi(\Gamma A)=\Gamma A$. Its support is $\Phi$-closed, belongs to $\KK$ and covers $A$. Lower closure excludes any further success. The construction for $\KK=\nil$ uses no responses.
			\item For each $A\in\KK$, the inclusion $O\subseteq m(\Gamma A)$ proved in (i) gives the upper bound. The responses $O_A$ constructed there attain these bounds simultaneously.\qedhere
		\end{enumerate}
	\end{proof}
	
	For $\Phi=\Id$, the criterion reduces to \tref{semantic} since
	$m\Psi=m$.  For a prescribed stock, retain only the responses
	with $\Phi$-closed supports and apply \tref{fw:admission}.
	
	A lower family $\LL\subseteq\Pow(S)$ has \emph{finite character} if, for every $A\subseteq S$, the inclusion $\Powfin(A)\subseteq\LL$ implies $A\in\LL$. The converse follows from lower closure. Here and below the finite tests include the empty set.
	\begin{corollary}[Separate closure tests on finite carriers and for laws of finite character]\label{separateclosure}
		Suppose $\KK$ is a law for each of $\Phi$ and $\Psi$ separately and every $A\in\KK$ satisfies $m(A)\ne\nil$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finite carriers.} If $Q$ is finite, simultaneous realization follows.
			\item \textup{Finite character.} The same conclusion holds for arbitrary $Q$ when $\KK$ has finite character.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		Start at a success $B_0=A$.  At successor stages put
		$B_{\alpha+1}=\Psi(\Phi B_\alpha)$, and at nonzero limit stages take
		the union of all earlier stages.  Both closures preserve success.  Extensivity gives
		$B_\alpha\subseteq\Phi B_\alpha\subseteq B_{\alpha+1}$, so equality
		of successive stages gives a common fixed set.  Every common fixed
		extension of $A$ bounds the iteration by monotonicity.  Thus the
		first stationary value is $\Gamma A$.
		\begin{enumerate}[beginpenalty=10000]
			\item For finite $Q$ stationarity follows after finitely many steps.
			\item At a nonzero limit stage every finite subset of the union
			lies in an earlier stage.  Thus finite character preserves
			success at limits.  The upper bound $\Gamma A$
			persists.  The iteration must stop before the least ordinal
			that does not inject into $\Pow(Q)$ (its Hartogs ordinal),
			since otherwise all preceding stages would be distinct.
		\end{enumerate}
		In either case the assumed consistency applies to $\Gamma A$, and \tref{jointrealization} finishes the proof.
	\end{proof}
	
	\begin{example}[Separate realization without simultaneous realization]\label{alternate}
		Let $Q=\{0,1,2,\ldots\}$. Define $\Phi$ by adding $2k+1$ for every $2k$ in the input, and $\Psi$ by adding $2k+2$ for every $2k+1$ in the input. Each is a closure since the requests it adds cannot trigger its own rule. Take $Z=\Fix\Psi$ and $P_q=\{B\in Z:q\in B\}$. The set of outcomes satisfying $A$ consists of the $\Psi$-closed supersets of $A$. Their intersection is $\Psi A$, and $Q$ is always one such outcome.
		
		Let $\KK=\Powfin(Q)$. Both operators preserve finite sets, so $\KK$ is a law for each separately. It has an abstract $\Phi$-presentation by \tref{repr} and a realization on the specified tests by \tref{semantic}. But $\Gamma\{0\}=Q$ by induction along the two rules. A response covering $0$ under both constraints would cover all of $Q$. The desired law forbids this.
	\end{example}
	
	\begin{corollary}[A preserving witness in every realization with fixed tests and closed supports]\label{pt:forceoutcomes}
		Under the hypotheses of \tref{jointrealization}, let $\KK$ be
		realizable, let $M\in\KK$ and prescribe $H\subseteq Z$.
		Call $O$ preserving if $O\subseteq H$.  Every repertoire
		realizing $\KK$ has a preserving witness of $M$ iff
		\[
		(\exists N\in\KK)\quad
		\bigl[M\subseteq N\quad\text{and}\quad \nil\ne m(\Gamma N)\subseteq H\bigr] .
		\]
	\end{corollary}
	\begin{proof}
		Every witness of $N$ has support fixed by both operators and hence
		has outcomes inside $m(\Gamma N)$. This gives sufficiency.
		For necessity, the repertoire consisting of $m(\Gamma A)$ for all
		$A\in\KK$ realizes $\KK$ by \tref{jointrealization}. Take a preserving witness $m(\Gamma A)$ of $M$ there.
		Its support $N=\Gamma A$ succeeds, contains $M$, and satisfies
		$m(\Gamma N)=m(\Gamma A)\subseteq H$. Nonemptiness follows from
		realizability.
	\end{proof}
	
	\subsection{Universal properties of protected structures with fixed requirements}
	\label{univsection}
	
	Fix $Q$, the permissions $\BB$ and the distinguished requirements
	$M\subseteq Q$.  We vary the law $\KK$ of a protected structure
	$(Q,\BB,\KK\,;\,M)$.  With $\BB_M$ as in \tref{th:basic}, write
	\[
	\BB_M=\{B\in\BB:M\subseteq B\},\qquad
	\mathcal L_M=\{\KK:(Q,\BB,\KK;M)\text{ satisfies (A1)--(A3)}\}.
	\]
	Order $\mathcal L_M$ by inclusion.  Each inclusion gives a morphism
	of protected structures over the identity on $Q$.  When
	$\mathcal L_M\ne\nil$, its intersection records which sets of
	requirements are jointly realizable in every such structure.
	
	\begin{theorem}[Feasibility, greatest law, least law and terminal presentation at a mark]
		\label{universalmark}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Feasibility.} The set $\mathcal L_M$ is nonempty iff $\BB_M\ne\nil$.
			\item \textup{Greatest law.} If $\BB_M\ne\nil$, $\mathcal L_M$ has greatest member $\bigcup_{B\in\BB}\Pow(B)$.
			\item \textup{Least law.} Under this same feasibility assumption it has a least member iff $\bigcap\BB_M\in\BB$, and then this member is $\Pow(\bigcap\BB_M)$.
			\item \textup{Terminal presentation.} Each $\KK\in\mathcal L_M$ has a terminal exact-coverage presentation, with supports $\BB\cap\KK$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item If $M$ succeeds, (A2) provides a member of $\BB_M$. Conversely each $B\in\BB_M$ gives the law $\Pow(B)$ admitting $M$.
			\item Offering every permitted support realizes the upper bound
			by \tref{lowerlaws}.
			\item Put $F=\bigcap\BB_M$.  Each law admitting $M$ contains
			$\Pow(F)$ by (A1)--(A2).  The principal laws in \textup{(i)}
			show that their intersection is exactly $\Pow(F)$.  A least law must equal this intersection.
			By (A2) at $F$ it requires $F\in\BB$, and conversely a
			permitted $F$ alone presents it.
			\item Terminality is \tref{fw:canonical}.\qedhere
		\end{enumerate}
	\end{proof}
	A least law is initial in the order of Definition~\ref{universality}.
	The terminal presentation in \textup{(iv)} keeps the law fixed and
	uses exact coverage maps.  Neither construction selects a target
	or a response in a prescribed mechanism.
	
	On a consequence signature the least permitted extension of $M$
	is $\Phi M$.  Prescribing outcome tests replaces $\Phi M$ by
	$\Gamma M$ and adds a feasibility condition.
	
	\begin{corollary}[Free protected structure on a prescribed mark and realization under prescribed tests]\label{freemark}
		Let the source signature be $(Q,\Phi)$ with proposed mark $M$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Free protected structure.} Every signature map $f$ into a protected structure $(Q',\Phi',\KK';M')$ satisfying $f[M]=M'$ lifts uniquely, with that same underlying map, to a morphism from $(Q,\Phi,\Pow(\Phi M);M)$.
			\item \textup{Prescribed tests.} Under the hypotheses of \tref{jointrealization}, some law realizable by the prescribed tests with $\Phi$-closed supports contains $M$ if and only if $m(\Gamma M)\ne\nil$. In that case the least such law is $\Pow(\Gamma M)$.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Apply \tref{permissionmaps}\textup{(ii)} to $C=\Phi M$.
			\item By \tref{jointrealization}, any such law contains $\Gamma M$
			and hence $\Pow(\Gamma M)$, and $m(\Gamma M)$ is nonempty.
			Conversely, when nonempty this outcome set has exact support
			$\Gamma M$ and alone realizes $\Pow(\Gamma M)$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Information in the laws admitting a mark.}
	A support strictly contained in every permitted extension of
	$M$ can never be a maximal success in a law admitting $M$.
	
	\begin{theorem}[Permissions recoverable from marked laws and full recovery using actual operators]\label{pt:markedlaws}
		Fix a feasible mark $M$ on $(Q,\BB)$.  With $\mathcal L_M$ as
		above, put
		\[
		F=\bigcap\{B\in\BB:M\subseteq B\},\qquad
		E=\{X\subseteq F:M\nsubseteq X\},\qquad
		V=\bigcup_{\KK\in\mathcal L_M}\Max(\KK).
		\]
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Recovery from marked laws.} Then
			\[
			\bigcap_{\KK\in\mathcal L_M}\KK=\Pow(F),\qquad V=\BB\setminus E .
			\]
			On the same labeled carrier and with the same mark, the families of
			arbitrary permissions giving exactly $\mathcal L_M$ are precisely
			$V\cup D$ for $D\subseteq E$. No maximal-extension hypothesis is required.
			\item \textup{Full recovery with actual operators.} Moreover, choose any $Y$ with $M\subseteq Y$ and $\Pow(Y)\in\mathcal L_M$.
			The family $\mathcal L_M$ together with the range of attainable actual
			operators at this one law $\Pow(Y)$ determines $\BB$ completely.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By the proof of \tref{universalmark}\textup{(iii)},
			the intersection is $\Pow(F)$.  It determines $F$ and hence $E$.
			
			A maximal success must be permitted by (A2). Every $X\in E$ lies
			strictly below a permitted success containing $M$ in each law under
			consideration. Thus $V\subseteq\BB\setminus E$.
			For the converse take $X\in\BB\setminus E$. If $M\subseteq X$,
			use $\Pow(X)$. Otherwise $X\nsubseteq F$, so some permitted $B$
			containing $M$ does not contain $X$. Then $X$ is maximal in
			$\Pow(X)\cup\Pow(B)$, a law admitting $M$.
			
			Every law in $\mathcal L_M$ can be presented using only $V$.
			Indeed any covering support in $E$ can be replaced by a successful
			permitted extension of $M$ in that law. Conversely, in any law
			admitting $M$ under $V\cup D$, a permitted success containing $M$
			lies in $V$ and covers every support in $D$. Deleting $D$ therefore
			preserves all its successes. This proves sufficiency, and the two
			displayed identities give necessity.
			\item Such a $Y$ exists by feasibility and is permitted by (A2)
			applied to the maximal success $Y$ in
			$\Pow(Y)$. For $X\in E$ we have $X\subsetneq Y$. Test whether the
			operator of the two supports $X,Y$ occurs at law $\Pow(Y)$.
			If $X$ is permitted this is immediate. Conversely the only fixed
			sets of that operator are among $X,Y,Q$, with repetitions possible.
			Every offered support is fixed and contained in $Y$. Without $X$
			the only possible support is $Y$, returning $Y$ at $X$ in place of $X$.
			Thus the test detects precisely whether $X$ is permitted.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{example}[Even closed permissions can be hidden]\label{pt:hidden}
		Take $Q=\{a,b\}$ and $M=\{a\}$. Compare $\BB_1=\{\{a\},Q\}$
		with $\BB_2=\BB_1\cup\{\nil\}$. Both families are intersection-closed,
		including the empty intersection. Each admits exactly the marked laws
		$\Pow(\{a\})$ and $\Pow(Q)$. At the first law, only the second family
		permits an actual reply $\nil$ at $\nil$.  The freedom to choose
		any $D\subseteq E$ in \tref{pt:markedlaws} concerns arbitrary
		permissions.  For a prescribed class, retain only the
		choices in that class.
	\end{example}
	
	\subsection{Protection laws, finite consistency and entailment}\label{appA}
	A closure $\Phi$ is \emph{finitary} if each consequence of $A$
	follows from some finite subset of $A$.  Finite character
	determines the law from its finite successes.  Finitarity then
	determines $\Phi$ on every success from the consequences of its finite subsets.
	Consequences on consistent finite premises alone need not determine
	$\Phi$ at failures.
	
	For the comparison with Scott information systems \cite{Scott,LW} we use the following convention.  Fix a nonempty set $Q$ of tokens of arbitrary cardinality. Let $\operatorname{Con}$ be a lower family of finite subsets of $Q$ containing every singleton. Entailment $U\vdash q$ has a consistent premise $U\in\operatorname{Con}$ and a conclusion $q\in Q$. Require $q\in U$ to imply $U\vdash q$, and $U\vdash q$ to imply $U\cup\{q\}\in\operatorname{Con}$. The cut rule requires $U\vdash q$ whenever $U$ entails every element of $V\in\operatorname{Con}$ and $V\vdash q$.
	
	Call these data an \emph{information system}.  A \emph{state}
	is a set whose finite subsets are consistent and which contains
	every consequence of those subsets.  We first use the convention
	of the upper endpoint in \tref{operatorinterval}, assigning $Q$
	to every failure.
	
	\begin{theorem}[Representation of information systems, their states and uniqueness of the extension]\label{infocorrespondence}
		Fix a nonempty token set $Q$ as above.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Correspondence.} The information systems on $Q$ correspond bijectively to pairs $(\Phi,\KK)$ in which $\Phi$ is a finitary closure, $\KK$ is a $\Phi$-law of finite character containing every singleton, and $\Phi A=Q$ for every failure $A$.
			\item \textup{States.} The states are precisely the successful closed supports.
			\item \textup{Uniqueness of the extension.} For fixed $\operatorname{Con}$ and entailment on its members, the pair in \textup{(i)} is unique under the convention $\Phi A=Q$ on failures.
		\end{enumerate}
	\end{theorem}
	
	\phantomsection\label{proofinfo}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Following the consistent-set construction \cite{Scott,LW}, put
			$\KK=\{A\subseteq Q:\Powfin(A)\subseteq\operatorname{Con}\}$
			and $d(U)=\{q:U\vdash q\}$ for $U\in\operatorname{Con}$.
			If $U\subseteq V$ are consistent, $V$ entails every member
			of $U$, so cut gives $d(U)\subseteq d(V)$.  Thus one may
			adjoin any finite list of consequences of $U$ one at a time
			while retaining consistency.  By lower closure every finite
			subset of $d(U)$ is consistent.  Define
			\[
			\Phi A=
			\begin{cases}
				\displaystyle\bigcup_{U\in\Powfin(A)}d(U),& A\in\KK,\\
				Q,& A\notin\KK.
			\end{cases}
			\]
			For successful $A$, each finite $V\subseteq\Phi A$ lies in some $d(U)$ with $U\in\Powfin(A)$ by finite union of premises. Thus $V$ is consistent and $d(V)\subseteq d(U)$ by cut. This gives (P2) and idempotence. Extensivity and monotonicity are immediate. Each failure contains a finite failure, so the convention at failures also respects finitarity.
			
			Conversely use the finite successes and $U\vdash q$ iff $q\in\Phi U$. The law axioms give consistency of adjunction, and the closure axioms give membership and cut. On finite successes $\Phi U=d(U)$. Finite character, finitarity and the failure convention give the inverse identities.
			\item A state is exactly a successful fixed set by the formula for $\Phi$.
			\item The finite consistency family fixes $\KK$ by finite character. For $A\in\KK$, finitarity forces the union of the given $d(U)$ over the finite $U\subseteq A$. On every other input the value is prescribed to be $Q$.\qedhere
		\end{enumerate}
	\end{proof}
	On three tokens, let precisely the sets of size at most one succeed. The identity closure and the closure sending each failure to $Q$ agree on all consistent premises. On a failed pair the first returns the pair and the second returns $Q$. Consistent premises alone cannot distinguish these completions.
	
	\hypertarget{rule-consistency}{\emph{Consistency under monotonic rules.}}
	In Reiter's default logic, consistency of the justifications constrains the use of a default \cite{Reiter}. Marek, Nerode and Remmel~\cite[\S\S~3--4]{MarekNerodeRemmel} distinguish the monotonic rules from those with consistency constraints and retain monotonic closure on all inputs. Let $C$ be closure under their monotonic rules on a nonempty $Q$. Their consistency family $\mathcal D\subseteq\Pow(Q)$ contains $\nil$, is lower, is closed under directed unions and satisfies $A\in\mathcal D\Rightarrow C(A)\in\mathcal D$.
	
	For this comparison, identify two rule systems when they give
	the same pair $(C,\mathcal D)$.  These pairs are exactly the
	finitary closures $C$ with normalized $C$-laws of finite character.
	Indeed,
	$\bigcup_{U\in\Powfin(A)}C(U)$ contains $A$ and is closed under
	each monotonic rule, since its finitely many premises can be
	collected at a single finite stage.  Hence the union equals $C(A)$.
	Lower closure and stability under $C$ give (P1)--(P2).
	For a lower family, closure under nonempty directed unions is
	equivalent to finite character.  The finite subsets of a set
	form a directed family with that union, and every finite subset
	of a directed union lies in one member.
	Conversely take $\mathcal D=\KK$ and all rules $U\to q$ with
	$U$ finite and $q\in\Phi U\setminus U$.  Monotonicity and
	idempotence give $C(A)\subseteq\Phi A$, and finitarity gives equality.
	
	For finite nonempty $Q$ this covers every normalized system
	with $\BB=\Fix\Phi$.  For FC-normal rule systems every consistent
	input is contained in an extension
	\cite[Theorem~4.2]{MarekNerodeRemmel}.  In our correspondence
	any consistent input may serve as a mark.
	
	\leavevmode\hypertarget{pair-maps}{\emph{Maps of closure and consistency pairs.}}
	For these pairs only monotonic rules contribute to $C$.
	To compare with Definition~\ref{fw:arrows}, take as arrows the
	functions $f:Q\to Q'$ satisfying, for each finite $U\subseteq Q$,
	\[
	f[C(U)]\subseteq C'(f[U]),\qquad
	U\in\mathcal D\ \Longrightarrow\ f[U]\in\mathcal D'.
	\]
	For chosen consistent subsets require also $f[M]=M'$. These tests admit identities and compose since direct images of finite sets are finite.
	
	\emph{The resulting categories are isomorphic, over request sets and functions, to the full subcategories of protection systems and protected structures on the corresponding objects.}
	Indeed, finitarity extends the first test to all $A\subseteq Q$. By Lemma~\ref{inverse} this is exactly preservation of permissions by inverse image. For $A\in\mathcal D$, each finite $V\subseteq f[A]$ equals $f[U]$ for some finite $U\subseteq A$. Lowerness gives $U\in\mathcal D$, so $V\in\mathcal D'$ and finite character gives $f[A]\in\mathcal D'$. Conversely, both tests follow by restriction to finite inputs. Thus the inverse object assignments $C\mapsto\Fix C$ and $\BB\mapsto(A\mapsto\bigcap\{B\in\BB:A\subseteq B\})$ keep the law, any mark and exactly the arrows of Definition~\ref{fw:arrows}.
	
	Testing the first inclusion only on consistent premises changes
	the arrows.  On $Q=\{a,b,c,d\}$ let just the empty set and the
	singletons succeed.  Compare the closures generated separately by
	$\{a,b\}\Rightarrow c$ and $\{a,b\}\Rightarrow d$.  The identity
	preserves consistency and every consequence on successes in both
	directions.  The two closures of $\{a,b\}$ are incomparable, so
	neither identity is an arrow.
	
	\lead{Subterminal objects.}
	The unmarked and marked categories of pairs have $3$ and $5$
	subterminal classes, respectively.  For targets with at least
	two points use the two maps in the proof of
	\tref{th:distinction}\textup{(i)}, taking the unmarked singleton
	source with law $\{\nil\}$ and the marked source with law
	$\Pow(M)$.  Both sources have all permissions and laws of finite
	character.  On one point the permission families $\{Q\},\Pow(Q)$
	allow one and two normalized laws, giving two and three marked
	objects.  For arbitrary permissions the counts are $11$ and $7$
	in general and $4$ and $6$ on nonempty carriers with normalized
	laws, allowing empty marks.  In the latter case the extra singleton
	permission family $\{\nil\}$ admits just the law $\{\nil\}$.
	Thus both inequivalences persist.  On finite carriers, singleton
	success forces normalization, so the comparison with closed
	permissions in \tref{th:distinction}\textup{(ii)} applies directly.
	
	\section[Compatibility, factorization and symmetry of protection systems]{\fontsize{13}{16}\selectfont Compatibility, factorization and symmetry of protection systems}
	\label{G:6}
	
	A law records which demands have a common witness.  Factorizations
	and symmetries can depend on permissions that remain undetermined
	even when every presenting map is known.
	
	\subsection{One witness versus separate witnesses}
	\label{G:6:1}
	
	Fix a consequence signature $(Q,\Phi)$ and allow the law $\KK$
	to vary, including $\KK=\nil$.  Put
	$R=U(\KK)=\{q:\{q\}\in\KK\}=\bigcup\KK$.
	A joint witness for this record must meet every request that succeeds on its own.
	
	\begin{definition}[Compatibility in a presentation]\label{global-compatibility}
		For $h:W\to\Fix\Phi$, the witness form of compatibility
		(Definition~\ref{compatdef}) is
		$\bigcap_{i\in I}W_h(A_i)\ne\nil$.  Take the intersection in
		$W$ for a system and in $W_h(M)$ for compatibility with the
		mark.  This convention includes $I=\nil$.  Global compatibility
		means $W_h(R)\ne\nil$.
	\end{definition}
	
	\begin{proposition}[When pooling is exact]\label{pooling}
		A law with record $R$ is globally compatible iff $\KK=\Pow(R)$.
		This law exists on the signature iff $\Phi R=R$.  In that case
		every presentation offers $R$, and this one support suffices.
	\end{proposition}
	\begin{proof}
		By (A1), $R\in\KK$ iff $\KK=\Pow(R)$.  A witness of $R$ has
		support exactly $R$ since every request it covers lies in $R$.
		Hence $R$ is closed.  Conversely, a closed $R$ offered alone
		realizes $\Pow(R)$.
	\end{proof}
	
	\begin{example}[Three laws over one individual record]\label{trilaw}
		Let ${Q}=\{a,b,c\}$ and $\Phi=\Id$. The three laws consisting of all sets of size at most one, all sets of size at most two and all sets have the same individual record. They have respectively no successful pair, every pair but no triple, and a successful triple. Pairwise compatibility cannot determine even the verdict on three requests.
	\end{example}
	
	Call a failed demand an \emph{obstruction}.  It is minimal if
	each proper subset succeeds.  For $w\in W$ the set $Q\setminus h(w)$
	lists the requests missed by $w$.  A \emph{transversal} meets
	every set in a given family.
	
	\begin{proposition}[Missed tests and bounds on obstruction size]\label{miss}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Missed tests.} In a presentation a family $A$ fails iff it meets every set ${Q}\setminus h(w)$. Thus minimal failures are the inclusion-minimal transversals of these sets.
			\item \textup{Size bounds.} If there are $r$ responses with $r$ finite, every failure contains a failure of size at most $r$. Each finite minimal failure of size $s$ requires at least $s$ responses in every presentation.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A candidate response fails to cover $A$ exactly when it misses some member of $A$.
			\item If the repertoire is finite, take one missed member for each response. The chosen tests still defeat every response. For each member $a$ of a finite minimal failure $B$ take a witness for $B\setminus\{a\}$. Witnesses for two distinct deletions must differ, since a common witness would cover their union $B$. The lower bound for $B=\nil$ is vacuous.\qedhere
		\end{enumerate}
	\end{proof}
	On finite $Q$, suppose there is at least one missed set and none
	is empty.  Discarding nonminimal missed sets leaves a \emph{clutter},
	a family of pairwise incomparable sets.  Its \emph{blocker}, the
	family of minimal transversals \cite{EF}, is the family of minimal
	failures.  The size bound is sharp for each $r>0$.  On $r$ requests
	take identity consequences and offer the $r$ supports omitting one
	request each.  Only the full demand fails.
	
	A common response to several requests may supply a different part for each one. Requiring the same part as well is a further compatibility test (\tref{pt:deletion}\textup{(iii)}).
	
	\subsection{Joint factorization of protection laws and permissions}
	\label{G:8:3}
	
	To factor a protected structure we must be able to recombine
	the traces of successful demands on the blocks of a partition.
	The same partition must allow recombination of permitted supports.
	The mark restricts to each block.
	
	\lead{Cuts and product decompositions.}
	Apply Definition~\ref{irreducibility} simultaneously to a family
	of sets $T_d\subseteq\Pow(X)$, indexed by $d\in D$, on a nonempty
	set $X$.  We call each $T_d$ a \emph{row} and write
	$T_d|_B=\{Y\cap B:Y\in T_d\}$ for its traces on $B$.
	
	\begin{definition}[Splitting partitions, irreducibility and cuts]
		\label{splitdef}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Splitting partitions.} A partition $\pi$ of $X$ into nonempty blocks splits the rows if, for every $d$ and $Y\subseteq X$,
			\begin{equation}\label{split}
				Y\in T_d\quad\Longleftrightarrow\quad
				(\forall B\in\pi)\quad Y\cap B\in T_d|_B .
			\end{equation}
			
			\item \textbf{Irreducibility.} The rows are irreducible when only the one-block partition splits them.
			
			\item \textbf{Cuts.} A cut is a subset $B\subseteq X$ such that, for all $d$ and all $Y,Z\in T_d$,
			\[
			s_B(Y,Z)=(Y\cap B)\cup(Z\setminus B)\in T_d .
			\]
		\end{enumerate}
	\end{definition}
	Test all blocks against the same row $d$. Allowing a different row on each block changes the condition. Bijective relabeling of rows or coordinates preserves it.
	
	\begin{proposition}[Boolean algebra of cuts, splitting partitions and finest splits]\label{cuts}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Boolean algebra.} Cuts form a Boolean algebra of subsets of $X$.
			\item \textup{Splitting partitions.} Every union of blocks of a splitting partition is a cut. A finite partition splits iff its blocks are cuts.
			\item \textup{Finest split.} There is a finest splitting partition iff the equivalence classes of points indistinguishable by all cuts themselves form a splitting partition. This holds in particular for finite $X$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The empty and full cuts are immediate. Swapping the two inputs gives the complementary cut. For intersections use $s_B(s_C(Y,Z),Z)=s_{B\cap C}(Y,Z)$.
			\item A splice along a union of independent blocks has a permitted trace at every block. For a finite partition into cuts, a candidate satisfying the right side of \eqref{split} has a realizing row member on each block. Starting with one of these, splice in the finitely many required traces. An empty row has no candidate.
			\item Each nontrivial cut yields a splitting bipartition by the splice formula. Hence any finest splitting partition must refine every cut, while the classes stated in the proposition refine every splitting partition. This gives the equivalence. For finite $X$ the class of a point is the finite intersection of all cuts containing it and hence is a cut.\qedhere
		\end{enumerate}
	\end{proof}
	
	For the single row $\Powfin(X)$ on infinite $X$, every subset is
	a cut.  A finest split would have singleton blocks, yet their
	traces would admit $X$ itself.
	
	\begin{proposition}[Factorization under arbitrary permissions]\label{pt:arbblocks}
		Let $(Q,\BB,\KK;M)$ be a protected structure with $Q\ne\nil$.
		Fix a partition $\pi$ of $Q$ into nonempty blocks.
		A factorization into protected structures on the given blocks, with
		membership in each of $\BB$ and $\KK$ tested by conjunction of
		the local memberships and the mark assembled by union, exists
		exactly when both families split over $\pi$. The factors are uniquely
		$(D,\BB|_D,\KK|_D;M\cap D)$.
	\end{proposition}
	\begin{proof}
		The projected law is lower. A global success inducing a given successful
		trace has a permitted successful extension by (A2). Its trace supplies
		the local extension. The mark projects to a success. Hence the two
		splits suffice. Conversely, choose one global permitted success
		containing $M$, which exists by (A2). In either row any local member
		extends by using the traces of this global member on all other blocks.
		Thus the prescribed local families equal the projections and both
		families split. No independent choices over the blocks are needed.
	\end{proof}
	
	\begin{example}[Two decomposable families with no common split]\label{pt:cross}
		Take $Q=\{a,b,c,d\}$ and let $\Phi$ be generated by
		$a\Rightarrow c$ and $b\Rightarrow d$. Put
		\[
		\BB=\Fix\Phi,\qquad
		\KK=\{A\subseteq Q:\{a,b\}\nsubseteq A\},\qquad
		M=\{a,d\}.
		\]
		Closure adds neither $a$ nor $b$, so it preserves success.
		The law is lower, $M$ succeeds, and all singletons succeed.
		The two maximal successes are $\{a,c,d\}$ and $\{b,c,d\}$.
		They are incompatible, and the law is not principal.
		
		The law splits over $\{\{a,b\},\{c\},\{d\}\}$.
		Any split must keep $a,b$ together, since their separate singleton
		traces would otherwise admit the failed pair.
		Permissions split over $\{\{a,c\},\{b,d\}\}$. They require $a,c$
		to stay together, since separating them would allow the splice of
		$\{a,c\}$ and $\nil$ that gives $\{a\}$. Likewise $b,d$ must
		stay together. These three requirements force a single block.
		Thus the structure is jointly irreducible.
		
		The singleton closures distinguish the two antecedents from the
		two consequents. An automorphism must either fix all letters or
		exchange $a,b$ and $c,d$ together. The exchange preserves the law
		and moves $M$. Thus the protected structure is rigid.
		Moreover, $\Phi M=\{a,c,d\}$, and $M$ is the unique inclusion-minimal
		generator of this closed set. Indeed $a$ cannot be generated, and
		generating $d$ without $d$ would require $b$, which is absent
		from the closed set.
		
		For an outcome interpretation let a state record the working components
		$Y\subseteq Q$ of a reference with all four working. Use one membership
		test per component. The requirement is continued operation of both
		designated components $a,d$ at the observation. Use deterministic
		responses with one outcome $Y$ each, for $Y\in\BB\cap\KK$.
		The mark is exact on the full state space. Each designated test is
		essential even on the offered outcomes, as $\{d\}$ and $\{a,c\}$ show.
		The unique offered state meeting the mark is $\{a,c,d\}$.
	\end{example}
	
	\lead{Finding the factors from finite exclusions.}
	For one row the analogous problem is the finest splitting of
	a propositional theory \cite{Parikh,KM}.  A minimal forbidden
	finite pattern specifies a partial assignment that has no
	extension in the row, although every proper restriction does.
	The clause excluding it is a prime implicate \cite{VanDePutte}.
	Nourine and Vilmin~\cite{NVHierarchy} decompose an implicational
	base to enumerate meet-irreducible elements.  Here both rows
	must split over the same partition.  We use closedness under
	finite tests in the sense of Definition~\ref{closeness}.
	
	\begin{further}[Irreducibility from the exclusions of both rows]\label{th:patterns}
		Let $(Q,\BB,\KK\,;\,M)$ be a protected structure with $Q\ne\nil$
		and both rows topologically closed.  In each row $\mathcal T$
		retain the minimal forbidden patterns $e:F\to\{0,1\}$, where
		$F\subseteq Q$ is finite and extension means agreement with
		the indicator of a member of $\mathcal T$ on $F$.
		Join distinct requests if they occur together in the domain of
		a retained pattern of either row.  A partition gives a factorization
		iff every connected component lies in a block.  Thus the components
		form the unique finest factorization and joint irreducibility is
		equivalent to connectedness.  In the law row it suffices to use the
		finite minimal failures.
	\end{further}
	\begin{proof}
		If a minimal pattern crosses blocks, its restriction to each block extends to a row member. Splicing the finitely many affected traces in a split row, with one row member on the other blocks, realizes the forbidden pattern. Both rows are nonempty by (A3) and (A2). Conversely a set outside a closed row exhibits a forbidden finite pattern, hence a minimal one by finite descent. If every component lies in a block, that pattern prevents the corresponding block trace from being realized. Apply Proposition~\ref{pt:arbblocks} to both rows. For a lower row the positive entries alone already prevent extension, since any unwanted entries of an extension can be removed. This proves the last assertion.
	\end{proof}
	
	In Example~\ref{pt:cross}, the permission edges $ac,bd$ and the law edge $ab$ give disconnected graphs separately, but their union is connected. Closedness is essential. If all supports are permitted and exactly the finite subsets of an infinite $Q$ succeed, every finite pattern occurs. The graph has no edges, yet the singleton partition fails to split the law.
	
	\begin{theorem}[Blockwise characterization of factorization on a consequence signature]\label{pt:locality}
		Fix a protected structure $(Q,\Phi,\KK\,;\,M)$ with $Q\ne\nil$
		and a partition $\pi$ of $Q$.  It factors over $\pi$ iff $\KK$
		splits over $\pi$ and there are closures $\Phi_B$ on the blocks with
		\[
		(\Phi A)\cap B=\Phi_B(A\cap B)\qquad(B\in\pi).
		\]
		In that event $\Fix\Phi_B=(\Fix\Phi)|_B$.
	\end{theorem}
	\begin{proof}
		The projection of $\Fix\Phi$ onto $B$ contains $B$ and is closed
		under intersections.  Indeed, intersect all global fixed sets
		whose traces belong to the proposed collection and take the trace
		of that intersection.  This also handles the empty collection.
		Let $\Phi_B$ be the resulting closure.  If the permissions split,
		the union of the $\Phi_B(A\cap B)$ is a fixed extension of $A$
		contained in every such extension, so it equals $\Phi A$.
		Conversely the displayed identity makes fixedness a conjunction
		of local tests.  Each local fixed set extends by full blocks
		elsewhere.  Thus the projections are exactly the local fixed
		families, and \pref{pt:arbblocks} applies.
	\end{proof}
	
	\begin{proposition}[Decomposability of a globally compatible success row]\label{compatlimit}
		On a request set of size at least two, the success row of a globally compatible law splits across every partition. Thus irreducibility of the success row alone is incompatible with global compatibility.
	\end{proposition}
	\begin{proof}
		For $R=\bigcup\KK$, global compatibility gives $R\in\KK$, whence $\KK=\Pow(R)$. On each block $D$ the projection is $\Pow(R\cap D)$. The conjunction of the projected tests says exactly that the input is contained in $R$.
	\end{proof}
	
	\subsection{Symmetry of a protected structure}
	
	A symmetry of the system may move the mark.  We therefore
	distinguish the symmetries of the marked structure from those
	preserving only the consequences of its mark.
	
	\begin{definition}[Rigidity of a protected structure]
		\label{rigiddef}
		By Definition~\ref{fw:arrows}, a protected structure is rigid
		when its only automorphism is the identity.  For $\BB=\Fix\Phi$
		rigidity means that the only permutation
		$g$ of $Q$ satisfying the following conditions is the identity.
		\[
		g[M]=M,\qquad g[\Phi A]=\Phi(g[A]),\qquad
		A\in\KK\ \Longleftrightarrow\ g[A]\in\KK\quad(A\subseteq Q).
		\]
		For an arbitrary permitted family replace the closure equation by $\{g[B]:B\in\BB\}=\BB$.
		The condition $g[M]=M$ fixes the mark setwise.
	\end{definition}
	
	Rigidity concerns permutations of the request set.
	It imposes no requirement that each admissible response fix every part of a reference.
	
	\lead{A mark and its consequences.}
	Fix a consequence signature and law. Let $G$ be the group of their common automorphisms, before a mark has been specified. For $T\subseteq Q$ let $G_T=\{g\in G:g[T]=T\}$ be its setwise stabilizer. For any successful mark $M$,
	\[
	\operatorname{Aut}(Q,\Phi,\KK;M)=G_M\ \subseteq\ G_{\Phi M}\ \subseteq\ G .
	\]
	The first inclusion follows from $g[\Phi M]=\Phi(g[M])$.
	Every allowed support is closed, so $W_h(M)=W_h(\Phi M)$.
	For two successes, equality of witness sets in every presentation
	of their law is equivalent to equality of closures by
	\tref{markedfoundation}.  For two failures all witness sets are
	empty.  If we vary the law too, the full law with all closed
	supports tests equality of closures at every input.  In contrast,
	a sole response of support $Q$ witnesses all demands, even for
	identity consequences.
	
	Replacing $M$ by another generator of $\Phi M$ leaves $G_{\Phi M}$
	unchanged.  If $M$ is the least generator, every element of
	$G_{\Phi M}$ fixes it setwise because it permutes the generators
	in inclusion order.  Then $G_M=G_{\Phi M}$.  For strict inclusion
	take $Q=\{a,b\}$, $\BB=\{\nil,Q\}$, the full law and $M=\{a\}$.
	The transposition fixes $\Phi M=Q$ and moves $M$.
	
	\subsection{Structural distinctions beyond protection laws}
	We compare systems on the same request set, retaining the exact
	support of each response.  The labels identify requests across
	presentations and impose no restrictions on automorphisms.
	
	\begin{theorem}[A least law, rigidity despite symmetries of the marked law and exact certification]\label{pt:bare}
		For every $m\ge3$ there is a protected structure on $m+1$ requests with the following properties.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Least law.} The permissions are not the fixed sets of any closure on the given carrier. The law is the least law admitting the mark and has global compatibility.
			\item \textup{Rigidity and symmetries of the marked law.} The structure is rigid and has no nontrivial factorization. On forgetting the permissions, the symmetry group of the marked law has order $(m-1)!$. Every presentation has an actual consequence operator admitting all these symmetries.
			\item \textup{Exact certification.} There is a realization in which the mark is an exact test of preservation, the passive alternative fails and a single active alternative suffices.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		Let $S=\{x_1,\ldots,x_m\}$ consist of distinct elements, let $d\notin S$, and put $Q=S\cup\{d\}$. Set $P_j=\{x_1,\ldots,x_j\}$, including $P_0=\nil$. Define
		\[
		\BB=\{\nil,S\}\cup\{\{d\}\cup P_j:0\le j\le m\},\qquad
		\KK=\Pow(S),\qquad M=\{x_m\}.
		\]
		\begin{enumerate}[beginpenalty=10000]
			\item The successful permissions are exactly $\nil,S$. Offering $S$ alone presents $\KK$ and gives a witness for $M$. Among all permissions containing $M$ only $S$ and $Q$ occur. Thus every law admitting $M$ contains $\Pow(S)$ by (A1)--(A2). But the intersection of $S$ and $\{d,x_1\}$ is missing from $\BB$, precluding a closure declaration.
			\item An automorphism fixes $d$ as the only unsuccessful singleton. Among permissions containing $d$ each size occurs once. Hence it fixes each $P_j$ setwise, and fixes each difference $P_j\setminus P_{j-1}$ pointwise. A cut separating two points of $S$ would splice $S$ and $\nil$ to a nonempty proper subset of $S$, which is forbidden. The only remaining nontrivial bipartition separates $d$ from $S$. Splicing $\{d,x_1\}$ with $\nil$ then gives the forbidden $\{x_1\}$. Every nontrivial splitting partition gives a nontrivial cut. This proves irreducibility. Without the permissions every permutation of $S\setminus M$ is possible and these are all symmetries. Every offered support is $\nil$ or $S$, so each such permutation fixes every offered support and commutes with intersections defining the actual operator.
			\item Use one binary test per challenge, with challenges indexed by $Q$, identifying each test with its challenge. All responses are admissible. The passive response has outcome set $\{0\}$ at every challenge. The active response has outcome set $\{1\}$ on $S$ and $\{0\}$ at $d$. Each test accepts just $1$. The supports are exactly $\nil$ and $S$. Require continued success on $C_*=S$ with $H_c(s)=\{1\}$. The only preserving response is the active one. It is also the sole witness of $M$. This last equivalence is relative to the two responses. The single test alone imposes no pointwise implication at an omitted challenge in a different mechanism.\qedhere
		\end{enumerate}
	\end{proof}
	
	\dataheading{Information common to all presenting maps}
	Fix $Q$ and $\KK$.  For each response set $W$ we compare the maps
	$h:W\to\Pow(Q)$ presenting the system.  As in
	Section~\ref{identification}, for a failure $X$ call the revision
	by $X$ \emph{admissible} if $\KK\cup\Pow(X)$ is a law with the
	same permissions.  This retains every successful mark but may
	require new responses.  For finite examples write $ab$ for
	$\{a,b\}$ and similarly for longer lists.
	
	\begin{further}[Encoding set families by failed permissions]\label{th:hidden}
		\textup{The information in all presenting maps.} Put $I=\BB\cap\KK$ for a protection system $(Q,\BB,\KK)$. The permission families with exactly the same presenting maps at $\KK$ are
		\[
		I\cup F,\qquad F\subseteq\Pow(Q)\setminus\KK.
		\]
		For each failed $X$ the revision by $X$ is admissible iff $X\in F$.
		Suppose $Q$ is finite with $r$ failed demands.  If $F$ may be
		any subfamily of the failures, exactly $r$ additional binary
		answers are necessary and sufficient in the worst case to recover
		the labeled declaration from all presenting maps.
		
		Let $T$ be a nonempty set and let $\HH$ range over the families of nonempty subsets of $T$, including the empty family. For distinct new points $m,d$ put $S=T\cup\{m\}$, $Q=S\cup\{d\}$ and $M=\{m\}$. Set
		\[
		\BB_{\HH}=\{\nil,S,\{d\},Q\}
		\cup\{\{d\}\cup E:E\in\HH\},\qquad
		\KK=\Pow(S).
		\]
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Common presentations.} The law $\KK$ is globally compatible and is the least law admitting $M$ for every one of these declarations. They have exactly the same presenting maps, hence the same labeled witnesses and actual consequence operator for each such map.
			\item \textup{Isomorphisms and irreducibility.} Every bijection of underlying sets carrying one family $\HH$ onto another extends uniquely to an isomorphism of the marked structures, and every marked isomorphism arises this way. The marked structure is jointly irreducible iff $\HH\ne\nil$. In this construction this is also precisely when the permissions fail to be closed under intersections.
			\item \textup{Revision tests.} For nonempty $E\subseteq T$, the revision by $\{d\}\cup E$ is admissible iff $E\in\HH$. For $|T|=n$ finite, exactly $2^n-1$ binary answers are necessary and sufficient in the worst case to recover the labeled family.
			\item \textup{Intersection-closed construction.} For every such $T$ there is a second construction, with permissions closed under arbitrary intersections including the empty intersection. Every request succeeds individually and occurs in a minimal failure. For fixed $T$ all these systems again share their law, mark and every presenting map. Each of the two families $\BB,\KK$ separately splits nontrivially, yet their marked structure is jointly irreducible iff $\HH\ne\nil$. The isomorphism correspondence and the optimal binary bound persist.
			\item \textup{Five-request minimum.} Suppose permissions are closed under arbitrary intersections, including the empty intersection, every singleton succeeds and every request occurs in a minimal failure. Among pairs of systems on a common nonempty carrier with the same law and permission families related by a permutation of the carrier, \emph{five} is the least number of requests for which joint irreducibility can differ. At this minimum the systems can share the mark and all presenting maps while differing also in their marked automorphism groups and admissible revisions.
			\item \textup{Indistinguishable marks.} Under these same three conditions, a single protection system can have two marks of size two with identical witnesses in every presentation but nonisomorphic protected structures. On any one system with permissions closed under arbitrary intersections, singleton marks having the same witnesses in every presentation always give isomorphic structures. This implication can fail for arbitrary permissions.
		\end{enumerate}
	\end{further}
	\begin{proof}
		\emph{The information in all presenting maps.} Each offered support succeeds, so belongs to $I$. By (A1)--(A2) the inclusion of $I$ presents $\KK$. Thus $I$ is the union of all presenting images. Conversely $h$ presents $\KK$ iff
		\[
		h[W]\subseteq I,\qquad \dn h[W]=\KK.
		\]
		Thus exactly the permissions outside $\KK$ may vary.  By the
		permission test of Section~\ref{identification} a revision by
		$X$ reads one membership bit of $F$.  The $2^r$ possible families
		require at least $2^r$ leaves in a binary decision tree, and
		the $r$ revisions attain this bound.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Common presentations.} Only $\nil,S$ are successful permissions, and only $S,Q$ are permitted over $M$. Hence $\Pow(S)$ is least by (A1)--(A2), its union $S$ succeeds, and a map presents it precisely when its values lie in $\{\nil,S\}$ and include $S$.
			\item \textup{Isomorphisms and irreducibility.} Every marked isomorphism must match $d$ as the unique failed singleton and $m$ as the marked point. The remaining permissions record exactly the members of $\HH$, proving the isomorphism assertion in both directions.
			
			A cut separating points of $S$ splices $S$ and $\nil$ to a forbidden proper nonempty subset of $S$. The only remaining candidate for a nontrivial split separates $d$ from $S$. For $E\in\HH$ splicing $\{d\}\cup E$ with $\nil$ across this split gives the forbidden $E$, also the missing intersection with $S$. When $\HH=\nil$, both rows split over these two blocks and the four permissions are closed under intersections.
			\item \textup{Revision tests.} The revision test above reads membership of $E$ in $\HH$. The $2^n-1$ bits are independent, giving $2^{2^n-1}$ labeled families and the asserted optimal bound.
			\item \textup{Intersection-closed construction.} Use a new carrier $Q$ consisting of four points $a,b,c,d$ and disjoint pairs $\{x_t,y_t\}$ for $t\in T$, all points distinct. Let $\KK$ consist of all subsets containing none of the pairs
			\[
			ab,\quad bc,\quad cd,\quad \{x_t,y_t\}\quad(t\in T).
			\]
			Put $M=\{a\}\cup\{x_t:t\in T\}$. For each nonempty $E\subseteq T$ define
			\[
			A_E=\{a,b\}\cup\{x_t:t\in E\}\cup\{y_t:t\in T\setminus E\},\qquad
			\BB_{\HH}=\{B\subseteq Q:(\forall E\in\HH)\ [A_E\subseteq B\Rightarrow c\in B]\}.
			\]
			The implications hold in $Q$ and are preserved by arbitrary intersections. Every success avoids $ab$, so it contains no $A_E$ and is permitted. Thus (A2) holds with the demand itself, and $I=\KK$ for every $\HH$. The mark succeeds, since it contains only $a$ from the first four points and only one point from each pair. By the first part of the theorem all these systems have the same presenting maps. The listed pairs are exactly the minimal failures. One mechanism works for all the declarations. At each request $q$ the response indexed by $A\in\KK$ gives the single outcome $1$ if $q\in A$ and $0$ otherwise. All responses are admissible and each test accepts just $1$. Requiring outcome $1$ on $M$ with no condition elsewhere makes the mark exact for preservation.
			
			\emph{Separate splits.} Join two requests when they form a listed pair. The components of this graph are $abcd$ and the pairs $\{x_t,y_t\}$. A demand succeeds iff it contains no listed pair, and each listed pair lies in one component, so the law splits over the components. The permissions split over $\{d\}$ and its complement, because no implication mentions $d$.
			
			\emph{Blocks of a common split.} Each listed pair is a minimal
			failure, so its ends must lie in the same block.  Otherwise its
			traces would all succeed.  Hence every block is a union of components.
			
			\emph{Irreducibility for $\HH\ne\nil$.} Take $E\in\HH$. The sets $A_{E'}$ form an antichain. Indeed, if $t$ belongs to exactly one of $E,E'$, then one of $A_E,A_{E'}$ contains $x_t$ but not $y_t$, and the other contains $y_t$ but not $x_t$. Consequently a proper subset of $A_E$ contains no $A_{E'}$ and is permitted, whereas $A_E$ itself omits $c$ and is forbidden. Now suppose that a common split has at least two blocks. The set $A_E$ contains $a,b$ and one point of each pair $\{x_t,y_t\}$, so it meets every component and hence every block. Its trace on each block is therefore a proper subset of $A_E$ and is permitted. The split of the permissions would make $A_E$ permitted, a contradiction. The argument uses no finiteness of $T$.
			
			\emph{Reducibility for $\HH=\nil$.} Every support is then permitted, so the permissions split over every partition. The law splits over the components, of which there are at least two since $T\ne\nil$.
			
			\emph{Isomorphisms and revisions.} The graph of minimal failures has a unique four-vertex path. Its marked endpoint $a$ fixes the path in order. The remaining pairs are permuted with their $x$-ends distinguished by $M$. Thus the induced bijection $\sigma:T\to T'$ sends the pattern $A_E$ to $A_{\sigma[E]}$. By the antichain property, $A_E\notin\BB_{\HH}$ iff $E\in\HH$. Hence $\sigma$ carries one family onto the other. Conversely each family isomorphism extends uniquely by this rule. The revision by $A_E$ is admissible iff $E\notin\HH$. These complementary bits give the same optimal bound as in \textup{(iii)}.
			\item \textup{Five-request minimum.} Take $Q=\{a,b,c,d,e\}$, $M=\{b\}$ and
			\[
			\KK=\{A\subseteq Q: ab\nsubseteq A,\ bd\nsubseteq A,\ ce\nsubseteq A\},\qquad
			\BB_z=\{A\subseteq Q:ab\subseteq A\Rightarrow z\in A\}\quad(z=d,c).
			\]
			The swap of $c,d$ carries $\BB_d$ onto $\BB_c$ and fixes the mark. Each family is closed under arbitrary intersections and contains $\KK$, giving identical presenting maps. Every request lies in a minimal failure and every singleton succeeds. The closures agree on all successes but send $ab$ to $abd$ and $abc$, respectively.
			
			\begin{center}\normalfont\small
				\begin{tabular}{@{}lll@{}}
					\toprule
					& Rule $ab\Rightarrow d$ & Rule $ab\Rightarrow c$\\\midrule
					Finest permission split & $abd\mid c\mid e$ & $abc\mid d\mid e$\\
					Finest law split & $abd\mid ce$ & $abd\mid ce$\\
					Finest simultaneous split & $abd\mid ce$ & $abcde$\\
					Marked automorphisms & Identity and $(c\,e)$ & Identity only\\
					Revision by $abd$ & Admissible & Inadmissible\\
					\bottomrule
				\end{tabular}
			\end{center}
			
			Indeed the minimal failures force $a,b,d$ together and $c,e$ together. The unique minimal forbidden permission pattern has $a,b$ present and $z$ absent. By \tref{th:patterns} this gives exactly the displayed splits. The failure graph fixes $b$ as its unique vertex of degree two. Its automorphisms can independently interchange the endpoints $a,d$ of the path and the ends $c,e$ of the isolated edge. Preserving the unique minimal forbidden support $ab$ fixes $a$ once $b$ is fixed. The least permitted extension $abz$ of $ab$ then fixes $z$. This gives the displayed groups even without the mark. The failure $abd$ belongs to $\BB_d$ alone, deciding the last row by the revision test.
			
			\emph{Minimality.} We show that on at most four requests two systems satisfying the hypotheses cannot differ in joint irreducibility. Suppose that one of them, with permissions $\BB$ and law $\KK$, has a joint split into at least two blocks.
			
			Each minimal failure lies in one block, since otherwise its
			traces would all succeed.  Each point lies in such a failure
			and singletons succeed.  Thus every block has at least two
			points.  With at most four requests there must be two blocks
			of size two, each itself a minimal failure.
			
			In fact every subset of $Q$ is permitted. Let $\{p,q\}$ be one of the blocks. Since $\{p\}$ succeeds, (A2) gives a permitted success containing $p$. It omits $q$, because $\{p,q\}$ fails, so its trace on the block is $\{p\}$. In the same way some permitted success has trace $\{q\}$. The intersection of these two supports is permitted and has empty trace. The support $Q$ is permitted and has full trace. Thus all four subsets of each block are traces of permissions. As $\BB$ splits over the two blocks, $\BB=\Pow(Q)$.
			
			Finally, the permission family of the second system is isomorphic to $\BB$, so it is also $\Pow(Q)$. The second system has the same law by hypothesis. The two systems therefore coincide, and in particular neither is irreducible.
			
			The requirement that every request occur in a minimal failure matters.
			On $Q=\{a,b,c,d\}$ take $M=\{b\}$ and let the law forbid just the pairs $ab,bc$ and their supersets. The rules $ab\Rightarrow c$ and $ab\Rightarrow d$ give isomorphic permission families by exchanging $c,d$. Both contain the law, yet the finest joint splits are $abc\mid d$ and $abcd$, respectively. Here $d$ lies in no minimal failure.
			
			\item \textup{Indistinguishable marks.} On $Q=\{a,b,c,d\}$ put
			\[
			\KK=\Pow(abc)\cup\Pow(\{d\}),\qquad
			\BB=\{\nil,\{b\},abc,\{d\},Q\},\qquad M_1=ab,\quad M_2=ac .
			\]
			The permissions are closed under arbitrary intersections. Both maximal successes $abc,\{d\}$ are permitted, giving (A2). The minimal failures $ad,bd,cd$ cover $Q$ and every singleton succeeds. In every presentation $h$ the support $abc$ must occur and is the only possible support covering either mark. Hence
			\[
			W_h(M_1)=h^{-1}[\{abc\}]=W_h(M_2).
			\]
			Every automorphism fixes $d$ since $\{d\}$ is the unique maximal singleton success. It then fixes $b$ since $\{b\}$ is the only other singleton permission. No automorphism carries $ab$ to $ac$. The only possible nonidentity symmetry, $(a\,c)$, preserves both families and just the second mark. The respective marked automorphism groups have orders one and two.
			
			Suppose now that $\BB=\Fix\Phi$. If singleton marks $\{u\},\{v\}$ have equal witnesses in every presentation, then $\Phi\{u\}=\Phi\{v\}$ by \tref{markedfoundation}. Hence every permission contains both points or neither. If distinct, their transposition preserves all permissions and fixes every successful permission setwise, so it preserves the law by \tref{lowerlaws} and interchanges the marks.
			
			For arbitrary permissions take $Q=\{a,b,c\}$, $\KK=\Pow(ab)\cup\Pow(\{c\})$ and $\BB=\{\nil,ab,\{c\},ac,Q\}$. Both maximal successes are permitted. Only $ab$ among successful permissions covers either $a$ or $b$, so their singleton marks have identical witnesses in every presentation. The law fixes $c$ and the permission $ac$ distinguishes $a$ from $b$, ruling out an isomorphism.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Scope of the two constructions.}
	In \textup{(i)--(iii)}, taking $\HH$ to be the edge set of a simple graph preserves and reflects its isomorphisms. Taking all nonempty initial segments of a linear order on finite $T$ with $|T|\ge2$ gives \tref{pt:bare}. All the structures in this first construction can use the two responses and the preservation criterion from that proof.
	
	For the smallest instance of \textup{(iv)}, take $T=\{t\}$. With $\HH=\nil$ the two law components $abcd$ and $x_ty_t$ are independent. With $\HH=\{\{t\}\}$ the single implication $\{a,b,x_t\}\Rightarrow c$ joins them in every common split. The revision by $\{a,b,x_t\}$ is admissible only in the first case.
	
	The second construction precludes global compatibility. Since every singleton succeeds, global compatibility would force $Q$ to succeed and hence $\KK=\Pow(Q)$ by (A1). Then $I=\BB$, so the presenting maps would recover every permission.
	
	\dataheading{Laws represented by graphs of incompatible pairs}
	Babin~\cite{Babin} asks whether implications and intersection
	generators specify the same finite closure system.  In
	\tref{th:hidden}\textup{(v)}, intersections of all observed
	supports give the same family for two different declarations.
	
	Omitting the mark in \tref{th:hidden}\textup{(v)} gives two inputs to the enumeration problem of Nourine and Vilmin~\cite[preprint, \S\S\,2 and~4]{NourineVilmin}. On a finite set $Q$ the input consists of implications defining $\BB=\Fix\Phi$ and a simple graph $G$ of inconsistent pairs with at least one edge. The closure is standard, meaning that $\Phi\nil=\nil$ and $\Phi\{x\}\setminus\{x\}\in\BB$ for every $x$. Write $L=\operatorname{Ind}(G)$ for the independent sets, those containing no edge. The authors enumerate $\Max(\BB\cap L)$ and identify these sets as the coatoms (maximal proper members) of $\CC=\BB\cap(L\cup\{Q\})$.
	
	The largest law contained in $L$ is
	\[
	\KK_G=\dn(\BB\cap L)=\{A\subseteq Q:\Phi A\in L\},\qquad
	\BB\cap\KK_G=\BB\cap L.
	\]
	The family $\BB\cap L$ is lower in $\BB$, so \tref{lowerlaws} gives the law and the last equality. By (A2), every law contained in $L$ lies in $\KK_G$. A demand has a closed independent extension iff its least closed extension is independent. Since every independent set extends to a maximal one, $L$ itself is a law iff $\Max(L)\subseteq\BB$. For example, with sole edge $bc$ and rule $ab\Rightarrow c$, the independent set $ab$ fails because its closure contains $bc$.
	
	As $G$ has an edge, $\CC\setminus\{Q\}=\BB\cap\KK_G$ determines all presenting maps by \tref{th:hidden}. In part~\textup{(v)} of that theorem every set avoiding $ab,bd,ce$ satisfies both rules $ab\Rightarrow d$ and $ab\Rightarrow c$. Thus
	\[
	\BB_d\cap\KK=\BB_c\cap\KK=\KK=L,\qquad
	|\KK|=15,\qquad \Max(\KK)=\{acd,ade,bc,be\}.
	\]
	The two inputs give the same $16$ members of $\CC$. Downward closure of the four maxima recovers the law but need not recover the successful permissions. On the same graph, the rule $ac\Rightarrow d$ keeps all four maxima closed yet excludes $ac$ as an exact support.
	
	\emph{Two marks over one standard input.}
	On a fixed system, marks $M,N$ have identical witnesses in every presentation iff
	\[
	\{B\in I:M\subseteq B\}=\{B\in I:N\subseteq B\},\qquad I=\BB\cap\KK.
	\]
	The inclusion of $I$ is a presentation, and every offered support in any presentation belongs to $I$. The closure in \tref{th:hidden}\textup{(vi)} is not standard, since $\Phi\{a\}=abc$ but $bc$ is not closed. To obtain a standard closure on $Q=abcd$, use edges $ad,bd,cd$, marks $ab,ac$ and permissions
	\[
	\BB^+=\{\nil,\{a\},\{b\},\{c\},\{d\},abc,bd,Q\}.
	\]
	All singletons are closed, so the closure is standard. The intersection-closed family contains both maximal independent sets $abc,\{d\}$, so the law remains $\Pow(abc)\cup\Pow(\{d\})$. The only successful permission containing either mark is $abc$. Every system automorphism fixes $d$ by degree and then $b$ by the unique two-point permission $bd$. The swap $(a\,c)$ preserves both families and fixes only the second mark setwise. Thus one input gives nonisomorphic marked structures with identical witnesses and automorphism groups of orders one and two, respectively. For distinct two-point marks this is minimal under the hypotheses of \textup{(v)}. On three points a common witness for distinct two-point marks would make $Q$ successful, precluding minimal failures.
	
	\begin{graphcriterion}
		Fix a finite set $Q$, a closure $\Phi$ with $\BB=\Fix\Phi$ and a law $\KK$ for $\BB$. Allow the edgeless graph. Put
		\[
		\mathcal J=\Min(\BB\setminus\KK),\qquad
		E_*=\{e\subseteq Q:|e|=2,\ e\notin\KK\},\qquad
		P_D=\{e\in E_*:\Phi e=D\}\quad(D\in\mathcal J).
		\]
		Here $\mathcal J$ is the second of the \hyperlink{dual-antichains}{dual antichains} for $\BB$. There exists a graph $G$ on $Q$ with $\KK=\KK_G$ if and only if every minimal failed closed set contains a failed pair. For a graph $G$ with edge set $E(G)$ on $Q$,
		\[
		\KK=\KK_G\quad\Longleftrightarrow\quad
		E(G)\subseteq E_*\quad\text{and}\quad (\forall D\in\mathcal J)\ E(G)\cap P_D\ne\nil.
		\]
	\end{graphcriterion}
	\begin{proof}
		By (A1)--(A2), a pair succeeds iff its closure succeeds. A failed pair in $D\in\mathcal J$ has a failed closed extension inside $D$, namely its closure. Minimality forces that closure to equal $D$. In a representation every edge fails, and each $D$ contains an edge since a closed independent set succeeds. Conversely, the displayed conditions make each success independent. Every failed closed set contains a member of $\mathcal J$ by finiteness, hence an edge. Thus $\BB\cap L=\BB\cap\KK$, giving $\KK_G=\KK$ by \tref{lowerlaws}. In particular one may take all failed pairs as edges whenever a representation exists.
	\end{proof}
	
	Since each pair has a unique closure, the $P_D$ are disjoint. A representing graph chooses a nonempty subset of each $P_D$ and any subset of the remaining failed pairs. With $t=|E_*\setminus\bigcup_{D\in\mathcal J}P_D|$, the number of labeled graphs is $2^t\prod_{D\in\mathcal J}(2^{|P_D|}-1)$.
	
	If arbitrary forbidden subsets are allowed, every finite law is represented by its minimal failed demands. Indeed a demand fails iff it contains one of them. This includes the empty law, for which $\nil$ is forbidden.
	
	In \tref{th:hidden}\textup{(v)} the inputs have the same $\AAc$, while $\mathcal J_d=\{bd,ce\}$ and $\mathcal J_c=\{abc,bd,ce\}$. Indeed $\Phi_d(ab)=abd$ contains the smaller closed failure $bd$, whereas $\Phi_c(ab)=abc$ is minimal among closed failures. Thus $bd,ce$ are forced in both cases and $ab$ is optional only in the first. The respective counts are two and one.
	
	In \cite[preprint, Example~1]{NourineVilmin}, $135$ is a minimal failed demand whose closure $1235$ contains the edge $25$. For $Y$ of \tref{th:distinction}\textup{(iv)}, $abc$ itself is closed and fails although every pair succeeds. No graph on these requests works. The obstruction depends on the carrier. Specializing the construction of \cite[preprint, Lemma~1]{NourineVilmin}, adjoin $u,v$ with sole edge $uv$ and sole rule $abc\Rightarrow uv$. Among subsets of $abc$ only the triple fails, and all eight occur as traces of closed sets.
	
	\emph{Comparison with specified morphisms.}
	The enumeration problem specifies no morphisms. We use Definition~\ref{fw:arrows}, as in \tref{permissionmaps}\textup{(iii)}. When both laws are the full independence families, a permission-preserving map $f$ preserves success iff it reflects edges, that is,
	\[
	\{f(x),f(y)\}\in E(G')\quad\Longrightarrow\quad \{x,y\}\in E(G).
	\]
	For necessity, apply success preservation to each nonedge. For sufficiency, an edge in the image of a set would lift to an edge in the set itself. For marked maps also require $f[M]=M'$.
	
	For general induced laws edge reflection is neither necessary nor sufficient. Delete $ab$ from the graph $G$ of \tref{th:hidden}\textup{(v)} to get $G_0$. With permissions $\BB_d$ the identity from $G_0$ to $G$ fails to reflect $ab$ but the induced systems coincide. Keeping $G_0$ and changing permissions from $\Pow(Q)$ to $\BB_d$, the identity pulls back permissions and reflects edges, yet $ab$ succeeds only in the source since $\Phi_d(ab)$ contains $bd$. Both comparisons allow the mark $\{b\}$.
	
	Consider the full subcategory of finite protection systems induced by standard closures and graphs with at least one edge, and its marked counterpart allowing all successful marks. \emph{Neither has a subterminal object.} Each carrier has at least two points. A minimal nonempty closed set $C$ is a singleton, since for $x\in C$ we have $\Phi\{x\}=C$ and $C\setminus\{x\}$ closed. Thus a singleton succeeds. A constant map to any successful point is an endomorphism distinct from the identity since $\nil,Q$ are closed. This also works for the empty mark and, by choosing the marked point, a singleton mark.
	
	For $|M|\ge2$ take a star with a copy of $M$ as leaves. Permit all subsets, use the independence law and mark the leaves. Two different bijections onto $M$, each extended by sending the center into $M$, give distinct marked arrows since every image lies in $M$.
	
	The categories of all finite protection systems and all finite protected structures each have a subterminal singleton. This proves inequivalence, also under the restrictions of \tref{th:distinction}\textup{(ii)}. If edgeless graphs are admitted, impose those restrictions on both sides. In each graph category the singleton with full permissions and full law, marked in full when applicable, is terminal because $\nil,Q$ are closed in every source. By the same theorem the restricted protection categories have no terminal object.
	
	\leavevmode\hypertarget{common-restrictions}{\emph{Categorical separation under common restrictions.}}
	Now impose the same hypotheses on both sides. Take finite nonempty carriers, standard closures, successful singletons and every point in a minimal failed demand. Allow all nonempty successful marks in the marked case. With the arrows of Definition~\ref{fw:arrows}, \emph{each category is inequivalent to its full subcategory of objects whose law is induced by a graph on the given carrier}. The graph is not part of the object. On both sides every carrier has at least two points, $\nil,Q$ are closed and some demand fails.
	
	An equivalence need not preserve underlying sets, so we recover their sizes from arrows. For an unmarked object $X$, every constant is an endomorphism and a left zero of $\operatorname{End}(X)$. Conversely, if $z\circ h=z$ for every endomorphism $h$, taking $h$ constant shows that $z$ is constant. Counting left zeros therefore recovers the carrier size.
	
	In either marked category the \emph{weakly terminal} objects, those receiving an arrow from every object, are exactly those with singleton marks. Constants give the required arrows, and a singleton cannot map onto a larger mark. Let $P$ have two points, all permissions, just the proper subsets successful and the first point marked. A single edge represents it. For weakly terminal $Y$ we have $|\operatorname{Hom}(P,Y)|=|Q_Y|$, since the first point must go to the marked point and the second can go anywhere.
	
	Each marked category determines $P$ up to isomorphism. It is weakly terminal, has two endomorphisms and has at least two arrows to every weakly terminal object. If $Z$ has these properties, at least one $g:Z\to P$ is nonconstant since only one constant respects the mark. Choose the marked point of $Z$ and a preimage of the second point of $P$. This defines a section $s:P\to Z$ since $P$ permits every support and its only nonempty successes are singletons. Now $s\circ g$ is nonconstant. The identity and the constant to the mark exhaust $\operatorname{End}(Z)$, so $s\circ g=\Id_Z$ and $Z\cong P$.
	
	An equivalence preserves endomorphism monoids, weak terminality and hom-set sizes. It must therefore preserve the number of three-point isomorphism classes, restricted in the marked case to weakly terminal objects, equivalently those with singleton marks. There are finitely many such classes. Graph representability is invariant under relabeling. The full-permission system failing only the triple in \tref{th:distinction}\textup{(iv)} satisfies all common hypotheses yet admits no such graph, also with mark $\{a\}$. Thus the full subcategory has strictly fewer classes in each case.
	
	For the exact counts, the minimal failures covering three points form a triangle of pairs, a two-edge path or the triple alone. In the first two cases the failed pairs give a graph representation. Singleton marks up to isomorphism correspond to orbits of points under the automorphism group. In the triangle all singletons are maximal successes and hence closed. Choosing zero to three closed pairs gives four classes with $1+2+2+1=6$ orbits of points in total.
	
	For the path $a,b,c$ the maximal successes $ac,\{b\}$ are closed. For each endpoint $\BB$ may contain both its singleton and its incident pair, the singleton alone, or neither. The pair alone is impossible by intersection with $ac$. Standardness excludes omitting both endpoint singletons, since then $\Phi\{a\}=ac$ with $\{c\}$ missing. All other choices are intersection-closed and standard. Up to reversal five choices remain. Two admit reversal and give two orbits each. The other three give three orbits each, hence $13$ singleton-marked classes in total. For the triple alone all pairs are maximal successes, forcing full permissions by intersection and the presence of $Q$. Thus
	\[
	\begin{array}{lcc}
		\text{Three-point isomorphism classes}&\text{All systems}&\text{Graph representable}\\
		\hline
		\text{Unmarked}&4+5+1=10&4+5=9\\
		\text{With a singleton mark}&6+13+1=20&6+13=19
	\end{array}
	\]
	
	\dataheading{Rules for permissions and success}
	\hypertarget{implication-models}{\emph{Implications and forbidden premises.}}
	For Hirai and Nakashima~\cite[preprint, \S\,4.1, p.~16]{HiraiNakashima}, a proper implication $U\to V$ requires any model containing $U$ to contain $V\ne\nil$. An improper implication $U\to\nil$, written here $U\to\bot$, forbids models containing $U$. We need no modularity assumption.
	
	On finite $Q$ with $\BB=\Fix\Phi$ take all proper rules $U\to\{q\}$ for $q\in\Phi U\setminus U$ and all prohibitions $D\to\bot$ for $D\in\mathcal J=\Min(\BB\setminus\KK)$. Denote the two collections by $\Sigma^+$ and $\Sigma^-$, respectively. Then
	\[
	\operatorname{Mod}(\Sigma^+)=\BB,\qquad
	\operatorname{Mod}(\Sigma^+\cup\Sigma^-)=I=\BB\cap\KK,\qquad
	\KK=\dn_{\Pow(Q)}I .
	\]
	Indeed a model $B$ of the proper rules contains $\Phi B$ by taking $U=B$, and every closed set satisfies them by monotonicity. A closed set fails iff it contains some $D\in\mathcal J$. The last equality follows from \tref{lowerlaws}.
	
	Conversely, the models of any family of proper rules are closed under intersections and include $Q$. Prohibitions select a lower set of these models and hence a unique law by \tref{lowerlaws}. Forbidding $\nil$ gives the empty law. Two rule sets on $Q$ therefore give the same system iff \emph{both} model families agree. Any subset of a joint model can serve as a mark.
	
	In \tref{th:hidden}\textup{(v)}, forbid $ab,bd,ce$. Adding either $ab\to d$ or $ab\to c$ leaves the joint models and hence all presenting maps unchanged. Yet $abd$ is permitted only in the first system and $abc$ only in the second. The identity is therefore a morphism in neither direction. By Definition~\ref{fw:arrows} and \tref{permissionmaps}\textup{(iii)}, $f$ is a morphism iff $f^{-1}[T]\in\BB$ for every $T\in\BB'$ and each $B\in I$ has $f[B]\subseteq T$ for some $T\in I'$. For marks add $f[M]=M'$. This is the success-preserving convention of \sref{sec:morphisms}.  The extended map of \pref{pt:flag} tests preservation of failure.
	
	In \tref{th:hidden}\textup{(v)} the two systems share their maximal successes but differ in their minimal failed permissions $\mathcal J$. We now require both labeled antichains to agree.
	
	\begin{sixminimum}
		Let $\BB,\BB'$ be permission families on the same finite nonempty set $Q$, closed under arbitrary intersections including the empty intersection. Suppose a permutation of $Q$ carries $\BB$ onto $\BB'$. Assume that the two systems have the same law $\KK$ and the same presenting maps, that every singleton succeeds and that every request belongs to a minimal failure. The law fixes $\AAc=\Max\KK$. Require also that $\mathcal J$ agree as a family of subsets of $Q$, even though the ambient \hyperlink{dual-antichains}{permission posets} may differ. Under these conditions, six requests are necessary and sufficient for the systems to differ in joint irreducibility.
	\end{sixminimum}
	\begin{proof}
		Take $Q=abcdef$, $M=\{b\}$ and let $\KK$ be the independence family of the path $a,b,c,d$ and the disjoint edge $ef$. Each singleton succeeds and the four minimal failures cover $Q$. Let $\BB_z$ consist of the models of $abc\Rightarrow z$ for $z=d,e$. The swap $(d\,e)$ carries $\BB_d$ onto $\BB_e$ and fixes $M$. Both closures are standard. Every success avoids $ab$ and every pair is permitted, so
		\[
		I_d=I_e=\KK,\qquad \mathcal J_d=\mathcal J_e=\{ab,bc,cd,ef\}.
		\]
		All presenting maps agree. No edge can cross a law split, leaving only the cut $abcd\mid ef$. The first rule respects this split. For the second, splicing the $abcd$ trace of $abce$ with the $ef$ trace of $\nil$ would admit $abc$. Thus only the second system is jointly irreducible. Any marked automorphism preserves the failure graph and fixes $b$, hence fixes the path pointwise. The swap $(e\,f)$ respects the first rule but moves the closure $abce$ of $abc$ in the second system. The marked groups have orders two and one. Revision by $abcd$ is admissible only for $\BB_d$.
		
		For necessity, \tref{th:hidden}\textup{(v)} excludes four or fewer requests. Suppose that two systems on five requests satisfy the hypotheses and that the first has a nontrivial joint split. We show that $\BB=\BB'$, or else $\mathcal J$ differs.
		
		\emph{Step 1. A test on three points.} As in the proof of \tref{th:hidden}\textup{(v)}, each block has at least two points, so the blocks are a three-point set $R$ and a two-point set. The two-point block is a minimal failure, and all four of its subsets are traces of permissions. Since $\BB$ splits, $X\in\BB$ iff $X\cap R$ is the trace on $R$ of a permission. Applying this to $X\cap R$ in place of $X$ gives
		\[
		X\in\BB\iff X\cap R\in\BB\qquad(X\subseteq Q).
		\]
		Let the permutation carry $\BB$ onto $\BB'$ and put $R'$ for the image of $R$. Then $X\in\BB'$ iff $X\cap R'\in\BB'$.
		
		\emph{Step 2. Agreement on small sets.} The two permission families agree on sets of size at most two. The presenting maps determine $I$ and hence settle all successful sets, which include $\nil$ and the singletons. A failed pair is permitted iff it belongs to $\mathcal J$, since all its proper subsets succeed, and $\mathcal J$ is common to both systems.
		
		\emph{Step 3. Reduction to the intersection.} Put $H=R\cap R'$. A proper subset $U$ of $R$ has at most two points, and so does $U\cap H$. Steps 1 and 2 give, for $U\subsetneq R$,
		\[
		U\in\BB\iff U\in\BB'\iff U\cap H\in\BB'\iff U\cap H\in\BB .
		\]
		The middle equivalence is the test for $\BB'$, since $U\cap R'=U\cap H$. Interchanging the families gives the corresponding test on proper subsets of $R'$. Since $Q$ is permitted in both, Step 1 gives $R\in\BB$ and $R'\in\BB'$.
		
		\emph{Step 4. A permitted intersection.} If $R=R'$ then
		$H=R$ is permitted in both families.  Otherwise $|H|\le2$,
		so Step 2 settles membership in both at once.  If both
		permit $H$, Step 3 extends to $U=R$ and its counterpart to
		$U=R'$.  Step 1 then reduces both tests to $X\cap H$.  They
		agree there by Step 2 on proper subsets of $H$ and by hypothesis
		on $H$ itself.  Thus $\BB=\BB'$.
		
		\emph{Step 5. The case where $H$ is missing.} Now $R\ne R'$ and $H$ belongs to neither family. If $H\subseteq U\subsetneq R$, then $U\cap H=H\notin\BB$, so $U\notin\BB$ by Step 3. As $R\in\BB$, the least permitted extension of $H$ in the first system is $\Phi H=R$. A minimal failure through a point of $R$ lies in $R$, so $R$ fails. By (P2), $H$ fails. Since $\nil$ and the singletons succeed, $|H|=2$.
		
		Let $r$ be the third point of $R'$. It lies outside $R$, hence in the other block of the first system. For $p\in H$ the pair $\{p,r\}$ meets both blocks in singletons, which succeed, so $\{p,r\}$ succeeds by the law split. Thus $H$ is the only failed proper subset of $R'$. The set $R'$ itself fails by (A1), since it contains $H$. As $R'\in\BB'$ and $H\notin\BB'$, the set $R'$ is a minimal failed permission of the second system. On the other hand $R'\cap R=H\notin\BB$, so $R'\notin\BB$ by Step 1. Thus $R'$ is a minimal failed permission of the second system only, contradicting equality of $\mathcal J$.
	\end{proof}
	
	\leavevmode\hypertarget{four-requests}{\emph{Removing one failed permission.}}
	The five- and six-request examples both admit the \hyperlink{pair-maps}{description by closure and consistency pairs}. We now keep the presenting maps fixed and ask whether they determine the existence of such a description. On a finite nonempty $Q$, require that $\nil,Q$ and all singletons be permitted, every singleton succeed and each request belong to a minimal failure. Then \emph{four requests are necessary and sufficient for two systems to share their law and all presenting maps while only one comes from a pair}.
	
	On at most three requests, two incomparable permissions intersect in at most one point. Thus binary intersections are permitted and, by finiteness and permission of $Q$, so are arbitrary intersections. Every such system therefore comes from a pair.
	
	Take $Q=abcd$, $M=ac$ and
	\[
	\KK=\{A\subseteq Q:ab\nsubseteq A,\ cd\nsubseteq A\},\qquad
	\BB_+=\Pow(Q),\qquad \BB_-=\Pow(Q)\setminus\{ab\}.
	\]
	The minimal failures $ab,cd$ cover $Q$. The law is lower and every success is permitted on both sides. Thus (A1)--(A2) hold and $I_+=I_-=\KK$. By \tref{th:hidden} all presenting maps agree. Their images must contain $ac,ad,bc,bd$ and can include any of the other five successes, giving $32$ images. The witnesses of $M$ are precisely the responses offering $ac$.
	
	\begin{center}\small
		\begin{tabular}{@{}lll@{}}
			\toprule
			& $\BB_+$ & $\BB_-$\\\midrule
			Fixed sets of a closure & Yes, identity closure & No\\
			Finest simultaneous split & $ab\mid cd$ & $abcd$\\
			Order of the automorphism group & $8$ & $4$\\
			Order with mark $ac$ & $2$ & $1$\\
			Revision by $ab$ & Admissible & Inadmissible\\
			\bottomrule
		\end{tabular}
	\end{center}
	
	Indeed $abc,abd\in\BB_-$ but their intersection $ab$ is missing. No relabeling can restore intersection closure. The two minimal failures force the only possible nontrivial law split $ab\mid cd$. It works for $\BB_+$. For $\BB_-$, splicing the $ab$ trace of $abc$ with the $cd$ trace of $\nil$ would admit $ab$.
	
	The law allows independent swaps within the two pairs and interchange of the pairs. Deleting $ab$ forces both pairs to be fixed setwise. Preserving $ac$ leaves just the identity and $(a\,c)(b\,d)$ in the first system and only the identity in the second. Revision tests permission of $ab$ by \tref{th:hidden}. The identity is a marked arrow from the first system to the second. In reverse it fails to pull back $ab$.
	
	More generally, for a normalized law on a finite nonempty carrier, some closure reproduces all presenting maps iff $I$ is closed under nonempty intersections, by the consistency criterion~\ref{lawdata} and \tref{th:hidden}. One may then take $I\cup\{Q\}$ as permissions. Here the test succeeds for $\BB_-$ because $\BB_+$ reproduces all its presentations. It does not reproduce the declaration. The two permission families have different sizes, whereas the minima of five and six require isomorphic intersection-closed families.
	
	\dataheading{Systems represented by closure and consistency pairs}
	\hypertarget{pair-separation}{\emph{Categorical separation.}}
	On both sides take finite nonempty carriers and impose the hypotheses of the \hyperlink{four-requests}{four-request example}. Thus $\nil,Q$ and all singletons are permitted, every singleton succeeds and every point belongs to a minimal failure. Allow all nonempty successful marks in the marked case. With Definition~\ref{fw:arrows} and the \hyperlink{pair-maps}{maps of pairs}, \emph{each protection category is inequivalent to its full subcategory arising from pairs}.
	
	The objects arising from pairs are exactly those with intersection-closed permissions. To apply the \hyperlink{common-restrictions}{carrier-size argument for the graph comparison}, note that every carrier has at least two points. Constants preserve permissions since $\nil,Q$ are permitted, and preserve success since every singleton succeeds. The two-point object $P$ has full permissions and hence arises from a pair. The same characterization of $P$ and of weakly terminal objects applies. An equivalence therefore preserves the size of every unmarked carrier, by counting left zeros, and of every weakly terminal marked carrier $Q_Y$, by counting arrows $P\to Y$.
	
	Compare the finite numbers of four-point isomorphism classes, restricting to singleton marks in the marked case. Full inclusion preserves distinct classes. The system with $\BB_-$ above supplies a missing unmarked class, and choosing $\{a\}$ as its mark supplies a missing marked class.
	
	For an explicit count let $R$ consist of the pairs and triples on four points. The full set fails since minimal failures cover it. For a permutation $\sigma$, write $T=\KK\cap R$ and $S=\BB\cap R$. To count fixed systems take unions of $\sigma$-orbits for $T,S$. Retain lower $T$ in $R$ for which the minimal members of $(R\setminus T)\cup\{Q\}$ cover $Q$. Require $\Max T\subseteq S$, exactly (A2) since all singletons are permitted. For the last row require also that the intersection of any two distinct triples in $S$ belong to $S$. These are the only additional intersections to test.
	
	\begin{center}\small
		\begin{tabular}{@{}lrrrrr@{}}
			\toprule
			Cycle type on four requests & $1^4$ & $2\,1^2$ & $2^2$ & $3\,1$ & $4$\\\midrule
			Permutations & $1$ & $6$ & $3$ & $8$ & $6$\\
			Fixed laws & $87$ & $23$ & $19$ & $6$ & $5$\\
			Fixed systems & $15\,824$ & $872$ & $372$ & $44$ & $22$\\
			Fixed systems from pairs & $8\,736$ & $510$ & $216$ & $30$ & $14$\\
			\bottomrule
		\end{tabular}
	\end{center}
	For each retained $T$, choose any union of triple orbits containing the maximal triples of $T$. Each pair orbit is free unless forced by $\Max T$ or by the intersection test when imposed. Summing $2^k$ for $k$ free pair orbits gives the two system rows. By orbit--stabilizer, each orbit of systems contributes $24$ to the sum of fixed counts over all permutations. Averaging over the $24$ permutations gives $944$ and $532$ unmarked classes. Weighting each fixed-system count first by the number of fixed points, respectively $4,2,0,1,0$, gives $3\,088$ and $1\,721$ singleton-marked classes. These last counts distinguish the categories allowing all nonempty marks.
	
	\leavevmode\hypertarget{full-rules}{\emph{Permissions under all the rules.}}
	In the pairs of \sref{appA}, only monotonic rules contribute to the closure. Marek, Nerode and Remmel~\cite[\S\S~3--4]{MarekNerodeRemmel} also consider deductive closure under all the rules. For this comparison a rule system represents $(Q,\BB,\KK)$ if it uses the same $Q$, its deductively closed sets are exactly $\BB$ and $\KK$ is a consistency property as in \sref{appA}, a normalized lower family closed under directed unions and monotonic consequences. We keep any mark separately. Write $V+q=V\cup\{q\}$. A rule $P:D/q$ has premises $P$, constraints $D$ and conclusion $q$. A set $V$ violates the rule exactly when
	\[
	P\subseteq V,\qquad V\cap D=\nil,\qquad q\notin V .
	\]
	It is deductively closed if it violates no rule. The monotonic rules have $D=\nil$. For forward-chaining normality (FC-normality), each rule with $D\ne\nil$ must satisfy
	\[
	V+q\in\KK,\qquad V+q+r\notin\KK\quad(r\in D)
	\]
	whenever $V\in\KK$ is closed under the monotonic rules and violates this rule. In the \hyperlink{four-requests}{four-request example} the single rule $ab:\{d\}/c$ excludes exactly $ab$. It is FC-normal since $ab$ fails. Thus even $\BB_-$ has this representation.
	
	\emph{Without FC-normality every normalized protection system on finite nonempty $Q$ permitting $Q$ has such a representation.} For each missing permission $X$ choose $q\notin X$ and use $P=X$, $D=Q\setminus(X+q)$. Only $X$ violates this rule. By (A2) each success lies in a successful permission, which satisfies every monotonic rule. Thus the monotonic closure of the original success lies in that permission and succeeds by (A1). This proves the consistency property since $\KK$ is normalized and directed unions are automatic on finite $Q$.
	
	Consistency alone need not imply (A2). On $ab$ take $\KK=\{\nil\}$ and the rule $\nil:\{b\}/a$. The only consistent set violates the rule. In a finite FC-normal system every maximal consistent set is deductively closed. Monotonic closure preserves consistency, and violating a rule with constraints would allow a consistent enlargement. Extending each consistent set to a maximal one gives (A2).
	
	\begin{fccriterion}
		Fix a normalized protection system on finite nonempty $Q$ with $Q\in\BB$. Let $\CC$ consist of all intersections of permissions. For each $A\in(\CC\cap\KK)\setminus\BB$ seek a $q\notin A$ with $A+q\in\KK$. For each candidate put
		\[
		D_q=\{r\in Q\setminus(A+q):A+q+r\notin\KK\}.
		\]
		Require every permission containing $A$ and omitting $q$ to meet $D_q$. Also require $V+q\in\KK$ whenever $V\in\CC\cap\KK$ violates $A:D_q/q$. An FC-normal representation exists if and only if every such $A$ admits a candidate satisfying both tests.
	\end{fccriterion}
	\begin{proof}
		Every member of $\CC$ satisfies the monotonic rules of any representation. Since $A$ is forbidden, it violates some rule $P:D/q$, necessarily with constraints. FC-normality at $A$ gives $A+q\in\KK$ and $A+q+r\notin\KK$ for $r\in D$. Thus $q\notin D$ and, since $A\cap D=\nil$, we have $D\subseteq D_q$. Since $P\subseteq A$, every violation of $A:D_q/q$ violates the original rule. Thus no permission violates the new rule, and FC-normality of the original rule gives the second test.
		
		Conversely take all monotonic implications valid in $\BB$. Their closed sets are $\CC$ and their closure preserves success by (A2). Add the selected rules $A:D_q/q$. Each respects $\BB$ and has a constraint, since some permission above $A$ omits $q$ by $A\in\CC$. The second test gives $V+q\in\KK$, and $V+q+r$ fails by (A1) since $A+q+r$ fails. For each remaining failure in $\CC\setminus\BB$ use the rule excluding it alone. Such a failure omits at least two points, since a set missing just one has only $Q$ as a strict superset. Hence the rule has a constraint. Its FC test is vacuous. These rules exclude precisely the missing permissions.
	\end{proof}
	
	\leavevmode\hypertarget{fc-minimum}{\emph{Five requests for separation at fixed evidence.}}
	Impose the \hyperlink{pair-separation}{same restrictions as in the comparison with pairs}. Let $Q$ be finite and nonempty, permit $\nil$, $Q$ and all singletons, and require every singleton to succeed and every request to lie in a minimal failure. Under these hypotheses, \emph{five is the smallest number of requests on which a protection system can lack an FC-normal representation}. On at most four points use the rule excluding each missing $X$ alone. For failures the FC test is vacuous. If $X$ succeeds, (A2) gives a strictly larger successful permission. Since $|X|\ge2$ and $Q$ fails, $X$ is a pair on four points. Choose $q$ in that extension outside $X$. Then $X+q$ succeeds and adding the remaining point gives $Q$.
	
	On $Q=abcde$ mark $\{a\}$ and put
	\[
	\KK=\{A\subseteq Q:abde\nsubseteq A,\ cde\nsubseteq A\},\quad
	\BB_0=\{B\subseteq Q:ab\subseteq B\Rightarrow c\in B\},\quad
	\BB_1=\BB_0\cup\{abde\}.
	\]
	The minimal failures cover $Q$. Closing a success under $ab\to c$ cannot create $cde$, for then the input would already contain $abde$. Nor can adding $c$ create $abde$. This proves (A2) for $\BB_0$, represented by a monotonic rule. Adding the failed permission $abde$ leaves all presenting maps unchanged by \tref{th:hidden} but makes revision by $abde$ admissible.
	
	In any representation of $\BB_1$, the intersection $ab$ of the permissions $abc$ and $abde$ satisfies the monotonic rules. It succeeds but violates some rule with constraints. The premises of that rule lie in $ab$ and its conclusion lies outside $ab$. If the conclusion is $c$, the permission $abde$ forces a constraint $d$ or $e$. If the conclusion is $d$ or $e$, the permission $abc$ forces the constraint $c$. In every case FC-normality would make $abcd$ or $abce$ fail, yet both succeed.
	
	We identify rule systems that induce the same permissions and law. For marked structures we also require the same mark. With the arrows of Definition~\ref{fw:arrows}, each of the two protection categories under these restrictions is therefore inequivalent to its full subcategory of objects admitting FC-normal representations. The \hyperlink{common-restrictions}{carrier-size argument} applies unchanged since the two-point object $P$ belongs to both marked categories. The missing five-point class, also with singleton mark, gives strict inequality of the finite counts.
	
	\section{Extension and transfer of protection claims}
	\label{sec:revision}
	
	Recovering a protection system from all its presentations requires
	identifying the permissions outside its law.  Given only the law,
	we may also have to test which of its members are permitted exact
	supports.  We count the tests needed for recovery, then examine
	what a morphism of protected structures preserves and what further
	data transport witnesses and guarantees about outcomes.
	
	\subsection{Recovering arbitrary permissions by changing the law}
	\label{pt:recoversec}
	
	Fix a system $(Q,\BB,\KK)$.  Write $\operatorname{Adm}_{\BB}(J)$
	if some map into $\BB$ presents $J$, with no restriction on the
	response set.  For $X\subseteq Q$ consider
	\[
	K_X^-=\KK\cap\Pow(X),\qquad K_X^+=\KK\cup\Pow(X).
	\]
	Restriction retains only successes contained in $X$ and can
	discard a mark.  Enlargement retains every success and adds
	every subset of $X$.
	
	\begin{theorem}[Recovery of permissions, isomorphism and optimal binary cost]\label{pt:recovery}
		Keep the permissions fixed in both experiments.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Recovery.} Then
			\[
			X\in\BB\quad\Longleftrightarrow\quad
			\begin{cases}
				\operatorname{Adm}_{\BB}(K_X^-),&X\in\KK,\\
				\operatorname{Adm}_{\BB}(K_X^+),&X\notin\KK .
			\end{cases}
			\]
			\item \textup{Isomorphism.} Thus a bijection of request sets is an isomorphism of protected structures if and only if it transports the mark, the verdicts and these experimental answers.
			\item \textup{Binary cost.} For finite $Q$ and known $\KK$, with no further restrictions on permissions, the optimal worst-case number of binary answers required to identify $\BB$ exactly is
			\[
			2^{|Q|}-|\Max(\KK)|.
			\]
			This bound allows adaptive binary questions of arbitrary form.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item In the indicated case $X$ is maximal in the revised
			family, so (A2) forces $X\in\BB$.  Conversely, if $X$ is
			permitted, offer it alone for $K_X^-=\Pow(X)$ when $X$
			succeeds, or alongside the original supports for $K_X^+$
			when $X$ fails.
			\item The isomorphism assertion follows by recovery in one direction and by transporting presentations along the bijection in the other.
			\item On a finite carrier every success is below a maximal one. Consequently the only mandatory permissions are the maximal successes, and all other membership bits are freely and independently specifiable. This includes the empty law. Write $m=2^{|Q|}-|\Max(\KK)|$. The $2^m$ possibilities require at least $2^m$ distinct terminal transcripts in an exact binary decision tree, so its worst-case depth is at least $m$. One indicated test for each optional bit suffices.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{example}[Both types of experiment matter]\label{pt:bothrevisions}
		With $Q=\{a,b\}$, full law and mark $\{a\}$, the permissions $\{Q\}$ and $\Pow(Q)$ agree on all enlargements. Restriction to $\{a\}$ separates them. With the same carrier and mark and law $\Pow(\{a\})$, take $\BB=\Pow(\{a\})$ and $\BB'=\BB\cup\{Q\}$. Every restriction is admissible for both. Enlargement by $Q$ separates them.
	\end{example}
	
	Knowing all presenting maps saves $|\KK|-|\Max(\KK)|$ binary
	answers on finite $Q$.  These are exactly the nonmaximal successes
	whose permission status the maps reveal (\tref{th:hidden}).
	If every experiment must retain a fixed mark, \tref{pt:markedlaws}
	describes the ambiguity even with access to every law admitting it.
	
	\lead{Admission of an additional response.}
	Consider adding a response of proposed support $X$.  Admissibility
	of the resulting law is a question about permissions.  Whether
	a prescribed mechanism can supply that response is a separate
	question.  On a consequence signature the permission test is
	a fixed-set test.
	
	\begin{translationcor}[Extension of a law and identification by binary tests]\label{extendtest}
		Let $\KK$ be a law for a closure $D$ on $\Pow(S)$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Extension.} For $X\subseteq S$ with $X\notin\KK$ put $\KK_X=\KK\cup\Pow(X)$. Then
			\[
			\KK_X\text{ is a law for }D\quad\Longleftrightarrow\quad D(X)=X .
			\]
			Consequently the values of $D$ on successes and these yes-or-no answers on failures determine $D$.
			\item \textup{Identification.} For the identification problem, let $\mathcal F$ be a nonempty family of closures on $\Pow(S)$ with least member $H$. Assume that $\KK$ is a law for every member, that the members agree on successes and that every closure $V$ with $H\le V\le D$ for some $D\in\mathcal F$ belongs to $\mathcal F$. Set
			\[
			\OO=\Fix H\ \setminus\!\!\bigcap_{D\in\mathcal F}\Fix D .
			\]
			A family of failed inputs chosen in advance distinguishes all members of $\mathcal F$ by the tests above iff it includes every member of $\OO$. In particular, for finite $S$ the minimum number of tests fixed in advance is $|\OO|$.
		\end{enumerate}
	\end{translationcor}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Apply \tref{pt:recovery}\textup{(i)} with $\BB=\Fix D$.
			The known values on successes and the extension tests on
			failures identify all fixed sets.  Their intersections
			recover $D$ by \pref{moore}.
			\item For the family assertion, $\Fix D\subseteq\Fix H$ for all $D\in\mathcal F$. The sets in $\OO$ are precisely those whose fixed status varies. They all fail, since the declared consequences on successes agree. Testing them suffices.
			
			For necessity take $X\in\OO$ and choose $D\in\mathcal F$ with $D(X)\ne X$. Put $\BB=\Fix D$ and form
			\[
			\BB_+=\BB\cup\{X\cap Y:Y\in\BB\},\qquad
			\BB_-=\BB_+\setminus\{X\}.
			\]
			Here $X=X\cap S$ belongs to $\BB_+$. This family is closed under arbitrary intersections. Indeed, a member outside $\BB$ has the canonical form $Z=X\cap D(Z)$, since $Z=X\cap Y$ with $Y$ fixed implies $Z\subseteq D(Z)\subseteq Y$. An intersection involving such a member is therefore $X$ intersected with an intersection of fixed sets. The empty intersection is $S\in\BB$. Removing $X$ preserves intersection closure. An intersection equal to $X$ could use only supersets of $X$, and every such member of $\BB_-$ lies in $\BB$, which excludes $X$.
			
			Both families contain $\Fix D$ and are contained in $\Fix H$, as $H$ fixes $X$. By reversal of fixed-set order their closures lie between $H$ and $D$, hence in $\mathcal F$. They differ in fixed status only at $X$. No test family omitting $X$ distinguishes these two closures. \qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Information returned by a single experiment.}
	Each experiment starts from the same law and returns one bit about a proposed enlargement. A full closure reply can carry more information. If $X$ already succeeds, the enlargement leaves the law unchanged even when $D(X)\ne X$. In that case a response with exact support $X$ would violate Definition~\ref{realizedsystem}, despite the positive verdict on the enlarged law.
	
	The requirement to include intermediate closures matters. On $S=\{s,a,b\}$ take $\KK=\Pow(\{s\})$ and retain only the identity and the rule fixing successes and sending every failure to $S$. They differ in fixed status at all five proper failures, but any one of those tests distinguishes the two rules.
	
	\subsection{Translating verdicts and designated witnesses}
	
	Let $f:Q\to Q'$ translate requests.  It \emph{preserves} success
	if every successful $A$ has successful image $f[A]$, and
	\emph{reflects} success if the converse holds.  The two tests
	together give exactness on verdicts.  A system morphism must
	also pull back every target permission, including those absent
	from a presentation.  A marked morphism further requires
	$f[M]=M'$ (Definition~\ref{fw:arrows}).
	
	\begin{theorem}[Preservation of success, reflection and agreement on consequences]\label{faithful}
		Consider presentations $h:W\to\Pow(Q)$ and $h':W'\to\Pow(Q')$, and a function $f:Q\to Q'$. Put $\widehat h(w')=f^{-1}[h'(w')]$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Preservation.} Every success $A$ for $h$ translates to a success $f[A]$ for $h'$ iff for each $w$ some $w'$ satisfies $h(w)\subseteq\widehat h(w')$.
			\item \textup{Reflection with preservation.} Success is also reflected, so that $A\in\KK_h$ iff $f[A]\in\KK_{h'}$ for every $A$, exactly when each support of either $h$ or $\widehat h$ is contained in a support of the other.
			\item \textup{Agreement on consequences.} For signatures
			$(Q,\Phi)$ and $(Q',\Phi')$, the equivalence
			$q\in\Phi A\Longleftrightarrow f(q)\in\Phi'(f[A])$
			holds for every $q\in Q$ and $A\subseteq Q$ iff
			\begin{equation}\label{consequal}
				\Phi A=f^{-1}[\Phi' f[A]]\qquad(A\subseteq Q).
			\end{equation}
			The translated demand is $f[M]$.  For a successful $M$ it
			can serve as a target mark under \textup{(i)}.  Agreement on consequences
			alone does not imply its success.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		The target witnesses of $f[A]$ are exactly the $\widehat h$-witnesses of $A$.
		\begin{enumerate}[beginpenalty=10000]
			\item Test $A=h(w)$ for necessity. Conversely any $A\subseteq h(w)$ is covered by the same support of $\widehat h$ that contains $h(w)$.
			\item Apply \cref{down} with identity consequences to $h$ and $\widehat h$.
			\item For each $A$, the requests whose translations belong to
			$\Phi'(f[A])$ form $f^{-1}[\Phi'(f[A])]$.  Equality with
			$\Phi A$ is precisely conservative translation
			\cite[Definition~2.2]{Feitosa}.  For the last distinction,
			take the identity on $Q=\{a\}$ with identity consequences
			on both sides.  Offer $Q$ alone in the source and $\nil$
			alone in the target.  Equation~\eqref{consequal} holds, yet
			$M=Q$ succeeds only in the source.\qedhere
		\end{enumerate}
	\end{proof}
	
	\phantomsection\label{mapguide}\lead{Transporting a deployed response.}
	A successful image demand need not specify a response.  For an exact coverage map $a:W\to W'$ over $f$, the witness identity in \tref{fw:canonical} shows that surjectivity of $a$ suffices for reflection of success. The identity holds for arbitrary support maps by taking all supports as permitted on both sides. Without surjectivity, reflection can fail even on one request. Take the identity request map and identity consequences. Map the sole source response, with empty support, to a target response with empty support. A second target response covering the request makes it succeed only in the target.
	
	\lead{Three instances of a common commitment.}
	Let $A$ be a set of challenges and $E_c$ the embeddings respecting
	the prescribed names at $c$, all drawn from a common class of
	embeddings.  For a set $D$ of challenge--time pairs let $F_{c,t}$
	consist of the admissible policies with nonempty outcomes at $c$
	whose every trajectory passes the test at time $t$.  Require
	each policy to make the same decision on histories indistinguishable
	at the time of action.  Finally, for presentations $h_i$ on
	$W_i$ and local demands $M_i$, let $R\subseteq W_1\times W_2$
	specify the admissible pairs.  The three witness sets are
	\[
	\bigcap_{c\in A}E_c,\qquad
	\bigcap_{(c,t)\in D}F_{c,t},\qquad
	R\cap\bigl(W_{h_1}(M_1)\times W_{h_2}(M_2)\bigr).
	\]
	The first demands one embedding and the second one policy.
	In the third, two separate witnesses may fail to form an
	admissible pair.  Any additional test on joint outcomes
	must be checked on that pair.
	
	\lead{Translating a mark or its consequences.}
	By \tref{markedfoundation}, a successful mark $M$ and its closure $\Phi M$ have the same witnesses. A marked morphism in Definition~\ref{signaturemap} must map the designated mark onto the target mark. We compare translating the closure with closing the translated mark.
	
	\begin{marktransport}[Transport of generated marks]\label{generatedtransport}
		Let $f:(Q,\Phi,\KK)\to(Q',\Phi',\KK')$ be a morphism of protection systems. For every $M\in\KK$,
		\[
		\Phi'(f[\Phi M])=\Phi'(f[M]).
		\]
		The following two conditions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Transport of generated marks.} $f[\Phi M]=\Phi'(f[M])$ for every $M\in\KK$.
			\item \textup{Closed images of successful closed sets.} $f[B]$ is $\Phi'$-closed for every $B\in\KK\cap\Fix\Phi$.
		\end{enumerate}
		Under the exact consequence condition \eqref{consequal}, equality in (i) for a given successful $M$ holds precisely when $\Phi'(f[M])\subseteq f[Q]$.
	\end{marktransport}
	\begin{proof}
		Extensivity followed by preservation of consequences gives
		\[
		f[M]\subseteq f[\Phi M]\subseteq\Phi'(f[M]).
		\]
		Apply $\Phi'$ to this chain and use idempotence. Both inner demands $f[M]$ and $f[\Phi M]$ succeed by (P2) in the source and preservation of success. Hence the displayed equality of closures identifies their witnesses in every target presentation.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] Assume (i) and take $M=B$ successful and closed. Then $f[B]=f[\Phi B]=\Phi'(f[B])$, proving (ii).
			\item[\textup{(ii)$\Rightarrow$(i)}] Conversely, $\Phi M$ is successful by (P2) and closed by idempotence. Under (ii) its image is a closed superset of $f[M]$, so contains $\Phi'(f[M])$. The chain gives the reverse inclusion.
		\end{enumerate}
		Finally, under \eqref{consequal},
		\[
		f[\Phi M]= f[f^{-1}[\Phi'(f[M])]]= f[Q]\cap\Phi'(f[M]),
		\]
		which proves the last assertion without any injectivity assumption.
	\end{proof}
	
	\lead{Exact translation can introduce a new consequence.}
	Let $Q=\{a\}$, $Q'=\{a,b\}$ and let $f$ be inclusion. Give both systems the full law. Take $\Phi=\Id$ and let $\Phi'$ add $b$ exactly when $a$ is present, retaining every input letter. This rule is extensive, monotone and idempotent. Restriction of each translated closure to $Q$ returns the original input, so \eqref{consequal} holds. Even the single responses with supports $Q$ and $Q'$ correspond by inverse image. For $M=\{a\}$,
	\[
	f[\Phi M]=\{a\}\subsetneq\{a,b\}=\Phi'(f[M]).
	\]
	Thus $f$ maps the mark onto $f[M]$, while its image misses the
	new consequence $b$.
	
	\lead{Exactness in the range test.}
	Keep this target but now use the same two-point set as source, with identity consequences and full law. The identity function on requests is a surjective system morphism by extensivity. Its image contains every target consequence, yet for $M=\{a\}$ the image of the source closure is still $\{a\}$ and the target closure is $\{a,b\}$. Equation~\eqref{consequal} fails at $M$. Thus containment in the range alone cannot replace exactness. The first equality in \pref{generatedtransport}, with a final target closure on both sides, remains valid.
	
	\lead{From responses to comparisons.}
	Exact agreement of offered supports may conceal a change in the
	meaning of a test.  For a fixed challenge, a positive verdict
	requires admissibility and a nonempty outcome set contained in
	the acceptance set, as in \eqref{covereq}.
	
	\begin{proposition}[Soundness and exactness of translated comparisons]\label{translate}
		Let $p:Z\to Z'$ translate outcomes and let $H\subseteq Z$, $H'\subseteq Z'$ be the intended acceptance sets for a given challenge. For each candidate outcome set $O\subseteq D_0\subseteq Z$ use the entire image $p[O]$ on the target side. Let $a,a'\in\{0,1\}$ record admissibility for the response and its translation. Put $H_1=H$, $H_0=\nil$, $H'_1=H'$ and $H'_0=\nil$. Hold these flags fixed.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Soundness.} A positive translated verdict implies a positive original verdict for all $O\subseteq D_0$ iff
			\[
			D_0\cap p^{-1}[H'_{a'}]\subseteq D_0\cap H_a .
			\]
			For $a=a'=1$ this reduces to $D_0\cap p^{-1}[H']\subseteq H$.
			\item \textup{Exactness.} The two verdicts agree for all $O\subseteq D_0$ iff
			\[
			D_0\cap p^{-1}[H'_{a'}]=D_0\cap H_a .
			\]
			For $a=a'=1$ this reduces to $D_0\cap p^{-1}[H']=D_0\cap H$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		Encoding inadmissibility by the empty acceptance set requires
		no actual outcome for an inadmissible pair.  The original test
		reads $\nil\ne O\subseteq D_0\cap H_a$.  Since $p[O]$ is
		nonempty iff $O$ is, the translated test reads
		$\nil\ne O\subseteq D_0\cap p^{-1}[H'_{a'}]$.
		\begin{enumerate}[beginpenalty=10000]
			\item Testing singleton outcomes gives the required inclusion. Conversely the inclusion carries every positive translated test back to the original one.
			\item Agreement requires the reverse inclusion as well, again by singletons. Equality suffices since both tests then use the same set.\qedhere
		\end{enumerate}
	\end{proof}
	On a one-point domain let $p$ be the identity and let both tests accept the point. If only the translated response is admissible, the singleton passes only after translation. Equality of acceptance sets alone misses this difference. The displayed conditions still suffice for a restricted family of possible outcome sets. Necessity uses the freedom to take any singleton as a candidate outcome set.
	\lead{Transport of the interpretation.}
	Bijections on references, challenges, responses, tests and outcome
	spaces must carry the designated data, identity criteria, admissibility,
	outcomes and acceptance sets to their counterparts to identify two
	interpretations.  If they also transport the permissions and mark,
	\eqref{covereq} and \eqref{law} give the corresponding marked
	isomorphism.  The converse need not hold.  For example, a test
	accepting every outcome gives the same support on a one-point
	and a two-point outcome space, with no bijection between them.
	For a preservation claim, check the realization axioms
	(R1)--(R4) and the soundness conditions of \tref{bridge} in
	the intended interpretation.
	
	\clearpage
	\parttitle{Protected parts, cores and limits}
	
	\section{Protected parts, non-collapse and least cores}
	\label{G:7}
	
	A viable part may survive in every outcome even when no one part
	survives them all (\tref{pt:deletion}\textup{(iii)}).  For parts
	ordered by inclusion or another partial order, we ask when a host
	has a greatest protected part, whether one response attains it,
	and when it meets the original preservation criterion.
	
	\lead{Information retained by a reduction.}
	We use the order conventions of \cite{Birkhoff,DP}.  Fixed points
	and approximation operators play a central role in lattice theory
	and abstract interpretation \cite{Tarski,CC}.  Complete abstractions
	and strong preservation concern computations and observations
	retained across a change of domain \cite{GRS,RT}.  Ascari, Bruni
	and Gori~\cite{ABG} distinguish precision at intermediate steps
	from precision of the result.  Carpenter and Giacobazzi~\cite{CG}
	study the recursion-theoretic complexity of local completeness.
	Here the parts lie in the original order.  To compare their readings in
	every context, we use syntactic congruences \cite{AGK}.  For
	questions of finite detection and compactness we use the product
	topology \cite{Munkres} and distinguish the choice principles
	needed for existence assertions \cite{Jech}.
	
	\subsection{Viability and non-collapse of protected parts}
	\label{G:7:1}
	
	Let $(P,\le)$ be a poset of candidate parts, ordered independently
	of the requests.  The protected family $B\subseteq P$ may refer
	to one response or collect parts attainable across responses.
	The parts available at host $x$ are $B\cap\dn x$.
	
	For example $B$ can be the protected locus of a fixed family of
	conditions in Definition~\ref{target}.  A part in $B\cap\dn x$
	is then a protected target in its own right.  Its existence does
	not settle whether $x\in B$ or whether a part specified in advance
	belongs to $B$.
	
	\begin{definition}[Non-collapse, uniform positive survival and a fixed response]
		\label{viability}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Non-collapse.}
			For hosts $H\subseteq P$ and a viability class $V\subseteq P$ specified independently of protection, $B$ is non-collapsing on $H$ relative to $V$ if
			\[
			(\forall x\in H)\qquad V\cap B\cap\dn x\ne\nil .
			\]
			\item \textbf{Uniform positive survival.}
			When $P$ has least element $0$, call non-collapse with $V=H=P\setminus\{0\}$ \emph{uniform positive survival}.
			
			\item \textbf{Fixed response.}
			If the witnessing response must be fixed for every host, apply the condition to the protected family of that one response.
		\end{enumerate}
	\end{definition}
	
	To apply Section~\ref{basic-properties} at a host $x$, let each
	protected part $b\in B$ have exact support $h(b)=\up b$.
	This presents the protection system $\SSy=(P,\Pow(P),\KK_h)$.
	Since $W_h(\{x\})=B\cap\dn x$, the pair $(\SSy,\{x\})$ is a
	protected structure exactly when $x$ contains a protected part.
	Its non-collapse relative to $W_+=B\cap V$ is the viability test
	at $x$ (Definition~\ref{noncollapse}).  The witness sets increase
	with $x$ and have union $B$.  A host may have several incomparable
	maximal protected parts or none.
	
	\begin{proposition}[Viability as a law]
		\label{survival}
		Let $B_i\subseteq P$ express separate requirements indexed by $i\in I$. For fixed $V$ and $x$, declare $A\subseteq I$ successful when some $y\le x$ in $V$ belongs to every $B_i$ for $i\in A$. With identity consequences this is a lower law, with supports $\{i:y\in B_i\}$ indexed by $y\in V\cap\dn x$. A single viable part witnesses several such demands iff their union succeeds.
	\end{proposition}
	
	\begin{proof}
		Membership of $A$ in the power set of the support of $y$ says exactly that $y$ witnesses it. Apply \eqref{law} and the containment test for a union, including the empty union.
	\end{proof}
	
	\begin{definition}[Core of a protected family and interiors]
		\label{coredef}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Core.}
			When $B\cap\dn x$ has a greatest member at every host $x$, denote it by $K_Bx$ and call the map $K_B$ the core of $B$.
			
			\item \textbf{Interiors.}
			A map $K:P\to P$ is a \emph{deflation} if $Kx\le x$
			for every $x$.  An interior is a monotone idempotent
			deflation.  A closure requires $x\le Kx$ instead. Write $\Int(P)$ for all interiors in pointwise order and $\Fix K=\{x:Kx=x\}$.
		\end{enumerate}
	\end{definition}
	
	\begin{theorem}[Existence of a core by adjunction]\label{core}
		A greatest member of $B\cap\dn x$ exists at every host $x$ iff the inclusion $B\hookrightarrow P$ has a right adjoint. Equivalently $B$ is the fixed set of an interior. This interior is unique and equals $K_B$.
	\end{theorem}
	\begin{proof}
		For the inclusion $j:B\hookrightarrow P$, a right adjoint
		$r:P\to B$ satisfies $j(b)\le x$ iff $b\le r(x)$
		\cite[eqs.~(5)--(7)]{Schmidt}.  Thus $r(x)$ must be the
		greatest available part, and these greatest parts, when they
		exist, define $r$.  Since $rj=\Id_B$, the composite $jr$
		is an interior with fixed set $B$.  Conversely, for any such
		interior, $b\in B$ and $b\le x$ imply $b=Kb\le Kx\le x$.
		Hence $Kx$ is that greatest part and is unique.
	\end{proof}
	\begin{proposition}[Local join and non-collapse]\label{orig17.2}
		Fix a host $x$ and write $K=K_B$ when the core exists.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Local join.} A greatest protected part below $x$ exists iff $\bigvee(B\cap\dn x)$ exists in $P$ and belongs to $B$.
			\item \textup{Non-collapse.} With a least element $0$ and a core, $Kx\ne0$ iff a nonzero protected part occurs below $x$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A greatest member is its own join. Conversely $x$ is an upper bound, so a protected join belongs to the required set.
			\item A nonzero core value is itself a nonzero protected part. Conversely, if $0\ne b\in B$ and $b\le x$, then $0<b\le Kx$.\qedhere
		\end{enumerate}
	\end{proof}
	
	In a poset with bottom $0$, call $x$ positive if $x>0$ and
	call a minimal positive element an \emph{atom}.  A map preserves
	positivity if it sends every positive input to a positive value.
	\begin{proposition}[Positivity of an interior on an atomic poset]\label{atom}
		Suppose $P$ has bottom $0$ and each $x>0$ dominates an atom. An interior $K$ preserves positivity everywhere iff it fixes every atom. If every element is a join of atoms below it, positivity forces $K=\Id$.
	\end{proposition}
	\begin{proof}
		Deflation and positivity force equality at an atom. A fixed atom below $x$ is below $Kx$ by monotonicity. Joining all such atoms gives the final claim.
	\end{proof}
	
	\begin{theorem}[Well-founded rigidity with prescribed observations]\label{wfrig}
		Let $P$ be well-founded, meaning every nonempty subset has a minimal element. For any function $f:P\to Y$, a nonidentity interior satisfying $fK=f$ exists iff some $x$ has a greatest strict predecessor $p$ with $f(p)=f(x)$. In particular, on a well-founded poset with bottom, a nonidentity positivity-preserving interior exists exactly when some element has a positive greatest strict predecessor.
	\end{theorem}
	\begin{proof}
		Choose a minimal moved point $x$. Every strict predecessor is fixed, hence is below $Kx<x$ by monotonicity. Thus $p=Kx$ is greatest among those predecessors and has the required value. Conversely replace $x$ alone by $p$. Points below $x$ are at most $p$ and points above $x$ remain above $p$. The map is a monotone deflation, fixes its image and preserves $f$. Apply this to the indicator of positivity for the last assertion.
	\end{proof}
	The interval $[0,1]$ shows where well-foundedness enters. No point has a greatest strict predecessor, yet $x\mapsto\min(x,1/2)$ is a nonidentity interior preserving positivity. The set of moved points has no least element.
	
	\subsection{Existence and attainment of greatest protected parts}\label{G:7:2}
	The fixed points of an interior are closed under existing joins.
	We first determine when the converse holds.  We then distinguish
	pooling available parts over responses from imposing several
	requirements on one part.
	
	\begin{theorem}[Characterization of fixed families by bounded joins]\label{bounded}
		An interior's fixed family contains every existing join of its subfamilies. For a nonempty poset $P$ the following assertions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Representation of join-closed families.} Every $B\subseteq P$ closed under all existing joins of its subfamilies, including the empty join when it exists, is the fixed family of an interior on $P$.
			\item \textup{Existence of bounded joins.} Every upper-bounded subset of $P$, including the empty set, has a join.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		If $x$ is the join of fixed points then $Kx$ bounds those points and is below $x$.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(ii)$\Rightarrow$(i)}] Under (ii), bounded joins and closure supply a greatest member at every host by Proposition~\ref{orig17.2}. This gives (i).
			\item[\textup{(i)$\Rightarrow$(ii)}] For the converse, if a bounded set $A$ has no join, let $U$ be its nonempty set of upper bounds. The family $B$ of common lower bounds of $U$ contains $A$ and is closed under all existing joins. For each $u\in U$ we have $B\cap\dn u=B$. By (i) and \tref{core}, $B$ has a greatest element. It bounds $A$ from above and lies below every member of $U$, so it is the missing join.\qedhere
		\end{enumerate}
	\end{proof}
	
	In a power set ordered by inclusion, the join is union. A greatest protected part exists at every host iff $B$ is closed under all unions, including the empty one. In that case
	\begin{equation}\label{coreformula}
		K_B(U)=\bigcup\{Y:Y\in B,\ Y\subseteq U\}.
	\end{equation}
	In a poset without a least element the empty join does not exist. One must check that every host contains a protected part.
	
	Even if every response has a greatest protected part at $x$, the join of these parts may be unattainable by any one response.
	\begin{theorem}[Attainment of the pooled value]\label{attain}
		Assume $P$ has all upper-bounded joins. Let each $B_w$ have a core $K_w$, and put $B=\bigcup_{w\in W}B_w$. For each $x$ define
		\[
		J(x)=\bigvee(B\cap\dn x)=\bigvee_{w\in W}K_w x .
		\]
		The pooled family has a greatest member below $x$ iff $J(x)\in B$, equivalently iff $K_w x=J(x)$ for some $w$. In particular the pooled family has a core everywhere iff these joins are attained everywhere.
	\end{theorem}
	\begin{proof}
		Every available part is bounded by the core of a witnessing
		response, and every $K_wx$ is available.  Thus the joins
		agree.  By \pref{orig17.2}, greatestness at $x$ is equivalent
		to $J(x)\in B$.  If $J(x)\in B_w$, then
		$J(x)\le K_wx\le J(x)$.  Conversely an attained value belongs
		to $B$.  Apply \tref{core} for the assertion at every host.
	\end{proof}
	If $W=\nil$, the join is bottom and the pooled family is empty. A failure of attainment also occurs with two responses. At the host $\{a,b\}$, the families $\Pow(\{a\})$ and $\Pow(\{b\})$ give core values whose union is the host. Neither response attains it, although every nonempty host on these two points admits a response protecting a positive part.
	
	Fix a poset $P$ of parts and protected families $(P_i)_{i\in I}$. Put $Q_A=\bigcap_{i\in A}P_i$, with $Q_\nil=P$. One part must meet every requirement in $A$. For instance, if the $P_i$ are fixed sets of transformations, the part must be fixed by all the indicated transformations.
	
	\lead{A common part inside a host.}
	\begin{proposition}[Least family of simultaneous requirements]\label{orig21.1}
		Write $T(y)=\{i:y\in P_i\}$. For a family $Y\subseteq P$ put $T^*(Y)=\bigcap_{y\in Y}T(y)$ (so $T^*(\nil)=I$) and $c(Y)=Q_{T^*(Y)}$. The least family of the form $Q_A$ containing $Y$ is $c(Y)$. In particular $c$ is a closure operation on families.
	\end{proposition}
	\begin{proof}
		The equivalence $Y\subseteq Q_A\Leftrightarrow A\subseteq T^*(Y)$ gives the least family by the order-reversing derivation argument of Section~\ref{G:5:1}.
	\end{proof}
	\begin{theorem}[Interpolation criterion for simultaneous cores]\label{interpolate}
		Every simultaneous family $Q_A$ has a core iff, for every
		$Y\subseteq P$ and every upper bound $x$ of $Y$, there is
		$z\in c(Y)$ such that
		\[
		z\le x,\qquad (\forall y\in Y)\quad y\le z .
		\]
		In particular, $Y=\nil$ still requires a member of $c(\nil)$ below $x$.
	\end{theorem}
	\begin{proof}
		Use the core of $c(Y)$ at $x$ for necessity. Conversely put $Y=Q_A\cap\dn x$. Since $c(Y)\subseteq Q_A$, the interpolant belongs to $Y$ and bounds it. This is its greatest element.
	\end{proof}
	\begin{proposition}[Existence of simultaneous cores under bounded joins]\label{orig21.3}
		If $P$ admits all upper-bounded joins and each $P_i$ has a core, all $Q_A$ have cores.
	\end{proposition}
	\begin{proof}
		Each family is closed under existing joins by Theorem~\ref{bounded}. This is preserved by intersections. Alternatively the join of $Y$ supplies the interpolant of Theorem~\ref{interpolate}.
	\end{proof}
	\begin{theorem}[Uniform compatibility on a meet semilattice]\label{meetambient}
		On a nonempty meet semilattice every set-indexed intersection of families with cores has a core iff every nonempty subset has an infimum.
	\end{theorem}
	\begin{proof}
		Every principal ideal $\dn a$ has core $x\mapsto x\wedge a$. Intersect these ideals for $a$ in a nonempty set $A$. Evaluating a joint core at any member of $A$ gives the greatest common lower bound. Conversely if $Y$ is upper bounded, take the infimum of all its upper bounds. Every member of $Y$ is below that infimum, so it is the least upper bound. Apply Proposition~\ref{orig21.3}.
	\end{proof}
	\subsection{The original criterion on surviving parts}\label{G:7:3}
	A smaller protected part may pass an identity test that the greatest
	protected part fails.  A criterion for testing only the greatest
	part must exclude this possibility.
	
	For a fixed reference $s$, let $T\subseteq P$ consist of the parts that meet its identity criterion. Examples include an equivalence class, the parts containing a specified anchor and the parts admitting a copy of a designated subobject under prescribed maps. More generally $T$ can be an acceptance set as in \eqref{pullmark}. The order alone need not determine $T$.
	
	\begin{theorem}[Exact test for retention by the greatest part]\label{markcore}
		Let $B$ have core $K$. The following conditions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Retention at the core.} For every host $x$,
			\begin{equation}\label{coretest}
				B\cap T\cap\dn x\ne\nil\quad\Longleftrightarrow\quad Kx\in T .
			\end{equation}
			\item \textup{Upper closure within the protected family.} $B\cap T$ is upper in the induced order of $B$.
		\end{enumerate}
		For a specified class of hosts $H$, it is necessary and sufficient that $Kx\in T$ for every $x\in H$ above some member of $B\cap T$. Uniformly for all families with cores and all hosts, the exact condition is that $T$ be upper in $P$.
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(ii)$\Rightarrow$(i)}] If $Kx\in T$ it is itself a qualifying part. If $b\in B\cap T$ lies below $x$, then $b\le Kx$ and upper closure in $B$ suffices.
			\item[\textup{(i)$\Rightarrow$(ii)}] Conversely test a pair $b\le b'$ in $B$ with $b\in T$ at host $b'$, where $Kb'=b'$. This forces $b'\in T$.
		\end{enumerate}
		The restriction to $H$ follows from the direction that always holds. For necessity uniformly take $B=P$ and the identity core.
	\end{proof}
	Containing a specified part is an upper condition. Equality to that part need not be. Take $T=\{\{a\}\}$ and make every subset of $\{a,b\}$ available. The host $\{a,b\}$ admits an acceptable part, but its greatest part fails the test. For arbitrary $T$, nonemptiness of $B\cap T\cap\dn x$ decides existence. Its greatest member, if any, is the greatest acceptable part.
	
	\begin{proposition}[Separate responses, a common response and a common part]\label{commonpart}
		For responses $w\in W$ and specifications indexed by $i\in I$, let $A_i(w)\subseteq P$ be the acceptable and realizable parts for response $w$ at $i$. The following list is ordered from weakest to strongest.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Separate responses.} $(\forall i)(\exists w)\ A_i(w)\ne\nil$.
			\item \textup{Common response.} $(\exists w)(\forall i)\ A_i(w)\ne\nil$.
			\item \textup{Common part.} $(\exists w)\ \bigcap_{i\in I} A_i(w)\ne\nil$.
		\end{enumerate}
		For nonempty $I$, fix $\ell_i,x_i\in P$ and suppose each $B_w\subseteq P$ has core $K_w$ and $A_i(w)=\{y\in B_w:\ell_i\le y\le x_i\}$. The second condition is then equivalent to
		\[
		(\exists w)(\forall i)\quad \ell_i\le K_w x_i .
		\]
		If $x_*=\bigwedge_i x_i$ exists, the third condition is equivalent to $(\exists w)(\forall i)\ \ell_i\le K_w x_*$.
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Condition (ii) implies (i) since a common response supplies a response for each specification. The converse fails for two specifications served by disjoint nonempty sets of responses.
			\item Condition (iii) implies (ii) since a common part supplies a part for each specification with the same response. The converse fails for one response and two disjoint nonempty sets of parts. For intervals, greatestness makes $K_w x_i$ a witness whenever any part works at $i$.
			\item Any common part is below $x_*$, hence below $K_w x_*$. Conversely, if all $\ell_i\le K_w x_*$ for one $w$, then $K_w x_*\le x_*\le x_i$ for each $i$. Thus $K_w x_*$ itself witnesses (iii).
		\end{enumerate}
		These choices of parts are given by a formula and use no choice axiom.
	\end{proof}
	For an empty index set the first condition is vacuous, the second requires a response and the third also requires $P\ne\nil$. No existence of joins is assumed in these interval tests.
	
	\lead{Retaining the observations of every host.}
	When each host is its own reference, the acceptance set depends
	on $x$.  Given a reading $f:P\to Y$, put
	$T_x=\{y\in P:f(y)=f(x)\}$.  Then $Kx\in T_x$ for every host
	iff $fK=f$.  These sets need not be upper.  We first treat
	readings that ask whether a named part is present.
	
	\begin{theorem}[Retention of threshold probes and the least retaining core]\label{thresholdcore}
		Let $D\subseteq P$ be a set of named probes. The observation at probe $d$ is the truth of $d\le x$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Retention.} An interior $K$ preserves every such observation at every host iff it fixes every $d\in D$.
			\item \textup{Least retaining core.} If $P$ has all upper-bounded joins, the least such interior in pointwise order has fixed family
			\[
			J(D)=\{\bigvee A:A\subseteq D,\ A\text{ upper bounded}\}
			\]
			and value $\kappa_D x=\bigvee(D\cap\dn x)$. Thus $\kappa_D=K_{J(D)}$. The probe set $D$ itself need not admit a core. To fix an additional part, adjoin it to $D$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Testing at $x=d$ forces $d\le Kd$ and deflation gives equality. Conversely if $d$ is fixed, $d\le x$ implies $d\le Kx$ by monotonicity, and the reverse follows by deflation.
			\item For the formula, the map $\kappa_D$ is a monotone deflation, and its value has exactly the same $D$-probes below it as $x$. It is therefore idempotent. Its values belong to $J(D)$. Every join in $J(D)$ is fixed since all contributing probes are fixed. Finally every other such core at $x$ bounds the probes below $x$, hence dominates $\kappa_Dx$. For example, the single probe $1$ in $\{0<1\}$ has no member below $0$, so the probe set itself need not admit a core.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Consequences of fixing two hosts.}
	Let $P$ be a complete lattice with bottom $0$. On $Q=P\setminus\{0\}$, consider all interiors as permitted responses, each covering precisely the positive hosts it fixes. For $a,b>0$ we have
	\[
	\bigcap_{\substack{L\in\Int(P)\\La=a,\ Lb=b}}(\Fix L\setminus\{0\})
	=\{a,b,a\vee b\}.
	\]
	Every such interior fixes the join. By \tref{thresholdcore} the least one fixing $a,b$ has just these positive fixed points. For a restricted repertoire the intersection can be larger. If there is no common witness, its value is $Q$ by the empty-intersection convention. The formula includes comparable $a,b$, for which the join adds no new point.
	
	\begin{corollary}[Rigidity and positivity under probe retention]\label{proberigid}
		Let $P$ have all upper-bounded joins and fix probes $D\subseteq P$
		as in \tref{thresholdcore}.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Rigidity.} Every interior retaining the probes is the identity iff $J(D)=P$.
			\item \textup{Positivity.} The least retaining core preserves positivity at every positive host in a poset with bottom iff every positive host dominates a positive probe.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item By \tref{thresholdcore} the least retaining core has fixed family $J(D)$. It is the identity exactly when $J(D)=P$, and then every retaining interior is the identity.
			\item A join of elements all equal to bottom, including the empty join, is bottom. A positive contributor forces a positive value.\qedhere
		\end{enumerate}
	\end{proof}
	
	\subsection{Persistent protection under transitions}\label{fw:transitions}
	For a set $G$ of admissible self-maps of $X$, the one-step test
	in Definition~\ref{target} uses $C=G\cup\{\Id_X\}$.  Persistent
	protection under finite action uses the entire monoid generated
	by $G$, including the empty composite.  Testing the generators
	suffices when the identity preserves the target and its preservers
	are closed under composition.  The witness axioms (GP1)--(GP2)
	alone impose no condition on composition.
	
	For partial or nondeterministic transitions, the criterion must
	also specify what happens when an execution stops early.  We ask
	for the greatest part of a set that remains safe under each of
	two such criteria.
	
	Let $X$ be a set and let $(R_a)_{a\in I}$ be relations on $X$, with $R_a[x]=\{y:xR_ay\}$. Let $I^*$ be the set of finite words in the labels $a\in I$, executed from left to right, with empty word $\varepsilon$. Fix $\dagger\notin X$ to record an execution that stops before its word is completed. Define nonempty outcome sets by
	\begin{equation}\label{fw:runs}
		O_\varepsilon(x)=\{x\},\qquad
		O_{aw}(x)=\begin{cases}
			\{\dagger\}&\text{if }R_a[x]=\nil,\\
			\bigcup_{y\in R_a[x]}O_w(y)&\text{otherwise.}
		\end{cases}
	\end{equation}
	Thus $R_w[x]=O_w(x)\setminus\{\dagger\}$ is the set of states reached by complete executions of $w$. For $K\subseteq X$ put
	\begin{equation}\label{fw:twocores}
		\begin{aligned}
			\operatorname{Safe}(K)&=\{x:(\forall w\in I^*)\ O_w(x)\subseteq K\cup\{\dagger\}\},\\
			\operatorname{Cont}(K)&=\{x:(\forall w\in I^*)\ O_w(x)\subseteq K\}.
		\end{aligned}
	\end{equation}
	Both tests require every completed execution to end in $K$. The difference concerns early termination. The first test allows it, whereas the second requires every execution of every prescribed finite word to finish.
	
	\begin{theorem}[Greatest transition-invariant parts, interior operators and protection tests]\label{fw:transitioncore}
		Let $K\subseteq X$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Greatest parts.} $\operatorname{Safe}(K)$ is the greatest $L\subseteq K$ with $R_a[x]\subseteq L$ for all $x\in L$ and $a\in I$. $\operatorname{Cont}(K)$ is the greatest $L\subseteq K$ with $\nil\ne R_a[x]\subseteq L$ for all $x\in L$ and $a\in I$.
			\item \textup{Interior operators.} Both maps are interiors on $\Pow(X)$. Their fixed sets are the sets $L$ satisfying the respective condition in \textup{(i)}. The map $\operatorname{Safe}$ preserves all intersections, and $\operatorname{Cont}$ preserves all nonempty ones.
			\item \textup{Protection tests.} For each criterion take requests $I^*\times X$, identity consequences and one passive response.  For the first criterion it covers $(w,x)$ iff
			$O_w(x)\subseteq K\cup\{\dagger\}$, and for the second iff
			$O_w(x)\subseteq K$. For $L\subseteq X$ the demand $I^*\times L$ succeeds iff $L\subseteq\operatorname{Safe}(K)$, respectively $L\subseteq\operatorname{Cont}(K)$. The demand $I^*\times K$ succeeds iff the condition in \textup{(i)} holds for $L=K$, which is a test on single transitions.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		Write $K^+$ for $K\cup\{\dagger\}$ in the first reading and for $K$ in the second. Let $V$ be the corresponding set in \eqref{fw:twocores}.
		\begin{enumerate}[beginpenalty=10000]
			\item The empty word gives $V\subseteq K$. If $x\in V$ and $y\in R_a[x]$, then $O_w(y)\subseteq O_{aw}(x)\subseteq K^+$ for every $w$, so $y\in V$. In the second reading $R_a[x]\ne\nil$, since otherwise $O_a(x)=\{\dagger\}\not\subseteq K$. Hence $V$ satisfies the condition.
			
			Conversely, let $L\subseteq K$ satisfy the condition. Induction on the length of $w$ gives $O_w(x)\subseteq L\cup\{\dagger\}$ for $x\in L$ in the first reading and $O_w(x)\subseteq L$ in the second. Thus $L\subseteq V$.
			\item By (i) the two maps give the greatest available part at every host for the families of sets satisfying the respective conditions. \tref{core} shows that they are interiors with these fixed sets. Membership in \eqref{fw:twocores} is a conjunction of inclusions in $K^+$. It therefore commutes with nonempty intersections of hosts. For the empty intersection, $\operatorname{Safe}(X)=X$ always holds.
			\item The sets $O_w(x)$ are nonempty, so Definition~\ref{robust} applies to the stated tests. The single response covers $I^*\times L$ iff every $x\in L$ belongs to $V$. For $L=K$ this says $V=K$, and (ii) gives the last assertion.\qedhere
		\end{enumerate}
	\end{proof}
	
	A nonempty core certifies a surviving part.  Preservation of
	the specified host requires equality of the core with $K$.
	For $I\ne\nil$ and $K\ne\nil$, equality $K=\operatorname{Cont}(K)$ guarantees
	continuation at every step of every prescribed finite word.
	Any quantitative bound along a trajectory must enter the criterion
	separately.
	
	\lead{Relation to earlier results.}
	For one relation, \tref{fw:transitioncore}\textup{(i)} describes
	the invariant regions obtained by allowing or excluding early
	termination.  For relational evolution under observations and
	admission constraints see \cite{MaDynamicalPackaging}.  Invariance
	and viability kernels are classical \cite{Aubin}.  Here each
	criterion gives a law with one passive response for the entire
	family of relations.
	
	\begin{example}[Endpoints do not detect a stopped execution]\label{fw:stopped}
		Let $X=\{x,y,z\}$ with one transition $a$, where $R_a[x]=\{y,z\}$, $R_a[y]=\{y\}$ and $R_a[z]=\nil$. Every word has a complete execution from $x$, so testing $R_w[x]\ne\nil$ for all $w$ would accept $x$. Yet $O_{aa}(x)=\{y,\dagger\}$. Here $\operatorname{Safe}(X)=X$ and $\operatorname{Cont}(X)=\{y\}$. In particular $\operatorname{Cont}$ need not preserve the empty intersection.
	\end{example}
	
	\begin{corollary}[Persistent core of an action]\label{fw:actioncore}
		Let $N$ be the monoid generated by a family $H$ of self-maps of a set $C$, let $n\ge1$, and for $T\in N$ let $T^{(n)}$ act coordinatewise on $C^n$. For $R\subseteq C^n$ put
		\begin{equation}\label{fw:actionformula}
			P_N(R)=\bigcap_{T\in N}(T^{(n)})^{-1}[R].
		\end{equation}
		Then $P_N(R)$ is the greatest $B\subseteq R$ with $T^{(n)}[B]\subseteq B$ for every $T\in N$. The map $P_N$ is an interior on $\Pow(C^n)$ preserving all intersections, and its fixed sets are the $N$-invariant relations. Moreover $P_N(R)=R$ iff $g^{(n)}[R]\subseteq R$ for every $g\in H$.
	\end{corollary}
	\begin{proof}
		Apply \tref{fw:transitioncore} on $X=C^n$ to the graphs of $g^{(n)}$ for $g\in H$. These maps are total, so no execution stops and the two readings agree. The word $g_1\cdots g_k$ has the single outcome $(g_k\circ\cdots\circ g_1)^{(n)}x$, and the composites of words are exactly the members of $N$. This identifies \eqref{fw:twocores} with \eqref{fw:actionformula}. A set invariant under $H$ is invariant under all composites.
	\end{proof}
	
	\section{Observation-preserving and joint cores}
	\label{obssection}
	
	We consider protection of a reading $f$ on a fixed lattice.
	A single interior $L$ must preserve that reading at every host,
	so the criterion is $fL=f$.  Related questions arise under changes
	of representation \cite{CC,GRS,RT}.  Here we seek the least
	preserving interior, ask when fixing specified parts recognizes
	preservation exactly, and study joint cores for several requirements.
	
	\subsection{Least cores for arbitrary observations}
	\label{observationcores}
	
	Let $P$ be a complete lattice, $Y$ any set and $f:P\to Y$ a
	reading.  Even if $f(x)=f(y)$, a common restriction may separate
	the two hosts.  We compare their readings after taking the meet
	with each $z\in P$.  Put
	\begin{equation}\label{meetcontexts}
		x\sim_f y\quad\Longleftrightarrow\quad
		(\forall z\in P)\ f(x\wedge z)=f(y\wedge z),\qquad
		\mathcal I_f=\{K\in\Int(P):fK=f\}.
	\end{equation}
	A \emph{meet congruence} is an equivalence relation preserved by
	taking meets with any fixed element.  By associativity,
	$\sim_f$ is such a congruence.  Taking $z=\top$ shows that it
	refines equality of readings.  Conversely every meet congruence
	refining equality of readings passes all these tests, so $\sim_f$
	is the largest one.  Equivalently, it is the intersection of the
	syntactic congruences of the fibers of $f$ \cite{AGK}.
	Write $[x]_f$ for the class of $x$.
	
	\begin{theorem}[Least observation-preserving interior]\label{arbitrarycore}
		For every $x$ the possible retained values are exactly
		\begin{equation}\label{allretained}
			\{Kx:K\in\mathcal I_f\}=[x]_f\cap\dn x .
		\end{equation}
		The following conditions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Least interior.} $\mathcal I_f$ has a least element in pointwise order.
			\item \textup{Least class members.} Every class of $\sim_f$ has a least member.
			\item \textup{Attained class infima.} For every $x$, $\bigwedge[x]_f\in[x]_f$.
		\end{enumerate}
		In this case the map $K_f$ defined by $K_f(x)=\bigwedge[x]_f$ is the least member of $\mathcal I_f$. The identity is the only preserving interior iff the restrictions in \eqref{meetcontexts} separate all distinct hosts.
	\end{theorem}
	\begin{proof}
		For any interior $K$,
		\[
		K(x\wedge z)=K(Kx\wedge z).
		\]
		The left side is fixed and below both $Kx$ and $z$, which gives one inequality. Deflation and monotonicity give the other. Applying $f$ with $fK=f$ shows $x\sim_f Kx$.
		
		Conversely, fix $y\le x$ with $y\sim_f x$ and put
		\[
		L_{x,y}(u)=
		\begin{cases}
			u\wedge y,&u\le x,\\
			u,&u\nleq x.
		\end{cases}
		\]
		The map is monotone on each region, and across the boundary $u\le x$, $u\le v$, $v\nleq x$ imply $u\wedge y\le v$. Deflation and idempotence follow directly. For $u\le x$ one has $f(u)=f(u\wedge x)=f(u\wedge y)$. Thus $L_{x,y}$ preserves $f$ and takes $x$ to $y$. This proves \eqref{allretained}.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] If $K$ is least and $y\sim_f x$, meet compatibility gives $x\wedge y\sim_f x$. By \eqref{allretained}, $Kx\le x\wedge y\le y$, so $Kx$ is least in its class.
			\item[\textup{(ii)$\Rightarrow$(iii)}] A least member of a class is its infimum, which therefore belongs to the class.
			\item[\textup{(iii)$\Rightarrow$(i)}] If each class contains its infimum, this is its least element. Let $k(x)$ be the least class member. For $x\le y$, $x=x\wedge y\sim_f x\wedge k(y)$, whence $k(x)\le x\wedge k(y)\le k(y)$. The map is deflationary and is constant on classes with values in those classes. It is therefore idempotent and preserves $f$. Formula \eqref{allretained} gives leastness.
		\end{enumerate}
		A class with distinct members contains a strict comparable pair by taking their meet. The local construction then gives a nonidentity preserving interior. The converse follows from \eqref{allretained}.
	\end{proof}
	
	\begin{corollary}[Existence on finite lattices and failure on an infinite chain]\label{finiteobservation}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finite lattices.} Every observation on a finite lattice admits a least preserving interior.
			\item \textup{Infinite chain.} On an infinite complete chain even one Boolean observation can fail this conclusion.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Each class is closed under binary meets and hence contains its infimum if finite.
			\item On $[0,1]$ take $f(x)=\one_{\{x>0\}}$. Its restriction classes are $\{0\}$ and $(0,1]$. The latter omits its infimum. The preserving interiors $x\mapsto\min(x,\epsilon)$ for $0<\epsilon\le1$ also show directly that any common lower bound would send every positive input to zero.\qedhere
		\end{enumerate}
	\end{proof}
	
	For the threshold reading $f(x)=D\cap\dn x$,
	$f(x\wedge z)=f(x)\cap f(z)$.  Thus the classes are the original
	fibers and their minima are the joins of \tref{thresholdcore}.
	For a protection law, take the reading to be its success verdict
	and reverse the order on demands.
	
	\begin{corollary}[Duality with compatible consequences]\label{dualcontext}
		For a lower family $\KK\subseteq\Pow(Q)$ put
		\[
		A\simeq B\quad\Longleftrightarrow\quad
		(\forall C\subseteq Q)\ (A\cup C\in\KK\ \Longleftrightarrow\ B\cup C\in\KK).
		\]
		A greatest compatible consequence operator exists iff each such class has a greatest member. Its value at $A$ is then the union of the class. Whether or not the greatest operator exists, this union is $D_{\KK}(A)$ of \eqref{safe}.
	\end{corollary}
	\begin{proof}
		Apply \tref{arbitrarycore} to the reverse inclusion order on $\Pow(Q)$ and the characteristic function of $\KK$. Interiors become closures and preservation of the verdict is equivalent to (P2) by (P1). Pointwise order is reversed, so least becomes greatest. For the last identity, $q\in D_{\KK}(A)$ iff $A\cup\{q\}\simeq A$, by testing the successful extensions $A\cup C$ and using lower closure. Conversely, if $q\in B\simeq A$, then $A\cup\{q\}\simeq B\cup\{q\}=B$ by union compatibility.
	\end{proof}
	
	\subsection{Exact recognition of preservation by fixing parts}\label{exactsection}
	
	We now take interiors as candidates.  The elementary requirements
	specify parts to be fixed.  Which protected structures have
	precisely the preserving interiors as witnesses?
	
	Fix a complete lattice $P$ with bottom $0$ and a reading $f:P\to Y$. A single interior $L$ acts on all hosts. For each $q\in Q=P\setminus\{0\}$ the request is to retain $q$ itself, so $h(L)=\Fix L\setminus\{0\}$. By \tref{bounded} this support is closed under nonempty joins. Conversely, adjoining $0$ to any such support gives the fixed set of a unique interior by Theorems~\ref{bounded} and~\ref{core}. Write
	\[
	\Phi^+A=\{\bigvee F:\nil\ne F\subseteq A\},\qquad A\subseteq Q .
	\]
	This is the least support containing $A$.  Indeed the join of
	any nonempty family in $\Phi^+A$ is the join of all elements
	of $A$ below at least one family member.  Thus $\Phi^+A$ is
	closed under nonempty joins without choosing representations.
	Consequently $\Phi^+$ is a closure operator and its fixed sets
	are exactly the possible supports.
	
	In the full repertoire $\Int(P)$ the identity fixes every part.
	The resulting protection system is $\SSy=(Q,\Phi^+,\Pow(Q))$.
	Every $M\subseteq Q$ therefore gives a protected structure
	$(\SSy,M)$.  We call $M$ an \emph{exact mark for $f$} if
	\begin{equation}\label{exactmeaning}
		fL=f\quad\Longleftrightarrow\quad M\subseteq\Fix L
		\qquad(L\in\Int(P)).
	\end{equation}
	By \pref{uniformmark}, the candidate for the greatest exact mark is the intersection of the supports of all preserving interiors.
	
	\begin{theorem}[Exact representation of preservation by a mark]\label{exactmark}
		For the full class of interiors on $P$ the following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Exact mark.} There exists an exact mark for $f$.
			\item \textup{Least preserving interior.} The set $\mathcal I_f$ of \eqref{meetcontexts} has a least member $K_f$ in pointwise order.
			\item \textup{Least class members.} Every class of $\sim_f$ has a least element.
		\end{enumerate}
		When these conditions hold, put $S_f=\Fix K_f\setminus\{0\}$. Then
		\begin{equation}\label{markgenerator}
			M\text{ is exact for }f\quad\Longleftrightarrow\quad\Phi^+M=S_f .
		\end{equation}
		In particular $S_f$ is the greatest exact mark. All exact marks have the same witnesses in every repertoire of interiors.
	\end{theorem}
	\begin{proof}
		By \tref{thresholdcore}, the least interior fixing $M$ is $\kappa_M=K_{\{0\}\cup\Phi^+M}$, with fixed family $\{0\}\cup\Phi^+M$. This uses all joins of marked hosts, including the empty join.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] If $M$ is exact, the interiors fixing $M$ are precisely $\mathcal I_f$. Thus $\kappa_M=K_f$ exists and $\Phi^+M=S_f$.
			\item[\textup{(ii)$\Rightarrow$(i)}] Conversely, suppose $K_f$ exists. If $fL=f$, then $K_f\le L$, so deflation gives $Lx=x$ whenever $K_fx=x$. If $L$ fixes $\Fix K_f$ pointwise, then $K_fx=L(K_fx)\le Lx\le x$. Applying $K_f$ gives $K_fL=K_f$, whence $fL=fK_fL=fK_f=f$.
			
			Since every interior fixes $0$, we obtain $fL=f$ iff $S_f\subseteq\Fix L$. If $\Phi^+M=S_f$, then $L$ fixes $M$ iff it fixes $S_f$, by closure of its fixed points under joins. This proves \eqref{markgenerator} and the equivalence of (i) and (ii).
			\item[\textup{(ii)$\Leftrightarrow$(iii)}] Apply \tref{arbitrarycore}.
		\end{enumerate}
		Extensivity puts every exact mark inside $S_f$. Restricting \eqref{exactmeaning} to any repertoire proves the last assertion.
	\end{proof}
	
	\lead{Exactness and success in a restricted repertoire.}
	By \cref{freemark} the least law admitting an exact mark $M$
	is $\Pow(S_f)$, realized by $K_f$ alone.  For an arbitrary
	$W\subseteq\Int(P)$ the proof gives
	\[
	W_h(M)=\{L\in W:K_f\le L\}=\{L\in W:fL=f\}.
	\]
	If this set is empty, the equivalence still holds on $W$ but
	$M$ no longer qualifies as a mark under (A3).  Even with the
	same witnesses, different generators of $S_f$ may have different
	stabilizers, as discussed in \sref{G:6}.
	
	The constant bottom interior shows that $\nil$ is exact on
	$\Int(P)$ iff $f$ is constant.  For positivity on $[0,1]$
	there is no exact mark on the full repertoire
	(\cref{finiteobservation}).  On the identity response alone
	the empty demand suffices for any reading.
	
	\begin{corollary}[When an exact mark has a least generating set]\label{essentialmark}
		Suppose $K_f$ exists. Put $B_f=\Fix K_f$ and let $J_f$ consist of the positive completely join-irreducible elements of $B_f$. Thus $b\in J_f$ iff $b>0$ lies in $B_f$ and every $F\subseteq B_f$ with $\bigvee F=b$ contains $b$. Then
		\[
		J_f=\bigcap\{M:M\text{ is exact for }f\}.
		\]
		A least exact mark exists iff $\Phi^+J_f=S_f$, in which case it is $J_f$. This holds whenever $B_f$ is finite.
	\end{corollary}
	\begin{proof}
		Joins in $B_f$ are computed in $P$ by \tref{bounded}. By \eqref{markgenerator} every exact mark generates every positive member of $B_f$, hence contains $J_f$. If $b\in S_f\setminus J_f$, some family in $B_f$ omitting $b$ has join $b$. Deleting $0$ leaves a nonempty representation since $b>0$. Thus $S_f\setminus\{b\}$ is exact. No point outside $S_f$ belongs to an exact mark. This proves the intersection formula and the leastness criterion. In the finite case any positive element outside $J_f$ is a join of strictly smaller elements. Induction in the finite order gives a representation by members of $J_f$ for each positive element.
	\end{proof}
	
	For $f=\Id$ on $[0,1]$, $K_f=\Id$ but no least exact mark exists. Each $b>0$ is the join of $(0,b)$, so $J_f=\nil$ and $S_f=(0,1]$.
	
	\lead{A least exact mark for two readings.}\phantomsection\label{G:1:2}
	Order $\{0,1,2\}^2$ coordinatewise and write $ij$ for $(i,j)$.
	One reading records which coordinates are positive, the other
	whether the state is $22$.  These are the threshold probes
	$10,01,22$.  By \tref{thresholdcore}, preserving both readings
	is equivalent to fixing these three points.  The least
	preserving interior has fixed set
	\[
	B_f=\{00,10,01,11,22\}.
	\]
	In this set $11$ is the join of $10$ and $01$, while none of
	$10,01,22$ is a join of strictly smaller members.  Thus
	\cref{essentialmark} gives $\{10,01,22\}$ as the least exact mark.
	
	\subsection{Representatives of protected parts}\label{appB}
	A preorder is a reflexive and transitive relation.  A host may have several greatest protected parts.
	Each of them then lies below every other one.  We ask what can be recovered from the
	incidence of parts and hosts, and when a core on equivalence
	classes can be lifted to actual representatives.
	\begin{proposition}[Order comparison of protected families by their host restrictions]\label{orig19.1}
		For protected families $P_d$ in a preorder $P$ put $B_d(x)=P_d\cap\dn x$. Then $P_d\subseteq P_e$ iff $B_d(x)\subseteq B_e(x)$ for all $x$. Each $B_d$ is monotone in the host.
	\end{proposition}
	\begin{proof}
		Intersect inclusions with the host ideal. Conversely a protected $y$ occurs at its own host. Transitivity gives monotonicity.
	\end{proof}
	\begin{proposition}[Representation and unique recovery from part incidence]\label{orig19.2}
		Now let the possible parts and hosts be arbitrary sets, with
		$\le$ a relation from parts to hosts.  Fix a requirement $d$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Representation.} A proposed incidence between parts $y$ and hosts $x$ can be represented by $y\in P_d$ and $y\le x$ for some family $P_d$ iff each row at $y$ is either empty or its full set of hosts $\{x:y\le x\}$.
			\item \textup{Unique recovery.} The protected family is uniquely recoverable for every such incidence iff every $y$ has a host.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The formula forces the row alternatives, and the nonempty rows give one realization.
			\item If every part has a host, membership is read off from the nonempty rows. A hostless point can be freely inserted or deleted.\qedhere
		\end{enumerate}
	\end{proof}
	\begin{proposition}[Greatest protected classes on a preorder quotient]\label{orig20.1}
		For a protected family $B$ in a preorder write $x\sim y$ for mutual comparison and $\pi:P\to P/{\sim}$ for the quotient ordered by $[x]\le[y]$ iff $x\le y$. Greatest protected parts exist at every host, up to equivalence, iff $\pi(B)$ admits a core on the quotient.
	\end{proposition}
	\begin{proof}
		The classes of $B\cap\dn x$ are exactly $\pi(B)\cap\dn\pi(x)$. A greatest class has a representative in $B\cap\dn x$, and every such protected representative dominates every competitor there. No simultaneous choice of representatives is asserted. Theorem~\ref{core} now applies on the quotient.
	\end{proof}
	\begin{theorem}[Idempotent lifts and the axiom of choice]\label{orig20.2}
		Assume the greatest classes exist.  A lift assigns to each
		host a protected representative of its greatest class.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Idempotent lifts.} An idempotent monotone deflation on $P$ with fixed set exactly $B$ exists iff the sets of greatest protected parts at the individual hosts $x\notin B$ admit a choice function.
			\item \textup{Uniform choice principle.} Over Zermelo--Fraenkel set theory (ZF), existence of these lifts for all such preorders is equivalent to the axiom of choice.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For such a lift $K$, idempotence puts $Kx$ in $B$ and deflation puts it below $x$. Every $b\in B$ below $x$ satisfies $b=Kb\le Kx$, so $K$ selects greatest parts. Conversely fix $B$ pointwise and use the chosen values elsewhere. Comparison follows from the quotient core and all values are fixed.
			\item For necessity of choice, take a disjoint component per nonempty set $A_i$ with tagged copies of $A_i$ mutually equivalent and one additional host above that class. Protect precisely the copies. Values at the extra hosts select members of every $A_i$. Choice plainly suffices.\qedhere
		\end{enumerate}
	\end{proof}
	
	\subsection{Joint cores and simultaneous enforcement}
	\label{enforcement}
	
	Let $(K_i)_{i\in I}$ be interiors on a poset $P$.  A
	\emph{joint core} is the core of $\bigcap_{i\in I}\Fix K_i$,
	with empty intersection $P$.  We compare the joint core with the meet in
	$\Int(P)$ and with successive application of the interiors.
	\begin{theorem}[Order of interiors, joint cores as meets and the converse with bottom]\label{orig22.1}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Order.} For interiors $K,L$ one has $K\le L$ iff $\Fix K\subseteq\Fix L$.
			\item \textup{Joint core as meet.} If a family has a joint core, that core is its meet in $\Int(P)$.
			\item \textup{Converse with bottom.} Conversely on a poset with bottom, existence of the meet implies it is the joint core.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item If $K\le L$, a $K$-fixed point is bounded above by its $L$-image and deflation gives equality. Conversely $Kx$ is then $L$-fixed below $x$, hence below $Lx$.
			\item The fixed family of the joint core is the intersection of all the fixed families, so (i) makes the core the greatest lower bound.
			\item For the converse let $y$ be common fixed. The map returning $y$ on $\up y$ and bottom elsewhere is an interior below every member. The meet dominates this map, so fixes $y$. All its fixed points are common, giving equality.\qedhere
		\end{enumerate}
	\end{proof}
	\begin{proposition}[Projection to a joint core and completeness of the order of interiors]\label{orig22.2}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Projection.} For a nonempty family, when a joint core $J$ exists and $m=\bigwedge_i K_i x$ exists, one has $Jx=Jm$. The pointwise meet at that host gives the joint core value exactly when $m$ is jointly fixed.
			\item \textup{Completeness.} If $P$ admits all bounded-above joins, $\Int(P)$ is complete.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For a nonempty index set use $Jx\le m\le x$ and idempotence. For the empty family $J=\Id$ and the empty pointwise meet, if defined, is the top element, so the formula is restricted to nonempty families.
			\item For completeness, Proposition~\ref{orig21.3} gives all meets including the empty one. A join is the meet of all upper bounds.\qedhere
		\end{enumerate}
	\end{proof}
	\begin{proposition}[The operator form of conjunction]\label{orig22.3}
		Let $K_A$ be interiors on $P$ for $A\subseteq I$.  For
		$\mathcal A\subseteq\Pow(I)$ consider the conjunction identity
		\[
		\Fix K_{\bigcup\mathcal A}=
		\bigcap_{A\in\mathcal A}\Fix K_A\qquad(\mathcal A\ne\nil).
		\]
		Together with $K_\nil=\Id$, this is equivalent to requiring
		each $K_A$ to be the joint core of $(K_{\{i\}})_{i\in A}$.
	\end{proposition}
	\begin{proof}
		Apply Theorem~\ref{conj} with $Q=I$, $W=P$ and $V(A)=\Fix K_A$. For $A\ne\nil$ the singleton decomposition gives $\Fix K_A=\bigcap_{i\in A}\Fix K_{\{i\}}$, and for $A=\nil$ both sides are $P$. Use uniqueness of the interior for its fixed set. Conversely intersection over a union is the iterated intersection. On a poset with bottom the fixed-set equations are equivalently meet equations in $\Int(P)$ by Theorem~\ref{orig22.1}.
	\end{proof}
	
	\lead{Sequential enforcement.}
	For maps on $P$ write $KL=K\circ L$, so $L$ acts first.
	\begin{proposition}[Fixed points and idempotence of a finite composite]\label{orig23.1}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Fixed points.} For a finite list of deflations $K_1,\ldots,K_r$, the fixed points of $K_r\cdots K_1$ are precisely the common fixed points.
			\item \textup{Idempotence.} For interiors the composite is the joint core iff idempotent.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A descending chain ending at its starting point is constant. The converse follows by substitution.
			\item The composite of monotone deflations is a monotone deflation, so Theorem~\ref{core} applies.\qedhere
		\end{enumerate}
	\end{proof}
	\begin{proposition}[Joint cores in one order and in both orders]\label{orig23.2}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{One order.} For interiors $K,L$ the composite $KL$ is the joint core iff $K[\Fix L]\subseteq\Fix L$.
			\item \textup{Both orders.} Both orders give the joint core iff $KL=LK$.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Preservation puts the image of $KL$ in the common fixed set and hence gives idempotence. Conversely apply the composite to an $L$-fixed point.
			\item Uniqueness equates two successful orders. Commutation also gives idempotence by moving equal factors together.\qedhere
		\end{enumerate}
	\end{proof}
	\begin{theorem}[Enforcement by all finite words]\label{orig23.3}
		Suppose every nonempty downward-directed subset of $P$ has
		an infimum.  Here downward directed means that any two members
		have a common lower bound in the subset.  For a family of
		interiors let $W$ consist of all finite composites (words),
		including the identity.  The word orbit at $x$ is
		$\{w(x):w\in W\}$.  Put
		\[
		D(x)=\bigwedge_{w\in W}w(x),\qquad x_0=x,\quad x_{\alpha+1}=D(x_\alpha),
		\qquad x_\lambda=\bigwedge_{\alpha<\lambda}x_\alpha
		\]
		at nonzero limits. The sequence stabilizes at the greatest common fixed point below $x$.
	\end{theorem}
	\begin{proof}
		Word values are downward directed since $uv(x)\le u(x),v(x)$. Their infimum defines a monotone map below the identity, with exactly the common fixed points by the one-letter words. The descending iteration uses only nonempty directed infima. It stabilizes before the Hartogs ordinal of $P$ \cite{Hartogs}, since strict descent would give an injection into $P$. Every common fixed point below $x$ remains below all iterates by transfinite induction. Compare the complete-lattice iteration in \cite{CC79}.
	\end{proof}
	
	\Needspace{5\baselineskip}
	\lead{The first infimum and ordinal delays.}
	\begin{theorem}[Exactness at the first infimum]\label{orig23.4}
		Under the assumptions of \tref{orig23.3}, $D(x)$ is the
		joint core value at $x$ iff each generating interior $K$
		preserves the infimum of the word orbit, that is,
		$K(D(x))=\bigwedge_{w\in W}K(w(x))$.
	\end{theorem}
	\begin{proof}
		The values $K(w(x))$ belong to the orbit, and each $w(x)$
		bounds $K(w(x))$ from above.  Thus the two families have
		exactly the same lower bounds.  The condition reduces to
		$K(D(x))=D(x)$ for every generator.  Apply \tref{orig23.3}.
	\end{proof}
	\begin{example}[Arbitrary ordinal lengths]\label{orig23.5}
		For an ordinal $\gamma$ consider the order obtained by reversing the usual lexicographic order on the pairs
		\[
		(\xi,0),(\xi,1)\quad(\xi<\gamma),\qquad(\gamma,0).
		\]
		The last point is bottom. Every nonempty infimum exists, since $(\gamma,0)$ bounds every subset in the unreversed well order and the set of upper bounds has a least member. Let $K$ move each $(\xi,0)$ with $\xi<\gamma$ to $(\xi,1)$, fixing all other points. Let $L$ move each $(\xi,1)$ to $(\xi+1,0)$, fixing the rest.
		
		In the unreversed order, for $a<b$ and $F\in\{K,L\}$ one has $F(a)\le b\le F(b)$ because each moved point advances to its immediate successor. Thus both maps are monotone also in the reversed order. They are deflations in the reversed order and every image is fixed by the same map. The only common fixed point is bottom. Starting at $(0,0)$, iteration of $LK$ with infima at limits gives $(\xi,0)$ at stage $\xi\le\gamma$. This follows by the successor formula and the least upper bound of the preceding pairs at a limit. The first fixed stage is exactly $\gamma$.
		
		The all-word operation $D$ of Theorem~\ref{orig23.3} has a different time scale. From $(\xi,0)$ the finite word values run through the successive pairs up to the available finite steps. Their infimum is $(\min(\xi+\omega,\gamma),0)$. If $\gamma=\omega+1$ then $D(0,0)=(\omega,0)$ is moved by $K$, witnessing failure of the first infimum criterion. More generally, choosing $\gamma=\omega\cdot\alpha$ makes the first fixed stage of $D$ equal to any prescribed ordinal $\alpha$. Induction gives $(\omega\cdot\beta,0)$ at stage $\beta\le\alpha$, using continuity of ordinal multiplication in its right argument.
	\end{example}
	
	\section{Closure and compact realization of protection laws}
	\label{G:8}
	
	In a protection system $\SSy$, every finite subset of $M$ may
	belong to the law even though $(\SSy,M)$ fails (A3).  We ask
	when finite tests detect such failures, when limits of laws with
	fixed permissions still define systems and when a system admits
	a presentation with a compact space of responses.
	
	\subsection{Finite detection of protection failures}
	\label{G:8:1}
	
	A finite record may specify both present and absent requests.
	For a lower family, the present requests alone suffice to
	certify failure.
	
	As in Definition~\ref{closeness}, identify each subset of $S$ with its indicator in the product $2^S$ of discrete two-point spaces. A basic neighborhood of $A$ fixes $A\cap F$ for a finite $F\subseteq S$. We use neighborhoods directly because sequences need not detect closedness in an arbitrary product.
	
	\begin{theorem}[Finite detection]\label{finitecharacter}
		For a lower family $\LL\subseteq\Pow(S)$ the following
		conditions are equivalent.  In \textup{(iii)}, directed means
		that any two members have a common upper bound in the subfamily.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finite character.} If every finite subset of $A$ belongs to $\LL$, then $A\in\LL$.
			\item \textup{Finite failures.} Each failure contains a finite failure, equivalently a finite minimal failure.
			\item \textup{Directed unions.} The family is closed under unions of nonempty inclusion-directed subfamilies.
			\item \textup{Topological closedness.} $\LL$ is a closed subspace of $2^S$.
		\end{enumerate}
		Moreover
		\begin{equation}\label{topclose}
			\overline{\LL}=\{A:\Powfin(A)\subseteq\LL\}.
		\end{equation}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Leftrightarrow$(ii)}] Conditions (i) and (ii) are contrapositives followed by finite descent.
			\item[\textup{(i)$\Rightarrow$(iii)}] Any finite subset of a directed union lies in one member, by combining finitely many bounds. Nonemptiness handles the empty subset.
			\item[\textup{(iii)$\Rightarrow$(i)}] The finite subsets of $A$ form a nonempty directed family with union $A$.
			\item[\textup{(i)$\Leftrightarrow$(iv)}] For \eqref{topclose}, membership in the closure lets us match the positive coordinates of every finite subset of $A$ by a member of $\LL$. Lower closure then puts that finite subset itself in $\LL$. Conversely for a finite list of positive and negative coordinates at $A$, the set of the positive coordinates is a finite subset of $A$ and matches the entire list. This proves the formula including the empty case and shows that closedness is equivalent to finite character.\qedhere
		\end{enumerate}
	\end{proof}
	
	Finite verdicts determine at most one law of finite character. Whenever such a law exists, \eqref{topclose} recovers it. Without finite character, the finite subsets of $\mathbb N$ and the full power set give the same finite verdicts.
	
	\lead{Closedness of a class of laws.}
	A point of $2^Q$ is a set of requirements.  In $2^{\Pow(Q)}$
	a point records an entire candidate law, with one verdict $s_A$
	for each $A\subseteq Q$.  With $Q,\BB$ fixed, (A1)--(A2) select
	the protection systems.  For protected structures with specified $M$,
	(A3) requires the coordinate $s_M$ to be true.
	A finite test here inspects finitely many sets, each possibly
	infinite.
	Fix $\BB$ and recall the finite extension condition of
	\sref{fw:logic}.  For each $A$ there must be a finite family
	$F_A$ of permitted extensions of $A$ such that every permitted
	extension contains some member of $F_A$.
	
	\begin{further}[Finite extension as a criterion for closedness in a compact verdict space]\label{th:closedlaw}
		The finite extension condition of \tref{th:records}\textup{(ii)} makes $\LL(\BB)$ closed in $2^{\Pow(Q)}$. If that cube is compact, the following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finite extension.} The finite extension condition holds.
			\item \textup{Closedness.} $\LL(\BB)$ is closed in the verdict space.
			\item \textup{Boolean compactness.} Every set of finite
			Boolean formulas in the $s_A$ whose finite subsets have
			models in $\LL(\BB)$ has a common model in $\LL(\BB)$.
		\end{enumerate}
		Under (i), fixing a successful mark preserves closedness and, under cube compactness, the conclusion of (iii).
	\end{further}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] This direction needs no compactness assumption. Violations of (A1) are witnessed by two verdicts. Under the finite extension condition, impose (A1) and for each $A$ require
			\[
			s_A\ \Longrightarrow\ \bigvee_{C\in F_A}s_C .
			\]
			These clauses are equivalent to (A2) in the presence of (A1), including the empty disjunction. Each is closed because it inspects finitely many coordinates. No simultaneous choice of the $F_A$ is needed, since one may impose the clause for every qualifying family.
			\item[\textup{(ii)$\Rightarrow$(iii)}] The truth set of each formula is clopen (both closed and open). Use the finite intersection property in the compact space of laws.
			\item[\textup{(iii)$\Rightarrow$(i)}] Condition (iii) applies to verdict records, giving (i) by \tref{th:records}.
		\end{enumerate} 
		A successful mark adds one clopen constraint, so closedness and the compactness conclusion persist.
	\end{proof}
	
	For identity consequences the class of laws is closed, yet the law of finite subsets of $\mathbb N$ is not closed in $2^{\mathbb N}$. Conversely, permit only singleton supports on $\mathbb N$. Each law is closed in the request cube, yet the laws $\Pow(\{n\})$ converge pointwise to $\{\nil\}$, which violates (A2). Thus neither form of closedness implies the other.
	
	The converse for a single fixed mark can fail. On $\mathbb N$ permit the entire carrier and all singletons. There is no finite family as in \tref{th:records} for $A=\nil$. Requiring the whole carrier as mark leaves only the full law, a closed singleton in the verdict space.
	
	Return to the witness map $V:\Pow(Q)\to\Pow(W)$ of \tref{conj}.
	The next criterion concerns one response at a time.
	\begin{corollary}[When finite conjunction suffices]\label{finiteconjunction}
		Under \textup{(GP1)} the arbitrary conjunction identity \textup{(GP2)} is equivalent to its binary version and finite detection of failures for each fixed response $w$, meaning finite character of $\{A:w\in V(A)\}$.
	\end{corollary}
	\begin{proof}
		Fix $w$ and put $\mathcal L_w=\{A:w\in V(A)\}$.
		The binary identity gives lower closure and, with (GP1),
		all finite conjunction identities.  If a union fails for
		$w$, finite character gives a finite failed subset.  Finitely
		many contributors cover it, so their union fails and one of
		them fails.  This gives (GP2).  Conversely, under (GP1)--(GP2)
		every failure for $w$ is nonempty and contains a failed
		singleton by decomposition into singletons.
	\end{proof}
	
	For a presentation $h$ write $C_q=\{w\in W:q\in h(w)\}$ for the
	\emph{passing set} of $q$.  A space is compact here if every
	open cover has a finite subcover.  We impose no separation axiom.
	\begin{proposition}[Compactness of a given repertoire]\label{compactW}
		A presentation has a law of finite character iff every cover of $W$ by members of $\{W\setminus C_q:q\in Q\}$ has a finite subcover. A compact topology on $W$ in which every $C_q$ is closed suffices.
	\end{proposition}
	\begin{proof}
		The equation $\bigcap_{q\in A} C_q=\nil$ means the complementary sets cover $W$. The finite versions correspond by the same identity. A finite subcover given as sets requires only finitely many test representatives. The empty repertoire is covered by the empty subfamily.
	\end{proof}
	
	\begin{example}[Finitary implication does not give finite detection]\label{kernelsexample}
		On the vector space of finitely supported sequences indexed by $\mathbb N$ over a field, let $Q$ be the coordinate forms and take nonzero vectors as responses. A response covers a form if the vector lies in the kernel of the form. The rule $\Phi A=Q\cap\operatorname{span}(A)$ is sound by linearity and is the identity here by independence. Every finite set of tests leaves an unused coordinate vector. All tests together force the zero vector, which is excluded. Thus even identity consequences do not ensure finite character of an individual law.
	\end{example}
	
	\subsection{Preservation of consequence rules under limits}\label{G:8:2}
	Topological closure preserves finite verdicts by \eqref{topclose}.
	Its effect on (P2) for all laws on $(Q,\Phi)$ depends on $\Phi$.
	Recall from \sref{appA} that finitarity means
	\begin{equation}\label{finitary}
		\Phi A=\bigcup_{F\in\Powfin(A)}\Phi F
		\qquad(A\subseteq{Q}).
	\end{equation}
	Finitarity concerns the premises needed for each conclusion. A finite premise may still have infinitely many consequences.
	
	\begin{theorem}[Compatibility of consequences with limits]\label{topcriterion}
		Fix $(Q,\Phi)$ and write $\CC_\Phi=\Fix\Phi$.  The following
		conditions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finitarity.} $\Phi$ is finitary.
			\item \textup{Directed unions.} $\CC_\Phi$ is closed under unions of nonempty directed families.
			\item \textup{Closedness of the fixed family.} $\CC_\Phi$ is a closed subset of $2^{Q}$.
			\item \textup{Closure of laws.} For every protection law $\KK$, its topological closure in $2^{Q}$ is again a protection law for the same $\Phi$.
			\item \textup{Extension with unchanged finite answers.} Every law has a finite-character extension with exactly the same finite answers.
		\end{enumerate}
		In the last assertion the extension, when it exists, is unique and is the least topologically closed law containing the given law.
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Leftrightarrow$(ii)}] Assume (i). A forced request in the closure of a directed union follows from a finite subset of the union, which is contained in one closed member. Thus the union is closed under consequences. Conversely, the sets $\Phi F$ for $F\in\Powfin(A)$ form a directed family. Under (ii) their union is closed, contains $A$ and lies inside $\Phi A$, proving (i).
			\item[\textup{(i)$\Leftrightarrow$(iii)}] Under (i) if $q\in\Phi A\setminus A$, there is a finite $F\subseteq A$ forcing $q$. Every set containing $F$ and omitting $q$ fails to be closed under consequences. This gives (iii). Conversely a directed union is in the topological closure of the family of its members. Match any finite collection of positive coordinates by one member. Negative coordinates of the union are automatically absent there. Thus (iii) gives (ii), hence (i) by the first equivalence.
			\item[\textup{(i)$\Rightarrow$(iv)}] Suppose (i) holds and $A\in\overline\KK$. For each finite $G\subseteq\Phi A$, there is a finite $F\subseteq A$ with $G\subseteq\Phi F$. Take one finite set of premises for each element of $G$ and then their finite union. If $G$ is empty take $F=\nil$. Formula \eqref{topclose} puts $F$ in $\KK$, hence $G$ in $\KK$. Reapplying the formula gives $\Phi A\in\overline\KK$. The closure is lower by that formula. This proves (iv).
			\item[\textup{(iv)$\Rightarrow$(v)}] By \tref{finitecharacter} this closed law has finite character, and \eqref{topclose} preserves each finite answer.
			\item[\textup{(v)$\Rightarrow$(i)}] For necessity suppose $q\in\Phi A$ lies in no $\Phi F$ for finite $F\subseteq A$. Take the law
			\[
			\KK=\bigcup_{F\in\Powfin(A)}\Pow(\Phi F).
			\]
			It accepts every finite subset of $A$ and rejects $\{q\}$. A finite-character law with these finite answers would accept $A$, then $\Phi A$, then $\{q\}$. This contradiction proves (v) implies (i).
		\end{enumerate}
		Finally every closed lower family is recovered from its finite answers by \eqref{topclose}. The formula also proves minimality.
	\end{proof}
	
	\begin{example}[A limit that changes the rule]\label{limitexample}
		Let ${Q}=N\sqcup\{q\}$ with $N$ the natural numbers and let $\Phi$ adjoin $q$ exactly when the input contains all of $N$. The family of all finite subsets of $N$ is a law. Its topological closure contains $N$ and still rejects $\{q\}$. If one insists on retaining every finite verdict, no closed protection law for this signature can repair the failure.
	\end{example}
	
	\lead{Keeping the finite verdicts or keeping the declaration.}
	For any $\Phi$ put $\Phi_{\rm f}A=\bigcup_{F\in\Powfin(A)}\Phi F$.
	\begin{proposition}[Finitary part and least closed enlargement]\label{fpart}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finitary part.} $\Phi_{\rm f}$ is the greatest finitary closure operator below $\Phi$. It agrees with $\Phi$ on finite inputs. For any $\Phi$-law $\KK$ its topological closure is a $\Phi_{\rm f}$-law.
			\item \textup{Least closed enlargement.} There is always a least topologically closed $\Phi$-law containing $\KK$, although this enlargement may add finite successes.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Extensivity and monotonicity follow from the formula. Each finite $G\subseteq\Phi_{\rm f}A$ lies inside $\Phi F$ for some finite $F\subseteq A$ by finite combination of premises. Thus $\Phi G\subseteq\Phi F$, proving idempotence. Agreement on finite inputs and the formula give finitarity. A finitary operator dominated by $\Phi$ is bounded by $\Phi_{\rm f}$ after taking the union over finite premises. Now $\KK$ satisfies (P2) for $\Phi_{\rm f}$ by (P1), so \tref{topcriterion} applies.
			\item Finally intersect all closed $\Phi$-laws containing $\KK$. The full law belongs to this collection and both properties are preserved by intersection. In the preceding example this enlargement adds $\{q\}$.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Realizability by prescribed outcomes.}
	In the semantics of \eqref{models}, let $\mathcal S=\{A:m(A)\ne\nil\}$ be the family of demands consistent with the outcome tests. Since $m(\Psi A)=m(A)$, this lower family is a $\Psi$-law. It contains every law realizable on the prescribed outcomes.
	\begin{proposition}[Preservation of outcome realizability under topological closure]\label{fixedlimits}
		For fixed tests on $Z$, topological closure preserves realizability by arbitrary nonempty outcome sets for every realizable law iff both of the following conditions hold.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Finite inconsistency.} If $m(A)=\nil$, some finite $F\subseteq A$ has $m(F)=\nil$.
			\item \textup{Finite entailment on consistent inputs.} For $m(A)\ne\nil$ and $q\in\Psi A$, some finite $F\subseteq A$ has $q\in\Psi F$.
		\end{enumerate}
		Equivalently, $\Psi$ is finitary and $\mathcal S$ has finite character.
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Apply the assumed preservation to $\mathcal S$ itself. By \tref{semantic} it is the largest realizable law, so its closure cannot enlarge it. This proves (i).
			\item If (ii) fails, the union of $\Pow(\Psi F)$ over the finite $F\subseteq A$ is a law. It is consistent since for $B\subseteq\Psi F$ we have $m(B)\supseteq m(\Psi F)$ and $m(\Psi F)=m(F)\supseteq m(A)\ne\nil$. Thus \tref{semantic} realizes it.  Its topological closure contains $A$ but omits $\{q\}$ by \eqref{topclose}. This contradicts \tref{semantic}.
		\end{enumerate}
		Conversely (i) makes $\mathcal S$ closed. At an inconsistent input a finite inconsistent subset forces every $q$, so (i) and (ii) imply full finitarity of $\Psi$. Apply \tref{topcriterion} and use containment of the resulting closure in $\mathcal S$. The two conditions also follow immediately from the equivalent formulation.
	\end{proof}
	A finite certificate of inconsistency is a finite subfamily of acceptance sets with empty intersection. For an implication with conclusion $q$, add $Z\setminus P_q$ to test for a counterexample. If $Z$ is compact and the $P_q$ are clopen, the finite intersection property gives both certificates whenever required. The criterion itself needs no compactness assumption.
	
	\subsection{Spatial closure of target families}
	
	When each request is a target $Y\subseteq X$, we can vary the
	target itself, testing membership of individual states in $X$.
	Call closedness in $2^X$ \emph{spatial closedness}.  A target
	family $\HH\subseteq\Pow(X)$ need not be lower, so a finite
	test may need both the presence and the absence of states.
	\begin{proposition}[Spatial closedness, arbitrary unions and failure of the converse]\label{spatialclosure}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Spatial closedness.} A family $\HH$ is closed in $2^X$ iff each $Y\notin\HH$ has a finite $F\subseteq X$ such that no $Z\in\HH$ has $Z\cap F=Y\cap F$.
			\item \textup{Arbitrary unions.} A closed family containing $\nil$ and closed under binary unions is closed under arbitrary unions.
			\item \textup{Failure of the converse.} Arbitrary union closure alone does not imply spatial closedness.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The finite restriction is a basic neighborhood disjoint from the family.
			\item To match a finite restriction of a union, include a contributing member for each of its finitely many positive bits. The empty union works for no positive bits. The resulting finite union lies in the family, so closedness proves the assertion.
			\item Finally $\{\nil\}$ together with all infinite subsets of the natural numbers is closed under unions. Every finite restriction of a singleton can be matched by an infinite set although that singleton is absent.\qedhere
		\end{enumerate}
	\end{proof}
	Take $Q=\Pow(\mathbb N)$.  Require each support to be closed
	under arbitrary unions, including the empty union.  This gives
	a consequence signature by \pref{moore}, since intersections
	of such families have the same property.  Offer the family in
	\textup{(iii)} as a single support.  It fails spatial closedness,
	but its principal law is closed in $2^Q$.
	
	Conversely, offer $\Pow(F)$ for each finite $F\subseteq\mathbb N$.
	Each support is spatially closed.  Every finite collection of
	singleton targets succeeds, but all singletons together fail.
	By \tref{finitecharacter} this law is not closed in $2^Q$.
	
	\subsection{Compact presentations of protection laws and choice}
	\label{appC}
	
	In ZF we compare the existence of compact presentations with the
	extension of successes to maximal successes for laws of finite
	character.  First use identity
	consequences on $C$, so any lower family $\LL\subseteq\Pow(C)$
	is a law.  A \emph{compact presentation} means a presentation on
	a compact response space.  Write $K_c$ for the passing set of $c$.
	
	\begin{proposition}[A canonical compact presentation]\label{orig13.2}
		Assume the cube $\{0,1\}^C$ is compact. A lower family $\LL\subseteq\Pow(C)$ has finite character iff it admits a compact response presentation with closed passing sets.
	\end{proposition}
	\begin{proof}
		From compactness to finite character use Proposition~\ref{compactW}. Conversely take $W=\LL$, closed by Theorem~\ref{finitecharacter}, and use $K_c=\{B\in\LL:c\in B\}$. These sets are clopen. Lower closure makes the verdict exact.
	\end{proof}
	\begin{theorem}[Compact presentations of laws of finite character in ZF]\label{orig13.3}
		Every lower family of finite character on every set admits
		a compact presentation with closed passing sets iff every
		binary cube is compact.
	\end{theorem}
	\begin{proof}
		Proposition~\ref{orig13.2} proves the implication from cube compactness. For the converse it remains to derive compactness of $\{0,1\}^I$. Take $C=I\times\{0,1\}$ and let the successes be the graphs of partial functions from $I$ to $\{0,1\}$. Failure is detected by two conflicting values. In the asserted compact presentation restrict to the closed subspace
		\[
		W_0=\bigcap_{i\in I}(K_{(i,0)}\cup K_{(i,1)}).
		\]
		No response passes both values at any one coordinate, since its entire support succeeds. Each response in $W_0$ therefore defines a total binary function. The resulting map is continuous because the two disjoint closed coordinate sets cover $W_0$, and onto because every total graph succeeds. Thus the cube is a continuous image of a closed subspace of the compact repertoire. Surjectivity needs no simultaneous selection of witnesses.
		
	\end{proof}
	
	In ZFC the compact product theorem \cite{Munkres} gives compactness of binary cubes.  Tychonoff's result for powers of the unit interval \cite{Tych} already suffices, since $\{0,1\}^C$ is closed in $[0,1]^C$.  In ZF we distinguish this compactness assertion from maximal extension of successes \cite{Jech}.
	
	\begin{theorem}[Choice as the uniform maximal-extension principle for successes]\label{orig13.4}
		In ZF, the assertion that every success of every lower family of finite character extends to a maximal success is equivalent to choice.
	\end{theorem}
	\begin{proof}
		Fix a success $B$.  The family
		$\mathcal H=\{A\subseteq C:B\cup A\in\LL\}$ contains $\nil$.
		If every finite subset of $A$ belongs to $\mathcal H$, then
		each finite $F\subseteq B\cup A$ lies in a success
		$B\cup(F\setminus B)$ and hence succeeds.  By finite character
		$B\cup A$ succeeds.  Thus $\mathcal H$ has finite character.
		Under choice the Teichm\"uller--Tukey principle \cite{Teich,Tukey}
		gives a maximal $A\in\mathcal H$.  Since $B\cup A\in\mathcal H$,
		maximality forces $B\subseteq A$.  Any successful superset of
		$A$ lies in $\mathcal H$, so $A$ is maximal in $\LL$.
		Conversely, apply the assertion with $B=\nil$ to each nonempty
		lower family of finite character.  This maximal principle is
		equivalent to choice \cite[Theorem~2.1]{Jech}.
	\end{proof}
	
	\lead{Compactness with a prescribed consequence operator.}
	With identity consequences each success could serve as its own witness. On a general signature a successful demand need not be closed under consequences, while every offered support must be.
	
	\begin{theorem}[Compact presentations with closed tests, clopen tests and finitary consequences]\label{compactmodel}
		Assume the binary cube $2^{Q}$ is compact. For a $\Phi$-law $\KK$ let $I=\KK\cap\CC_\Phi$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Closed tests.} The law has finite character iff
			it has a compact presentation with closed passing sets.
			\item \textup{Clopen tests.} A presentation on a compact space with every passing set clopen exists iff there is a subfamily $J\subseteq I$ cofinal in $I$ that is closed in $2^{Q}$. In this case a compact Hausdorff presentation is possible.
			\item \textup{Finitary consequences.} For finitary $\Phi$ and a finite-character law, one may take $J=I$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \emph{Closed tests.} The cover argument of \pref{compactW} gives necessity. Suppose the law has finite character. Use $I$ as the repertoire, with the inclusion as support map. Give it the topology with closed subbasis
			\[
			C_q=\{B\in I:q\in B\}\qquad(q\in{Q}).
			\]
			The case $I=\nil$ is immediate, so assume $I\ne\nil$. Write $U_F=\{A\in\KK:A\cap F\ne\nil\}$ for finite $F\subseteq Q$. Each $U_F$ is clopen in $\KK$ for the cube topology. In the topology just defined on $I$, each closed set $E$ is an intersection of clauses $I\cap U_F$. Consequently its closure $\overline E^{\,\KK}$ in the cube subspace $\KK$ satisfies
			\[
			A\in\overline E^{\,\KK}\quad\Longrightarrow\quad \Phi A\in E .
			\]
			Indeed, $A$ lies in every $U_F$ whose trace contains $E$. Since $A\subseteq\Phi A$ and $\Phi A\in I$, each finite $F$ meeting $A$ also meets its superset $\Phi A$. Hence all the defining clauses hold at $\Phi A$.
			
			Now let a family of closed subsets $E$ of $I$ have the finite intersection property. Their closures in $\KK$ retain that property. By \tref{finitecharacter}, $\KK$ is closed in the assumed compact cube, hence compact. Take $A$ common to the closures. Then $\Phi A$ belongs to every $E$. This proves compactness of $I$ without a choice of clause representations or a separation assumption on $I$.
			\item \emph{Clopen tests.} Clopen passing sets mean the support map to the binary cube is continuous coordinate by coordinate. Its image is compact and hence closed in the Hausdorff cube. It is cofinal in $I$ by \cref{down}. Conversely a closed cofinal $J$ is compact Hausdorff and realizes the law by inclusion. The passing sets are coordinate cylinders in $J$.
			\item \emph{Finitary consequences.} Both $\KK$ and $\CC_\Phi$ are closed in the cube by Theorems~\ref{finitecharacter} and \ref{topcriterion}.\qedhere
		\end{enumerate}
	\end{proof}
	
	\begin{example}[Closed tests can be strictly weaker than clopen tests]\label{clopen}
		Let $N$ be the positive integers, let $d_n$ be distinct new elements, and add one more element $q$. The closure on this disjoint union adjoins $q$ precisely when all of $N$ is present. Use supports
		\[
		H_n=\{d_n\}\cup\{1,\ldots,n\}\quad(n\ge1),\qquad
		H_\infty=N\cup\{q\}.
		\]
		Every one of them is closed under consequences. The generated law has finite character. Indeed, if all finite subsets of $A$ pass and $d_n\in A$, the pairs containing $d_n$ force $A\subseteq H_n$. Without a tag $A$ lies in $H_\infty$.
		
		A compact presentation with closed passing sets uses the indicated supports indexed by $\{1,2,\ldots\}\cup\{\infty\}$ with isolated integers and neighborhoods of $\infty$ containing a tail. Each $d_n$ holds at a single isolated index, each integer holds on a tail including $\infty$, and $q$ holds just at $\infty$. All these sets are closed. In any presentation the maximal successes $H_n$ must occur as exact supports. Their indicators converge in the cube to $N$, which is not a permitted support. The image of a compact presentation with clopen tests would have to contain this limit, an impossibility.
	\end{example}
	
	\lead{The mark at the limit.}
	In Example~\ref{clopen} take $M=N$.  Every finite subset of $M$
	is witnessed by some $H_n$.  Only the response at $\infty$
	witnesses all of $M$ in this presentation.  Its support is
	$H_\infty=\Phi M=N\cup\{q\}$, while the supports $H_n$ converge
	to $N$.  Thus $q$ passes at the limit alone.  By
	\tref{markedfoundation}, $M$ and $\Phi M$ have the same
	witnesses in every permitted presentation.
	
	\clearpage
	\parttitle{Information, composition and interpretation of protection}
	
	\section[Information, composition and transfer of protection guarantees]{\fontsize{13}{16}\selectfont Information, composition and transfer of protection guarantees}
	\label{fw:information}
	
	A policy counts as one candidate even when its actions depend on
	what it observes.  For a protected structure we ask what information
	a policy needs to meet the distinguished requirements and how
	composition and translation affect its guarantees.  For the
	underlying protection system we ask when access to a signal
	changes the law of joint realizability.
	
	\subsection{Information requirements for protection policies}\label{fw:selection}
	Challenges giving the same observation must elicit the same
	action.  For maps $f_i:X\to Y_i$ indexed by $i\in J$, put
	$F(x)=(f_i(x))_{i\in J}$ and write
	\begin{equation}\label{eqobs}
		xE_J y\quad\Longleftrightarrow\quad
		(\forall i\in J)\ f_i(x)=f_i(y).
	\end{equation}
	A function $g:X\to D$ is determined by these observations if
	$g=\bar g\circ F$ for some $\bar g:F[X]\to D$.
	\begin{proposition}[Unique factorization through the observation map]\label{eqfactor}
		For any family \eqref{eqobs}, a function $g:X\to D$ is determined by the observations iff $g$ is constant on $E_J$-classes. In that case it factors uniquely through the observation map with its codomain restricted to its image.
	\end{proposition}
	\begin{proof}
		The fibers of $F$ are exactly the $E_J$-classes. As in the proof of \tref{quotient}, the rule $\bar g(F(x))=g(x)$ is well defined precisely under constancy on fibers, and is then forced on $F[X]$.
	\end{proof}
	
	As in \tref{pt:signals}, a policy uses one action per observed
	value.  Fix a demand on challenges $C_0$ and a common action set
	$B$.  Let $B_c\subseteq B$ consist of the actions admissible at
	$c$ and satisfying \eqref{jointoutcome} for the tests requested
	there.  At an untested challenge put $B_c=B$.  To require an
	outcome there, add the test accepting the whole outcome space.
	For a signal $u:C_0\to Y$ put $Y_0=u[C_0]$.  Allow every policy
	$p:Y_0\to B$ and call it successful if $p(u(c))\in B_c$ for
	all $c\in C_0$.
	
	\begin{theorem}[Constant actions, policy selection and comparison of signals]\label{decision}
		Put $D_y=\bigcap_{c\in C_0,\ u(c)=y}B_c$ for $y\in Y_0$. The following statements hold.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Constant actions.} A successful constant action chosen in advance exists iff $\bigcap_{c\in C_0}B_c\ne\nil$, where the intersection is taken inside $B$.
			\item \textup{Policy selection.} A successful policy based on $u$ exists iff the family $(D_y)_{y\in Y_0}$ admits a choice function. In particular, for finite $Y_0$ it suffices that every $D_y$ be nonempty. The unrestricted assertion that this suffices for every such problem is equivalent over ZF to the axiom of choice.
			\item \textup{Signal comparison.} For a second signal $u':C_0\to Y'$, if $u=v\circ u'$ for a map $v:u'[C_0]\to Y_0$, a successful policy based on $u$ induces a successful one based on $u'$. For all possible choices of $B,B_c$, every problem solvable with $u'$ is solvable with $u$ iff $u'$ is constant on every fiber of $u$.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A fixed action must belong to all $B_c$, and any such action works.
			\item For $C_0\ne\nil$, \tref{pt:signals}\textup{(i)} identifies the policies in (ii) with the choice functions for $(D_y)_{y\in Y_0}$ and gives the finite case. For $C_0=\nil$ the empty function suffices. For necessity of choice in the uniform assertion use an arbitrary family $(A_j)_{j\in J}$ of nonempty sets. Put $C_0=J$, $u=\Id_J$, $B=\bigcup_j A_j$ and $B_j=A_j$. The policy is a choice function. These action sets are legitimate even under \eqref{covereq}, using a binary success outcome for membership.
			\item Composition with $v$ proves the first comparison. If $u'$ is constant on the fibers of $u$, it factors through the image of $u$ by \pref{eqfactor}, so composition proves the converse comparison. Otherwise take $B=u'[C_0]$ and $B_c=\{u'(c)\}$. The identity on $B$ is an admissible policy for $u'$, whereas a policy based on $u$ would have to assign two distinct actions to one observation.\qedhere
		\end{enumerate}
	\end{proof}
	
	For $C_0=\nil$ the empty policy exists even when $B=\nil$ and
	there is no action to choose in advance.  For $B\ne\nil$ a single
	default action extends a policy to unused signal values.
	
	\subsection{Sequential composition of protection mechanisms}\label{fw:sequence}
	Hoare's composition rule uses an intermediate assertion
	\cite[rule D2]{Hoare}.  For the responses considered here we use
	Dijkstra's weakest preconditions \cite{Dijkstra} with the convention
	that every stage must have a nonempty set of outcomes.
	
	Fix both commitments before composing them. Represent the first by $R:X\to\Pow(Y)$. Use $\nil$ for either inadmissibility or absence of an outcome, since both cause every robust test to fail. Define
	\[
	[R]H=\{x:\nil\ne R(x)\subseteq H\}\qquad(H\subseteq Y).
	\]
	For $S:Y\to\Pow(Z)$ take the sequential stage
	\[
	(S\star R)(x)=
	\begin{cases}
		\displaystyle\bigcup_{y\in R(x)}S(y),
		&R(x)\ne\nil\ \text{and }S(y)\ne\nil\text{ for all }y\in R(x),\\
		\nil,&\text{otherwise}.
	\end{cases}
	\]
	Every possible intermediate outcome must admit a continuation.
	The second action may depend on $y$, provided the rule selecting
	it is fixed in advance.  A set $A\subseteq X$ passes the composite
	test $H$ when $A\subseteq[S\star R]H$.
	
	\begin{theorem}[Sequential composition, intermediate tests and witness preservation]\label{sequential}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Sequential composition.} For every final test $H\subseteq Z$,
			\[
			[S\star R]H=[R]([S]H).
			\]
			Composition is associative with identity stages $x\mapsto\{x\}$.
			\item \textup{Intermediate tests.} A set of starting points $A$ passes the composite test iff there exists $B\subseteq Y$ with $A\subseteq[R]B$ and $B\subseteq[S]H$. When feasible, the possible intermediate sets form exactly the interval
			\[
			\left[\bigcup_{x\in A}R(x),\ [S]H\right].
			\]
			\item \textup{Witness preservation.} For a repertoire of
			responses $w$ specifying stages $(R_w,S_w)$, replacing each
			final test $H$ by the intermediate test $[S_w]H$ at $w$
			preserves the witness set of every demand.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The composition formula has the form of Dijkstra's sequential rule \cite[Example~3]{Dijkstra}. Both sides require $R(x)\ne\nil$ and $\nil\ne S(y)\subseteq H$ for every $y\in R(x)$. Each outcome set is recovered as the intersection of its accepted tests, or as $\nil$ if none passes. Thus composition of predicate maps gives associativity and identities.
			\item If $A\subseteq[S\star R]H$, part \textup{(i)}
			gives $A\subseteq[R]([S]H)$, so $B=[S]H$ works.
			Conversely, $A\subseteq[R]B$ and $B\subseteq[S]H$ imply
			$A\subseteq[R]([S]H)$ by monotonicity.  In the feasible case
			$R(x)\ne\nil$ for all $x\in A$, so $A\subseteq[R]B$ is
			equivalent to $\bigcup_{x\in A}R(x)\subseteq B$.  This gives
			exactly the stated interval.
			\item For each $w$ and each request $(x,H)$, part \textup{(i)}
			gives $x\in[S_w\star R_w]H$ iff $x\in[R_w]([S_w]H)$.
			Intersecting the response sets over the demand proves the
			claim.\qedhere
		\end{enumerate}
	\end{proof}
	To use one intermediate test for all responses, tag each $y\in R_w(x)$
	by $w$ as in Example~\ref{uniformstandard}.  The fixed test for $H$
	is then $\{(w,y):y\in[S_w]H\}$.  A union alone can conceal a failed
	continuation.  If $R(x)=\{a,b\}$, $S(a)=\{z\}$ and $S(b)=\nil$,
	the union passes $\{z\}$ even though the composite fails.
	
	\subsection{Transfer of protection certificates across request sets}\label{transfersection}
	Fix presentations $h:W\to\Fix\Phi$ and $h':W'\to\Fix\Phi'$
	on $Q,Q'$ and maps $f:Q\to Q'$, $g:W\to W'$.  We ask how
	identifying requests affects the witnesses and the smallest
	finite evidence of failure.  Such evidence concerns the absence
	of a common witness.  To transfer a guarantee about a specified
	target we must also compare preservation criteria
	(\pref{translate}).
	
	\lead{Sizes of certificates.}
	Use $\mathbb N\cup\{\infty\}$ with $\min\nil=\infty$ and $\sup\nil=0$. For a failure $A$ put
	\[
	\nu_{\KK}(A)=\min\{|F|:F\in\Powfin(A),\ F\notin\KK\},
	\qquad \delta(\KK)=\sup_{A\notin\KK}\nu_{\KK}(A).
	\]
	Finite character makes each $\nu_{\KK}(A)$ finite without
	requiring a uniform bound.  For a closed support $B\in\Fix\Phi$,
	a generator is a set $F\subseteq B$ with $\Phi F=B$.  Put
	\[
	a_\Phi(B)=\min\{|F|:F\in\Powfin(B),\ \Phi F=B\},\qquad
	\alpha(\Phi)=\sup_{B\in\Fix\Phi}a_\Phi(B).
	\]
	Write $\rho(\Phi,\KK)$ for the minimum number of responses in a finite presentation on this signature, with value $\infty$ when no finite presentation exists. In particular $\rho(\Phi,\nil)=0$.
	
	\begin{theorem}[Transfer of witnesses, finite failures, closed supports and cores]\label{transfer}
		Suppose $g$ is onto.  Choose $M\subseteq Q$ and $M'\subseteq Q'$,
		successful when used as marks, and assume
		\begin{equation}\label{transferdata}
			h(w)=f^{-1}[h'(g(w))]\quad(w\in W),\qquad M'=f[M].
		\end{equation}
		Then the following statements hold.
		\begin{enumerate}[beginpenalty=10000]
			\item \emph{Witnesses.} $W_h(A)=g^{-1}[W_{h'}(f[A])]$
			for every $A$.  Thus $A$ succeeds iff $f[A]$ succeeds, and
			$w$ witnesses $A$ iff $g(w)$ witnesses $f[A]$. Compatibility
			of arbitrary families is preserved and reflected.
			\item \textup{Finite failures.} Finite character of the target law implies finite character of the source, with $\delta(\KK_h)\le\delta(\KK_{h'})$. If $f$ is onto, finite character is equivalent on both sides and both $\delta$ and the set of sizes of finite inclusion-minimal failures agree.
			\item \textup{Closed supports.} Suppose $f$ is onto and satisfies the exact consequence condition \eqref{consequal}.
			Direct and inverse images give inverse order isomorphisms between the closed supports and between the successful closed supports. They identify the canonical presentations, the least closed extensions of successful marks and the inclusion orders on their supports. Corresponding closed supports have the same finite generator size, allowing $\infty$. Thus $\alpha$ and $\rho$ agree.
			\item \textup{Cores.} If hosts are also related by an order isomorphism $j:P\to P'$ carrying the protected family $B$ onto $B'$, then existence of cores is equivalent and $jK_B=K_{B'}j$ whenever they exist. Viability transfers for the transported host and viable sets.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \emph{Witnesses.} By \eqref{transferdata},
			$A\subseteq h(w)$ iff $f[A]\subseteq h'(g(w))$.
			Surjectivity of $g$ makes the inverse image of every
			nonempty witness set nonempty.  Apply the resulting
			equivalence to a union of demands, adjoining $M$ in the
			marked case, and use $f[M]=M'$ and preservation of unions
			by direct image.
			\item \emph{Finite failures.} For any failed $A$, a finite failure in $A$ projects to one of at most the same size in $f[A]$. A finite failure in $f[A]$ lifts inside $A$ by one representative per point. Hence $\nu_{\KK_h}(A)=\nu_{\KK_{h'}}(f[A])$, also when infinite. This proves the bound and the forward finite-character implication. If $f$ is onto, take $A=f^{-1}[A']$ for the reverse conclusions. A minimal finite failure cannot meet a fiber twice since deleting one of two such points preserves its image. Its image is minimal by lifting proper subsets. Conversely a finite minimal target failure lifts along a finite section to a minimal failure of the same size.
			\item \emph{Closed supports.} The closure equation and surjectivity give $f[\Phi A]=\Phi'f[A]$. Each source closed set $B$ is saturated, meaning $B=f^{-1}[f[B]]$.  For a target closed set $B'$, \eqref{consequal} at $f^{-1}[B']$ makes this inverse image closed. This gives both order isomorphisms by (i), identifies the inclusion presentations and sends $\Phi M$ to $\Phi'M'$. A finite generator projects to a generator. For a finite generator of $f[B]$ choose representatives in $B$. Their closure is $f^{-1}[f[B]]=B$, proving equality of generator sizes. The isomorphism of successful closed supports preserves finite cofinal families, hence $\rho$ by \tref{finitepres}.
			\item \emph{Cores.} Finally $j$ carries $B\cap\dn x$ in order onto $B'\cap\dn j(x)$, preserving greatest members and the transported viability condition.\qedhere
		\end{enumerate}
		
	\end{proof}
	\lead{Necessity of minimality.}
	Identify two requests with one. Use identity consequences and empty marks on both sides, with one response of empty support in each system. The unique response bijection satisfies \eqref{transferdata}, and both laws are $\{\nil\}$. The source has failures of sizes one and two, while the target has only a singleton failure. The minimal failures have size one on both sides. This example concerns \textup{(ii)} alone.
	
	\lead{Conditions on translated outcomes.}
	If translated outcome sets are full images under $p$, admissibility
	agrees, and acceptance pulls back exactly, \pref{translate} gives
	the support identity in \eqref{transferdata}.  Check $M'=f[M]$
	separately.  Applying the same test to the identity criteria
	transports preservation.  These conditions compose by substitution.
	
	Surjections can lose symmetries.  Map two names onto one, take
	full laws, mark all names and use one response of full support
	on each side.  Give the target identity consequences and define
	$\Phi A=f^{-1}[f[A]]$ in the source.  The two names can be exchanged
	while the quotient is rigid.  A bijection under the hypotheses
	of \tref{transfer}\textup{(iii)} transports automorphisms by
	conjugation.
	
	\subsection{Information and decomposition of the protection law}\label{signalsection}
	
	\tref{decision} tests a single set of requirements.
	We now compare the protection systems presented by actions and by
	policies that can use a signal.
	
	Take a nonempty challenge set $C$, one request per challenge
	and identity consequences.  Let $h:W\to\Pow(C)$ record the
	supports of the actions available before observation, with
	law $\KK$.  Restrict $u:C\to Y$ to its used values, so
	$Y=u[C]$.  In this subsection $D_y=u^{-1}[\{y\}]$ denotes
	a block of challenges and $\pi_u=\{D_y:y\in Y\}$ the resulting
	partition.
	
	A policy is a function $p:Y\to W$ chosen once. Allow every such function and assume coverage at $c$ depends only on the selected action $p(u(c))$ at that challenge. Thus
	\[
	h_u(p)=\{c\in C:c\in h(p(u(c)))\},\qquad \KK_u=\KK_{h_u}.
	\]
	For $A\subseteq C$ to belong to $\KK_u$, one policy must cover all
	of $A$, though it may use different actions on different blocks.  The systems
	$(C,\Pow(C),\KK)$ and $(C,\Pow(C),\KK_u)$ have the same
	permissions, which split over every partition.  Equality of the
	systems thus reduces to equality of their laws.
	
	\begin{theorem}[Decomposition of the protection law over signal fibers]\label{informationlaw}
		Suppose $Y$ is finite. Then for every $A\subseteq C$,
		\begin{equation}\label{signallaw}
			A\in\KK_u\quad\Longleftrightarrow\quad
			(\forall y\in Y)\ A\cap D_y\in\KK .
		\end{equation}
		Consequently $\KK\subseteq\KK_u$, with equality iff $\pi_u$ splits the success row $\KK$ in the sense of Definition~\ref{splitdef}. If $\KK$ has finite character, the following conditions are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Unchanged law.} $\KK_u=\KK$.
			\item \textup{Minimal failures within fibers.} Each minimal failure of $\KK$ is contained in a single signal fiber.
			\item \textup{Constancy on components.} $u$ is constant on each component of the graph joining two distinct challenges whenever they belong to a common minimal failure.
		\end{enumerate}
		In particular a minimal failure meeting two signal fibers is an explicit family made successful by the observation.
	\end{theorem}
	\begin{proof}
		For any signal set, the exact policy witness set is the indexed product
		\begin{equation}\label{signalwitness}
			W_{h_u}(A)=\prod_{y\in Y} W_h(A\cap D_y).
		\end{equation}
		Indeed, both sides consist of precisely those functions $p$ whose value at each $y$ covers all requests in $A\cap D_y$. For finite $Y$ the product is nonempty iff each factor is nonempty, by finite choice in ZF. A fiber disjoint from $A$ contributes $W_h(\nil)=W$, so this also covers $A=\nil$ and $W=\nil$. This proves \eqref{signallaw}.
		
		An action witnessing $A$ gives a constant policy witnessing $A$. For any block $D$ the projection $\KK|_D$ is $\KK\cap\Pow(D)$. Indeed a trace of a success succeeds by lower closure, and any success inside $D$ is its own trace. Hence the right side of \eqref{signallaw} is precisely the block test in \eqref{split}. This gives the asserted equivalence with splitting.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] If a minimal failure $F$ meets two fibers, every $F\cap D_y$ is a proper subset of $F$ and succeeds. Then $F\in\KK_u\setminus\KK$. Thus (i) implies (ii).
			\item[\textup{(ii)$\Rightarrow$(i)}] Conversely, if $A\notin\KK$ and the law has finite character, \tref{finitecharacter} supplies a finite minimal failure $F\subseteq A$. Under (ii) one has $F\subseteq A\cap D_y$ for some $y$, so that trace fails. For $F=\nil$ any fiber works since $Y\ne\nil$. Thus $A\notin\KK_u$.
			\item[\textup{(ii)$\Leftrightarrow$(iii)}] Finally (ii) is exactly equality of the signal at the endpoints of every edge. This is equivalent to constancy along every finite path. Empty and singleton failures impose no edge constraint and fit in one fiber.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Connectivity and signal range.}
	For a law of finite character, a connected graph forces every nonconstant signal of finite range to enlarge the law. For a globally compatible law $\Pow(R)$, a constant policy already covers $R$. These conclusions concern success. If consequences link requests, each policy support must also be permitted.
	
	\lead{The finite-character test for arbitrary signals.}
	For a law of finite character the equivalence of splitting
	and \textup{(i)--(iii)} in \tref{informationlaw} holds in ZF
	for any nonempty signal range.  Under \textup{(ii)} every
	failure has a failed trace, so the law splits.  Splitting gives
	\textup{(i)} since a policy supplies successful traces and every
	action defines a constant policy.  Conversely, a minimal failure
	meeting two fibers is finite by \tref{finitecharacter}.  Choose
	witnesses of its proper traces on the finitely many fibers it
	meets and use one of them elsewhere.  This yields a policy
	securing the failure, contradicting \textup{(i)}.  The graph
	argument is unchanged.
	
	\lead{Limits of the criterion.}
	On $C=\mathbb N$ offer all sets with infinite complement. They form the law. Every failure remains a failure after any single deletion, so there are no minimal failures and the graph has no edges. Yet both parity classes succeed, and observing parity makes the full demand $C$ succeed.
	
	For infinitely many signal values, \eqref{signalwitness} remains exact. If a demand passes every trace test, the converse of \eqref{signallaw} requires a choice function for the corresponding witness sets. This is automatic in the canonical presentation, where the successful trace itself is an action for identity consequences. In an arbitrary presentation, take $C=Y$, $u=\Id$, and let the actions be the disjoint union of a family $(E_y)_{y\in Y}$ of nonempty sets, each action tagged $y$ covering just $y$. The family $C$ passes the trace tests, but a witnessing policy for it would select one member of each $E_y$. Thus validity of the trace formula for all signals and presentations implies choice, even for the finite-character law of sets of size at most one. Choice suffices by \eqref{signalwitness}.
	
	\section{What successful tests certify about protection}
	\label{fw:tests}
	
	In a presentation of a protected structure $(\SSy,M)$ by responses,
	$M$ certifies preservation precisely when every witness preserves
	the specified target.  In Example~\ref{routeexample},
	both uninterrupted service and service restored after an
	interruption pass the final connectivity test.  We examine how
	the comparisons, the possible outcomes of each response and the
	choice of a common response affect certification.
	\subsection{Protection of identity and observational equivalence}\label{G:2:2}
	Take $X$ as the common space of references and outcomes.
	Use the identity map for both measurement and baseline in
	\eqref{pullmark} and \eqref{cal}.  Each comparison is now a
	relation $R_i\subseteq X\times X$, and calibration at every
	reference is reflexivity of $R_i$.  Put
	$R_J=\bigcap_{i\in J}R_i$, with $R_\nil=X\times X$.
	
	\begin{definition}[Literal identity, relative identity and certification by comparisons]
		\label{identity}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Literal identity.}
			Literal identity is the diagonal $\Delta_X=\{(x,x):x\in X\}$.
			
			\item \textbf{Relative identity.}
			A specified equivalence $E$ on $X$ expresses identity up to the distinctions it retains. For measurement maps $f_i:X\to Y_i$, exact retention of all readings indexed by $J$ is the relation $E_J$ of \eqref{eqobs}.
			
			\item \textbf{Certification by comparisons.}
			For arbitrary comparisons put $R_J[x]=\{y:xR_Jy\}$.  At the
			reference $s$, soundness on outcomes means
			$R_J[s]\subseteq[s]_E$, completeness means
			$[s]_E\subseteq R_J[s]$, and exactness means equality.
			For a mark to certify preservation in a mechanism,
			its witnesses must exist and all must preserve the
			specified target (Definition~\ref{certification}).
		\end{enumerate}
	\end{definition}
	
	\begin{theorem}[Recovery of identity by observations and representation of equivalences]\label{identityobs}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Recovery.} For an equivalence $E$, exact observations \eqref{eqobs} recover $E$ on all of $X$ iff each $f_i$ with $i\in J$ is constant on every $E$-class and the induced functions on $X/E$ jointly separate distinct classes. In particular, they recover literal equality iff they separate points.
			\item \textup{Representation.} Every equivalence admits an exact representation by one measurement map.
			
			For an arbitrary relation $R$, a representation $xRy$ iff $f(x)=f(y)$ for one function, or by simultaneous equalities as in \eqref{eqobs}, exists iff $R$ is an equivalence.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Constancy gives $E\subseteq E_J$, separation the reverse.
			\item Use the quotient projection for any equivalence. Conversely an intersection of equality kernels is an equivalence.\qedhere
		\end{enumerate}
	\end{proof}
	At one reference $s$ it suffices that the fiber of the joint
	reading through $s$ equal $[s]_E$.  This allows the two
	equivalences to differ elsewhere.  By \pref{eqfactor} a further
	reading is determined precisely when it is constant on the
	$E_J$-classes.
	
	\lead{Bounds and one-sided comparisons.}
	For $v:X\to L$ with $L$ preordered, $v(x)\le v(y)$ rules out
	a decrease and $d\le v(y)$ imposes a floor $d\in L$.  For real
	values, $|v(y)-v(x)|\le\epsilon$ bounds the deviation by a fixed
	$\epsilon\ge0$.  Such comparisons need not be equivalences.
	
	\begin{proposition}[Transitivity as the criterion for repeated comparison]\label{drift}
		For a relation $R$ on $X$, the following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Chains of positive length.} Every finite chain $x_0 R x_1 R\cdots R x_n$ of positive length satisfies $x_0 R x_n$.
			\item \textup{Transitivity.} $R$ is transitive.
		\end{enumerate}
		If zero length is also allowed, the precise condition is that $R$ be a preorder. At a fixed reference $s$, with zero length allowed, the precise condition is
		\[
		s\in R[s]\qquad\text{and}\qquad
		(\forall x\in R[s])\ R[x]\subseteq R[s].
		\]
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] Chains of length two force transitivity.
			\item[\textup{(ii)$\Rightarrow$(i)}] Transitivity gives the assertion for positive lengths by induction.
		\end{enumerate}
		Length zero tests reflexivity. For the fixed reference the two conditions follow by lengths zero and two. They suffice by induction starting at $s$.
	\end{proof}
	On the real line, successive steps along $0,1,2$ each have length at most one, yet the endpoints are two units apart. Comparing each stage to the original reference avoids this inference. Transitivity controls finite chains but gives no conclusion about an infinite chain's limit.
	
	\lead{A greatest relation preserving previous guarantees.}
	To retain all previous positive comparisons, take $\mathcal D\subseteq\Pow(X)$ to consist of the acceptance rows $R_i[r]$ for the relevant references and tests. The construction works for arbitrary $\mathcal D$.
	\begin{theorem}[Preservation of positive answers, exact agreement and reflexive comparisons]\label{contexts}
		Define $d(x)=\{D\in\mathcal D:x\in D\}$ and
		\begin{equation}\label{context}
			x\preceq_{\mathcal D}y
			\quad\Longleftrightarrow\quad d(x)\subseteq d(y).
		\end{equation}
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Positive answers.} This is the greatest relation $T$ satisfying
			\[
			x\in D,\ xTy\quad\Longrightarrow\quad y\in D
			\qquad(D\in\mathcal D).
			\]
			It is a preorder.
			\item \textup{Exact agreement.} Its symmetric part, relating $x,y$ when $d(x)=d(y)$, is the greatest equivalence preserving every verdict on $\mathcal D$.
			\item \textup{Reflexive comparisons.} If $\mathcal D$ consists of the rows of a single reflexive relation $R$, then $\preceq_{\mathcal D}$ is contained in $R$, with equality iff $R$ is transitive. More generally, when the collection consists of all rows of a family of reflexive relations $R_i$, it is contained in $\bigcap_i R_i$. Equality holds iff every row of each $R_i$ is upward closed under that intersection.
		\end{enumerate}
	\end{theorem}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For each pair $(x,y)$ preservation of all positive memberships is precisely the inclusion in \eqref{context}. Inclusion is reflexive and transitive.
			\item Equality of the two records is its symmetric part, and is necessary and sufficient for preserving positive and negative answers in both directions.
			\item If $xR_i x$ then the row of $x$ at $i$ belongs to $d(x)$. Inclusion implies $xR_i y$. For the converse inclusion in the family assertion one needs precisely that membership in each row pass along every pair in $\bigcap_i R_i$. For a single relation this is transitivity.\qedhere
		\end{enumerate}
	\end{proof}
	The preorder in \tref{contexts} must preserve every acceptance
	set.  We next ask what happens if we require only inclusion
	in the original relation.
	\begin{proposition}[Greatest preorder and greatest equivalence inside a reflexive relation]\label{largestpre}
		Let $R$ be a reflexive relation.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Greatest preorder.} The relation $R$ has a greatest preorder contained in it iff $R$ is transitive.
			\item \textup{Greatest equivalence.} The relation $R$ has a greatest equivalence contained in it iff $R\cap R^{-1}$ is transitive.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For each $(x,y)\in R$ the diagonal together with $(x,y)$ is a preorder contained in $R$. A greatest preorder must contain all these pairs and hence equal $R$. Conversely a transitive $R$ itself works.
			\item For equivalences use the diagonal together with both directions of any pair in $R\cap R^{-1}$. Taking all such pairs proves necessity, and the intersection is an equivalence when transitive.\qedhere
		\end{enumerate}
	\end{proof}
	For distance at most one on the line, the two closed unit-radius intervals with $x$ as opposite endpoints intersect only at $x$. Preserving every positive comparison therefore forces equality. For a single reference $s$, any new value in $[s-1,s+1]$ suffices.
	\subsection{Failure, feasibility and essential tests}\label{G:2:3}
	Fix a reference $s$, a reference mark $J$ as in
	Definition~\ref{reference}, and a domain $D\subseteq Z$ of
	possible outcomes.  In the notation of \eqref{pullmark} put
	\[
	H_i=p_i^{-1}[P_i(s)],\qquad F_i=Z\setminus H_i,\qquad
	F_J=\bigcup_{i\in J}F_i .
	\]
	The accepted outcomes in $D$ form $D\setminus F_J$.  A test is
	\emph{essential on $D$} if deleting it changes this set.  For
	irreducibility of a mark in a presentation
	(Definition~\ref{irreducibility}), deletion must change the
	witness set.  A distinguishing outcome in $D$ need never occur
	under an available response.
	
	\begin{definition}[Failure, feasibility, nontriviality and classification errors]
		\label{failuredef}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textbf{Failure.} An outcome fails the comparisons in $J$ iff it is in $F_J$.
			
			\item \textbf{Feasibility.} The reference mark $J$ is feasible in $D$ if $D\setminus F_J\ne\nil$.
			
			\item \textbf{Nontriviality.} The reference mark $J$ excludes a possible outcome if $D\cap F_J\ne\nil$. Call the mark nontrivial in $D$ if it is feasible and excludes a possible outcome.
			
			\item \textbf{Classification errors.} If an exact identity class $C\subseteq Z$ has been designated, a false positive lies in $D\setminus(F_J\cup C)$ and a false negative in $D\cap C\cap F_J$.
		\end{enumerate}
	\end{definition}
	
	Two distinct singleton acceptance sets in $D$ are individually feasible but have empty intersection. Even a nonempty intersection need not contain the full outcome set of any available response. Conversely, a successful intervention may eliminate all failures. Requiring nontriviality again after intervention could then exclude the very guarantee sought.
	
	\begin{proposition}[Essential tests, finite reduction and the infinite obstruction]\label{essentialtests}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Essential tests.} For $i\in J$, deletion of $i$ changes the decision on $D$ iff
			\[
			D\cap\left(F_i\setminus\bigcup_{j\in J\setminus\{i\}}F_j\right)
			\ne\nil .
			\]
			\item \textup{Finite reduction.} Every finite mark contains an inclusion-minimal submark with the same verdicts on $D$.
			\item \textup{Infinite obstruction.} The assertion can fail for infinite marks even with an accepted baseline.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item The displayed set consists exactly of the outcomes passing after deletion and failing before it.
			\item Finite descent removes redundant tests until none remain. If a proper submark had the same verdicts, deleting any one omitted member could not have changed the verdicts.
			\item For the infinite case take $Z=D=\mathbb N\sqcup\{*\}$, $H_n=\{*\}\cup\{k\in\mathbb N:k\ge n\}$ and baseline $*$. The full intersection is $\{*\}$. Precisely the unbounded index sets yield it, and removing one index preserves unboundedness.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Loss of information through observation.}
	Let $u:D\to Y$ be the available observation. A decision using $u$ must be constant on each fiber. For $P\subseteq D$ define
	\[
	P^-_u=\{z\in D:u^{-1}[\{u(z)\}]\subseteq P\},
	\qquad P^+_u=u^{-1}[u[P]] .
	\]
	These are the lower and upper approximations by observation classes \cite{Pawlak}.
	\begin{theorem}[Certification with partial information]\label{obsmin}
		The greatest set that can be accepted using $u$ without a false positive relative to $P$ is $P^-_u$. The least union of fibers of $u$ containing all of $P$ is $P^+_u$. The following are equivalent.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Exact decision.} Membership in $P$ can be decided exactly from $u$.
			\item \textup{Equal approximations.} $P^-_u=P=P^+_u$.
			\item \textup{No mixed fiber.} No observation is shared between $P$ and $D\setminus P$.
		\end{enumerate}
		For any collection of desired tests, equality of their Boolean answer vectors is the coarsest equivalence on $D$ permitting all their exact decisions.
	\end{theorem}
	\begin{proof}
		The lower approximation takes all fibers contained in $P$,
		the upper all fibers meeting $P$ \cite[Section~2]{Pawlak}.
		Every decision based on $u$ selects whole fibers, giving
		the two extremal assertions.
		\begin{enumerate}[beginpenalty=10000,leftmargin=4.7em]
			\item[\textup{(i)$\Rightarrow$(ii)}] Exact decidability makes $P$ a union of fibers of $u$, so both approximations equal $P$.
			\item[\textup{(ii)$\Rightarrow$(iii)}] If the approximations coincide, no fiber can meet both $P$ and its complement.
			\item[\textup{(iii)$\Rightarrow$(i)}] In the absence of mixed fibers, assign to each observed value the common verdict on its fiber.
		\end{enumerate}
		Simultaneous decisions require precisely constancy of the answer vector on each class.
	\end{proof}
	The outcome domain determines what a count can certify. If only one pair can survive together, a count of two identifies it. If all three pairs of a three-element set are possible, the same count cannot distinguish them.
	
	Observing positivity at each time gives the same record for
	$v(n)=1$ and $v(n)=2^{-n}$.  Only the first history is bounded
	away from zero.  This mixed fiber precludes exact certification
	of a uniform positive lower bound from the positivity record.
	
	\subsection{Protection guarantees of a single response}\label{G:3:3}
	Fix one challenge and allow every acceptance set $P\subseteq Z$
	as a test.  We characterize the families $\mathcal G\subseteq\Pow(Z)$
	of positive answers arising from a single admissible response under
	\eqref{covereq} and recover the outcome set, including the empty case.
	
	\begin{theorem}[The guarantee of a single response]\label{principal}
		There exists $O\subseteq Z$ such that
		\begin{equation}\label{nonemptyO}
			P\in\mathcal G\quad\Longleftrightarrow\quad
			\nil\ne O\subseteq P
		\end{equation}
		for every $P\subseteq Z$ iff the following conditions hold.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Exclusion of the empty test.} $\nil\notin\mathcal G$.
			\item \textup{Upward closure.} $\mathcal G$ is upward closed.
			\item \textup{Nonempty intersections.} If $\nil\ne\mathcal H\subseteq\mathcal G$, then $\bigcap\mathcal H\in\mathcal G$.
		\end{enumerate}
		The representing $O$ is unique. It is empty when $\mathcal G$ is empty and equals $\bigcap\mathcal G$ otherwise. In particular, the response passes the test $Z$ exactly when it has an outcome.
	\end{theorem}
	\begin{proof}
		An empty $O$ certifies nothing, so all three conditions hold vacuously. Suppose $O\ne\nil$.
		\begin{enumerate}[beginpenalty=10000]
			\item No empty test contains $O$.
			\item Every superset of a certified test still contains $O$.
			\item An intersection of a nonempty family of certified tests also contains $O$.
		\end{enumerate}
		Conversely, if $\mathcal G\ne\nil$, condition (iii) puts its intersection in $\mathcal G$ and (i) makes it nonempty. Condition (ii) gives every superset, proving \eqref{nonemptyO}. Any nonempty representing set certifies itself and is contained in every certified set, so must equal the intersection. The empty record forces $O=\nil$ since any nonempty outcome set certifies $Z$.
	\end{proof}
	
	The conditions are independent.  The full power set violates
	only \textup{(i)}.  On two points a family consisting of one
	singleton violates only \textup{(ii)}, and the family of all
	nonempty subsets violates only \textup{(iii)}.  On $\mathbb N$
	the cofinite sets are closed under finite nonempty intersections
	but have empty total intersection.  Requiring closure under the
	empty intersection would force $Z\in\mathcal G$, thereby
	requiring the response to have an outcome.
	
	\begin{corollary}[Preservation of guarantees for unrestricted and restricted tests]\label{outorder}
		Assume $O\ne\nil$.
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Unrestricted tests.} A new outcome set $O'$ preserves every guarantee of $O$ iff $\nil\ne O'\subseteq O$.
			\item \textup{Restricted tests.} For a restricted list of tests $\TT\subseteq\Pow(Z)$ and a nonempty record $\mathcal G_{\TT}=\{P\in\TT:O\subseteq P\}$, preservation of all these positive answers is equivalent to
			\[
			\nil\ne O'\subseteq\bigcap\mathcal G_{\TT}.
			\]
			If there are no positive answers to preserve, the requirement is vacuous.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item For the unrestricted statement use $O$ itself as the acceptance set.
			\item For the restricted statement intersect all the required containments. Conversely the displayed inclusion suffices for every one of them.\qedhere
		\end{enumerate}
	\end{proof}
	
	\lead{Omitted outcomes.}
	If one input succeeds and another stalls, recording only the
	completed outputs can conceal the failure.  Include a stopped
	execution as an outcome, as in \eqref{fw:runs}, or check completion
	and acceptance separately at each input.
	
	\begin{proposition}[Agreement of the two success criteria for prescribed and unrestricted tests]\label{angel}
		For a nonempty outcome set $O$ compare the existential and robust decision rules
		\[
		O\cap P\ne\nil,\qquad O\subseteq P .
		\]
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Prescribed tests.} For a test family $\TT$, the two rules agree for all $P\in\TT$ iff all elements of $O$ have identical memberships in the tests of $\TT$.
			\item \textup{Unrestricted tests.} If all subsets of $Z$ are tests, agreement holds iff $O$ is a singleton.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item A difference is precisely a test with one outcome inside and one outside.
			\item Distinct outcomes are separated by a singleton when all subsets are available.\qedhere
		\end{enumerate}
	\end{proof}
	When the response can resolve the uncertainty, its specification
	must say when and how that choice is made.
	
	\lead{A uniform guarantee.}
	A test chosen after seeing the outcome may pass even when no
	single test covers every outcome.  We ask when one bound can
	be fixed in advance.
	
	\begin{proposition}[When a bound can be fixed in advance]\label{uniformmargin}
		Let $\nil\ne O\subseteq Z$ and let $\mathcal T\subseteq\Pow(Z)$ be directed by inclusion, meaning that it is nonempty and any two members are contained in a third member. Assume that $O\subseteq\bigcup\mathcal T$. A single $T\in\mathcal T$ contains $O$ iff this cover of $O$ has a finite subcover. In particular this holds if $O$ is compact and the traces of the members of $\mathcal T$ on $O$ are relatively open.
	\end{proposition}
	\begin{proof}
		A single member gives a finite subcover. Conversely a finite subcover of a nonempty set uses at least one member. Repeated directedness bounds all those members by one element of $\mathcal T$. Compactness supplies the stated sufficient condition.
	\end{proof}
	Without directedness, two singleton tests may cover two outcomes separately while no test in the family covers both.
	
	\subsection{Shared and parallel protection commitments}\label{composesection}
	A single policy may specify different actions for different
	observations (\tref{decision}).  For two mechanisms the analogous
	question is which responses can be used together.
	
	Use disjoint tags for the challenges and requests of the two
	mechanisms, with support maps $h_i:W_i\to\BB_i$ on $Q_i$.
	In parallel composition an allowed pair $(w_1,w_2)\in E\subseteq
	W_1\times W_2$ has support $h_1(w_1)\sqcup h_2(w_2)$ because
	admissibility, outcomes and tests at each input come from its
	component.  Permit all $B_1\sqcup B_2$ with $B_i\in\BB_i$.
	The unrestricted law uses $E=W_1\times W_2$.  When $W_1=W_2=W$,
	shared commitment uses the diagonal $E=\{(w,w):w\in W\}$.
	
	A restriction on pairs can remove some local successes.
	The coupling of \sref{sec:CombinationAlgebra} requires both
	local laws to be retained.  Here we allow any $E$.
	
	\begin{proposition}[Joint witnesses, unrestricted parallelism and shared commitments]\label{parallel}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item \textup{Joint witnesses.} For $A_i\subseteq Q_i$ the witnesses of $A_1\sqcup A_2$ are
			\[
			E\cap\bigl(W_{h_1}(A_1)\times W_{h_2}(A_2)\bigr).
			\]
			\item \textup{Unrestricted parallelism.} The restricted law
			equals the unrestricted law iff every $(w_1,w_2)\in W_1\times W_2$
			admits $(v_1,v_2)\in E$ with $h_i(w_i)\subseteq h_i(v_i)$
			for $i=1,2$.
			\item \textup{Shared commitments.} In the diagonal case the joint demand succeeds exactly when the two witness sets intersect.
		\end{enumerate}
	\end{proposition}
	\begin{proof}
		\leavevmode
		\begin{enumerate}[beginpenalty=10000]
			\item Coverage is componentwise, which gives the formula.
			\item By \textup{(i)}, unrestricted success requires both
			component demands to succeed.  This includes the empty demand
			on either side, which requires a response there.  Apply equality
			of the laws to the full supports of any response pair to obtain
			domination.  Conversely, a dominating pair in $E$ witnesses every
			demand covered by the original pair.
			\item On the diagonal the displayed set consists of copies of the common witnesses.\qedhere
		\end{enumerate}
	\end{proof}
	Give each mechanism one request and the same response set $W=\{0,1\}$. If only $0$ covers each request, the two requests have a shared witness. Now let only $1$ cover the second request. Both component laws stay the same, but the shared witness disappears.
	
	\subsection{What a protected structure determines about preservation}\label{G:10:1}
	Take one challenge, one admissible response $w$ and a request $q$
	that a device operate.  Write $Z=\{o,b\}$, where $o$ means that
	the original operates and $b$ that a replacement operates.  The
	test accepts $Z$, while the criterion for retaining the
	original has acceptance set $\{o\}$.  Compare the outcome sets $\{o\}$ and $\{b\}$.
	With identity consequences both give
	\[
	h(w)=\{q\},\qquad \KK=\Pow(\{q\}),\qquad
	M=\{q\},\qquad W_h(M)=\{w\}.
	\]
	The two mechanisms present the same protected structure and have
	the same witness.  The preserving class is $P_*=\{w\}$ in the
	first and $P_*=\nil$ in the second.  By Definition~\ref{certification},
	only the first presentation certifies retention of the original.
	
	The loss here occurs in the test itself.  Passing from supports
	to the law can also discard multiplicities and change the
	available witnesses without changing any joint verdict
	(\cref{down}).  Passing to individual verdicts can then lose
	joint success (Example~\ref{trilaw}).
	
	\clearpage
	\section{Discussion and conclusion}
	\label{sec:DiscussionConclusion}
	
	Protection is relative to a specified target, a family of
	conditions and a criterion of preservation.  In a direct
	presentation, protection of $S_0$ under $C$ means
	$S_0\in\Prot(C)$.  For example, under access by $A$ a specified
	subalgebra $N_0$ is protected precisely when $N_0\subseteq A'$
	(Definition~\ref{commutant}).  The criterion here is relational.
	It asks whether every element of $N_0$ commutes with every
	element of $A$.
	
	\lead{Axioms and realization.}
	A protected structure $\PP=(Q,\BB,\KK\,;\,M)$ singles out
	requirements $M$ that one candidate can meet together.  Its
	underlying protection system $\SSy=(Q,\BB,\KK)$ specifies the
	elementary requirements, permitted exact supports and law of joint
	realizability.  Axioms (A1)--(A2) ensure that $\SSy$ has a
	presentation.  By (A3), every such presentation supplies a
	witness of $M$.  A prescribed mechanism must have permitted supports
	and induce exactly $\KK$ (\tref{realizationtheorem}).  Restrictions
	on responses or outcome tests can obstruct realization
	(\tref{fw:admission} and \tref{jointrealization}).
	
	\lead{Information determined by presentations.}
	The requirements common to all witnesses of $M$ can vary with
	the presentation.  On a consequence signature, the successful
	closed supports determine the declared consequences of every
	jointly realizable set.  The greatest declaration consistent
	with these supports is the least actual consequence operator
	among the presentations
	(\tref{operatorinterval} and \tref{actualrange}).
	
	The presentations of a protection system together determine which
	members of $\KK$ belong to $\BB$.  On five elementary requirements,
	two protected structures can have the same law, the same $M$,
	identical presentations and isomorphic permission families, yet
	only one admits a common nontrivial factorization of its law and
	permissions (\tref{th:hidden}).  Permissions outside the law can
	also affect symmetries and admissible revisions.
	
	A morphism of protection systems carries jointly realizable sets
	forward and pulls all permissions back.  A morphism of protected
	structures also carries $M$ onto the distinguished requirements
	of the target.  These conditions enter both the reconstruction of
	the categories (\tref{intro:reconstruction}) and their separation
	from the categories compared in \tref{th:distinction}.
	
	\lead{The six basic properties.}
	Non-collapse requires a witness of $M$ in a specified viable class.
	In a presentation, $M$ is irreducible for its witnesses if removing
	any requirement enlarges the witness set.  A system on nonempty $Q$
	is jointly irreducible if its permissions and law admit no common
	nontrivial split.  Compatibility requires one candidate
	to meet the combined requirements, including $M$ when specified.
	For closeness to a family, each finite test must admit a matching
	member, which may depend on the test.  A law is closed iff each
	failure contains a finite failure (\tref{finitecharacter}).
	Completeness requires that every preserving response meet $M$ or,
	for consequences, that every valid implication be declared.
	Universality concerns initial or terminal objects for specified
	maps.  For instance, \tref{universalmark} distinguishes the least
	law admitting $M$ from the terminal presentation of a fixed system.
	
	\lead{Certification of the specified target.}
	A viable protected part may be strictly smaller than its host.
	When a greatest protected part exists, testing it decides whether
	any protected part meets the original criterion under the
	upper-closure hypothesis of \tref{markcore}.  For responses, preservation of
	$S_0$ by a specified $w_0$ means $w_0\in P_*$.  To infer that
	claim from the mark, we need
	\[
	w_0\in W_h(M)\subseteq P_* .
	\]
	The two mechanisms in \sref{G:10:1} agree on the protected
	structure and even on the sole witness of $M$.  Only one preserves
	the original device.  The requirement tests whether a device
	operates.  The preservation criterion also specifies which device
	must operate.
	
	\clearpage
	\linespread{1.045}\selectfont
	\appendix
	\addtocontents{toc}{\protect\addvspace{.4em}}
	\makeatletter
	\renewcommand*{\toclevel@section}{0}
	\renewcommand*{\toclevel@subsection}{1}
	\makeatother
	
	\section{Worked examples and an invariant realization}
	\label{fw:examples}
	
	We apply the criteria for a common witness to performance bounds
	and to the timing of a decision.  Finally, we start with the laws
	alone and construct a simultaneous realization by transformations
	of one state space.
	
	\subsection{Performance histories}
	\label{ex:histories}
	
	The choice of test determines which losses count as failures.
	The timing of a commitment determines whether the same bound
	must hold for every possible history.
	
	\begin{example}[Distinct failure conventions]\label{failureconventions}
		Consider histories $v:\mathbb N\to[0,\infty)$ with $v(0)=1$.
		The history $v(n)=2^{-n}$ remains positive but has no uniform
		positive lower bound.  The history $1,\tfrac12,1,1,\ldots$
		has such a bound but decreases at the first step.
		The history $v(n)=1+n$ is nondecreasing but fails to retain
		the initial value exactly.  These are comparisons of entire
		histories.
	\end{example}
	A bound may be uniform in time without being uniform across histories. For each positive integer $k$ let
	\begin{equation}\label{performance}
		v_k(0)=1,\qquad v_k(n)=1/k\quad(n\ge1).
	\end{equation}
	Each history has lower bound $1/k$, yet no positive lower bound
	works for all $k$.
	
	Endpoint comparisons alone can miss a loss even for a continuous history. On $[0,2]$, the function $v(t)=(1-t)^2$ has equal endpoint values but vanishes at $t=1$.
	
	Apply \pref{uniformmargin} to the histories in \eqref{performance} with $Z=\{v_k:k\ge1\}$, $O=Z$ and $T_j=\{v\in Z:(\forall n)\ v(n)\ge1/j\}$. For each positive integer $j$, $T_j=\{v_1,\ldots,v_j\}$. Every finite subfamily of histories lies in some $T_j$, yet no $T_j$ covers $O$. Allowing arbitrary positive margins gives the same verdict, since every positive real number dominates some $1/j$.
	
	\begin{example}[From performance histories to a marked law]\label{marginlaw}
		On the domain $Z$ above take one challenge and request set
		$Q=\{q_*\}\cup\{q_j:j\ge1\}$.  The request $q_j$ requires
		the bound $1/j$ throughout, while $q_*$ requires some positive
		bound for the realized history.  Their acceptance sets are
		$T_j$ and $\bigcup_{j\ge1}T_j=Z$, respectively.  Put
		\[
		\Phi A=\{q_*\}\cup
		\{q_j:(\exists i\le j)\ q_i\in A\}.
		\]
		The operator is extensive, monotone and idempotent.  With only
		the passive response $w$ giving $O(w)=Z$, the exact support is
		$\{q_*\}$ and the law is $\Pow(\{q_*\})$.  The mark $\{q_*\}$
		certifies a bound for each history separately.
		
		Add $w'$ with $O(w')=\{v_1,v_2\}$.  Its support is
		$B=\{q_*\}\cup\{q_j:j\ge2\}$.  Both supports are $\Phi$-closed
		and $\KK=\Pow(B)$.  Thus $(Q,\Phi,\KK\,;\,\{q_*,q_2\})$ is a
		protected structure.  Its sole witness $w'$ guarantees the
		same bound $1/2$ before the outcome is known.  Exact retention
		of the initial value on $Z$ is equivalent to $q_1$, since only
		$v_1$ retains it.  Neither response guarantees $q_1$.
	\end{example}
	
	\Needspace{10\baselineskip}
	\subsection{Levels of commitment}\label{ex:levels}
	The policy test in \tref{decision} distinguishes a separate
	choice at each challenge, a policy fixed before a signal is
	observed, and one action chosen in advance.
	
	\begin{example}[Three levels of commitment]\label{commitmentlevels}
		Take challenges $0,1$ and actions $a\ne b$.  Suppose the
		passing action sets are $B_0=\{a\}$ and $B_1=\{b\}$.
		Separate choices succeed.  A successful policy exists iff the
		signal distinguishes $0$ and $1$.  With distinct values the policy
		can assign $a$ at the first and $b$ at the second.  With one value
		it would need an action in $B_0\cap B_1=\nil$.  No constant action
		works.  If $a$ is added to $B_1$, the constant action $a$ succeeds
		under every signal.
	\end{example}
	
	\Needspace{13\baselineskip}
	\subsection{Realization by invariance}\label{ex:invariance}
	We now prescribe several laws on the same set of tests.  For
	each law we seek a host in which a demand succeeds exactly when
	some nonempty part is invariant under all the requested
	transformations.  Here invariant means mapped into itself.
	
	\begin{theorem}[Simultaneous invariant realization]\label{invariant}
		Let $C$ be a set of tests, $S$ a set of labels and $L_s\subseteq\Pow(C)$ for each $s\in S$. The families $L_s$ are all lower if and only if there exist a common state set $Z$, commuting idempotent transformations $f_c:Z\to Z$ for $c\in C$ and hosts $U_s\subseteq Z$ such that for every $s\in S$ and $A\subseteq C$
		\[
		A\in L_s\quad\Longleftrightarrow\quad
		(\exists\,\nil\ne Y\subseteq U_s)(\forall c\in A)\quad f_c[Y]\subseteq Y .
		\]
		If the $L_s$ are laws for one consequence signature $(C,\Phi)$, we can arrange that for each state in a host the set of tests fixing that state is closed under consequences.
	\end{theorem}
	\begin{proof}
		The same invariant part witnesses every subdemand, so each
		$L_s$ is lower.  Conversely, take $I_s=L_s$ in general and
		$I_s=L_s\cap\Fix\Phi$ in the signature case.  In both cases
		$\dn I_s=L_s$, by \tref{repr} in the second.  Define
		\[
		U_s=\{(s,B):B\in I_s\},\qquad
		Z=\{*\}\cup\bigcup_{s\in S}U_s ,
		\]
		where $*$ lies outside every host.  Let $f_c(*)=*$ and put
		\[
		f_c(s,B)=
		\begin{cases}
			(s,B),&c\in B,\\
			*,&c\notin B .
		\end{cases}
		\]
		A composite of two maps fixes $(s,B)$ iff both tests belong
		to $B$, sending it to $*$ otherwise.  Hence the maps commute
		and are idempotent.  The tests fixing $(s,B)$ are exactly $B$.
		
		If a nonempty $Y\subseteq U_s$ is invariant under the maps
		indexed by $A$, each $(s,B)\in Y$ satisfies $A\subseteq B$
		since $*\notin Y$.  Conversely any such state gives the
		invariant singleton $\{(s,B)\}$.  Thus the successful demands
		are precisely $\dn I_s$, also when $I_s=\nil$ and the host
		is empty.
	\end{proof}
	
	For a specified nonempty $Y_0\subseteq U_s$, the criterion of
	Definition~\ref{target} is $f_c[Y_0]\subseteq Y_0$ for every
	$c\in A$.  In this construction that is equivalent to
	$A\subseteq B$ for \emph{every} $(s,B)\in Y_0$.  Success of
	$A$ alone requires only one such state in the host.  The
	construction realizes the laws without recovering a prescribed
	target or prescribed dynamics.
	
	\section*{Disclosure of AI assistance}
	
	The author used OpenAI's ChatGPT and Anthropic's Claude in
	mathematical development, literature searches, drafting, proof
	review and finite computations.  Their contributions included
	the formulation of the axioms and six basic properties, the
	access--commutant example, Example~\ref{threemodes} and the
	distinction between preservation, success and certification.
	
	Assistance with arguments and proofs concerned the selection of
	responses (Theorem~\ref{fw:admission}), assembly of restrictions
	(Theorem~\ref{fw:glue}), categorical comparisons
	(Theorems~\ref{th:distinction} and~\ref{permissionmaps}\textup{(iii)}),
	recovery of permissions (Theorem~\ref{pt:markedlaws}), hidden
	permissions (Theorem~\ref{th:hidden}), the
	\hyperlink{six-requests}{six-request minimum}, the
	\hyperlink{pair-separation}{comparison with closure and consistency
		pairs} and greatest transition-invariant parts
	(Theorem~\ref{fw:transitioncore}).
	
	The author takes responsibility for the mathematical arguments,
	citations and all other content of this paper.
	
	\clearpage
	\phantomsection\label{biblio}
	
\end{document}